\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype,array}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,bookmarksopen,bookmarksopenlevel=0]{hyperref}
\hypersetup{pdftitle={Bounded-Depth Quantum Non-Malleable Codes against Commuting Operators},pdfauthor={Qian Peng and Peiwei Wu}}
\setlist{topsep=4pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[2]
\newtheorem{result}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint #1}}
\newcommand{\qc}{C_{\mathrm{qc}}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\pref}{pref}
\DeclareMathOperator{\ASL}{ASL}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\cut}{cut}
\DeclareMathOperator{\Dep}{Dep}
\DeclareMathOperator{\Ext}{Ext}
\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\pow}[1]{\lfloor #1\rfloor_{2}}
\newcommand{\Hb}{h_2}
\title{Bounded-Depth Quantum Non-Malleable Codes\\against Commuting Operators}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 31, 2026; revised January 1, 2027}
\begin{document}
\maketitle

\begin{abstract}
We construct public keyless quantum non-malleable codes with a
deterministic isometric encoder that uses zero random coins. For every
fixed arity $b\ge2$ and $0\le c<1$, the codes tolerate arbitrary wiring
through depth $\lfloor c\log_b n\rfloor$ with arbitrary commuting-operator
resources at every gate. Encoding and decoding take uniform polynomial
time. Recovery is exact, the rate is $1-O(n^{-\zeta})$, and the full
diamond error from a mixture of delivery and fixed replacement is
$2^{-\Omega(n^\zeta)}$ for some $\zeta=\zeta(c)>0$. The encoder stores
coherent header labels and polynomial evaluations in the word.
Signed deletion of commuting tests bounds the off-diagonal terms
one block of header bits at a time.

At a fixed rate gap we obtain pure exponential error at fixed depth and
on a bounded-traffic $D$-dimensional mesh through a sufficiently small
multiple of $n^{1/D}$. A private-coin construction gives this error
for a prescribed polynomial budget of ordinary gates.
A separate logarithmic-depth decoder gives rate
loss $O(n^{-1/512})$ and error $2^{-\Omega(n^{97/128})}$ at a smaller
logarithmic coefficient. Conversely, every exact channel decoder of
depth $d$ forces error at least $(1-2^{-k})/\lceil n/k\rceil$ at
tampering depth $d+1$. On an open box of side $L$ with parallel work
tracks and decoder budget $aL+o(L)$, positive rate is possible below
tampering coefficient $2a$ and impossible from $2a$ onward for
$0<a\le D/2$. With an additional unplaced decoder implementation of
depth $o(L)$ and polynomial work, the threshold is $\min(2a,D)$ for
every $a>0$. We give exact bounds on two intermediate approximations.
Pure exponential error at fixed gap for positive fractional logarithmic
depth in the full model and a general converse at $c=1$ with unrestricted
decoder complexity remain open.
\end{abstract}
\clearpage

\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage

\section{How far can a shallow circuit move a message?}\label{sec:question}

At depth $d$ a single output of a circuit with arity $b$ can depend on at
most $b^d$ inputs. Can one store almost one logical qubit per physical
qubit as long as this bound is a strictly sublinear power of the length?
Theorem~\ref{thm:subcone} answers this question affirmatively with
private coins even when the gates share arbitrary commuting resources.
It replaces an acceptance test by a signed sum of tests, each of which
separates some pair of fresh words. The pair may vary across terms.

Can the encoder dispense with all sampled randomness? Simply preparing
the random words in superposition gives the tampering circuit access
to their relative phases. Theorem~\ref{thm:isometric} controls this
coherence by encoding extra marker bits and check symbols in the same
$n$ qubits. For each fixed $0\le c<1$, one isometry per length
suffices. The family and its error exponent may depend on $c$.
Sections~\ref{sec:isometric} and~\ref{sec:iso-security} give the
construction and proof. Section~\ref{sec:obstructions} quantifies
the limits of the argument.

\paragraph{A short route to the isometry.}
Start with the storage and inverse in Section~\ref{sec:isometric}.
Proposition~\ref{prop:iso-finite} bounds the cost of replacing
coherent labels by a mixture. Only then can one regenerate the checks
from the header and use Section~\ref{sec:comparison-end}. The two
cases there are equality and change of a returned sum. Both use
Lemma~\ref{lem:pair-replace}. Its key estimate comes from
Lemma~\ref{lem:twoarms}, via the tracial comparison, Theorem~\ref{thm:query}
and the zero-communication case of \eqref{eq:averaged-header}.
This route needs no large outgoing allowance from Theorem~\ref{thm:header-direction}.

A further question concerns the decoder. For an exact channel decoder,
one additional layer after decoding suffices to force a quantitative
error (Theorem~\ref{thm:channel}). To see why a fast detecting decoder
is delicate, consider the following example.

Suppose we protect two packets separately and give each packet a header from which the
receiver can recover its key. A single layer of disjoint swaps exchanges the packets,
headers included. Both local checks still pass. For two independent logical qubits the
resulting swap can be distinguished from every mixture of keeping the input and replacing
it by a fixed state. For example, it takes $|01\rangle$ to $|10\rangle$ and $|10\rangle$
to $|01\rangle$. No one replacement state gives both outcomes.

Putting an address on every packet would distinguish these two positions.
With $N$ packets, however, an address costs $\lceil\log N\rceil$ bits.
This grows without bound precisely where we want a constant packet size to obtain an exponential
error bound. We instead put a random word at each end of an edge and ask the receiver
to compare the two copies. A permutation might preserve many edges.
To bound how many it preserves, we will need expansion on ordered pairs as well as on
vertices.

\subsection{The channel tested by the receiver}\label{sec:model}
All logarithms are binary. The length $n$ counts every stored qubit, including classical
fields and padding. A uniform polynomial-time encoder $E$ stores $k$
prescribed qubits and may use private independent fair coins.
Theorem~\ref{thm:isometric} uses none. For the first three constructions the detecting decoder $D$
has a classical success
flag. Its output is block diagonal on the message space and an orthogonal one-dimensional
failure sector. Write $\iota$ for the inclusion of the message summand, as an isometry
or as a channel. We require $DE=\iota$ exactly.

\paragraph{One use of a public code.}
Fix the public description first. The strategy may use it to choose
a wiring, gates and a shared prior. The prior is independent of the
message, its reference and the encoder's private coins. In the real
experiment the observer receives $(DTE\otimes\id_F)(\rho_{MF})$.
In the ideal experiment a simulator chosen for $T$ and the description
delivers the message with probability $p$ and otherwise discards it
and prepares $\sigma$. Rejection is an output in the failure sector.
We compare the complete experiments, including failures.

For each allowed channel $T$ on one word there must exist one $p\in[0,1]$ and one density
operator $\sigma$ on the decoded space, possibly including failure, such that
\begin{equation}\label{eq:security}
 \|DTE-p\iota-(1-p)\Tr(\cdot)\sigma\|_\diamond\le\epsilon .
\end{equation}
The same pair works for every input and every reference $F$.
On a joint input $\rho$ the replacement term outputs $\sigma\otimes\rho_F$.
The observer sees the decoded system and $F$. Private environments are discarded.
We use the full completely bounded trace norm
\[
 \|\Phi\|_\diamond=\sup_{F,\,\|Z\|_1=1}\|(\Phi\otimes\id_F)(Z)\|_1 .
\]
A bound on states suffices for a Hermiticity-preserving difference.
Embedding $X$ in the off-diagonal blocks $X/2,X^*/2$ of a Hermitian matrix preserves trace
norm at input and output. Jordan decomposition and convexity then reduce to pure states
of Schmidt rank at most $2^k$.

\paragraph{Access and scheduling.}
The physical operations access one encoded word. Their private records
and the decoder's internal transcript never reach the observer.
Measurements can direct later gates only through the allowed wires,
including any writable memory, routing instructions and copied controls.
Random schedules are independent of the input. There is no free
postselection. When a decoder reads an address and then the indicated
word, fixing both answers in a proof specifies an output effect.
It grants the strategy no further access to the encoding.

Capacity is the supremum of asymptotic lower rates $k/n$ with exact recovery and vanishing
worst-case error. Honest operations have no depth restriction in this definition.
When we restrict the honest decoder, its depth counts the whole channel, including what
happens on malformed words.

\subsection{Depth bounds}\label{sec:results}
A gate receives and returns at most $g$ qubits each way, for a fixed $g\ge2$.
Gates in a layer have disjoint ports. Controls and active memory travel on counted wires.
The locations may share arbitrary input-independent commuting advice as specified in Section~\ref{sec:gates}.
Circuit workspace is polynomial and depth is worst case.
On a mesh a bounded number of qubits can cross a lattice edge in one layer.
Constants in asymptotic estimates may depend on fixed design and hardware parameters.

\begin{result}[Arbitrary wiring]\label{thm:a}
For each fixed $g$ there is a family satisfying \eqref{eq:security} at every depth at most $c_0\log n$, where
\[
 c_0=\frac{1}{2^{28}\log(100g)},\qquad
 \frac{k}{n}=1-O(n^{-1/512}),\qquad
 \epsilon\le 2^{-\Omega(n^{97/128})}.
\]
The detecting decoder has depth $O(\log n)$ on all words
(Section~\ref{sec:logdecoder}). The capacity at this coefficient is one.
\end{result}

\begin{result}[Mesh]\label{thm:b}
Fix the dimension $D$ and the hardware of Section~\ref{sec:mesh}.
For every $0<\xi<1$ there are $c_{D,\xi}>0$ and a family of rate at least $1-\xi$ with
$\epsilon\le 2^{-\Omega_{D,\xi}(n)}$ at depths up to $c_{D,\xi} n^{1/D}$.
In particular every $o(n^{1/D})$ depth bound has capacity one.
\end{result}

\begin{result}[Constant depth]\label{thm:c}
One family works eventually for each fixed pair of arity and depth bounds $g,d$. It satisfies
\begin{equation}\label{eq:constant}
 n-k=\Theta\!\left(\frac{n}{(\log n)^{1/32}}\right),\qquad
 \epsilon\le 2^{-\Omega(n/(\log n)^{124/32})}.
\end{equation}
For each fixed $g,d$ and $0<\xi<1$ a separate family with constant packet size has rate
at least $1-\xi$ and $\epsilon\le 2^{-\Omega_{g,d,\xi}(n)}$.
\end{result}

In Theorem~\ref{thm:b} the coefficient is chosen after the gap.
The capacity statement covers every fixed polylogarithmic depth.
In Theorem~\ref{thm:c} the eventual threshold may depend on $g,d$.
The exponent in~\eqref{eq:constant} is also $\Omega((n-k)/(\log n)^{123/32})$.
Section~\ref{sec:rank} shows why a linear exponent in $n$ requires a positive rate loss
even at depth one.

\paragraph{Which depth orders are sharp?}
The detecting decoders of Theorems~\ref{thm:a} and~\ref{thm:c} have
depth $O(\log n)$ with arbitrary wiring. That of Theorem~\ref{thm:b}
has depth $O_D(n^{1/D})$ on the mesh at fixed gap. Within the respective classes of families having such
decoders, capacity
is zero against the union over all constants in the corresponding depth bound.
For a fixed decoder coefficient, a sufficiently large tampering coefficient suffices.
This conclusion needs only a single readable logical bit.
For arbitrary decoder complexity we prove a separate bound depending on the encoder spectrum,
which can tend to zero. Section~\ref{sec:control} sharpens the arbitrary-wiring bound
for general channel decoders. With unrestricted decoding complexity, the general converse
at $c=1$ in the full commuting model remains open.

\subsection{Comparison of rates and depth conventions}\label{sec:compare}

For the same arity $b=g$, a bound $c\log_b n$ is $(c/\log b)\log n$ in binary units.
Thus the coefficient in Theorem~\ref{thm:a}, expressed in base $b$, is
$c_A=(\log b)/(2^{28}\log(100b))$. A larger admissible depth can cost both error
exponent and speed of decoding. Table~\ref{tab:arbitrary} keeps these three quantities
separate. We write $r=1-k/n$ and $E$ for a lower bound on $-\log\epsilon$ up to
a positive constant. All the statistical guarantees use the full norm in
\eqref{eq:security}. Each line holds for sufficiently large block lengths.

\begin{table}[tbp]
\centering\small
\caption{Arbitrary wiring. The depth column bounds tampering. The last column gives
the honest decoding guarantee or the restriction on public selection.}
\label{tab:arbitrary}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.205\linewidth}>{\raggedright\arraybackslash}p{.187\linewidth}>{\raggedright\arraybackslash}p{.155\linewidth}>{\raggedright\arraybackslash}p{.148\linewidth}>{\raggedright\arraybackslash}p{.216\linewidth}@{}}
\toprule
Construction & Depth & Rate loss $r$ & Exponent $E$ & Implementation\\
\midrule
Theorem~\ref{thm:a} & $c_A\log_b n$ & $O(n^{-1/512})$ & $n^{97/128}$ & $O(\log n)$ depth\\
Theorem~\ref{thm:c}, one family & Each fixed $b,d$ &
$\Theta((\log n)^{-1/32})$ & $\dfrac{n}{(\log n)^{124/32}}$ & $O(\log n)$ depth\\
Theorem~\ref{thm:c}, fixed gap & Fixed $b,d$ & $\le\xi$ & $n$ & $O(\log n)$ depth\\
\midrule
Scattered groups, Theorem~\ref{thm:subcone} & $c\log_b n$, $c<1$ &
$O(n^{-\alpha\eta/4})$ & $n^\zeta$ & Polynomial time, private coins\\
Isometry, Theorem~\ref{thm:isometric} & $c\log_b n$, $c<1$ &
$O(n^{-\zeta})$ & $n^\zeta$ & Polynomial time, zero coins\\
Private list \eqref{eq:initial} & $c\log_b n$, $c<1/5$ & $\le\xi$ &
$\dfrac{n^{(1-5c)/2}}{(\log n)^{16}}$ & Uniform polynomial time\\
One slot \eqref{eq:one-slot} & $c\log_b n$, $c<1/5$ & $\le\xi n^{-\delta}$ & $n^{e_1}$ & Uniform polynomial time\\
Several slots \eqref{eq:many-slots} & $c\log_b n$, $e_2>0$ & $\le\xi n^{-\delta}$ & $n^{e_2}$ & Uniform
polynomial time\\
Fixed list \eqref{eq:public-list} & $c\log_b n$, $0<c<1/9$ & $\le\xi$ & $n^{1-8c}$ & Supplied budget or rational $c$, good list\\
\midrule
Ordinary gates \eqref{eq:design} & At most $s_0(n)$ gates & $5h/n$ & $h/128$ & Good public draw\\
\bottomrule
\end{tabular}
\end{table}

For both scattered groups and the isometry one may take $\zeta=\alpha\eta/16$
with $\alpha,\eta$ as in Section~\ref{sec:scatter-code}. Neither construction
needs a prescribed rate gap. For the private-coin construction,
Corollary~\ref{cor:universal} also gives a single family
covering all fixed subunit coefficients with a weaker uniform estimate.
For the two uniform slot constructions, take $c>0$ and $\delta\ge0$ rational and require
the indicated exponent to be positive. Their exponents are
\[
 e_1=(1-5c)/2-\delta,\qquad
 e_2=\min\{(2-8c-4\delta)/3,\,1-6c-2\delta\}.
\]
At fixed gap the two terms in $e_2$ agree at $c=1/10$.
Several slots improve the one-slot exponent for $0<c<1/7$.
Every $c<1/5$ admits a rational upper coefficient below $1/5$ and a positive
$\delta$ for the one-slot result. Hence capacity is one throughout this strict range.
At $\delta=1/512$, even evaluating the two exponents at $c=c_A$ gives
less than $97/128$. The same comparison holds for any admissible rational
coefficient just above $c_A$.
Theorem~\ref{thm:a} also supplies a fast decoder, a property the list analysis does
not establish. In \eqref{eq:initial} use rational $c$. For
\eqref{eq:public-list} supply $d=\lfloor c\log_b n\rfloor$ or $s$,
or compute the budget from the length (as for rational $c$). A larger
rational design coefficient changes the displayed power. At general
$s^9\log n=o(n)$ the exponent is $n/s^8$ for a good list. Public
selection fails with probability at most $2^{-\Omega_{b,\xi}(s^8)}$.
The choice can instead be nonuniform, or deterministic uniform for a
polynomial-time computable budget when $s^8\log s=O(\log n)$.
Theorem~\ref{thm:ordinary} takes a prescribed polynomial gate budget,
$h/\log n\to\infty$ and $h\le n/10$. One public draw works
simultaneously for that budget with probability $1-o(1)$.
Honest recovery holds for every draw. Equation~\eqref{eq:exceptional}
accounts for additional commuting resources.

\paragraph{Efficient tests.}
The two conditional results use the game in Section~\ref{sec:generator}.
Both give exact recovery and rate tending to one under their respective
resource bounds. Table~\ref{tab:efficient} gives the three contributions
to distinguishing advantage in proof order. The middle term measures
one challenge for the whole generator output. Its reduction to the
decisional assumption includes the polynomial hybrid loss.

\begin{table}[tbp]
\centering\small
\caption{Conditional bounds under the decisional assumption. Add the
three costs in a row. Equality decides whether to reuse the fresh string.}
\label{tab:efficient}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.21\linewidth}lll@{}}
\toprule
Resource & Statistical cost & Expansion & Dummy & Equality\\
\midrule
\ref{thm:cutcode}. $B_A\le(1-\rho)H$,
$B_B\le c_\rho H$, $\nu=\lambda$ &
$2^{\ell-\beta_\rho H}$ & $\operatorname{Adv}_{\rm gen}$ & $2^{1-\lambda}$ & Raw pair\\
\ref{thm:computational}. $d\le c\log_b n$, $c<1/2$,
$n=\nu^C$, $C\delta>2$ &
$\begin{aligned}&O(2^{-\Omega(E_*)}\\&\quad+2^{-\Omega(\lambda)})\end{aligned}$ &
$\operatorname{Adv}_{\rm gen}$ & $2^{1-\nu}$ & Aggregate\\
\bottomrule
\end{tabular}
\end{table}
In the second row $\delta=1-(1+2c)/2$ and $E_*=\lfloor n^{\delta/2}\rfloor$
for the chosen design coefficient. The first row requires the two
outgoing budgets even at small depth. The second permits arbitrary
wiring. The two statistical costs concern intermediate key replacements.
The final guarantees are computational.

\paragraph{Pure and stretched exponentials.}
By pure exponential error we mean $2^{-\Omega(n)}$. At any fixed rate gap
$0<\xi<1$ this holds in Theorems~\ref{thm:b} and~\ref{thm:high}
within the stated depth budgets, in particular for each fixed
polynomial depth $n^\lambda$ with $0\le\lambda<1/D$ on the
bounded-traffic mesh. It also holds for fixed arbitrary-wiring depth.
For logarithmic depth $c\log_b n$, including $0<c<1/5$,
Theorem~\ref{thm:ordinary} gives pure exponential error at fixed gap
for a public draw with a prescribed ordinary gate budget. With
$h=\lfloor\min(\xi/5,1/10)n\rfloor$, its extension still gives
$O(2^{-h/256})$ for $q$ exceptional commuting gates if $2048bq\le h$. With unrestricted commuting resources
at every gate the slot exponents for $0<c<1/5$ are sublinear,
even at fixed gap. Pure exponential error at fixed gap in that
generality remains open. Theorems~\ref{thm:subcone} and~\ref{thm:isometric} give
\emph{stretched-exponential} error and rate tending to one for the
full interval $0\le c<1$. A linear exponent with vanishing rate loss
would contradict Proposition~\ref{prop:rank} already for product Paulis.
At fixed gap, Propositions~\ref{prop:deletion-distance}
and~\ref{prop:product-distance} give exact errors for two steps of
the isometric proof. They leave the optimal channel error open.

\paragraph{Two geometric models.}
Theorem~\ref{thm:b} imposes a constant traffic bound on every edge, including for the
decoder. The remaining rows of Table~\ref{tab:geometry} allow polynomially
many parallel tracks. Both models charge one layer per nearest-neighbor step.
In the second model write $n=L^D$ and let $a,t$ be the limits of the honest decoder
and tampering depth budgets divided by $L$. Raw logical ports can be collocated.
Section~\ref{sec:interface} specifies these ports and the placement of a gate.

\begin{table}[tbp]
\centering\small
\caption{Geometric guarantees. The first two rows give rate $1-\xi$
for a fixed gap. The last three give positive rate below the stated
thresholds. Achievability has error $2^{-\Omega(n)}$ for fixed parameters.
Every zero-rate endpoint includes equality.}
\label{tab:geometry}
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.298\linewidth}>{\raggedright\arraybackslash}p{.39\linewidth}@{}}
\toprule
Hardware & Decoder & Achievable rates and limits\\
\midrule
Bounded traffic, Theorem~\ref{thm:b} & $O_D(n^{1/D})$ depth &
$1-\xi$ through $c_{D,\xi}n^{1/D}$. Capacity one at subdiameter depth.\\
Parallel tracks, Section~\ref{sec:layout} & Midpoint, depth $(D/2+o(1))L$ &
$1-\xi$ for $t<1/M$, with $1/M=\Theta_D(\xi^{1/D})$.\\
Parallel tracks, $0<a\le D/2$ & Depth budget $aL+o(L)$ & Positive below $2a$, zero at and above $2a$.\\
Parallel tracks, $a>D/2$ & Depth budget $aL+o(L)$ & Positive below $D$, zero from $\min(2a,D-1/2+a)$.\\
Parallel tracks, any $a>0$ & Same budget and also depth $o(L)$ with polynomial work without placement &
Positive below $\min(2a,D)$, zero at and above it.\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Why decode first?}
On two complementary basis messages an exact decoder exposes $k$ copies of the same
classical bit. One more layer can use those bits as controls. Comparing the two possible
assignments of the controls to preparations yields a bound on how much erasure the
decoder can tolerate. This argument works even if the decoder always returns a message.
Theorem~\ref{thm:channel} gives its finite-length form. Theorem~\ref{thm:box} combines
it with a volume calculation and a placement of two quantum shares. For $a>D/2$
the general interval in Table~\ref{tab:geometry} remains open. The largest depth
coefficient at a prescribed high rate also remains open.

\paragraph{Where the keys enter.}
An interaction can return a different pair of header words and leave a quantum record.
Uniformity of the original key alone does not account for this record.
Appendix~\ref{app:header} proves the joint comparison \eqref{eq:H}, retaining the
true marginal of the equality flag, changed key and laboratory. Section~\ref{sec:cutcode}
uses equal word lengths. Section~\ref{sec:listcode} uses unequal lengths so that, when
the two endpoints of a returned pair are reversed, the shorter word still fits in the
outgoing allowance. This order of operations is shared by the statistical and
computational proofs.

\paragraph{Proof dependencies for Theorems A--Q.}
\begin{itemize}
\item Theorems~\ref{thm:a} and~\ref{thm:c} share the packet proof
in Sections~\ref{sec:local}--\ref{sec:ac}. Theorem~\ref{thm:b}
uses Theorem~\ref{thm:query} with its own mesh header and row
comparison in Sections~\ref{sec:header}--\ref{sec:geometry}.
Section~\ref{sec:decoders} implements all three decoders.
\item Theorem~\ref{thm:channel} and the upper bounds of
Theorem~\ref{thm:box} use Section~\ref{sec:conditional}.
The lower bounds of Theorem~\ref{thm:box} place the two shares
of Lemma~\ref{thm:qq} from Appendices~\ref{app:keys}--\ref{sec:qqend}.
Theorem~\ref{thm:ordinary} uses the moment and design arguments in
Section~\ref{sec:ordinary}.
\item Theorem~\ref{thm:header-direction} uses the tracial estimates,
Theorem~\ref{thm:query} and the directional argument in
Appendix~\ref{app:header}. It supplies the header for
Theorem~\ref{thm:cutcode} and the list comparisons of
Theorems~\ref{thm:initial}, \ref{thm:single}, \ref{thm:several}
and~\ref{thm:fixed}. The latter reuse the
single-block calculation of Section~\ref{sec:single-block}.
Theorem~\ref{thm:computational} combines the list comparison with
the generator of Section~\ref{sec:generator} used in Theorem~\ref{thm:cutcode}.
\item Theorems~\ref{thm:high}, \ref{thm:subcone} and~\ref{thm:isometric}
use the isolated key of Lemma~\ref{lem:twoarms}, which needs the
tracial estimates and Theorem~\ref{thm:query}. Theorem~\ref{thm:isometric}
adds sequential dephasing to the scattered-group comparisons of
Sections~\ref{sec:scattered}--\ref{sec:comparison-end}. It requires
neither the long communication allowance of Theorem~\ref{thm:header-direction}
nor the long projections and two-share construction of
Appendices~\ref{sec:linear}--\ref{sec:qqend}.
\end{itemize}

\subsection{Earlier work and the two propagation arguments}\label{sec:earlier}

\paragraph{Relation to split-state coding.}
The companion paper by Peng and Wu~\cite{Split}
(\doi{10.5281/zenodo.25834184}) treats communication between shares.
We develop the needed split-state proofs in
Appendices~\ref{app:header}--\ref{sec:qqend}. In particular,
Lemma~\ref{lem:twoarms} supplies the two-word comparison and
Lemma~\ref{thm:qq} gives the security of the circuit scheduled in
Section~\ref{sec:parallel}. The separation of regions, the decoder
schedules and the use of scattered groups concern the circuit model here.
For works listed with both a publication and a versioned preprint,
the theorem, definition and section numbers cited here refer to the
specified preprint unless indicated otherwise.

\paragraph{Local and global circuits.}
Ball, Dachman-Soled, Kulkarni and Malkin~\cite{BDKM} studied classical bounded fan-in
circuits. Gupta, Maji and Wang~\cite{GMW} achieved rate one when each output depends on
at most $\xi\log n$ inputs, $\xi<1$. In the unbounded fan-in model, Ball, Dachman-Soled,
Guo, Malkin and Tan~\cite[Theorems 1--2]{BDGMT} treated small depth, including $\mathrm{AC}^0$.
Both directions of incidence matter here. Theorem~\ref{thm:a} allows a polynomial number
of inputs in a single cone but also limits how many output cones can meet one input.
Freitag, Komargodski, Kondapaneni and Silbak~\cite{FKKS} attain rate one against bounded
polynomial-depth tampering in the auxiliary-input random oracle model.
Our codes use no oracle.

For quantum operations, Bergamaschi~\cite[Theorem 1.3 and Appendix E]{Berg} gave a near-unit-rate
Monte Carlo tamper code with near-linear error exponent for products of single-qubit channels.
Even the opening swap uses gates across qubits. For quantum messages, Broadbent, Kapshikar
and Rochette~\cite[Theorem 15]{BKRdet} prove the existence of tamper-detecting codes under
simultaneous bounds on family size, Kraus rank and entanglement fidelity.
Their later work~\cite[Theorem D and \S7.1]{BKR} gives efficient constant-rate non-malleability
with exponential error for classical messages under bounded global computation.
In the notation of Broadbent, Kapshikar and Rochette (BKR),
the honest circuit budget is $q=\mathrm{poly}(n,p)>p$ for the prescribed
adversarial budget $p$. This dependence matters when fixing a family of codes.
Here the message may be quantum, and gate locations may use shared commuting advice.
Our statistical constructions in the full commuting model do not require a finite
gate set. For comparison, the depth variant of~\cite[\S7.1, Definition 15]{BKR}
counts circuits over a specified gate set with a width bound. Our ordinary-gate
result in Section~\ref{sec:ordinary} controls an arbitrary finite program state
by operator norm. Its gate count and the size of the public sampler are linked.

Schuster, Haferkamp and Huang~\cite[Theorem 1 and Corollary 1]{SHH} construct
approximate unitary designs by combining random designs on overlapping patches.
Their depth bounds concern the unitary ensemble itself. The argument in
Section~\ref{sec:design} needs polynomial size at high moment order and small
error. There we use the balanced-moment bound of~\cite[Corollary 7]{BHH}.
No logarithmic-depth implementation of the resulting decoder is inferred.

Stambler~\cite[Theorems 1.1 and 6.1--6.2]{Sta} studies one-time memories for geometric
circuits with classical processing. Sekii and Nishide~\cite{SN} give constant-depth and
polynomial-depth results for one-time memories. Selecting one of two stored values is
a different correctness and security experiment from~\eqref{eq:security}.

\paragraph{Communication between shares.}
Chattopadhyay and Li~\cite[Theorems 4 and 5.1]{CL} use transcript rectangles for deterministic
classical tampering with bounded communication in each direction.
Aggarwal, Boddu and Jain~\cite[Theorems 1--4]{ABJ} construct
split-state codes for classical messages secure against quantum
tampering, including a one-to-many variant.
Boddu, Goyal, Jain and Ribeiro~\cite[Theorems 1--2]{BGJR} separate an average-case two-share
quantum rate approaching $1/11$ from a worst-case sublinear payload.
Batra, Boddu and Jain~\cite[Theorems 1--2]{BBJ} give a two-share randomness encoder of
rate $1/2$ and a three-share quantum code of rate $1/11$.
Bergamaschi and Boddu~\cite[Theorem 1]{BB} give three-share tamper detection with a bound
on prior entanglement. The use of protected classical information with
quantum data already appears in the split-state constructions
of~\cite[\S3]{BGJR}, \cite[\S5]{BBJ} and~\cite[\S2.2]{BB}.
Here the wiring can cross a proposed partition in one layer. We must
justify a comparison for the selected regions of that wiring and combine
the resulting maps into one simulator uniform over messages and references.

The closest communication result is Peng and Wu~\cite{Split}.
For $t\ge5$ equal quantum shares it gives every fixed rate below $(t-4)/t$ with exponential
error at a sufficiently small positive linear communication budget.
We prove the information-theoretic estimate needed for Theorem~\ref{thm:b}
in Sections~\ref{sec:header} and~\ref{sec:geometry}.
The mesh imposes an additional implementation problem.
An unrestricted laboratory can compute a key by elimination and field inversion.
A mesh decoder must move the bits of each intermediate word through bounded interfaces.
Sections~\ref{sec:header}--\ref{sec:decoders} give an inversion-free header, replace the
random multipliers by two shears, count the traffic including exterior wires, and implement
the resulting detecting channel.

\paragraph{Quantum extraction and authentication.}
Aggarwal, Chung, Lin and Vidick~\cite[Theorem 1]{ACLV} prove quantum
security for Li's seeded non-malleable extractor. Boddu, Jain and
Kapshikar~\cite[Lemma 1 and Theorems 3 and 5]{BJK} develop quantum
alternating extraction and two-source extraction with one or several
tamperings. The transfer arguments here keep the sender's copy and
track the recipient's actual records in commuting algebras.
Barnum, Cr\'epeau, Gottesman, Smith and Tapp~\cite[Protocol 5.2 and Theorem 4]{BCGST}
combine quantum encryption with purity testing. Alagic and
Majenz~\cite[Theorem 4.9]{AM} analyze keyed authentication with
approximate unitary designs. Our public codes must justify the use
of an independent key when the same circuit can affect both the
header and the payload. For Theorem~\ref{thm:isometric} this also
requires bounding interference between coherent header values.

\paragraph{The ordered rank estimate and the header.}
Peng and Wu~\cite{PWC} group equal answer tuples under a common marginal
and sum from the middle of an ordered product. Their classical
linear-exponent result assumes a Schmidt-number bound. The
positive-functional argument and the two tensor transports developed
for the quantum problem~\cite{Split} are proved here in
Section~\ref{app:query}. We use Theorem~\ref{thm:query} in
Section~\ref{sec:coordinates} and prove the independent row-pad
estimate, spectral split and comparison with a prepared return in
Section~\ref{sec:rows}. For the local list, the centered moments of
Cheng and Wu~\cite{CW} motivate the calculation in
Section~\ref{sec:list}.

\paragraph{Why arbitrary wiring needs another proof.}
Divide the word into $t$ blocks of $m$ qubits. In each block reserve $\lfloor m/(t-1)\rfloor$
sites for each other block and match the reserved sites in pairs across blocks.
One layer can then use
$\binom{t}{2}\lfloor m/(t-1)\rfloor=\Theta(n)$ crossing gates at fixed $t$.
The geometry of the mesh gives a small communication coefficient.
A fixed block partition here need not give one.

Instead, Section~\ref{sec:local} extracts a key even when a list of other keys is disclosed,
except for exact copies. Section~\ref{sec:encoding} controls these copies using an affine
action, and stores a private sharing of a computation record for fast decoding.
Sections~\ref{sec:sparse}--\ref{sec:effects} prove that suitably separated comparisons
multiply on an arbitrary shared state. The key difficulty in Section~\ref{sec:stop} is
that the set of copies is known only after reading the returned word.
We retain a common reading until all but a small set of input translations have been removed.
Section~\ref{sec:ac} concludes the estimates.

\subsection{Commuting gates and the doubled circuit}\label{sec:gates}
The finite-port convention is the stochastic operator matrix model of Todorov and
Turowska~\cite[Definition 4.2 and Theorem 6.3]{TT},
with the following wire order. A state on a joint unital $C^*$-algebra
supplies the prior resource independently of inputs and private coins.
Distinct gate locations have commuting local algebras, including adjoints.
For a local Heisenberg operation $\Phi$ the matrix
\[
 C_{ri,sj}=\Phi(|r\rangle\langle s|)_{ij}
 \quad\text{satisfies}\quad C\ge0,\qquad
 \sum_r C_{ri,rj}=\delta_{ij}I .
\]
The indices $i,j$ are inputs and $r,s$ are outputs.
A suboperation has a matrix inequality $\le I$ in the second relation.
Taking norm closures first, the matrix square root gives entries $V_{er,i}$ with $C_{ri,sj}=\sum_e
V_{er,i}^*V_{es,j}$.
These form an isometric or contractive column. The joint operation on disjoint ports pairs
products of the commuting coefficients with the state.
Cyclic representation and von Neumann closure preserve the commutations, including for
an originally singular state.

For two laboratories Proposition~\ref{prop:tracial} proves a whole-channel tracial reduction,
using the periodic method of Haagerup, Junge and Xu~\cite[Theorem 2.1]{HJX}.
Its finite tracial algebra may be diffuse. We use the direct vector formulation for the
local comparisons below. All normalized partial traces in the comparisons are over finite
registers. There is no traciality assumption on the prior and no use of Connes embedding.

\paragraph{Counting wires.}
A register of $b$ bits or qubits consumes $b$ ports.
We use $\mathrm{QNC}^0$ for a constant number of bounded-arity layers in this model.
Noncommuting writable memory from one gate to another uses such ports.
An environment leaving the circuit can be arbitrarily large and is never used as a wire.
Measurements and retained classical records can be dilated locally.
Classical controls follow the same network, with no free scheduler, postselection or global
fan-out. We allow convex mixtures with independent schedules by averaging the positive
simulator coefficients. Local operations and classical communication (LOCC) across a cut
must pay for each transmitted bit. For instance, along a chain of Bell pairs, simultaneous
Bell measurements at the intermediate sites leave the endpoint correction determined by
two parities. Free global classical processing could supply both parities in one round.
Here the bits must travel along wires.

This distinction also arises in measurement and feedforward circuits~\cite[Proposition 1]{ST}.
Hadamard conjugation reverses all constituent controlled-NOT gates of a fan-out, giving
parity. Nehoran, Slote and Yuen~\cite[Theorem 6.1 and Corollary 7.2]{NSY} give exact general
unitary synthesis with exponential ancillary width in linear depth for binary gates and
in constant depth with fan-out. Width alone leaves the bound $g^d$ on the number of external
ports of a single forward or backward cone unchanged.

\paragraph{One common inverse.}
Let $U$ be a joint unitary dilation. A rectangular local isometry $V$ can be completed
on a direct sum by the unitary
\[
 \begin{pmatrix}0&V^*\\ V&I-VV^*\end{pmatrix}.
\]
One can embed the initial and image sectors on opposite values of a private flag, swap
them by $V,V^*$ and fix the orthogonal complement.
This uses only local coefficients and leaves each transmitted wire in its prescribed space
on genuine inputs. Retain the discarded registers.
Save the actual header and payload outputs and run $U^*$ with those ports replaced by
independent maximally mixed qubits with fresh purifications.
The inverse acts on these dummies and the actual environment, including the ignored physical
filler. It has no access to the saved outputs. This is an operation in the proof.

In the undirected wire graph identify each inverse gate with its original location.
Count a private dilation endpoint as one location and allow input, output and identity
vertices. Conjugation cancels gates outside the successive supports because their coefficient
algebras commute. A radius $10(d+1)$ ball therefore covers either direction in the real
or doubled circuit, including a retained output and a recovered port.
The degree is at most $10g$. We use the conservative allowance
\begin{equation}\label{eq:cone}
 C=(100g)^{1000(d+1)}
\end{equation}
for each incidence count in either direction, including at most twenty successive balls
and twenty endpoint types. Completing a block or group is always charged separately.

For fixed parameters the constructions are uniform in $n$.
Smaller dyadic slacks suffice for any strict real slack.
Sizes are rounded by integer arithmetic with fixed tie breaking.
If a size or distance requirement fails at a finite length we use a zero-payload code.
All the required inequalities hold eventually. Security is for the channel averaged over
the private coins.

\section{A packet key with a list of returned keys}\label{sec:local}
A payload group in one packet may influence checked outputs in several other packets.
In the local comparison we must know their returned keys as well as the key returned at
home. A literal copy of the original header would expose the key we are trying to replace
by a fresh string. The following lemma marks such copies with a star.
Section~\ref{sec:graph} will bound their number separately.

\paragraph{Scales.}
The parameter $\Lambda$ controls both the redundancy and the number of locations a comparison
can meet. The powers below allow for the successive costs of disclosing the list, testing
a quantum input and choosing separated packets.

Take an integer $\Lambda$ tending to infinity, or a sufficiently large fixed integer.
Set $\lambda=\Lambda^{100}$, $[x]_2=2^{\lceil\log x\rceil}$, $\nu=\lceil\log_2(n+1)\rceil$.
We assume
\[
 C\le\Lambda,\qquad n\ge\Lambda^{13000}.
\]
Under these inequalities all packet estimates hold for sufficiently large $\Lambda$, with
constants independent of $n$. Set
\[
 T_*=[\Lambda^{313}]_2,\quad L=\Lambda^{2110},\quad
 r=[\Lambda^{418}]_2,\quad s=[\Lambda^{735}]_2,\quad
 h=128T_*s,\quad M=\Lambda^{1055}.
\]

The list length $T_*$ and the fingerprint length $r$ have product $O(\Lambda^{731})$.
We take $s$ slightly larger in order to pay for this disclosure.
The parameter $M$ controls the moment used for the two long sources.
The packet payload and its checks will be specified after the extraction argument.

\subsection{The comparison and its moment bound}\label{sec:list}

\begin{lemma}[Simultaneous list comparison]\label{lem:list}

Two commuting parties, Alice and Bob, receive independent uniform $L$-bit strings $X,Y$.
They produce up to $T_*$ pairs $(X_j',Y_j')$ by local instruments, Alice supplying the
left entries. In this section $d$ denotes a fixed label of at most $L$ bits.
Each $d_j$ is an additional output of Alice of the same length.
We pad all these labels to $L$ bits. Put
\[
 Z=F_d(X,Y),\qquad
 V_j=\begin{cases}
 * &(d_j,X_j',Y_j')=(d,X,Y),\\
 F_{d_j}(X_j',Y_j')&\text{otherwise}.
 \end{cases}
\]
There is a uniform polynomial-time choice of $F$ with $h$ output bits such that, for Bob's
remaining algebra $\mathcal B$ including his outputs and any local quantum registers,
\begin{equation}\label{eq:list}
 \|\omega_{ZV\mathcal B}-U_h\otimes\omega_{V\mathcal B}\|
       \le 2^{-\Omega(r)} .
\end{equation}
The norm is the predual norm. Bob may use a common state of arbitrary dimension.
In particular the positions of all stars are available.

\end{lemma}

The proof occupies the rest of this section. The polynomial evaluation and
noncommuting centered moments are motivated by Cheng and
Wu~\cite[proof of Theorem 6.4, (6.5)--(6.9)]{CW}.
We give the estimate for subnormalized positive functionals because the header comparison
will select records before normalizing.

Write $E_{N,w,m}$ for the following seeded evaluation with an $s$-bit seed.
If $N\ge2mw$ and $w\ge s$, form $E(W,a)=E_{N,w,m}(W,a)$ by reading the first $2m$ field
coefficients of $W$ and evaluating at the embedding of the $s$-bit seed $a$ into the $w$-bit
field. For uniform $W$, distinct rows indexed by at most $2m$ seeds are independent and
uniform by Vandermonde inversion. If the subnormalized functionals for $W$ satisfy $\rho_x\le2^{d_0-N}\sigma$
with $\sigma(1)=1$ and total mass at most one, the full norm error against the side algebra
and an independent public uniform seed is at most
\begin{equation}\label{eq:moment}
 4m\, 2^{d_0/(2m)-s/2}.
\end{equation}
For each $x$ the test is $H_x=2^{-s}\sum_a(B_{a,E(x,a)}-\mathbb E_z B_{a,z})$ for self-adjoint
contractions. H\"older on the spectral measures bounds the error by $(\sum_x\rho_x(H_x^{2m}))^{1/(2m)}$.
After domination, averaging over uniform $x$ annihilates every word with an index occurring
once, even when the factors do not commute. The equality patterns and their labels give
at most $(2m)^{2m}2^{sm}$ remaining words of norm at most $2^{2m}$, proving~\eqref{eq:moment}.

For $E_X,E_Y,E_Z$ the triples $(N,w,m)$ are, respectively,
\[
 (L,h,M),\qquad (L,s,M),\qquad (h,s,64T_*).
\] In particular $2Mh\le1024\Lambda^{2103}\le L$ eventually and $2(64T_*)s=h$.
The bound in~\eqref{eq:moment} is $2^{-\Omega(s)}$ for the first two with $d_0=O(T_*rh)$
and for the last with $d_0\le 2(T_*+1)s$. In the first case $T_*rh/M=O(\Lambda^{724})$.

\subsection{Transferring a seed with side information}\label{sec:transfer}

We give a few details about functionals to specify the infinite-dimensional comparison.
The norm of a Hermitian functional is the supremum on self-adjoint contractions (take
the real part after a scalar phase). For diagonal labels it sums over blocks.
A state has a vector representation by completing the algebra modulo null vectors for
$\langle a,b\rangle=\omega(a^*b)$ with left multiplication and vector $1$.
Left multiplication by $x$ is bounded by $\|x\|$ since $x^*x\le\|x\|^2 I$.
For a Hermitian functional of norm one a decomposition as the difference of two positive
functionals of total mass one follows by separation.
The convex hull of states and their negatives is weak-star compact as the image of two
state spaces and $[0,1]$. Its support function on self-adjoint elements is the operator
norm (vector states already suffice), so separation gives the assertion.
For a difference of normalized states the two masses consequently equal half the norm.
We use only these properties of the positive and negative parts.

We give the state comparison behind the alternation, following the
retained-copy argument of~\cite[Lemma 1]{BJK} in the commuting setting.
Each classical computation can be made reversible with a retained input copy.
A send transmits a new copy and preserves all old records.
Taking one von Neumann closure and its full commutant, the two laboratories may be enlarged
to mutual commutants $\mathcal A,\mathcal A'$ in a vector representation, with the finite
registers assigned to their owners. This enlargement is only for the comparisons.
Write $\beta$ for the infimum of vector distances over common representations.
For normalized states
\[
 \|\rho-\tau\|\le2\beta(\rho,\tau),\qquad
 \beta(\rho,\tau)\le\sqrt{2\|\rho-\tau\|}.
\]
For the first bound expand the vector functionals.
For the second dominate both by $\rho+(\tau-\rho)_+$, realize each decomposition of this
functional by a direct sum, align the vectors for the sum and discard the two remainder
vectors. Each has squared norm $\|\rho-\tau\|/2$.

The alignment used here works in the given commutant with extra local workspace.
Equal vector functionals give a cyclic intertwiner $b\xi\mapsto b\zeta$ extended by zero.
Given a comparison pair in a second representation, the two intertwiners $V,W$ to that
representation give a contraction $V^*W$ in the first commutant with the desired overlap.
Unitary dilation on two copies preserves that overlap.
This also proves the triangle inequality by alignment and permits arbitrary slack at the
infimum. Restriction and channels contract the distance.
For classical labels one can align in each orthogonal label block.

\paragraph{The transfer rule.}

If a copied string $K$ on one side has distance $e$ from uniform independent of the other
side, it may be sent as a seed to the other side. If independent-seed extraction there
from its source has vector error $f$ against the sender just before sending, the new string
has vector error at most $2e+f$ against the remaining sender.
Indeed just after sending the recipient's marginal differs by $e$ from that with an independent
uniform seed. The latter can be purified with a fresh entangled pair.
Align on the sender, then compute at the recipient.
The purifying seed copy at the sender is classical in the test since the recipient keeps
its copy. Returning to the real joint state and its marginal costs $e$ each.
Extra sends \emph{from} the side against which uniformity holds preserve the bound by
restriction.

Sending $l$ qubits to a side raises its domination exponent by at most $2l$.
Cauchy--Schwarz on the $2^l$ vector components bounds a positive joint functional by $2^l$
times its marginal tensored with unnormalized trace.
Conditioning on a transcript with copies on both sides costs at most $\log(1/\Pr[\mathrm{transcript}])$.
These facts apply to $X$ and $Y$, which start with exponent zero against the other side.

For $E_Z$, suppose the current $h$-bit string $z$ is within $e$ of uniform against Bob.
Alice may send Bob up to $(T_*+1)s$ bits before the extraction seed returns.
In the use below these are only prefixes. The norm and alignment estimates apply blockwise
with the sum of squared vector distances over the blocks, by the orthogonal summands of
a representation of a direct sum. Bob's computations on them can be postponed.

For the independent-seed comparison, the ideal uniform marginal on $z$ and the old Bob
has a nearby extension to the messages. To see this, in each $z=v$ block take as its ideal
vector $2^{-h/2}$ times the entire state after the sends, with a new label.
Align to the actual block on the old Bob algebra, then restrict the aligned representatives
to include the messages. The sum of squared vector differences is at most $e^2$ up to
arbitrary slack. Each ideal old marginal is $2^{-h}\rho_{\rm Bob}$, so the extension has
domination cost $2(T_*+1)s$. Applying~\eqref{eq:moment} in this ideal extension and comparing
both joint and marginal gives $f\le2e+2^{-\Omega(s)}$.
This avoids taking a square root of the preceding round's error.

\subsection{Fingerprints and the order of the messages}\label{sec:schedule}

Write $x_0=\pref_r X$, $y_0=\pref_r Y$ and $y_1=Y_{r+1:r+s}$.
Let $J_R$ denote evaluation at $R$ of a word viewed as a coefficient polynomial, starting
at degree zero. Evaluate $X\Vert d$ and $Y$ as polynomials in $r$-bit coefficients with
zero padding, at $R=x_0+y_0$. The advice and initial string are
\[
 \mathfrak a=(x_0,y_0,J_R(X\Vert d),J_R(Y)), \qquad z=E_X(X,y_1).
\]
For $P=\operatorname{pref}_s z$ and $A=E_Y(Y,P)$ the short round returns $E_X(X,A)$.
The long round computes $C_0=E_Z(z,A)$, $B_0=E_Y(Y,C_0)$ and returns $E_X(X,B_0)$.
For each advice bit in order run short then long for zero, long then short for one.
The final string is $F_d$. Every primed computation follows the same rule.

Equal advice forces equal prefixes. By no signalling, $R$ is uniform given $(X,(X_j',d_j)_j)$
and separately given $(Y,(Y_j')_j)$. The root bound \emph{before} conditioning on prefix
equality shows that substituting advice equality for actual equality fails with probability
at most $2T_*\lceil 2L/r\rceil2^{-r}$.

First exchange all prefixes and evaluations needed for the advices, using at most $b_0=4(T_*+1)r$
bits. Discard transcripts of probability below $2^{-2b_0}$, of total mass at most $2^{-b_0}$.
Then Bob sends $y_1$ and all $y'_{1j}$. The initial unprimed string has vector error $2^{-\Omega(s)}$
against Bob on each retained transcript. In fact fixing incoming transcript values makes
the two local filters commute. Alice's filtered functional at each $x$ is dominated by
$2^{-L}$ times the original Bob state. Apply~\eqref{eq:moment} before Bob's filter with
independent $y_1$. For each $y_1$ Bob can generate the remaining uniform bits coherently,
run his prescribed filter and copy the primed seeds.
Alice's retained copy of $y_1$ removes off-diagonal seed terms on Bob's side.
This is a trace-nonincreasing operation on the seeded comparison.
Normalization costs at most $2^{2b_0}$ before converting to vector distance, and $b_0=o(s)$.

For precision the following schedule describes the extra sends for each primed path.
At every ordinary receive the next unprimed value is computed immediately.
An ordinary short round sends $P,A$, and a long one sends $P,A,C_0,B_0$.

\begin{itemize}
\item At equal bits before the first difference each ordinary send is followed by its primed counterpart.
\item For short-long against long-short, send the whole incoming $z'$ after $P$.
Bob sends the last response of that primed long round after $A$.
In the next round the order is $P,P',A,A',C_0,z'_{\rm next},B_0$.
Here the new primed short output goes to Bob after he computes $B_0$.
\item For long-short against short-long the first round has order $P,P',A,A',C_0,z'_{\rm mid},B_0$.
Bob computes the last primed long response from $z'_{\rm mid},Y'$ and sends it after $B_0$.
The second round has order $P,z'_{\rm next},A$.
\item After the first differing bit Bob holds the completed primed string.
He sends the next primed round's last response before the ordinary round.
Alice sends the resulting primed string just before Bob sends the last ordinary response,
after he has computed it.
\end{itemize}

For a list, concatenate the extra sends in each gap in the displayed orders, putting end-of-round
sends before start-of-round sends. Within a gap they all leave the side against which
the current unprimed value is uniform. The only Alice-to-Bob messages before the seed
return in an unprimed long round are $P$ and at most $T_*$ primed prefixes.
No path needs a response from another primed path.
Thus the short-source comparison in Section~\ref{sec:transfer} applies with exactly the
indicated leakage. The total communication is $O(T_*rh)$, so~\eqref{eq:moment} applies
to the two long sources throughout. A path identical throughout needs no final disclosure.

The number of ordinary receives per round is bounded independently of the list size.
A round has error at most $K(e+2^{-\Omega(s)})$ for an absolute $K$, and there are $8r$
rounds. The final vector error is still $2^{-\Omega(s)}$.
Bob has every required nonstar value. Tracing out the auxiliary copies recovers the actual
classical and residual registers since they were computed by copies with the controls
retained. Charging the discarded mass and the collision probability on the joint and ideal
sides proves~\eqref{eq:list}.

In these comparisons we represent the raw words by uniform superpositions with protected
local copies. Returned classical controls are kept with their local purifying registers.
Sending a copy can dephase a control locally. It does not change the ultimate diagonal
blocks. In the initial extraction the record predicate at Alice uses only Alice's own
labels and fixed incoming constants. Before Bob's filter the dominated assemblage is therefore
independent of his fresh seed. In each later use the only entropy charges for the two
raw words are the initial conditioning and the transmitted wires.

For the short $E_Z$ application one may first align the old Bob marginal with the prefix
registers still on the purifying side, then include those registers on the tested side.
Alignment preserves the old marginal and the dimension bound applies to \emph{any} such
extension. The error recursion has a fixed multiplicative constant per ordinary round
since extra sends in a gap can be grouped. The required strict inequalities are $313+418=731<735$,
$313+418+1048-1055=724<735$, and $1055+1048<2110$.

This proves Lemma~\ref{lem:list}.\hfill$\square$

\section{The encoded word}\label{sec:encoding}

The encoder has two tasks. It must keep the data readable if all local keys are correct,
and it must preserve a record of which packets still contain the data after tampering.
We first specify three nested quantum codes within a packet.
A graph of classical labels limits copies of the key material.
A second graph places Bell pairs between packets to test whether the packets have behaved
consistently. The global data code permits the last comparison to ignore a small set of
packets.

Throughout the construction a \emph{packet} contains several \emph{groups}, each group
consists of \emph{blocks}, and a block consists of field symbols.
A block is the smallest unit tested at a returned key.
A group is the unit on which the proof attempts quantum recovery.

\subsection{Erasure, cleaning and two reversible shears}\label{sec:css}

For $2t<l\le q=2^u$, choose distinct $\alpha_i\in\mathbb F_q$ and form
\[
 v_i^2=\prod_{j\ne i}(\alpha_i-\alpha_j)^{-1},\qquad
 H_{ji}=v_i\alpha_i^j\quad(0\le j<t).
\]
Squaring is bijective. Interpolation at degree $l-1$ applied to monomials through degree
$2t-2$ gives $HH^{\mathsf T}=0$. Every $t$ columns are independent.
Put $S=\operatorname{row}(H)$. The Calderbank--Shor--Steane (CSS) isometry sends the basis
vector indexed by $x+S\in S^\perp/S$ to $|S|^{-1/2}\sum_{z\in S}|x+z\rangle$.
These disjoint cosets carry $l-2t$ symbols. The stabilizers are translations by $S$ and
phase characters from $S$, acting by $(-1)^{\operatorname{Tr}_{q/2}(z\cdot x)}$.
Products form a group whose average projects onto the common fixed space, exactly the
displayed coset space. A nonzero syndrome takes it to an orthogonal space.
Pairing a nonzero field word against arbitrary multiples detects it since the absolute
trace is a nonzero binary functional. The two Pauli components $a,b$ pass exactly when
$Ha=Hb=0$, using the absolute trace for the phase pairing and all field multiples of the
rows. Hence the code projector has
\begin{equation}\label{eq:erasure}
 P O_D P = \frac{\operatorname{Tr}O_D}{\dim D}P
\end{equation}
on at most $t$ positions, including subsets of their bits.
With extra systems the trace is partial over $D$. This is Pauli expansion, so it holds
coefficientwise over ancillary algebras. In particular these positions are maximally mixed
and independent of any external system. Each logical Pauli can be represented away from
any such positions by adding check rows to both components.
We call this change of representative \emph{cleaning}.
These properties hold in parallel over columns with whole rows as positions.
A fixed Pauli translate preserves~\eqref{eq:erasure}.

Errors on at most $\lfloor t/2\rfloor$ positions have orthogonal Pauli images for distinct
Pauli labels, by~\eqref{eq:erasure} on a union. An isometry taking these images to the
original vector and a label extends to a unitary with spare registers.
This recovery is used only in the proof.

\paragraph{The double shear.}

A scaling by a nonzero field multiplier would require the decoder to invert a variable
field element. We use a random binary-linear symbol transformation, called a scaling below,
whose inverse has the same cost as its forward map.
For even dyadic $u$, split the $u$ binary coordinates into $(x,y)$, two words of the $u/2$-bit
field. Use $u$ fresh bits for independent uniform elements $a,b$ in that field.
Use two shears, first $y\gets y+ax$, then $x\gets x+by$.
Each is its own inverse. This is a binary-linear Clifford basis permutation, with the
corresponding inverse transpose on phase labels. The field for the shears needs only a
binary identification with each half. It does not have to implement multiplication in
the CSS field.

Under either the inverse or transpose of this random transformation, a fixed nonzero Pauli
component gives any prescribed new component with probability at most $2^{-u/2}$.
Indeed the action is again two independent shears on alternate coordinates, using the
dual trace coordinates for a phase. If the first shear has a nonzero control, its target
is uniform and remains unchanged in the second step.
Otherwise the second shear has a nonzero control. Changing between fixed trace-dual coordinates
and the original phase pairing is an invertible relabeling.
Use independent scalings at the different positions of one CSS column.
For a fixed nonidentity Pauli the chance to pass after undoing the scalings is at most
\begin{equation}\label{eq:shear}
                       q^{-t/2}.
\end{equation}
A nonzero component of weight at most $t$ cannot pass.
Otherwise condition on all but $t$ nonzero positions.
The syndrome fixes the remaining $t$ values by column independence and the preceding bound
multiplies. Equation~\eqref{eq:erasure} holds for every fixed scaling and Pauli translate.
Both layers preserve the class of pure translations.

Thus the price of avoiding inversion is a factor of two in the syndrome exponent for one
check. This is affordable both locally and in the mesh argument.

\subsection{Packet sizes and classical headers}\label{sec:packet}

Reserve $H=\lfloor n/\lambda\rfloor$ computational-basis qubits for the linear sharing
in Section~\ref{sec:transcript} and fixed padding.
Put
\[
 B=\Lambda^{3900},\qquad N=\lfloor(n-H)/B\rfloor,\qquad
 \alpha=\Lambda^{-300}.
\]
Fewer than $B$ qubits remain after this allocation.
They are unused physical filler. Given the labels $d_i$ of Section~\ref{sec:graph}, sample
independent uniform $X_i,Y_i$ for each packet and form $Z_i=F_{d_i}(X_i,Y_i)$.
The coins used in the next step are also independent across packets.

Let $R_c=\Lambda^{314}$, $v=\Lambda^{2429}$ and $u_c=[\lceil\log(2v)\rceil]_2$.
The $Y$ part consists of $R_c$ copies per bit. In the $u_c$-bit field take a polynomial
of degree below $\lfloor v/2\rfloor$. Its first $\lfloor v/4\rfloor$ coefficients are
uniform coins and the remaining coefficients contain $X\Vert d_i$, with prescribed zero
padding. Store evaluations at $v$ distinct field elements with $R_c$ copies per bit.
Thus
\[
 H_0=R_c(L+v u_c)=O(\Lambda^{2743}\log\Lambda).
\]
At most $\lfloor v/4\rfloor$ symbols have uniform joint law independent of the secret
by Vandermonde inversion. Any $\lfloor v/2\rfloor$ determine it.
The decoder checks unanimity, polynomial consistency, all prescribed zeros and the label
constraints below. It recomputes keys from the recovered triples.
A sparse reading in the proof may interpolate a subset without checking consistency.
It agrees on valid records.

An internal group consists of $m$ blocks of $b$ qubits. For the following three layers set
\[
\begin{aligned}
 u&=[\Lambda]_2, & q&=2^u, & l&=\Lambda^{102}, & t_1&=\Lambda^2,\\
 b&=lu, & a&=mb, & m&=\Lambda^{207}, & t_2&=\Lambda^{107},\\
 G&=\lfloor(B-H_0)/a\rfloor, && && & t_3&=\Lambda^{3480}.
\end{aligned}
\]
There are $G=\Theta(\Lambda^{3590})$ groups per packet.
Eventually $q\ge\max(G,m,l)$. The three applications of Section~\ref{sec:css} are in this
order.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Encoding & Length & Checks per component & Parallel instances\\
\midrule
Across groups & $G$ & $t_3$ & $(m-2t_2)(l-2t_1)$\\
Within a group & $m$ & $t_2$ & $l-2t_1$\\
Within a block & $l$ & $t_1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

After the inner encoding apply the scalings of~\eqref{eq:shear} and a Pauli pad on every
block. The first $\Lambda^{417}w$ bits of $Z$, $w=[\Lambda^{105}]_2$, are coefficients
of a single polynomial of degree below $\Lambda^{417}$ over the $w$-bit field.
Evaluate at the distinct block indices in the packet and take $b$ bits for the scalings
and $2b$ for the pad. Eventually $3b\le w$, $\Lambda^{417}w\le h$ and $Gm\le2^w$.
With an ideal key, any $\Lambda^{417}$ blocks have independent uniform coins.
The leftover packet wires are fixed physical filler.
Here and below the receiver discards such filler without testing it.
An internal group check is the projection onto the translated, scaled image of its middle
and inner encoders. It is dominated by all its inner block checks.
Decoding on the success branch takes nested partial inverses, including that of the code
across groups.

The number of logical qubits per packet before reserving the final checks is
\[
 K_0=(G-2t_3)(m-2t_2)(l-2t_1)u = B(1-O(1/\lambda)).
\]

The binary fields for the packet codes, the extractor and the outer codes use power-of-two
degrees. The auxiliary bias field in Section~\ref{sec:graph} has its own construction
and its degree need not be dyadic. For a tower doubling adjoin a root of $x^2+x+c$ for
a trace-one element $c$ found by testing a basis. The trace polynomial is nonzero of degree
below the field size. The image of $x^2+x$ is exactly the trace-zero space by counting.
This proves the construction and its polynomial cost.
CSS encoders use Hadamards and reversible binary linear maps.

\subsection{Equality checks from an affine group action}\label{sec:graph}

Ordinary vertex expansion can coexist with a nontrivial permutation that preserves every
edge color. We need to count both internal edges and the edges preserved by a proposed
reassignment. The second count is an edge count on ordered distinct pairs.
We construct one list of permutations for both counts using $\ASL(3,\mathbb F_p)=\mathbb
F_p^3\rtimes\mathrm{SL}_3(\mathbb F_p)$.

\paragraph{A common spectral gap.}

Take a prime $p$ between $\lceil N^{1/3}\rceil$ and $8\lceil N^{1/3}\rceil$ for large
$N$, by scanning and trial division. For existence the product of primes up to integer
$m$ is at most $4^{2m}$ by splitting at $\lceil m/2\rceil$ and bounding the upper part
by $\binom{m}{\lfloor m/2\rfloor}\le2^m$ inductively.
If $(m,8m]$ has no prime, then $\binom{8m}{4m}\le 4^{2m}(8m)^{\sqrt{8m}}$ since each prime
contributes at most one power per level by the factorial formula.
This contradicts $2^{8m}/(8m+1)$ eventually.

Use $\mathcal V=\mathbb F_p^3$, $Q=p^3$, so $N\le Q\le4096N$.
Identify the real packets with the first $N$ vertices.
The following elementary gap proof is included for both actions.
Take the 6 unit translations and the 12 signed elementary shears $I\pm e_{ij}$ for $i\ne j$,
and pad by identities to 64. The average is a positive self-adjoint contraction.
On either centered space its norm is at most $1-2^{-80}$.

Indeed suppose a unit vector moves by at most $e$ under each generator.
For an abelian subgroup of two coordinate translations, or of two elementary entries in
the same column outside its diagonal, decompose the vector under the characters of $\mathbb F_p^2$.
Write their squared masses as a probability on $(x,y)$ with coordinates the signed residues
divided by $p$. Both coordinate shears and their inverses on this dual plane come from
conjugating by generators (use the two affected rows).
The probability outside $|x|,|y|\le 1/32$ is at most $512e^2$, by the two displacement
squares and $|1-\exp(2\pi i x)|\ge4|x|$. A shear to the power $j$ changes the mass of
any set by at most $2|j|e$ by projecting the two vectors.

Split the nonzero points into $|x|\ge |y|$ and its complement.
On the small square, the three images of the first part under $y\mapsto y+jx$, $j=3,6,9$,
are disjoint in the second part by the intervals for $y/x$, with no wraparound.
Interchanging coordinates gives the reverse assertion for the strict part.
Adding the inequalities gives $3(m_0-512e^2)\le m_0+72e$ for total nonzero mass $m_0$.
Hence $m_0\le1000e$ for $e\le1$. Every element of the subgroup moves the vector by at
most $2\sqrt{1000e}$.

Every element of the affine special linear group is a product of fewer than 50 arbitrary
such translations and transvections. Eliminate by row addition, adding a lower row to
make a zero pivot nonzero, and clear above the pivots.
A diagonal pair $(a,a^{-1})$ costs six transvections since
$E_{12}(a)E_{21}(-1/a)E_{12}(a)$ has rows $(0,a),(-1/a,0)$ and one can multiply by the
corresponding matrix at $-1$. Two pairs suffice for the diagonal.
The affine group is transitive on distinct ordered pairs by completing nonzero differences
to bases of equal determinant. On centered vectors its group average is zero.
A unit vector with Rayleigh quotient greater than $1-2^{-80}$ would have $e\le\sqrt{128\cdot2^{-80}}<2^{-36}$
and be within $100\sqrt{1000e}<1$ of its average, a contradiction.

\paragraph{Reducing the centered norm.}

Use a fixed power of this list, of length $2^{83}$ in generators, so the centered norm
is below $2^{-4}$. The size of this fixed list is enormous but independent of all parameters.
To obtain a list $(\pi_j)_{1\le j\le J}$ of centered norm at most $2^{-b}$ for $b=\lceil305\log\Lambda\rceil$
and $J\le\Lambda^{1300}$ eventually, proceed as follows.

\begin{itemize}
\item For desired $b>4$ recursively obtain norm $2^{-a}$ with $a=\lceil(b+1)/2\rceil$.
A list of size $2^l$ has binary indices. Average the products $\pi_{x+z}\pi_x$ over a
uniform index $x$ and a step $z$ from a fixed small-bias list of bias $2^{-b-1}$.
In the $f$-bit field with $f=b+1+\lceil\log(l+1)\rceil$ use independent uniform $u,v$
and the first $l$ bits in the concatenation of $v u^j$, $1\le j\le\lceil l/f\rceil$.
A nonzero binary character is a trace of a nonzero polynomial times $v$.
The root bound gives the bias. For this auxiliary field one may find an irreducible polynomial
by enumeration and trial division in $2^{O(f)}$ time.
For existence, the roots of $x^{2^f}-x$ form a field of size $2^f$ in a splitting field,
and proper subfields together contain fewer elements by summing $2^i$ through $\lfloor f/2\rfloor$.
\item On either centered space the new norm is at most $2^{-2a}+2^{-b-1}$.
Indeed lift a vector to the uniform index, apply the diagonal permutations, the convolution
on indices, then diagonal permutations and average the index.
Replacing convolution by uniform projection gives the square of the old average.
Its cost is bounded by the bias by binary character diagonalization.
\item The index length increases by $2f$. Summing the recurrence gives $l\le4b+O((1+\log b)^2)+O(1)$.
In detail, the indices along the recursion decrease in target exponents as $b/2^j+O(1)$,
and the length at each level is $O((1+b)^2)$ by induction with a sufficiently large absolute
constant. Thus the logarithmic overhead per level is $O(1+\log b)$.
This proves the asserted eventual polynomial bound.
Finite size exceptions may be detected before enumerating a list by computing its index
length. The power list can also be indexed by words.
\end{itemize}

\paragraph{Labels.}

At each directed edge $(v,j)$ from $v$ to $\pi_j v$ take an independent uniform $\Lambda$-bit
word. A packet label contains all outgoing and incoming words, in index order.
Keep the slots to or from virtual vertices but check equality only for real-to-real edges.
Leftover label bits are zero. There is room because $2J\Lambda\le L$.
Each real edge contributes one comparison of its two slots.
A slot touching a virtual vertex has no comparison.
The high degree is a constant in $n$ at fixed gap.
The use of $d_i$ inside the fingerprint means that a star requires copying the \emph{entire label}.

\begin{lemma}[Copies at other packets]\label{lem:copy} Let each $i$ have a fixed list
of at most $\Lambda^{3910}$ candidate destinations different from $i$.
Define $A$ on a valid returned header to be the set of sources $i$ whose triple $(X_i,Y_i,d_i)$
reappears at some listed destination. Write $\alpha_0=\Lambda^{-301}$.
Over the initial coins, the probability that there exists any valid return with $|A|>\alpha_0 N$
is at most
\begin{equation}\label{eq:copies}
                       2^{-\Omega(\alpha_0 N\Lambda)}.
\end{equation}
\end{lemma}
\begin{proof}

Prescribe $m=\lceil\alpha_0 N\rceil$ sources and their listed destinations.
There are at most $(e_{\rm nat}N\Lambda^{3910}/m)^m$ choices, with $e_{\rm nat}$ the natural
base. Fewer than $m/2$ distinct destinations force at least $m/2$ independent equalities
of $X$ words by grouping sources. Otherwise keep one source at each destination, giving
a set $S$ of $s\ge m/2$ destinations and an injection $f:S\to\mathcal V$ to the sources,
with no fixed point.

For any subset of size $s$ in an action of size $q_0$ the number of directed internal
edges divided by $J$ differs from $s^2/q_0$ by at most $\Lambda^{-305}s$, by centering
its indicator. Apply this first to $S$, then to the $s$ ordered pairs $(v,f(v))$.
The second count measures exactly the internal edges for which $f(\pi_jv)=\pi_j f(v)$.
Consequently at least
\[
 J s\left(\frac{s}{Q}-\frac{s}{Q(Q-1)}-2\Lambda^{-305}\right)
                  \ \ge\ \frac{Js^2}{2Q}
\]
internal edges do not have this property. Each forces equality of \emph{different} original
random words, those with source-index pairs $(f(v),j)$ and $(\pi_j^{-1} f(\pi_j v),j)$.
Each word occurs at most once in each role by injectivity.
A graph of these equalities is a union of paths and cycles, allowing parallel edges, so
at least half the constraints are independent. Also $J\ge \Lambda^{305}/4$ eventually.
For instance the image of a point under the list has squared norm at least $1/J$ and at
most $1/Q+\Lambda^{-610}$ by mixing. Thus the cost is at most $2^{-\Omega(m\Lambda)}$
per choice, absorbing the count.
\end{proof}

Only the candidate lists must be fixed before sampling.
The set $A$ can depend on the measured returns. Its dependence on them is the reason for
the stopping argument in Section~\ref{sec:stop}.

\subsection{Bell links and the global data code}\label{sec:global}

For Bell links use a \emph{fixed} list of constant degree with centered norm at most $1/4$
on $\mathcal V$, from the fixed power above. Map the $Q$ vertices onto $N$ vertices by
reduction modulo $N$ in their enumeration, and use all projected directed edges as undirected
links with multiplicities, discarding loops. The maximum degree $D_0$ is bounded by an
absolute constant, since each fiber has size at most 4096.
Every set has at least $\tfrac14\min(|S|,N-|S|)$ crossing links by centering its full
preimage indicator, using $(1-1/4)|S'|(1-|S'|/Q)$ for the normalized outgoing cut of a
preimage $S'$. Place $\Lambda^{305}$ fresh Bell pairs per link on distinct coordinates.
Reserve $D_0\Lambda^{305}$ coordinates per packet, filling unused ones with zeros.
Write $K=K_0-D_0\Lambda^{305}$ for the remaining number.

We next construct a binary CSS data code on $NK$ coordinates of rate $1-O(1/\lambda)$
whose logical Paulis can all be represented off \emph{any} $6\alpha N$ packets.
Let $w=[\nu]_2$.

\begin{enumerate}
\item If $K\ge\lambda w$, use $\lfloor K/w\rfloor$ parallel length-$N$ codes of Section~\ref{sec:css}
with $t=\lceil N/\lambda\rceil$ over the $w$-bit field.
Pad unused coordinates. Then $k=(N-2t)w\lfloor K/w\rfloor$.
\item Otherwise let $r_b=\lceil w/\lambda\rceil$, $b_b=w+2r_b$, $R=\lfloor NK/b_b\rfloor$.
Use Section~\ref{sec:css} over the $w$-bit field with length $R$ and $t=\lceil R/\lambda\rceil$.
Each symbol is further encoded into $b_b$ bits by the binary code below, laying the chunks
consecutively and padding at the end. Now $k=(R-2t)w$.
Here $w>K/\lambda=\Omega(\Lambda^{3800})$ and $R\le n<2^w$.
\end{enumerate}

The binary code starts with $r_b$ fixed zero qubits, $r_b$ plus qubits and $w$ data qubits.
Apply a binary invertible linear transformation $A$ on basis words.
Its $X,Z$ transformations are $A,A^{-\mathsf T}$. For a random $A$, a fixed nonzero pure
$X$ or pure $Z$ of weight at most $b_b/\Lambda^{150}$ commutes with all stabilizers with
probability at most $2^{-r_b}$ by uniformity of the pulled-back vector.
The expected count is less than one since
$2\sum_{j=1}^{\lfloor b_b/\Lambda^{150}\rfloor}\binom{b_b}{j}\le 2( e_{\rm nat}\Lambda^{150})^{b_b/\Lambda^{150}}$
by the binomial generating function. Choose columns greedily by minimal conditional expectation.
For a tested physical vector $v$, $A^{-1}v$ is fixed on the known column span and otherwise
uniform off the corresponding coordinate subspace.
For $A^{\mathsf T}v$ its known initial bits are fixed and the suffix is uniform over completions
giving a nonzero word. These statements follow by changes of basis fixing the prescribed
columns. Enumerating candidates, vectors and completions costs $2^{O(b_b)}=\mathrm{poly}(n)$.
This gives the strict distance property for both components.

On a set of at most $b_b/\Lambda^{150}$ bits, restrictions of the $X$ stabilizers span
every $X$ pattern, since otherwise a nonzero $Z$ on the set commutes with them.
The reverse holds too. Thus any logical Pauli can be cleaned off such a set.
Given $6\alpha N$ packets, the number of chunks with more touched bits than this is at
most
$6\alpha NK\Lambda^{150}/b_b\le 12R/\Lambda^{150}\le t$.
Clean the outer representative off these chunks, then use the inner cleaning on the rest.
All representatives preserve the code. Binary CSS codes here use fixed binary-linear choices
of the logical basis, so pure logical $X$ can always use pure physical $X$ up to phase.

Only the label comparisons and the Bell links have bounded degree at a fixed rate gap.
We need a global distance property for the quantum data code and make no sparsity assertion
about its checks.

\subsection{A private sharing of the computation record}\label{sec:transcript}

A direct evaluation of Section~\ref{sec:schedule} may use many sequential rounds.
Writing the key itself on a public wire would invalidate the comparison in Lemma~\ref{lem:list}.
Instead we store a linear sharing of the entire computation.
The decoder can check all its transitions at once, while the small collections of wires
used in the proof disclose nothing about the computation.

Use a fixed computation transcript of $b_T=\Lambda^{2600}$ bits per packet, including
the key and zero padding. Record the two fingerprint evaluations by their Horner chains,
the advice and the honest, unprimed intermediate values of Section~\ref{sec:schedule}.
Include the Horner chain of \emph{each} evaluation in~\eqref{eq:moment}, in the indicated
short/long schedule. Use fixed slots for a maximum-size round with inactive slots zero.
A fingerprint chain costs $O(L+r)$ bits. Each ordinary round uses $O(Mh+T_*s+h)$ bits
because each of the constantly many evaluations has at most $2M$ coefficients of at most
$h$ bits or $128T_*$ of $s$ bits. There are $8r$ rounds.
The largest power needed is $418+1055+1048=2521<2600$.
The decoder checks every transition from the supplied intermediate values, including initial
values, bit choices and the final key. From the input triples all those values are uniquely
determined by induction. Thus on every valid record the key equals the key computed directly
from the triple.

Use $H_c=N\Lambda^{2700}\le H$ of the reserved bits, and leave the rest fixed padding.
Construct a full-row-rank binary matrix $A_H$ with $N b_T$ rows and $H_c$ columns, of
row-space minimum distance at least $H_c/1000$. For example take a Reed--Solomon evaluation
code of length $\lfloor H_c/(4w)\rfloor$ and dimension half that length rounded down over
the $w$-bit field, where $w=[\nu]_2$. Its distance follows from the polynomial root bound.
Encode each output symbol in $4w$ bits by a binary linear map of minimum nonzero weight
at least $4w/32$. To construct its image basis greedily, at each step avoid the previous
span plus the ball of radius $\lfloor4w/32\rfloor$.
Its size is at most $2^w(32e_{\rm nat})^{4w/32}<2^{4w}$.
Enumeration costs $2^{O(w)}$. Pad with zeros and use the first $N b_T$ independent generator
rows, possible since $Nb_T/H_c=\Lambda^{-100}$ and $H_c/w$ grows.
The two distance bounds give the asserted distance.

Store a uniform solution of $A_H x=\mathsf{T}$, with $\mathsf{T}$ the concatenated transcripts,
by linear elimination. On fewer than $H_c/1000$ specified positions the marginal is exactly
uniform for \emph{every} assignment of all the preceding encoder coins.
Indeed a nonuniform affine projection would yield a nonzero parity supported there in
the row space. The full string is classical with an untouched copy.
The sharing uses only the private coins of the encoder.
These $H_c$ outputs are public header ports in the doubled experiment.
They are measured, multiplied by $A_H$ and checked as above.
For a local upper bound on squared error, the transcript check can be dropped and the
key computed from the respective triple on the extended event.
On actual success that substitution is exact.

The final encoding order is global CSS, fixed Bell links and padding, the three packet
layers, then keyed scalings and pads, with the classical registers as specified.
Decoding performs the local checks and nested partial inverses and then projects onto
the link pairs, logical padding and global data code, returning the inverse on success.
All failures merge into the same dephased flag. The decoder checks the logical padding,
the initialized code and link ancillas and the prescribed zeros inside checked records.
It ignores the unused physical filler, which still counts toward $n$.
Exact correctness holds on each sample. Both dimension formulas give
\begin{equation}\label{eq:rate}
 \frac{k}{n}=\frac{NB}{n}\frac{K_0}{B}\frac{K}{K_0}
             \frac{k}{NK}=1-O(\Lambda^{-100}),
 \qquad n-k=\Theta(n/\lambda).
\end{equation}
For the last statement the reserved $H$ alone gives the lower bound.
The field, size, rank and rate tests can be made by integer arithmetic.
In particular at small inputs one can use the zero-payload convention before constructing
any excessively large fixed list.

\section{Separating the local comparisons}\label{sec:sparse}

Fix the circuit and its wiring. Suppose the header at packet $i$ changes.
To show that the input can be recovered in the environment, we will test every output
block that a chosen group can reach. These blocks can belong to other packets.
We first arrange to learn their returned keys using a small part of the input.
All choices of supports in this section depend only on the wiring.

All classical encoder samples and all header outcomes (including the shared transcript
bits) have untouched orthogonal records in an environment.
Consider the real contraction $W$ from the $N$ arbitrary packet logical registers to the
corresponding decoded packet registers and this enlarged environment.
It includes \emph{all} packet checks but precedes the global Bell, padding and data checks
of Section~\ref{sec:global}. We use the same letter $W$ for the map with an additional
unitary on the environment. In a valid branch put $s_i=1$ when the three entries of the
triple at position $i$ are unchanged, and $s_i=0$ otherwise.
Equality ignores the polynomial-sharing coins. These flags are proof variables.
Each measured header has an untouched record even if the key happens to agree.

Fix an internal group $j$ in packet $i$, with physical input $A_j$.
Let $J_j$ be all whole physical output blocks met by its forward neighborhoods, in \emph{any}
packet. For the unchanged comparison retain the actual output group $j$.
For the changed comparison retain $J_j$ and the recovered group $\widehat A_j$ in the
doubled network. The latter comparison needs the returned key of packet $i$ and those
of the owners of $J_j$. Their number is at most $1+Ca\le T_*$ eventually.

\subsection{One sparse reading for all packets}\label{sec:transversal}

We select one output qubit in each repetition class of every packet, once for the entire
proof. The sparse reading uses no separate transcript outputs.
We require disjoint backward supports including gate locations and no reuse of any payload
input group across choices. Two ports conflict if they violate either condition.
A candidate port conflicts with at most $Ca$ others by reverse incidence, including completion
of an input group. Choose independently uniformly in the classes.
A specified conflicting pair from distinct classes has probability $R_c^{-2}$ and shares
a class with at most $2R_c Ca$ other pairs. Since $Ca=O(\Lambda^{311})$, the desired choice
exists by the local lemma.

Indeed, if each event has probability at most $x(1-x)^b$ and is independent of the collection
outside its at most $b$ neighbors and itself, induction bounds its probability conditioned
on avoiding any other events by $x$. First condition on nonneighbors, then divide by the
probability of avoiding the at most $b$ remaining neighbors, bounded below by $(1-x)^b$
by the shorter inductions. Multiplying the conditional complements gives positive avoidance
probability. Use $x=1/(b+1)$ for the indicated degree bound.
The choices are for the proof alone.

The entire sparse reading has $L+v u_c$ ports per packet.
A canonical interpolation on the first $\lfloor v/2\rfloor$ symbols defines a triple even
on invalid outcomes. In a local comparison at $i$ read all selected $Y$ bits of the required
owners. For their left words discard any symbol with a selected backward support meeting
a $Y$ input of packet $i$. Interpolate on any $\lfloor v/2\rfloor$ remaining symbols.
This is possible because
\begin{equation}\label{eq:sparse}
 C R_c L < v/4,\qquad C T_* L < \lfloor v/4\rfloor.
\end{equation}
The exponents on the left are $2425,2424$. The first bound counts even across all output
packets by reverse incidence. The second means the $Y$ readings see only a private subset
of input polynomial symbols in $i$. The different interpolations all agree on valid outcomes.

\subsection{Excluded groups and the conflict graph}\label{sec:conflict}

Call a group bad if its forward support hits a header output, either local experiment
(including the input group itself) meets a header input or intersects a backward support
of a header output, or any payload input group used in either experiment also feeds a
header output. Use the enlarged neighborhoods for all tests.
Unused physical outputs are discarded. At most
\[
                       C (N H_0+H_c) a b
\]
groups are bad. To see the count, from a header port traverse its support, optionally
complete a payload input group ($a$), traverse to a retained output block and complete
it ($b$), then go back to an input qubit of the candidate group.
This qubit \emph{determines} its group. A recovered output in the inverse network already
has a group index. An unchanged group is determined by any of its output qubits.
These routes and the shorter direct intersections need no second input group completion.
Each route uses fewer than ten elementary ball traversals.
In particular the bound also covers the actual and dummy copies of a location.
Mark packets with more than $t_3$ bad groups exceptional, with set $E$.
Since $2700<2743$, $2743+1+310+103=3157$ and $t_3=\Lambda^{3480}$,
\[
                    |E|\le N/\Lambda^{310}
\]
eventually. In each nonexceptional packet all logical Paulis can avoid the bad groups by~\eqref{eq:erasure}.

For each packet $i$ let $O_i$ consist of itself and all owners of output blocks hit by
any of its forward payload supports, without using sampled outcomes.
Its out-degree and reverse degree are at most $1+CB\le\Lambda^{3910}$.
These are the candidate lists for~\eqref{eq:copies} after deleting self.
Build a conflict graph on packets as follows.

\begin{itemize}
\item Use the union $U_i$ of the payload experiments at good groups in $i$, with their
ordinary and dummy supports, as well as all input ports of $i$ as a separate reserved
set $I_i$. The payload union has size and reverse incidence $O(CBb)$, an overestimate
allowing one block completion. For reverse incidence one traverses from a location to
a possible hit block, completes it, and traverses back to an input whose owner determines
$i$. The unchanged and recovered paths are shorter.
\item Reserve also the selected sparse header supports of all owners in $O_i$, denoted
$H_i$. Different sparse ports have disjoint supports.
All $U_i$ avoid all sparse supports by exclusion. Join packets for intersections among
$U_i,I_i,H_i$ and the corresponding sets at the other packet.
Dummy and saved ports of an output can be counted together.
\end{itemize}

For $H_i,H_j$ an intersection requires a common owner, so costs at most $(1+CB)^2$ neighbors.
For $I_i,H_j$ there are at most $CB$ incident sparse ports, each with at most $1+CB$ users.
In reverse, $H_i$ sees at most $(1+CB)(L+v u_c) C$ input packets.
All other nonempty products are bounded by $O((CBb)^2)$ using the deliberately coarse
union count above. We can therefore take the closed-neighborhood bound
\begin{equation}\label{eq:conflict}
                       \Delta=\Lambda^{8100}.
\end{equation}

Denote this graph by $\Gamma$. The comparisons at nonadjacent vertices use disjoint ordinary
ports and commuting algebras, even when their joint state is entangled.
Reserve in addition as exceptional any packet having more than $t_3/2$ input groups seen
by the full simultaneous sparse reading. The extra count is at most $2CN(L+v u_c)/t_3$.
We still have $|E|\le N/\Lambda^{310}$ eventually.
No graph or transversal depends on the outcomes. They serve only in the proof.

\subsection{How large a quantum input must the list test see?}\label{sec:choi}

Call a group good if it is not bad. Fix one good group $j$ of $i$.
Keep its entire $A_j$ and \emph{only the physical input ports used} in its own packet
by the payload experiment, including the doubled pass when needed.
This has at most $Cab$ bits and meets at most $Cab$ blocks, with a harmless constant covered
by the radius allowance. The sparse reading for the at most $T_*$ relevant packets uses
at most $CT_*(L+vu_c)$ further ports. The total number of input groups in $i$ needed for
the two reductions is less than $t_3$ since the two counts have powers $414$ and $2743$
of $\Lambda$, both below $3480$ even with logarithmic factors.
They are disjoint between reading and experiment by exclusion.

At the input to the middle encoders these groups have jointly tracial product marginal
independent of all other packets and the reference by~\eqref{eq:erasure}.
The same marginal is obtained after any product of group Pauli translations.
In a cross term with an action on $j$ multiply the reduction on the appropriate side.
Each sampled header port uses at most $C\le t_1$ bits from a given group and no second
sampled port uses that group. By~\eqref{eq:erasure} inside the inner blocks these pieces
are exactly tracial for \emph{every} key. The other payload pieces may depend on the key.
For the Choi comparison they are obtained by applying the middle and inner encoders to
the tracial groups and tracing off unobserved parts first.
No dimension for those traced-off parts is needed.

Condition on the graph labels and on the independent samples of other packets.
Their physical inputs can be arbitrary jointly with prior resources since the above small
reductions factor. All linear-sharing inputs seen in such a local test, even in the union
of
\[
                    m_*=\lfloor N/\Lambda^{8430}\rfloor
\]
tests, are independently uniform and independent of every sample, since $m_* C(ab+T_*(L+vu_c))<H_c/1000$.
In particular this conclusion is used only for sparse subcollections.
Indeed the exponent per $N$ on the left is at most $2743-8430$ up to logarithmic factors,
compared with $2700$ on the right. These inputs and unselected physical ports can be supplied
as prior registers at their respective locations. They require no disclosure of whole
foreign groups.

The polynomial symbols from $i$ visible to the $Y$ selections are independent of $X,Y,d_i$.
Generate them as common randomness, with Alice completing the polynomial conditionally.
The $X$ selections including the labels see no input $Y$ of $i$.
Thus Alice can supply the left words and labels, Bob the right words, and Bob can be given
the separate payload experiment with the above free input.
Cancellation of unused gates on products of output observables proves the statement as
a joint channel, including the saved outputs and recovered ports.
The setup uses only commuting algebras.

On $s_i=0$ and $i\notin A$ there are \emph{no stars} for $i$ and the owners of $J_j$.
Keep this no-star predicate just on that list in the extended sparse event.
Feed the free input halves of normalized Bell pairs with the partners retained at Bob.
By~\eqref{eq:list}, the original key is uniform independent of the returned keys and retained
normalized Choi register up to full subnormalized norm $2^{-\Omega(r)}$.
Here the compared marginal is obtained by summing away the old key label, and the old
samples and circuit still realize it. A fresh key controls preparation of the free input
and recovery, while the returned keys control the saved projections.
For a normalized Choi matrix $J$ the action on $M_0$ is $d_{\rm in}\operatorname{Tr}_{\rm
ref}[(M_0^{\mathsf T}\otimes I)J]$.
In each of the four terms of a squared contraction difference, the input operator is the
reduction of $B_1\rho B_2^*$ with $\|B_1\|,\|B_2\|\le1$.
Its trace norm is at most one by applying Hilbert--Schmidt Cauchy--Schwarz to the two
factors containing $\sqrt\rho$. The test norm is also at most one.
This costs
\begin{equation}\label{eq:choi}
                4d_{\rm in}\,2^{-\Omega(r)}=2^{-\Omega(r)},\qquad
 \log d_{\rm in}\le Cab=O(\Lambda^{414})=o(r).
\end{equation}
At $s_i=1$ one uses the original key also for the output, then forgets all header restrictions.
Only its marginal uniformity is needed. No estimate divides by an acceptance probability.

\section{Recovering a group in the environment}\label{sec:bell}

A single physical input qubit reaches only a small part of each output block.
On a block that passes its check, the compression of an observable on that part is its
normalized partial trace. We compare this compression with the observable obtained by
inserting fresh dummies. The comparison will be useful even when the joint probability
of passing is very small.

Insert normalized Bell pairs between the physical input qubits of $A_j$ and references
$R_v$. Other inputs are independent of these pairs.
Fix the original classical samples and a sparse header outcome on the changed branch,
with its list of returned keys. Let $\psi$ be the unnormalized vector after this header
projection, with dummy purifications appended. For a Hermitian one-qubit Pauli $p$ at
position $v$ write
\[
 L=U p_v U^*,\qquad \widetilde L=U_{\rm dum}p_v U_{\rm dum}^*,
 \qquad L\psi=p_{R_v}^{\mathsf T}\psi.
\]
The last equality holds because the header projection commutes with $L$ for a good group.
The tilde replaces all public output ports by the dummies on the same discarded system,
so it is the pullback of the recovered Pauli.

Let $D_v$ be the set of actual public wires in the forward neighborhood, all payload,
and $\Pi_v$ the product of the corresponding \emph{whole block} checks at their own returned
keys. The product can be empty. Each block is met in at most $C\le t_1$ qubits.
Equation~\eqref{eq:erasure} gives, with $\bar L$ the normalized partial trace over $D_v$,
\[
 \Pi_v L\Pi_v=\Pi_v\bar L .
\]
Put $\chi=\Pi_v\psi$ and $e=\|(I-\Pi_v)\psi\|$. Subtracting the Bell relation gives
\[
 \|(\bar L-p_{R_v}^{\mathsf T})\chi\|\le e,\qquad
 \|(I-\Pi_v)L\chi\|\le 2e .
\]
The dummy expectation of $\widetilde L$ is $\bar L$. Since $L^2=I$,
\[
 \|(\widetilde L-\bar L)\chi\|^2
 =\langle\chi,(I-\bar L^2)\chi\rangle
 =\|(I-\Pi_v)L\chi\|^2 .
\]
The centered vector is orthogonal to $(\bar L-p_{R_v}^{\mathsf T})\chi$ by freshness of
these dummies. For the failure projector $F_v$ of the Bell test on $R_v$ and the recovered
qubit we obtain
\begin{equation}\label{eq:bell}
 \|F_v\chi\|^2=\tfrac18\sum_p
 \|(\widetilde L-p_{R_v}^{\mathsf T})\chi\|^2
 \le(15/8)e^2,\qquad
 \|\Pi_v(I+F_v/4)^{1/2}\psi\|^2\le\|\psi\|^2 .
\end{equation}
Only the three nonidentity Paulis contribute since the Bell projector is $\frac14\sum_p
p_{R_v}^{\mathsf T}\widetilde L$.
All the $F_v$ commute with each other and with saved outputs, since one conjugation by
the same inverse circuit defines all recovered qubits.

Within $A_j$ color the inputs so that forward supports, including discarded supports,
and whole output blocks are pairwise disjoint in each color.
Greedy coloring needs $K_{\rm col}\le Cb$ colors by reverse incidence.
Iterate~\eqref{eq:bell} within a color. Each prior factor commutes with the next Bell
relation and leaves its dummy pairs fresh. The product of all saved block checks $\Pi_J$
is smaller than the product used within the color.
Thus for each color $I_0$ the expectation of $\Pi_J(5/4)^{\sum_{v\in I_0}F_v}$ is at most
$\|\psi\|^2$. The commuting spectral calculus and a union bound give
\begin{equation}\label{eq:tail}
 \Pr_{\rm sub}\{\Pi_J\text{ passes},\ \sum_{v\in A_j} F_v\ge z\}
 \le K_{\rm col}(5/4)^{-z/K_{\rm col}}\|\psi\|^2 .
\end{equation}
This is uniform in the entire key list. At $z=\lfloor t_2/2\rfloor+1$ the factor is $2^{-\Omega(\Lambda^3)}$.
Summing the right side over the sampled outcomes and averaging over old samples uses only
total mass at most one.

\section{Multiplying local error estimates}\label{sec:effects}

The local experiments can share entangled advice. To multiply their error bounds, we will
integrate the square of each difference to obtain a positive operator bounded by a scalar
times the identity. These operators commute on a separated set of packets.
This gives a product estimate without any independence hypothesis on the state.

For $s_i=1$ the comparison sends each packet logical Pauli to that decoded packet.
For $s_i=0$ it sends it to a logical packet in the environment.
To define the latter, run \emph{one} inverse pass as in Section~\ref{sec:gates}, undo
the original pads, scalings and inner encoders, and perform the coherent middle recovery
of Section~\ref{sec:css} on each recovered group. The remaining registers, including syndromes,
stay in the environment. Conjugate the action on the recovered group registers back through
this unitary, including its initialized workspace.

For the across-group CSS code in each nonexceptional packet, choose one Pauli representation
cleaned off the excluded groups. This can be chosen multiplicatively on the whole logical
matrix algebra. In detail, choose physical Pauli representatives for the logical $X$ and
$Z$ generators, cancelling the excluded coordinates by check rows.
They have the prescribed commutators because their actions on the code have those commutators
and physical Pauli commutators are scalar. Choose Hermitian phases giving the exact logical
actions and extend by products and linearity. The resulting representation is unital and
is unitarily equivalent to a logical factor tensored with identity.
The different environmental packet factors commute and are simultaneous tensor factors,
by the same unitary recovery and disjoint recovered registers.
Indeed, matrix units identify all the diagonal ranges with one common multiplicity space.
This splits off finite matrix factors only.

For $i\notin E$, let $T_i(P)$ be the corresponding output or environmental Pauli controlled
by the orthogonally recorded $s_i$. The controls are preserved.
For maps from all packet inputs into the decoded packet and environment space define commuting
projections and their complements
\begin{equation}\label{eq:twirl}
 \mathcal P_i W=\mathbb E_{P}T_i(P)^* WP_i,\qquad
 \mathcal D_i=1-\mathcal P_i,
\end{equation}
where $P_i$ is a logical Pauli on packet $i$. Phases cancel in the average.
Each $\mathcal P_i$ is a contraction in operator norm.
Its range consists of the exact intertwiners $T_i(P)W=WP_i$ for all $P$, by invariance
of the average. Distinct packet operations commute also on a superposition of flags.

For a set $S$, let $R_S$ be the orthogonal record projection onto $S\cap A=\varnothing$.
All record projections below commute with~\eqref{eq:twirl}, including its left actions.
Define $A$ on invalid records by the canonical sparse interpolation when needed, keeping
complete samples.

\begin{lemma}[Simultaneous comparison]\label{lem:effects} For an independent $S$ of nonexceptional
vertices with $|S|\le m_*$,
\begin{equation}\label{eq:product}
 \left\|R_S\left(\prod_{i\in S}\mathcal D_i\right)W\right\|_{\rm op}
 \le \eta^{|S|},\qquad \eta\le 2^{-\Omega(\Lambda^3)} .
\end{equation}
This holds on arbitrary, possibly entangled, packet inputs before imposing the global code. \end{lemma}

The proof takes the rest of this section. Section~\ref{sec:stop} will allow earlier projections
to depend on the returns.

\subsection{One group in the square of a difference}\label{sec:single}

First fix the selected flag and one group Pauli $Q$.
Compare acting on the indicated output or recovered group with acting on its input before
the middle and inner encodings. Write $V$ for the group isometry without its Pauli pad
$R$, and $D_0$ for the partial inverse without the pad in the unchanged case or the unitary
recovery without the pad in the changed case. First restrict the intervening operation
to the causal light cones of the retained outputs, including the saved checks and the
inverse pass when applicable. Take its local dilation there, keeping the incident input
legs inside the Kraus operators. For fixed ancillary state, matrix elements in the discarded
legs give Kraus operators $N_f$ between the tested group ports.
Gates outside the cones have cancelled before taking these matrix elements.
On spectator wires one tensors with the identity. This is a Kraus description of a reduced
finite-port suboperation. No tensor decomposition of the shared algebra is involved.
Its squared comparison on a purification $\phi$ has terms of the form
\begin{equation}\label{eq:square}
 \sum_f\|(T D_0 R^*N_f R V-D_0 R^*N_f R VQ)\phi\|^2 .
\end{equation}
The left $T$ acts on the resulting logical group. When $N_f$ is independent of $R$, averaging gives
\[
 \sum_P w_P\|(T D_0P V-D_0P VQ)\phi\|^2,\qquad
 w_P=\sum_f|c_{fP}|^2,\quad N_f=\sum_P c_{fP}P .
\]
Indeed the cross characters vanish. The $w_P$ are precisely the subprobabilities of the
Bell words on a normalized Bell input, of total mass at most one across the instrument.
This is an identity for the squared difference, including its interference term.
The real environment is never measured in a Pauli basis.

\paragraph{Unchanged header.} Extend $Q$ at the output by its action on the translated
group code and identity on its complement. It commutes with the group check.
Drop every check except that group check, and extend to all header outcomes using the
original key. Each added squared error is nonnegative.
The group experiment has no header inputs from $i$.
By~\eqref{eq:choi} use an independent uniform key.
The other touched parts of groups in $i$ involved in this experiment are averaged to normalized
identity by their pads. The number of blocks is within $\Lambda^{417}$, so the remaining
operation in~\eqref{eq:square} is independent of the group's pad and scalings.
The identity term gives zero. For any other Pauli choose a nonidentity block.
Rejection there kills both terms, and~\eqref{eq:shear} bounds the chance of passing.
The squared error is bounded by
\[
 \delta_1^2=4q^{-t_1/2}+2^{-\Omega(r)} .
\]

\paragraph{Changed header.} The indicated action is on the environment.
It commutes with all public checks. Retain only $\Pi_J$ and extend the header test to
the sparse reading, requiring change of the original triple at $i$ and absence of stars
for the retained list. All added squared errors are nonnegative.
The recovered action uses the original key. The retained checks need all the keys of the
owners of $J_j$, which were included in~\eqref{eq:choi}.
In the independent-key comparison of that equation, average the other touched parts of
groups in $i$ as before. The operation from $A_j$ to $\widehat A_j$ includes the saved
checks and the sampled header event, both independent of the fresh key.
In~\eqref{eq:square} the scalings are in $V,D_0$. The weights of physical Paulis of weight
at least $\lfloor t_2/2\rfloor+1$ have total mass bounded by~\eqref{eq:tail}.

On the independent side of~\eqref{eq:choi}, restore the old samples, insert Bell halves
on the free $A_j$, use the tracial inputs just obtained on the other touched parts, and
restore the original circuit. No other input of $i$ is needed except the sampled header
inputs and their tracial pieces. The restored extension has the same local channel by
cancellation. The Bell relation holds before the saved block checks for every sampled
outcome. This verifies the hypothesis of~\eqref{eq:tail}.

Each remaining Pauli affects at most $\lfloor t_2/2\rfloor$ middle rows after the inner
inverses. The coherent recovery gives the original logical state and the same spare vector
with or without $Q$, so its comparison vanishes. Consequently
\[
 \delta_0^2=4K_{\rm col}(5/4)^{-(\lfloor t_2/2\rfloor+1)/K_{\rm col}}
                 +2^{-\Omega(r)} .
\]
\paragraph{Uniformity over the prior.} Both estimates hold for \emph{every} joint state
on the other touched input ports and the commuting resources independent of the local
samples and the prescribed tracial group reduction.
Those other ports can be included in the prior state of the sparse simulation.
The estimates~\eqref{eq:list}, \eqref{eq:shear}, \eqref{eq:bell} and~\eqref{eq:tail} hold
uniformly in that state. The local squared comparison defines a positive effect on those
ports and resources after integrating over the local samples and prescribed inputs.
Its bound as an operator is $0\le H_j\le\delta_{s_i}^2 I$, by testing all vector states.
Fresh intrinsic workspace and dummy states are integrated out too.

\subsection{Telescoping before projecting}\label{sec:multiply}

Expand a factor $1- T_i(P)^*(\cdot)P_i$ as a unitary times the difference of left and
right actions. At the input lift $P_i$ to its cleaned product $Q=\prod_j Q_j$ across groups.
On an unchanged output, if $V_3$ is the across-group encoder, then $V_3^*Q=P_i V_3^*$
on the whole space since $Q$ preserves the code and its orthogonal complement.
On a changed output the lifted action is precisely the one chosen in the environment.
Thus the packet difference telescopes before the across-group partial inverse.
For group-level contraction $K'$ the identity is
\[
 (\prod_j T_j)K'-K'(\prod_j Q_j)
 =\sum_j(\prod_{u<j}T_u)(T_jK'-K'Q_j)(\prod_{u>j}Q_u).
\]
A bad group contributes zero because its representative is the identity.
After fixing the flags just on $S$, telescope once per selected packet.
There are at most $G^{|S|}$ summands, each with one simultaneous group difference per
selected packet. The extra output unitaries can be pulled to the left of these differences
and removed in norm, and the extra input Paulis are fixed translations.
In particular the across-group output projections can be dropped \emph{after} the lifting.
These steps follow by expansion of left and right multiplications, which commute across
packets.

For a fixed such summand, drop the transcript consistency check and the remaining checks
except the respective retained group or block checks as in Section~\ref{sec:single}.
This is done on the vector of mixed differences, before expanding its squared norm.
On valid outcomes the retained projections dominate the actual ones and each indicated
action commutes with the needed success tests. The unchanged action is extended on the
physical output group as above. The changed one acts only on the discarded system and
its recovery workspace. In particular, the public transcript outputs were already saved
before inversion and commute with it. The selected supports are disjoint, so none uses
the retained check of a different selected packet.
Extend to the sparse events or drop the unchanged conditions, keeping orthogonal records.
This also adds only nonnegative squared norms. All unselected outcomes may now be traced
out.

Here is an explicit way to evaluate the resulting square.
For each selected packet the two arms are its tested output action and its input action,
with signs $+,-$. Expanding bra and ket locally gives four terms.
Pull back their local output tests through the saved-output and inverse network.
Products pull back to products, with disjoint ordinary ports and commuting resource algebras
by~\eqref{eq:conflict}. Input actions multiply the group reduction on the corresponding
left and right. By~\eqref{eq:erasure} the needed small reductions in each selected packet
are tracial and independent of the rest, \emph{jointly}, since the across-group encoders
are separate isometries. This remains true for the translated inputs used in the telescoping.

Fix the entire graph label assignment and the independent samples outside $S$.
The small number of linear-sharing positions still used can now be supplied as independent
coins by Section~\ref{sec:transcript}. The remaining joint state $\omega$ includes arbitrary
unselected physical inputs and shared resources. Samples of a selected packet do not enter
the support of any other selected comparison. Average the four terms per packet over its
own samples, contract its own tracial inputs and fresh dummy pairs, and sum the two signs
on each side. The square is exactly
\[
 \omega\left(\prod_{i\in S}H_{j(i)}\right)
 \le\prod_{i\in S}\delta_{s_i}^2 .
\]
The product contains the actual positive effects of the enlarged experiments.
The hybrid key estimates were used only to bound the individual operator norms.
Adding a list of absolute hybrid errors to a joint probability would lose this bound.
The inequality follows from positivity and commutation and does not factor the state.

Take vector norms and sum the telescoping terms. Accounting even by triangle inequality
for $2^{|S|}$ selected flag patterns and averaging the fixed Paulis gives~\eqref{eq:product}
with $\eta=2G\max(\delta_0,\delta_1)$. The polynomial $G$ is absorbed since $ut_1/2=\Omega(\Lambda^3)$
and $t_2/K_{\rm col}=\Omega(\Lambda^3)$. This proves Lemma~\ref{lem:effects}.\hfill$\square$

For the changed estimate, uniform pads on touched blocks suffice even if only parts of
those blocks were kept, by first averaging on the whole block and then taking its partial
trace. In~\eqref{eq:tail} the number of bad Bell \emph{qubits} bounds the number of affected
middle rows after the inverse inner Clifford. The latter may change the initialized syndrome
bits too. Those bits are part of the spare vector and need not pass any test in the environmental
recovery.

\section{Stopping the expansion after a sparse set of errors}\label{sec:stop}

The exceptional set of copies in Lemma~\ref{lem:copy} depends on a measured record.
Replacing the Pauli average by the identity on some records can increase the norm of the
entire map. For example, the column with entries $|0\rangle\langle0|$ and $|1\rangle\langle1|$
has squared norm one. Averaging only the second entry over Pauli conjugations replaces
it by $I/2$, and the squared norm becomes $5/4$. This is why we keep a common reading
while comparing different sets of copies.

\subsection{The cost of a path with a measured set of copies}\label{sec:record}

Project away records with $|A|>\alpha_0 N$. This costs operator norm at most $2^{-\Omega(\alpha_0 N\Lambda)}$
by~\eqref{eq:copies}, since even the larger bad event is on the initial classical samples
alone. For $i\notin E$ write $e_i=\mathbf{1}[i\in A]$, as a diagonal operator in the untouched
record. Expand
\[
 1=\mathcal Q_i+\mathcal R_i,\qquad
 \mathcal R_i=(1-e_i)\mathcal D_i,\qquad \mathcal Q_i=1-\mathcal R_i .
\]
These maps commute. On each fixed $A$ the first term is $\mathcal P_i$ off $A$ and identity
on $A$. The example above precludes using contractivity across records.

Start with all nonexceptional vertices available and $F=S=\varnothing$.
Take the first available vertex $i$ in a fixed order.
The $\mathcal Q_i$ branch adds $i$ to $F$ and removes only $i$.
The $\mathcal R_i$ branch adds $i$ to $S$ and removes its closed neighborhood $N_\Gamma[i]$.
Stop when $|S|=m_*$ or no vertex remains. Thus $S$ is independent in $\Gamma$.
Given $S$, one can reconstruct the path, including $F$, by taking the second branch exactly
at vertices of $S$. This reconstruction uses no outcomes.

\begin{lemma}[Record-dependent projections]\label{lem:stop} The operator norm of this
fixed path, including the record cutoff, is at most
\begin{equation}\label{eq:path}
                   2^{|S|/2}\eta^{|S|}.
\end{equation}
\end{lemma}
\begin{proof}
We bound the sum of squared norms on all records for a single input vector.
The order of the next four steps matters.

\begin{enumerate}
\item In the averages~\eqref{eq:twirl} sample one Pauli for every $i\in F\cup S$, whether
or not used. Fix them, fix the flags just on $S$, and telescope the differences at $S$
as in Section~\ref{sec:multiply}. For a given summand there is one tested group $j(i)$
per $i\in S$. On a record $A$ disjoint from $S$ the factors from $F$ are left output unitaries,
removed in norm, and an input translation by the fixed Paulis just on $F\setminus A$.
Orthogonality allows us to sum the \emph{squares} for these different $A$ at fixed input
vector.
\item On each such square drop checks as in Section~\ref{sec:multiply}, but temporarily
retain the \emph{entire} simultaneous sparse reading (Section~\ref{sec:transversal}) and
compute $A$ by canonical interpolation from it and the original triples.
Also keep the local comparisons' own predicates on their possibly different interpolations.
All actual valid outcomes agree with both rules. Extending to invalid readings that meet
both predicates only adds nonnegative squares. On unchanged comparisons use the original
key, and on changed ones require no stars in that local list.
No additional true-header projections are needed. The payload tests commute with these
classical projections. The supports of the added sparse ports avoid all the selected good
experiments. The local actions on the environment are controlled by the original samples,
and on this fixed flag summand need no further header outcomes.
\item Call a packet in $F$ heavy if the chosen payload experiments together use more than
$t_3/2$ input groups in it. Their number is at most $2|S|Cab/t_3\le |S|$.
Every other packet in $F$ has at most $t_3$ groups used even including the \emph{full}
sparse reading, by the extra exception rule of Section~\ref{sec:conflict}.
For each fixed $A$, remove the translations in these nonheavy packets without changing
the enlarged square. Indeed condition first on all original classical samples, even the
linear sharing. Every one of the bra-ket terms is supported, after cancellation, on just
the indicated inputs and prior. Its marginal there is unchanged by those logical translations
by~\eqref{eq:erasure} across groups, jointly and with arbitrary reference.
This is a marginal calculation before any conditioning on measured outcomes.
The record indicator is part of the test. This step does not assume that returns are independent
of the packet messages.
\item Group the squares by which heavy translations remain, at most $2^{|S|}$ possibilities.
Within each group the translated input is now fixed.
The different canonical $A$ predicates are disjoint for the same sparse reading.
Sum and drop them and the cutoff. The retained \emph{local} predicates still ensure no
stars where used. Forget the extra sparse outputs.
The square is bounded by exactly the enlarged local-effect product of Section~\ref{sec:multiply}
on this fixed input. Only at this point invoke the small marginal of the linear sharing.
Thus the sum of squares for this summand is at most $2^{|S|}\prod_{i\in S}\delta_{s_i}^2$.
\end{enumerate}

Take square roots, sum over the flags and telescoping terms, and average over the Paulis.
This gives~\eqref{eq:path}.
\end{proof}
For fixed $A$ separately any path with $|S|<m_*$ has norm at most one already by~\eqref{eq:product}
and the fixed projections.

There are at most $\binom N{m_*}$ stopped paths of size $m_*$. Their sum costs at most
\begin{equation}\label{eq:stop}
 \binom N{m_*}(\sqrt2\eta)^{m_*}\le
 (e_{\rm nat}N\sqrt2\eta/m_*)^{m_*}
             \le 2^{-\Omega(m_*\Lambda^3)}.
\end{equation}
Indeed $N/m_*\le2\Lambda^{8430}$. Denote the sum of the smaller leaves by $W'$, with $\|W-W'\|\le\tau$
where $\tau$ is the sum of~\eqref{eq:stop} and the initial cutoff cost.
Split these leaves also by $A$. For each resulting leaf $L$, put
\[
 B_L=E\cup A\cup \bigcup_{i\in S} N_\Gamma[i].
\]
Every packet outside $B_L$ belongs to $F\setminus A$, so its $\mathcal Q_i$ acts as $\mathcal P_i$.
By~\eqref{eq:twirl} the leaf intertwines all its packet matrix units with their indicated
destinations. The closed-neighborhood bound~\eqref{eq:conflict} gives
\begin{equation}\label{eq:size}
 |B_L|\le |E|+|A|+m_*\Delta\le 3N/\Lambda^{301}=o_\Lambda(\alpha N).
\end{equation}
The last ratio tends to zero as $\Lambda$ grows. In the constant-parameter case we choose
$\Lambda$ large enough that $D_0|B_L|\le \alpha N/8$ and $|B_L|\le\alpha N$.

\subsection{A Bell test for mixed flags}\label{sec:mixed}

Project a leaf onto any fixed flag pattern $s$. The exact intertwining outside $B_L$ means,
after rearranging factors, that the map there is an identity from each input packet to
either the corresponding public packet (one) or the recovered environmental packet (zero).
It tensors with one residual map from the exceptional inputs of that leaf to the remaining
factors. This follows by testing all matrix units in the intertwining equations.
The residual map has norm at most one. The rearrangement of the environmental factors
is allowed to depend on the fixed pattern and on the orthogonal sample records.

Call a pattern mixed if both counts exceed $\alpha N$.
There are at least $\alpha N/4$ crossing links and at least $\alpha N/8$ survive off $B_L$.
On every surviving crossing pair, one input half goes to an actual output and the other
to the environment. They were prepared independently of the data and the residual map.
Thus the actual halves are jointly tracial independently of the proposed opposite actual
halves after ignoring those environmental halves. Contracting the Bell projector on $j$
pairs against $I/2^j$ on one side gives $4^{-j}I$ on the other.
The amplitude cost is $2^{-j}$, with $j\ge N\Lambda^5/8$.
This count is only for the smaller leaves. We have already bounded the stopped part in~\eqref{eq:stop}.
Even counting separately the at most $2^N$ paths, $2^N$ sets $A$, and $2^N$ flag patterns,
the mixed accepted amplitude is at most $2^{3N-N\Lambda^5/8}$.

\subsection{Nearly uniform flags and coherence between leaves}\label{sec:leaves}

Let $V_*$ encode the global CSS word with its fixed link pairs and padding.
The accepted map of a leaf at a pattern is
$A_{L,s}=(V_*^*\otimes I)L_s V_*$. Here the adjoint includes all final projections.

If at most $\alpha N$ flags are zero, the global CSS code can represent every message
Pauli off those packets and $B_L$, by~\eqref{eq:size} and Section~\ref{sec:global}.
Its representative acts on data only. All factors on its support intertwine with the actual
outputs. Moving it through $V_*^*$ therefore gives $(P\otimes I)A_{L,s}=A_{L,s}P$.
The whole accepted sum at such patterns is identity tensored with a vector.

If at most $\alpha N$ flags are one, compare \emph{two} leaves $L,M$ at this same pattern
and the same $A$ (different $A$ records are orthogonal).
The union of $B_L,B_M$ and those one flags has size at most $3\alpha N\le6\alpha N$.
Represent a message Pauli off the union. Its image is a \emph{common} unitary $\widehat P$
on the environmental factors of both leaves. Thus for $J=L,M$,
\[
 A_{J,s} P=(I\otimes\widehat P)A_{J,s}.
\]
The cross map $\rho\mapsto\operatorname{Tr}_{\rm env} A_{L,s}\rho A_{M,s}^*$ is invariant
under input conjugation by every Pauli. Averaging proves that it factors through trace.
Different flag patterns have orthogonal environmental records.
Summing within and then across patterns gives a positive replacement map since it is the
channel of an actual sum of amplitudes. No decoherence between distinct leaves was assumed.

\section{Error, rate and redundancy for arbitrary wiring}\label{sec:ac}

\subsection{Completing the channel comparison}\label{sec:completion}

\paragraph{From acceptance to a channel.}
For any detecting decoder, write $\Phi_{\rm acc}$ for its accepted
map after encoding and tampering. Suppose that, for one $p\ge0$
and $\omega\ge0$ independent of the input, the accepted comparison
satisfies
\[
 \|\Phi_{\rm acc}-p\id-R_\omega\|_\diamond\le\Delta,
 \qquad R_\omega(X)=\Tr(X)\omega .
\]
Set $s=p+\Tr\omega$. Testing any density gives $s\le1+\Delta$.
If $s>1$, divide both coefficients by $s$. This costs exactly $s-1$
since the positive comparison has trace $s$ on every state with
reference, and Section~\ref{sec:model} reduces the norm to such states.
Otherwise leave the coefficients unchanged. The accepted error is
now at most $2\Delta$. Add the missing mass to the replacement as
rejection. For each joint input the failure difference equals minus
the partial trace over the accepted register of the accepted
difference. Contractivity and the classical direct sum give full
error at most $\min(2,4\Delta)$. Divide the completed replacement
by its weight $1-p$ using the updated $p$, taking an arbitrary
density if $p=1$. For a mixture of strategies or a partition into
suboperations, first sum the positive comparisons with their actual
weights. No division by a branch probability is needed.

\paragraph{Application to the packet code.}
The actual accepting contraction $A_{\rm acc}$ differs from the sum $A'_{\rm acc}$ of
the two nearly uniform classes of accepted leaves by norm at most $\zeta=\tau+2^{3N-N\Lambda^5/8}$.
Its accepted channel therefore differs in diamond norm by at most $d_*=(2+\zeta)\zeta$
from
\[
 \rho\longmapsto p'\rho+\operatorname{Tr}(\rho)\sigma',\qquad p'\ge0,\quad\sigma'\ge0 .
\]
This follows by expanding the two products, using $\|A_{\rm acc}\|\le1$, $\|A'_{\rm acc}\|\le1+\zeta$
and tracing out the environment. Applying the preceding argument with
$\Delta=d_*$ gives~\eqref{eq:security} with $\epsilon\le4d_*$.
Both simulator coefficients depend only on the channel.

The three error terms come from the copy cutoff, the stopped paths and the mixed flags.
Using $N\ge n/(2\Lambda^{3900})$ and $m_*\ge N/(2\Lambda^{8430})$, their respective exponents
are bounded below, up to absolute factors, by
\[
 \alpha_0 N\Lambda\ \gtrsim\ \frac{n}{\Lambda^{4200}},\qquad
 m_*\Lambda^3\ \gtrsim\ \frac{n}{\Lambda^{12327}},\qquad
 N\Lambda^5\ \gtrsim\ \frac{n}{\Lambda^{3895}} .
\]
The largest power in a denominator is $3900+8430-3=12327<12400$. Thus
\begin{equation}\label{eq:trade}
                   \epsilon\le 2^{-\Omega(n/\Lambda^{12400})}.
\end{equation}
\paragraph{Proof of Theorems~\ref{thm:a} and~\ref{thm:c}.} For Theorem~\ref{thm:a} take
$\Lambda=\lfloor n^{1/51200}\rfloor$. At the indicated depth, $1000(d+1)\log(100g)<\log\Lambda$
eventually since $1000/2^{28}<1/51200$. The error exponent has power $1-124/512=97/128$,
and~\eqref{eq:rate} gives the claimed rate. For Theorem~\ref{thm:c} take $\Lambda=\lceil\nu^{1/3200}\rceil$,
or first fix the depth, arity and gap and take a sufficiently large \emph{constant} $\Lambda$.
All size conditions then hold for sufficiently large $n$.
In the latter case~\eqref{eq:stop} has an exponent linear in $n$.
In the former, $12400/3200=124/32$ and $100/3200=1/32$.
More generally the proof gives a tradeoff for every admissible $\Lambda$.
We have rounded the power in the denominator up to $124/32$ and make no claim of optimality.

Restricting the message by an isometry and tracing out its padding on success preserves~\eqref{eq:security}.
For the converse, transmitting $n$ qubits bounds the Schmidt number across a reference
by $2^n$ even after decoding. Overlap with a maximally entangled $k$-qubit projector is
at most $2^{n-k}$ by Cauchy--Schwarz on pure components.
Exact recovery forces $k\le n$. This proves the capacity assertions.\hfill$\square$

\subsection{Redundancy forced by product Paulis}\label{sec:rank}

For comparison, Bergamaschi's Pauli manipulation detection (PMD)
criterion~\cite[Definition 1.1 and (2)]{Berg} bounds the amplitude
$\|\Pi P\Pi\|_\infty\le\epsilon_{\rm PMD}$ for every nonidentity
Pauli label $P$, where $\Pi$ projects onto the code subspace.
The probability of passing the subspace test is then at most
$\epsilon_{\rm PMD}^2$. For a $q$-ary subspace of dimension $q^k$,
Ichikawa and Yasunaga~\cite[Definition 1 and Theorem 1]{IY} prove
\[
 \epsilon_{\rm PMD}\ge
 \sqrt{\frac{q^{n+k}-1}{q^{2n}-1}} .
\]
Here $\epsilon$ is the full diamond error in \eqref{eq:security}.
Delivery and input-independent replacement are both permitted, so
passing the test alone need not distinguish the channel from its
simulator. We use the same Pauli averaging identity but test the
suboutput orthogonal to the Bell state and account for the encoder
rank, including mixed encodings.

\begin{proposition}[Encoder rank and redundancy]\label{prop:rank} Let $d=2^k$, $D_{\rm phys}=2^n$
and $s_*=n-k$. For any exactly correct code, let $r_*$ be the Kraus rank of the encoder.
For security against just the tensor products of single-qubit Paulis we have
\begin{equation}\label{eq:rank}
 \epsilon\ \ge\
 2\left[\frac{r_* d}{D_{\rm phys}}(1-d^{-2})-\frac{r_*^2}{d}\right]_+
 \ \ge\ 2^{1-s_*}\left[1-2^{-2k}-2^{3s_*-n}\right]_+.
\end{equation}
Here $[x]_+=\max(x,0)$. No locality assumption on the honest algorithms is needed.

\end{proposition}

\begin{proof} We recall the orthogonal-range representation of reversible
channels~\cite[Theorem 2.1]{NS} in a form that keeps the decoder
environment. Dilate the encoder and decoder by isometries.
Their composition with both environments retained maps $|\psi\rangle$ to $\iota|\psi\rangle$
tensored with a fixed vector in the two environments.
This holds on a basis by purity of the decoded output and on all superpositions by linearity.
Take a Schmidt decomposition of the fixed vector across those environments.
Taking each coefficient on the encoder environment gives
\[
 E(\rho)=\sum_{j=1}^{r_*} p_j V_j\rho V_j^*,\qquad
 U_{\rm dec}V_j|\psi\rangle=\iota|\psi\rangle\otimes|f_j\rangle
\]
with $p_j>0$, orthonormal $f_j$ and isometries $V_j$ with orthogonal ranges.
The Kraus operators $\sqrt{p_j}V_j$ are linearly independent, so their number is the Kraus
rank and $r_*\le 2^{s_*}$.

Let $P_{\rm ok}=\iota\iota^*$ and let $P_f$ project onto the span of the $f_j$.
Project the decoder dilation onto \emph{both} the success sector and these environmental
labels. For each $j$,
\[
 (P_{\rm ok}\otimes\langle f_j|) U_{\rm dec}
   =\iota\big((\iota^*\otimes\langle f_j|) U_{\rm dec}\big)
   =\iota V_j^* .
\]
Indeed $U_{\rm dec}^*(\iota\otimes|f_j\rangle)=V_j$.
The dephased output convention makes the resulting map with Kraus operators $\iota V_j^*$
a positive subchannel of the decoder. Within success the complement comes from $I-P_f$,
and failure is a separate positive block. This domination holds after any reference amplification.
Equivalently, block diagonality applied to $D(|x\rangle\langle V_j\psi|)$ forces the failure
component paired with $f_j$ to vanish. If coherent failure is allowed initially, pinching
the two sectors first fixes honest outputs, preserves the simulator class and contracts
diamond distance. The lower bound thus covers that convention as well.

Feed in a normalized maximally entangled message and reference.
For a physical product Pauli $P=\bigotimes_v P_v$ the composed subchannel has Kraus operators
$\sqrt{p_j}\,\iota V_i^*(\bigotimes_v P_v)V_j$. Each one-site action remains inside its
own depth-one light cone in this expression. The honest maps $V_j,V_i^*$ may be global.
Write $\tau_P$ for the subnormalized output and let $\Phi$ denote the ideal maximally
entangled projector, included in the success summand.
The full output dominates $\tau_P$. The Kraus representation above gives $\operatorname{rank}\tau_P\le r_*^2$.
Test with the support projection of $(I-\Phi)\tau_P(I-\Phi)$.
Its rank is at most $r_*^2$ and the actual mass is at least $\operatorname{Tr}((I-\Phi)\tau_P)$.
Its ideal mass is at most $r_*^2/d$, since the identity part contributes zero and every
normalized replacement has the form $\sigma\otimes I/d$.

The test may depend on the Pauli. The ideal mass bound holds for every simulator.
Averaging the real subchannel over the tensor Paulis replaces the physical register by
$I/D_{\rm phys}$ independently of the reference, giving
\[
 \mathbb E_P\tau_P=\frac{r_*d}{D_{\rm phys}}\,
             \frac{\iota I\iota^*}{d}\otimes\frac{I}{d}.
\]
The full output and simulator each have unit trace, so the difference in test probabilities
is at most $\epsilon/2$. Averaging proves the first bound in~\eqref{eq:rank}.
For the second use $r_*2^{s_*}/d\le 2^{3s_*-n}$ and $r_*\ge1$.

\end{proof}

For $s_*=o(n)$ the square bracket on the right tends to one.
In particular an error upper bound $2^{-\Omega(n/(\log n)^a)}$ for a fixed $a>0$ requires
$s_*=\Omega(n/(\log n)^a)$, and $2^{-\Omega(n)}$ requires $s_*=\Omega(n)$.
These conclusions also follow along any subsequence of smaller redundancy.
They apply to every split model here, since the Pauli family requires no communication.
They are compatible with true exponential error at each fixed positive gap.

\section{A linear header evaluable on a mesh}\label{sec:header}
We turn to Theorem~\ref{thm:b}. A mesh cut can carry a small positive fraction of the
entire word. The stretched exponential of Theorem~\ref{thm:a} would be exhausted by counting
the possible transcripts. We use two header laboratories
and separate data laboratories. The latter need just a short linear key
when each individual row is an erasure.

We adapt the short output $V$ of \eqref{eq:inner-key}, with polynomial
evaluation and a single field-product hash. This change and the choice of coordinates
below ensure that the receiver uses a constant number of products on words of linear size.
We specify the instantiation because polynomial-time uniformity alone does not give this
bound.

\subsection{The interface and a field-product hash}\label{sec:hash}

Here $X,Y$ are fresh independent uniform words of a common length $a=\Theta(n)$.
Alice and Bob each return one word of length $a$. Let $F_0$ be the equality flag for the
two original and two returned words together, $K$ the honest key, and $J$ the returned
key on change, a star otherwise. The required estimate for a sufficiently small linear
output length and for Bob's retained algebra $\mathcal B$ including any commuting spectators
is
\begin{equation}\label{eq:header}
 \|\omega^{\rm ok}_{K F_0 J\mathcal B}-
 U_\ell\otimes\omega^{\rm ok}_{F_0 J\mathcal B}\|
              \le e_H\le 2^{-\gamma_H n}.
\end{equation}
The superscript $\mathrm{ok}$ denotes joint success of two local suboperations.
Both terms retain this mass. In particular we can apply the estimate inside a fixed communication
transcript.

\paragraph{Hashing the linear answer.}
The following estimate lets us use a single fresh field multiplier as the seed in the
presence of arbitrary operator-algebraic side information.

For a word $U$ in a binary field of size $q_1$ let $p_g$ be the supremum of guessing probabilities
by positive operator-valued measurements in the side algebra.
For a uniform independent seed $T$ in the same field, take the first $s$ bits of $TU$
in a fixed binary basis, with $2^s=r_1\le q_1$. Its full strong norm error, keeping $T$
and the side algebra, is at most
\begin{equation}\label{eq:bessel}
                             \sqrt{r_1 p_g}.
\end{equation}
In fact the test on the side at $U=x$ is $H_x=\sum_{t,z} A_{x,tz} B_{t,z}$ for self-adjoint contractions, with
$A_{x,tz}=q_1^{-1}(\mathbf{1}[\pi_s(tx)=z]-1/r_1)$. For unequal $x,y$, $t(x-y)$ is uniform, so
$AA^*=(1-1/r_1)I/q_1$. Applying this scalar matrix to the vectors $B_{t,z}v$ for arbitrary
$v$ proves $\sum_x H_x^2\le r_1 I$. Divide by $r_1$ for a sub-POVM and use Cauchy--Schwarz
in the sum of the word functionals. This proves~\eqref{eq:bessel} directly on any commuting
resource. Revealing $j$ more classical bits increases $p_g$ by at most $2^j$ by averaging
the guessing POVMs. This statement applies to copied classical controls when their protected
original labels are traced at the opposite side. No SDP duality or attainment is needed.

\subsection{Evaluating the linear query without inversion}\label{sec:coordinates}
We spell out the interface of Theorem~\ref{thm:query}.
For a sufficiently large power of two $M$ let $F=\mathbb F_{2^M}$ and $D_q=4096$.
For fixed integer constants $C_X,C_U$ the theorem gives linear maps
\[
 L_{a,t}\colon\{0,1\}^{C_X M}\longrightarrow\{0,1\}^{C_U M},
 \qquad t\in F^{D_q}.
\]
The advice $a$ can encode $M-3$ bits. Fix two distinct indices $a,a'$ before the experiment.
Alice and Bob receive independent uniform $x,t$ and give local first responses $x',t'$
of the respective lengths using commuting prior advice.
Even after receiving $L_{a',t'}x'$, Bob guesses $L_{a,t}x$ with probability at most $2^{-M}$.
Only this conclusion is used. The six queries occur inside its proof.

\begin{lemma}[Choice of coordinates]\label{lem:coordinates}
For $4p\le M/2$ advice bits and all sufficiently large $M$, one can choose the indexing
and the input bases of these maps so that a single answer is computed by a constant number
of large-field operations, bit selections, parities and broadcasts.
The operations require no inversion of a variable field element.
\end{lemma}
\begin{proof}
In any of the dyadic degrees $m$ used for arithmetic, the trace-one element of Section~\ref{app:query}, Step~2,
has full degree. For $m>1$ every proper subfield lies in the subfield of index two, on
which the absolute trace vanishes. Its powers give a polynomial basis and binary elimination
gives the public minimal polynomial. Use this basis for $F$.
The field $E$ of Step~3 is a tower of constant relative degree $256D_q$ over
$F$, with the prescribed intermediate field. Its arithmetic thus takes constantly many
operations over $F$.

In the linear equations of each copy in that construction, choose a full-row minor at
one permissible advice index by elimination. This is possible by the full-row-rank argument
in Step~3. The path construction there keeps the index as a symbolic weight.
The chosen determinant is therefore a nonzero polynomial in that index of bounded degree.
The total number of roots over all copies, together with the two reserved indices $a_0,a_1$,
is bounded by a constant.

Use $4p$ coordinates for the advice, leaving one coordinate on which trace is nonzero
to enforce trace one. Try a fixed set of distinct suffixes on additional coordinates,
more than the bound on the exclusions, and select the first allowed value by testing the
determinants. Each choice is a trace-one element and different advice strings have disjoint
candidate sets. This uses one parity per candidate for the trace, along with a constant
number of polynomial evaluations, zero tests and selections.

For an equation matrix partitioned as $[B\ C]$ with the selected pivot columns first,
use the free vector $v$ through the map
\begin{equation}\label{eq:pivot}
       v\longmapsto\big(-\operatorname{adj}(B)Cv,\ \det(B)v\big).
\end{equation}
It lands in the kernel since $B\operatorname{adj}(B)=\det(B)I$.
The second block makes it injective, and dimensions give surjectivity.
At a fixed index the same change of basis is used for every query.
Thus it preserves the ranks of all stacks, and relabeling the two uniform input spaces
by fixed isomorphisms preserves the guessing bound.
The proof of Theorem~\ref{thm:query} uses only distinct permissible trace-one indices.
The remaining evaluations, including $z(t)^6$ and the degree-five polynomials, have fixed
size over $E$. All public constants can be computed in polynomial time.
\end{proof}

\subsection{A short output of the header protocol}\label{sec:schedulemesh}
Here are the parameters for the mesh variant of \eqref{eq:inner-key}.
In this section $s,p,M$ are local to the header. Write $m=2^{20}(D_q+1)$ and take the
largest power of two $M$ with
\[
 8m(C_X+C_U+D_q+1)M\le a,\qquad
 s=M/256,\quad p=s/4096,\quad w_T=[C_U M]_2 .
\]
Here $M=\Theta(a)$, and $s,p,w_T$ are powers of two for large $a$.
Let $\pi_j$ take the first $j$ bits of a word. Form the $4p$ advice bits from $\pi_p X,\pi_p Y$
and the two polynomial evaluations of $X,Y$ at the sum of those prefixes in the $p$-bit
field, with the coefficient convention of Section~\ref{sec:schedule}.
Write $\mathfrak a$ for their index. Let $x=\pi_{C_X M} X$ and take the $D_qM$ bits of
$Y$ after $\pi_sY$ as $t$. Use the evaluation of~\eqref{eq:moment} with $s$-bit seeds
to compute
\begin{equation}\label{eq:short}
\begin{aligned}
 U&=L_{\mathfrak a,t}x, & Z&=E_{a,s,m}(X,\pi_sY),\\
 T&=E_{a,w_T,m}(Y,Z), & V&=\pi_s(T\cdot U),\qquad K=\pi_\ell V .
\end{aligned}
\end{equation}
Here $\ell\le s$ and seeds and $U$ are embedded by zero extension as needed.
The primed quantities are computed on returned words by the same formulas.
Since $a/M$ is bounded, so are all polynomial lengths in field words.
Lemma~\ref{lem:coordinates} therefore bounds the cost of the whole header by a constant
number of the stated operations.

\begin{lemma}[Short linear header]\label{lem:header}
The key in~\eqref{eq:short} satisfies~\eqref{eq:header} for any fixed $\gamma_H>0$ such
that $\gamma_H\le p/(3n)$ for all sufficiently large $n$.
\end{lemma}
\begin{proof}
We check the losses in the order of the retained-copy transfers in Section~\ref{sec:keys},
using the functional estimates of Section~\ref{sec:transfer}.

Complete each local suboperation to a channel by adding the square root of its column
deficit on a separate failure row with dummy return.
Include the two failure bits. This gives literal no-signalling before any selection.
In the proof exchange the four prefixes, four polynomial evaluations, two local equality
bits and two failure bits. The record length is exactly $8p+4$.
Discard records of mass below $2^{-32p}$, of total mass at most $2^{4-24p}$.
On a change, equality of advice requires equal prefixes.
The original sum of prefixes is uniform given either local input and return before any
selection. The polynomial root bound therefore limits collisions to mass $2n2^{-p}$.
Only for the comparison fix a retained successful record of mass $\rho\ge2^{-32p}$ with
no collision. Its consistency filter is a product of local predicates when incoming values
are fixed. We normalize just this record.

\emph{Guessing.} Freeze the two numerical advice indices before imposing consistency.
On change they differ. Bob sends copies of the query labels $t,t'$ to Alice.
With a copy of $U'$ at Bob the guessing probability for $U$ before selection is at most
$2^{-M}$ by Theorem~\ref{thm:query} and Lemma~\ref{lem:coordinates}.
Ancillary input bits on either side can be generated locally, Bob's coherently given $t$.
The copies at Alice dephase $t,t'$ on Bob's side, and Alice's retained input and output
labels dephase her word choices there. The assemblage, first response effects and final
guesses thus have exactly the order of the game.

At fixed indices, Alice's record predicate selects positive subblocks.
Bob's predicate can be included in his guessing effects, putting any deficit into an arbitrary
guess. Explicitly, with first branch map $\mathcal B_{tu}$ and local filter $Q$, use $\mathcal
B_{tu}^*(Q^*M_y(b)Q)$
for guess $y$ given $b=U'$. The sum is at most $\mathcal B_{tu}^*(I)$.
The record constants give no additional variable input to these effects.
Dividing by $\rho$ now costs at most $2^{32p}$. On equality use a different dummy index
for the game and omit the changed answer. Copies of the $s$-bit prefixes sent away by
Bob only process his side on this marginal.

\emph{Fresh $Z$.} In the transfer protocol Bob sends the two $s$-bit prefixes before sending
the query labels. With the record constants fixed, Alice's local predicate before Bob's
generation leaves the subfunctional at any fixed value of $X$ dominated by $2^{-a}$ times
the original Bob state. Use the independent original prefix and~\eqref{eq:moment}.
For each seed, Bob's generation of the remaining uniform bits, operation, predicate and
copies of his other labels away are channels or subchannels on the conditioning side.
The original prefix copy at Alice removes coherences between seed values there.
The same argument as in Section~\ref{sec:schedule} gives full norm error at most $2^{32p-200p}$
after normalization. This uses $4m2^{-s/2}\le2^{-200p}$ eventually.
Hence vector error is at most $2^{-83p}$.

\emph{Fresh $T$.} Alice sends $Z$ and Bob computes $T$.
For the independent-seed estimate, the deficit of $Y$ against Alice is at most $d_0=32p+4D_qM+4s$
by conditioning and the sent-wire bound of Section~\ref{sec:transfer}.
We have $2mw_T\le a$ and $d_0/(2m)<s/4$. Equation~\eqref{eq:moment} gives full error at
most $2^{-200p}$ eventually. The copy-transfer argument of Section~\ref{sec:transfer}
now bounds the vector error of $T$ against Alice by $2\cdot2^{-83p}+\sqrt2\,2^{-100p}$.
Alice sends $Z',U'$ on change, so Bob can compute $V'$ before sending $T$.
Those sends preserve freshness against Alice.

\emph{Final key.} In estimating guessing at Bob before his $T$ send, $U'$ could have been
sent early and left idle. The additional classical $Z,Z'$ cost at most $2s$ bits, since
Alice keeps the defining labels. Bob's local computations cannot increase his guessing
probability. Thus $p_g(U)\le 2^{-M+32p+2s}$. Equation~\eqref{eq:bessel} gives independent-seed
error at most $2^{(-M+32p+3s)/2}\le2^{-s}$. Bob sends $T$ and Alice computes $V$.
One more transfer gives vector error at most $2^{-79p}$ against Bob including $V'$ on
change. On equality omit the primed value sends and use the star.
Truncation and restriction to final diagonal blocks give full error at most $2^{-70p}$.
Auxiliary copies leave exactly the actual retained laboratory on each diagonal block,
since all were computed with their controls kept.

Weight by the real record probabilities and charge discarded mass on both sides.
This proves~\eqref{eq:header} with
\begin{equation}\label{eq:headererror}
 e_H\le 2^{-70p}+2^{5-24p}+4n2^{-p}\le 2^{-p/3} .
\end{equation}
Take any sufficiently small positive lower bound $\gamma_H$ on $p/(3n)$.
The success predicates were included before the sole conditioning charge.
There is no division by total joint-success probability.

\end{proof}

The data laboratories can be grouped on Bob's side as spectators in~\eqref{eq:header}.
Their operations can be postponed
by commutation. In each key block append the encoded data with its reference, perform
these operations and apply the accepting decoder at $K$ on equality or at $J$ on change.
These are contractions on the tested functionals for every reference input.
The entire accepted channel thus incurs $e_H$ once, already summed over both flags.

\section{From communicating laboratories to a mesh}\label{sec:geometry}
\subsection{Which estimates survive the double shear?}\label{sec:rows}

Fix $t\ge5$ and put $d=t-2$ throughout this section.
Two laboratories hold the classical headers of Section~\ref{sec:header}.
Each of the remaining $d$ laboratories holds a row of $w$ qubits, with $\mu\mid w$ for
an even dyadic $\mu$. Use $w/\mu$ parallel length-$d$ CSS codes with one check per component
over the $\mu$-bit field, as in Section~\ref{sec:css}.
The message has $k=(d-2)w$ qubits.

For each row independently, use $\mu$ key bits for the double shear of Section~\ref{sec:css},
reusing that shear across the row's columns. Then use an independent short pad in each row.
Two uniform field elements $r_0,t_0$ specify the first $2w$ bits of the concatenation
of $t_0 r_0^j$, $1\le j\le\lceil 2w/\mu\rceil$. The total key length is $\ell=3d\mu$.
The decoder computes the key from the measured headers, removes the pads and reverses
the two shears. It then tests and inverts the column codes.
Honest recovery is exact. For each nontrivial character of the pad $Z$,
\[
 |\mathbb E\,\chi(Z)|\le\theta_w=\lceil 2w/\mu\rceil 2^{-\mu}.
\]
Indeed, averaging $t_0$ first leaves only roots of a nonzero polynomial in $r_0$ by trace
duality. Put $z=d\theta_w$.

\begin{proposition}[Modified row comparison]\label{prop:rows}
Suppose both headers have length $a=\Theta(n)$, $\ell\le s$, $\beta n\le\mu<2\beta n$
for fixed $\beta>0$, and $w\le n$. For every product of commuting local suboperations,
the unnormalized accepted map $\mathcal A$ obeys
\begin{equation}\label{eq:comparison}
 \|\mathcal A-p'\id-\Omega\Tr(\cdot)\|_\diamond\le\delta,\qquad
 p'\ge0,\quad\Omega\ge0,\qquad
 \delta\le 2^{-\gamma_H n}+O_{d,\beta}(2^{-\mu/(16d)}).
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:header}, pay $e_H$ once to make the key uniform
with the true joint marginal of the flags, the changed key and the
laboratories. Work on one summand of this marginal, normalizing only
for the calculation. All ensuing squared amplitudes and channel errors
are weighted by the original mass.

\paragraph{Row marginals.}
For every fixed choice of shears and pads, \eqref{eq:erasure} holds
on a whole row. Thus before applying a laboratory operation the row
has a tracial marginal in product with its own laboratory, even with
the message entangled with a reference. Write $R_x$ for the Pauli
of label $x$ and $\chi_a$ for its conjugation character on $R_a$.
For a row and laboratory operator $B$,
\begin{equation}\label{eq:rowtrace}
 D_a=(\mathbb E_Z-\mathbb E_{\rm unif})\,\chi_a(x)R_x^*BR_x,\qquad
 2^{-w}\Tr_{\rm row}(D_a^*D_a)\le\theta_w^2\|B\|^2 I .
\end{equation}
Indeed in $B=\sum_c R_c\otimes B_c$ the coefficient $a$ cancels.
Every other coefficient is multiplied by a scalar of modulus at most
$\theta_w$. Pauli orthogonality gives the bound since
$\sum_c B_c^*B_c=2^{-w}\Tr_{\rm row}(B^*B)$.
Consequently $\|D_a\psi\|\le\theta_w\|B\|$ on the original unit vector,
also with fixed row unitaries on either side. In a product of such
factors with independent labels, telescope one row at a time. Commute
the difference to the right through the other rows and apply
Cauchy--Schwarz on the original vector. The cost is at most
$z\prod_j\|B_j\|$, even with a joint contraction on the far left.

\paragraph{Unchanged headers.}
Let $V$ be the bare CSS isometry, $P_0=VV^*$, $Q$ a physical
representative of a logical Pauli, and $L$ the product of local
Stinespring contractions conjugated by the row encodings.
Compare that logical Pauli before encoding and after successful
decoding. Applying $V$ to the decoded output gives the difference
$P_0(QL-LQ)V$, with identities on environments understood. Expand
the square into four terms. In each, the single $P_0$ is an average
of stabilizers with absolute coefficient sum one. Between the two
arms of the local action $V_j$ there is a Pauli $M_j$ up to phase.
At a fixed shear $S_j$, conjugation of $M_j$ through $R_x S_j$ gives
a character times $S_j M_j S_j^*$. Thus \eqref{eq:rowtrace} applies
to $B_j=V_j^*(S_j M_j S_j^*)V_j$, with fixed outside shears and
Paulis. Replacing all short pads by uniform pads costs at most $4z$
in the squared difference.

For uniform pads expand the whole operation in Hermitian tensor Paulis
$E$ with laboratory coefficients $A_E$. Averaging the conjugation
characters cancels cross terms. The weights $\|A_E\psi_{\rm lab}\|^2$
sum to at most one by normalized partial trace and are independent
of the shears. The identity costs zero. For any other word choose
one nonidentity column. The shears are independent across its rows.
Equation~\eqref{eq:shear} bounds the pass probability by $2^{-\mu/2}$,
regardless of reuse in other columns. The squared difference is at most
$4(2^{-\mu/2}+z)$. Keep the keys in orthogonal records in the accepted
column $A$. The Pauli average $4^{-k}\sum_Q(Q^*\otimes I)AQ$,
now with logical Paulis, has the form $I\otimes|e\rangle$ by
orthogonality. Jensen on every input vector gives operator distance
at most $e_1=2\sqrt{2^{-\mu/2}+z}$ to this contraction. Factoring
the two squares costs $2e_1$ in diamond norm and leaves a nonnegative
multiple of delivery.

\paragraph{Changed headers.}
Fix the returned key $J$. Put $D_0=2^w$ and $R=\lfloor\mu/(8d)\rfloor$.
Insert a normalized Bell half in a local contraction $V_j$, keeping its
copy in the memory, so the return blocks are
$W_o=D_0^{-1/2}\sum_i |i\rangle\otimes(V_j)_{oi}$. Use the spectral
split \eqref{eq:low} of Appendix~\ref{sec:split}, proved there by
unfolding the projection on the memory. With
$M(W)=\sum_o W_oW_o^*$ this gives
\[
 \begin{gathered}
 V_j=V_h+V_l,\qquad \|W_h\|,\|W_l\|\le1,\qquad
 M(W_l)\le D_0 2^{-R}I,\\
 \|V_l\|\le 1+2^{R/2},\qquad
 V_h=(I_{\rm ret}\otimes U)(W_h\otimes I_{\rm in}),
 \qquad\|U\|\le2^{R/2}
 \end{gathered}
\]
up to the indicated wire order. All projections are local in the
von Neumann closures and preserve cross-commutation.

For the returned isometry $V_J$, the maps $\sqrt{D_0}\langle i|_j V_J$
are isometries with orthogonal ranges by \eqref{eq:erasure}.
They assemble into one isometry $B$ on the row copy and logical input.
Thus
\[
 V_J=(I\otimes B)(|\Phi_{D_0}\rangle\otimes I),\qquad
 \|(V_J^*\otimes I)(W_l\otimes I_{\rm other})\|^2
 \le \|M(W_l)\|/D_0\le 2^{-R}.
\]
Indeed $B^*$ on the other rows can act first. The Bell bra then
concatenates the blocks $(W_l)_o/\sqrt{D_0}$ horizontally.

Expand the joint amplitude by the local splits. On independently
tracial inputs any term containing a low part has accepted square
at most $2^{-R}$, by performing the other Bell-inserted contractions
first. To compare with the actual encoded data, expand the returned
acceptance projector $V_JV_J^*$ in stabilizers. Its absolute
coefficient sum is one, and every local factor after pullback has norm
at most $(1+2^{R/2})^2$. At fixed shears use \eqref{eq:rowtrace} with
the trivial character. Uniform input pads give precisely independent
tracial rows. The squared cost of the comparison for one term is
bounded by $z(1+2^{R/2})^{2d}$. With key records orthogonal, the sum of
accepted amplitudes containing a low part therefore has norm at most
\[
 e_2=(2^d-1)\sqrt{2^{-R}+z(1+2^{R/2})^{2d}} .
\]
Removing this sum from the original contraction costs $(2+e_2)e_2$
in full norm. The separate unfolded parts need not be channels.

In the all-high term perform all $W_h$ preparations before introducing
the input. An arbitrary decoded-output and reference contraction pulls
back through the fixed accepting decoder to the prepared returns and
reference. It commutes with the subsequent $U_j$. Leave it on the far
left and apply the product estimate to the input effects $U_j^*U_j$,
of norm at most $2^R$. The input row is tracial in product with
the prepared memory by \eqref{eq:erasure}. The cost is at most $z2^{dR}$.
Uniform pads now yield the normalized identity on all rows tensored
with the reference marginal, giving a positive replacement map.
Summing with the original branch weights yields
\begin{equation}\label{eq:margin}
 \delta\le e_H+2e_1+(2+e_2)e_2+z2^{dR}.
\end{equation}
The estimates on squared amplitudes have the corresponding prior masses as weights.
Summation over returned keys costs no cardinality factor.
Now $\theta_w\le\lceil2/\beta\rceil 2^{-\mu}$, $2d\log(1+2^{R/2})\le 2d+\mu/8$ and $R\ge\mu/(8d)-1$.
The low part controls the slowest exponent, giving~\eqref{eq:comparison}.
\end{proof}

\subsection{Communication and allocation}\label{sec:traffic}
The total communication cost is $b=b_c+2b_q$ for $b_c$ classical bits and $b_q$ qubits,
summed in both directions in the worst case. Speakers and routes are fixed by the transcript
or their control information is charged. Silence and timing carry no free information.
The positive comparison for each product of suboperations is important here.
A transcript can have an input-dependent probability.

By Lemma~\ref{lem:lift}, Proposition~\ref{prop:rows} gives
\begin{equation}\label{eq:lift}
 \epsilon\le\min(2,4\cdot2^b\delta)
\end{equation}
for arbitrary interactive protocols. The factor $2^b$ counts binary transcripts after
teleporting the communicated qubits. The comparison is summed before normalizing.
In particular the error is exponential for $b\le c_{t,\xi} n$ with
\[
 c_{t,\xi}=\tfrac12\min\{\gamma_H,\beta/(16d)\}.
\]
For share sizes $n/t+o(n)$ let $a$ be the minimum size and use $a$ for both headers.
Take $\mu=[\beta n]_2$ and $w=\mu\lfloor a/\mu\rfloor$.
Choose $\beta$ small enough that $6d\beta n\le s$ eventually, so the short header suffices.
Fixed unused positions can be prepared and discarded locally.
Then
\begin{equation}\label{eq:allocation}
 \frac{k}{n}=(t-4)\frac{w}{n}\ge(t-4)(1/t-2\beta-o(1)).
\end{equation}

\subsection{Counting traffic across a mesh partition}\label{sec:mesh}

\paragraph{Proof of Theorem~\ref{thm:b}.} Let $D\ge1$ now denote spatial dimension.
Use $n$ stored qubits at sites of a cubical box of side $L_D=\lceil n^{1/D}\rceil$, one
per occupied site with $L_D^D-n=O_D(L_D^{D-1})$ vacancies.
For a nearest-neighbor mesh assume a fixed bound on the number of communicating ports
at a site per layer, or directly a fixed constant bound on the total traversals per lattice
edge per layer. A fixed interaction range and bounded gate density give the same estimates
with changed constants. Work qubits count toward the polynomial ancilla limit.
Arbitrary prior correlations among the local algebras are still allowed.
The same proof allows an exterior lattice with the same edge bandwidth.

An edge bound is necessary for this reduction. With $n$ separate tracks at a single boundary
site, a layer of parallel swaps would already move a linear number of qubits through that
interface. A polynomial bound on the total workspace would still allow this.

Choose an integer $h$ with $t=h^D\ge5$ and $4/t<\xi/3$.
Partition each axis into $h$ nearly equal intervals.
The $t$ boxes have lengths in stored qubits $n/t+O_{D,h}(L_D^{D-1})$.
Assign the exterior, if any, to one laboratory. The number of internal boundary edges
is at most $D(h-1)L_D^{D-1}$ and the exterior adds at most $2DL_D^{D-1}$.
For a crossing gate assign its resource algebra and computation to one of the incident
boxes, send inputs there and return outputs. A fixed factor covers all ports, the two
directions, and conversion to equivalent bits. A mixture may be handled circuit by circuit.
The resulting worst-case budget at depth $d_{\rm geo}$ is at most
\begin{equation}\label{eq:boundary}
               b\le A_{D,h}\,d_{\rm geo}\, n^{1-1/D}.
\end{equation}
Here $A_{D,h}$ is a finite hardware constant. For example with at most $r$ nearest-neighbor
gates per edge per layer, $4grD(h+1)2^{D-1}$ suffices.
Internal operations within each laboratory may be arbitrarily strengthened to commuting
finite-port instruments for the reduction. Every classical causal wire is charged.
Moving a qubit through many gates cannot introduce any uncharged inter-box operations.

After fixing $h$ we choose $\beta$ small enough to meet both the key constraint and $2(t-4)\beta<\xi/3$.
Set $c_{D,\xi}=c_{t,\xi}/(2A_{D,h})$ using the communication coefficient in Section~\ref{sec:traffic}.
Then~\eqref{eq:allocation}, \eqref{eq:lift} and~\eqref{eq:boundary} give full diamond
error $2^{-\Omega_{D,\xi}(n)}$ at rate at least $1-\xi$ eventually, including arbitrary
vacancies as specified. No approximation by finite entanglement is used.
Since every fixed polylog and every $n^{1/D-\varepsilon}$ with fixed $\varepsilon>0$ is
$o(n^{1/D})$, this proves Theorem~\ref{thm:b}. The bound $k\le n$ follows as in Section~\ref{sec:ac}.
Taking the supremum over fixed gaps at any given subdiameter depth gives capacity one.\hfill$\square$

\section{Depth of the detecting decoders}\label{sec:decoders}
We have proved security without placing a depth bound on the honest maps.
We now implement the full detecting channels. A shallow implementation just on valid words
would leave open whether detection itself takes longer.
The two constructions address different bottlenecks.
For arbitrary wiring the stored computation record permits parallel checking.
For the mesh the limiting cost is moving the coefficients of a field product.

\subsection{Logarithmic depth with arbitrary wiring}\label{sec:logdecoder}

The decoder of Theorems~\ref{thm:a} and~\ref{thm:c} begins by discarding unused physical
filler. All binary matrices, indices, constants and comparisons with zero can be specified
in polynomial time. Coherently copy the computational-basis header bits, retaining the
originals to implement dephasing upon discard. Apply the fixed linear maps for interpolation,
consistency and $A_H$ in parallel. Each Horner step of Section~\ref{sec:transcript} requires
a field product and an addition. A field product in prescribed bases has each output bit
a parity of fixed pairwise products of input bits by bilinearity.
Hence all local transitions of the transcript, including initial and final tests, can
be checked simultaneously by a constant number of binary linear, Boolean product and selection
layers, followed by a tree AND. A field evaluation at a fixed block index for the pad
and scalings of Section~\ref{sec:packet} is itself binary linear in the key.

Each such layer has depth $O(\log n)$ with polynomial total ancillas.
Inputs can be distributed to polynomially many uses by binary CNOT trees, then combined
by product and parity trees. This acts correctly on superpositions by computing basis
functions into blank targets and reversing scratch computations after copying results.
A Toffoli uses a constant number of binary gates. For $V^2=X$, first apply controlled
$V$ from the second control. XOR the first control into the second, apply controlled $V^*$
from the second, undo the XOR and apply controlled $V$ from the first.
The target undergoes $X$ exactly when both controls equal one.

The labels determine the controlled Clifford operations that undo the pads and the two
shears. A shear updates a target by XOR of a product leaving both controls unchanged.
The coset description and the binary inner construction realize each CSS encoding by an
invertible binary linear transformation on the data and ancillas initialized in $|+\rangle$
or $|0\rangle$. Such a change and its inverse have logarithmic depth.
Compute the new word into a second register, erase the first by adding the inverse applied
to the second, and interchange the registers.

Inverting each encoding and testing its initialized ancillas therefore implements its
partial inverse on success. Keep a disjoint syndrome record, so all checks can be combined
at the end. The number of nested CSS layers is bounded.
The decoder inverts the link preparation and checks the link ancillas and logical zero
padding. It has already tested prescribed zero slots in the checked records.
A binary tree computes the final acceptance bit. A bounded broadcast and controlled swaps
into a blank output implement the failure sector. This is a channel implementation on
all inputs. The check of the classical computation uses only polynomially many extra circuit
bits and the $H_c$ bits already charged to storage.

Thus the depth of the entire detecting decoder is $O(\log n)$, including rejection.
In particular, reading its first output bit distinguishes two honest computational basis
messages that differ in that bit.

\subsection{Diameter depth with bounded traffic}\label{sec:diameter}

We use bounded gates, constant live tracks per site and $O_D(n^{1/D})$ depth.
Constants can depend on fixed word counts and fixed fractions of $n$.
Computations of labels on dephased classical headers may retain local garbage.
Data transformations on coherent words will uncompute it.
No global classical instruction is used.

\paragraph{Routing and prefix computation.} A prescribed permutation in a cube of side
$l$ takes $O_D(l)$ nearest-neighbor steps. On a line sort by prescribed destination using
alternating even and odd adjacent comparisons. For completeness, thresholding reduces
correctness to binary words since min and max commute with thresholds.
Label zeros and ones separately in their original order.
Each inverted pair consisting of one $i$ before zero $j$ must cross after the nearer inversions
involving the same zero with larger one index, or the same one with smaller zero index.
Once those have crossed the pair is adjacent and crosses within two steps, since equal
bits keep their order. Induct on $(\#\text{ones}-i)+j$ to get at most $2l$ steps.
All resulting swaps are predetermined.

In higher dimensions, view the requests as a regular bipartite multigraph between source
and target slices. Decompose into perfect matchings by the neighbor count $d|S|\le d|\mathcal N(S)|$
at current degree $d$ and augmenting paths (if no augmenting path exists from an unmatched
left vertex, its alternating reachable set violates this count).
Use the matching index as transverse coordinate. Permute within source slices, route along
the remaining coordinate, then permute inside target slices.
This proves the bound inductively, also for constantly many tracks by a constant number
of batches. Constant fan-out local functions of routed bits cost the same.

Parallel prefix for constant-sized associative products takes this time too.
Group the ordered data recursively in equal subcubes, compute products up and accumulated
preceding products down. Each level uses $O_D(l')$ steps at current side $l'$, with geometrically
decreasing sizes. Store a constant-sized record per tree node using $O(l^D)$ positions,
for instance assigning each internal summary to a different leaf below it by the subtree
counts. Pad to a convenient constant-radix power by simulating boundedly many virtual
sites per physical site, folding contiguous intervals onto each coordinate.
Adjacency and fixed multiplicity give constant simulation overhead.

\paragraph{Large binary polynomial products.} Take a fixed even radix $a_*>20$, $K_*=a_*^D$,
$R_*=2K_*$. Give a cube of side $l=a_*^j$ a product of two binary polynomials of length
at most $l^D$. Use direct computation for bounded $l$.
In variable $x$ split them into $R_*$ chunks of length $\lceil l^D/R_*\rceil$ and regard
each as a polynomial in a new variable $y$ with these chunk coefficients, to be recombined
at $y=x^{\lceil l^D/R_*\rceil}$. Evaluate at the $2R_*-1$ distinct values $1,x,\ldots,x^{2R_*-2}$
in $\mathbb F_2(x)$. Evaluation consists of a constant number of shifts and XORs.
Each evaluated length is at most $\lceil l^D/R_*\rceil+O(R_*^2)\le (l/a_*)^D$ above the
base threshold.

Multiply corresponding evaluations recursively. Interpolation by the fixed Vandermonde
adjugate uses shifts and XORs and exact division by its fixed nonzero determinant polynomial
in $x$. After removing a monomial factor, division by a fixed polynomial with constant
coefficient 1 is a binary recurrence of constant order.
Its next state is an affine function of the preceding state with the current numerator
bit known. Prefix products of its fixed-size affine matrices give all output bits.
Thus interpolation, recombination and distribution use $O(l)$ steps.

Run at most $K_*/2$ children simultaneously in disjoint subcubes, in at most eight batches.
Parent records of size $O(l^D)$ fit in the other half of the cube with a fixed number
of tracks. During a routing phase only that node is active in its cube, so routing tracks
can be reused at every level. Between batches keep both pending and returned arrays in
the parent half. This gives
\[
                 T(l)\le 8T(l/a_*)+O(l)=O(l)
\]
for classical computation. For coherent multiplication use a clean XOR target at each
call. Retain the evaluated arguments and child results, add the interpolated result into
the target and reverse all the work. A child is already a clean XOR operation and can
be used again to erase its result. Thus at most sixteen batches suffice including reversals,
giving $T_{\rm clean}(l)\le16T_{\rm clean}(l/a_*)+O(l)=O(l)$.
The fixed-size local maps of the prefix tree compute into blank records and are reversed
after use. Their total record count is linear in the volume.
During routing one can swap along predetermined paths in temporary tracks, then return
them to blank. The constants include all fixed evaluation and interpolation arrays.

For reduction modulo a public monic polynomial of degree $b$ after multiplying two $b$-bit
words, reverse the dividend at length $2b$ and multiply by the precomputed reciprocal
of the reversed divisor modulo $x^b$. The top $b$ quotient coefficients in reverse order
result because the reversed remainder starts at degree at least $b$.
Reverse them back and subtract divisor times quotient.
This uses a constant number of polynomial products.
Consequently all the large-field arithmetic required in Section~\ref{sec:header} has the
asserted mesh bound.

\paragraph{Decoding.} Compute the key of Section~\ref{sec:schedulemesh} on the two received
headers. This uses a constant number of large-field products, coordinate selections, parities
and bit broadcasts by Section~\ref{sec:coordinates}.
Compute the row scalings and pads of Section~\ref{sec:rows}, with $w/\mu$ bounded independently
of $n$. Split each $\mu$-bit symbol into halves in the polynomial bases of the $\mu/2$-bit
field to reverse the two shears by the clean product operation.

Invert the CSS code of Section~\ref{sec:rows} by a fixed invertible matrix over the $\mu$-bit
field on the $d$ positions of each column. Such a matrix exists by extending the field
bases for $S$ and $S^\perp$ in Section~\ref{sec:css}.
Its dimension and column count are fixed. Compute its products and erase the old word
by the inverse, exactly as in Section~\ref{sec:logdecoder}.
Test the initialized ancillas in the appropriate bases, reduce the failure bits and select
the output by bounded broadcast. This implements the entire detecting decoder coherently
up to the intended measurements and discards. Routing between any of the prescribed storage
and work layouts is covered by the permutation bound.

The total number of ancillas is polynomial, with a constant number of live tracks for
the coherent arithmetic. Fixed additional tracks can be time multiplexed at bounded edge
bandwidth with constant-factor slowdown.

Only selected bits, parities and fixed permutations are needed between products in the
header. In particular, the coordinate choice in~\eqref{eq:pivot} avoids a data-dependent
change of basis by general binary elimination. The decoder ignores the physically unused
positions in each box and tests all initialized ancillas of the column codes.
This establishes the full depth bound in the geometry of Theorem~\ref{thm:b}.

\section{Converse bounds and the role of decoder depth}\label{sec:limits}

At logarithmic depth with arbitrary wiring, or diameter depth on a mesh, a single bit
can reach the entire word. Computing that bit is a separate requirement.
We first give a converse when one logical bit can be read within the depth bound.
A second bound applies to all encoders and depends on the spectrum of an honest word.

\subsection{Reading one bit}\label{sec:readout}

Say a code has a binary readout at depth $r$ if an allowed network can distinguish the
honest encodings of two fixed orthogonal logical states with certainty in a single designated
output bit. It may destroy the input. This includes codes with a depth-$r$ honest decoder,
but the property needs only one bit. It also allows the states to be selected separately
at each length. Write $b_{\rm cast}$ for the least depth of a broadcast \emph{from the designated readout location}
to all output sites. One may instead use the maximum of these depths over the possible
origins.

\begin{proposition}[Readout bound]\label{prop:read} For the class with such a readout the capacity at depth
\begin{equation}\label{eq:read}
                         r+b_{\rm cast}+O(1)
\end{equation}
is \emph{zero}, even allowing codes to change with length.
In fact every such code with positive payload has $\epsilon\ge1$ there.
\end{proposition}
\begin{proof}
Prepare two independent honest encodings of the two fixed states in the input-independent
prior, distributed at their output sites. Read the bit, broadcast it by bounded gates,
and return the opposite stored word by controlled local swaps.
This requires only $O(n)$ extra qubits and local selectors.
To avoid any mid-circuit measurement one can copy a computational-basis result by a tree
of CNOTs, retain the control records and discard them at the end.
The same operation on the two chosen inputs gives two opposite decoded states by exactness.
Testing their respective target projectors, the sum of the real probabilities is 2.
For one simulator the sum is at most $1-p$, since the identity contributes zero to each.
Each discrepancy is at most $\epsilon/2$, proving the claim.
If each readout error is at most $e$ the conclusion becomes $\epsilon\ge 1-2e$.

\end{proof}

For arbitrary wiring $b_{\rm cast}\le\lceil\log n\rceil+O(1)$ by doubling.
On the mesh $b_{\rm cast}=O_D(n^{1/D})$ by expanding along one coordinate at a time.
For either setting the order is necessary to reach all sites from a single bit, by the
fan-out or distance bound. Hence for codes with $r\le a\log n$, respectively $r\le a n^{1/D}$,
\eqref{eq:read} gives collapse at a fixed larger coefficient.
For the union over readout constants take the corresponding union of bounded-depth families.
Section~\ref{sec:decoders} places the high-rate constructions within these classes.

\begin{corollary}\label{cor:orders}
Among families with $O(\log n)$ detecting decoders under arbitrary wiring, capacity is
one at the coefficient of Theorem~\ref{thm:a} and zero against the union of all $O(\log n)$
depth bounds. Among families with $O(n^{1/D})$ mesh detecting decoders, capacity is one
at every subdiameter depth and zero against the union of all $O(n^{1/D})$ mesh depth bounds.
\end{corollary}
\begin{proof}
For the lower bounds use Theorems~\ref{thm:a} and~\ref{thm:b} with the implementations
of Section~\ref{sec:decoders}. For any candidate family in either class, a basis bit at
its decoder output supplies the readout of Proposition~\ref{prop:read} whenever $k\ge1$.
Its broadcast fits the corresponding order. The coefficient may depend on the family.
This prevents vanishing error at any positive lower rate against the indicated union.
\end{proof}

\subsection{A bound independent of readout complexity}\label{sec:swap}

Take any exactly correct code with $k\ge1$. Let $p_{\max}$ be the largest eigenvalue of
the encoding of a pure message, the largest $p_j$ of Section~\ref{sec:rank}.
Use the pure word $V_j|0\rangle$ for a maximizing $j$ as one more distributed state in
the prior, where $0,1$ denote two orthogonal logical basis states.
The product of local two-qubit swaps of the received word with this prior word is their
global swap. Read its sign by local Bell-basis changes (only the singlet has negative
sign) followed by parity. The expected sign on states $\rho,\tau$ is $\operatorname{Tr}(\rho\tau)$
by expansion in matrix units. Hence the positive-sign probabilities on the two messages
are $(1+p_{\max})/2$ and $1/2$. Use the same broadcast and two-word selection as in Section~\ref{sec:readout},
sending logical one on a positive sign and zero otherwise.
The two opposite-output test probabilities sum to $1+p_{\max}/2$.
Consequently
\begin{equation}\label{eq:swap}
             \epsilon\ge p_{\max}/2\ge 1/(2r_*).
\end{equation}
The local signs, parity and broadcast require only bounded gates at depths $O(\log n)$
or $O_D(n^{1/D})$, linear ancillary space, and constant traffic per edge per layer.
Mesh parity can be reduced along one coordinate at a time.

Thus at the matching depth orders there is zero capacity for the entire class with $p_{\max}$
bounded below, including isometric encoders, irrespective of the complexity of the encoder
and decoder. More generally, \eqref{eq:rank} before dropping $r_*$ gives
\[
 \epsilon\ge 2r_*2^{-s_*}[1-2^{-2k}-2^{3s_*-n}]_+ .
\]
Take the geometric mean with~\eqref{eq:swap} to obtain $\epsilon\ge2^{-s_*/2}\sqrt{[1-2^{-2k}-2^{3s_*-n}]_+}$.
This is a quantitative constraint when randomness grows.
It need not be bounded away from zero. The single-bit readout argument, which also covers
the high-randomness constructions here, uses a different hypothesis.

\subsection{What cone information alone can show}\label{sec:reach}

For gates with two ports in each direction, a forward or backward cone has at most $2^d$
external ports. For $n=2^j$ a butterfly using a pair along each successive binary coordinate
has a causal path between every input and every output in $j$ layers.
On a general length one can pad, and the order is unchanged.
On the mesh simultaneous nearest-neighbor propagation has full possible reach at diameter
order. Thus an argument using only absence of input-output paths becomes vacuous at these
scales. In the abstract relaxation imposing only that missing paths forbid dependence,
full reach permits every channel, so the relaxation has zero capacity by~\eqref{eq:read}
with unrestricted readout. That relaxation is used only to state the limitation of the
method. The structural converses use~\eqref{eq:read}, \eqref{eq:swap} and the explicit
circuits above. We have not replaced any gate by an operation on a growing bundle of qubits.

For unrestricted decoding in the full commuting model,
Theorem~\ref{thm:subcone} covers every fixed $c<1$ at depth
$c\log_b n$. Full reach alone gives no general converse at $c=1$.
Security against all of $\mathrm{QNC}^1$ would require a single
family handling every fixed coefficient.

\section{Channel decoders and placement conventions}\label{sec:interface}

We now allow any completely positive trace-preserving (CPTP) decoder with the output
interface below. There is no requirement that the decoder detect tampering.
The positive results use exact recovery, and the upper bounds on rate impose no
complexity condition on the encoder. We denote the decoder by $D_0$ to free $D$ for
the dimension, and use $T$ for the physical channel or, in a depth comparison, its
depth budget. Write $R_\sigma(X)=\Tr(X)\sigma$. For any decoded channel $\Phi$ let
\begin{equation}\label{eq:criterion}
 \nu(\Phi)=\min_{0\le p\le1,\,\sigma\ {\rm state}}
 \|\Phi-p\iota-(1-p)R_\sigma\|_\diamond .
\end{equation}
The minimum exists by compactness on the finite output. We require $D_0E=\iota$ and
$\nu(D_0TE)\le\epsilon$ for each allowed $T$. This is \eqref{eq:security}, including
the arbitrary reference and a single simulator for the entire channel. The observer
receives no adversary records. Capacity uses $\epsilon=o(1)$ uniformly over physical
channels. Computational distinguishing advantage is defined separately below.

\paragraph{Output interface.}
The decoder has $k$ raw logical output wires. On success they give the logical state.
A failure flag may signal an orthogonal failure summand, with arbitrary garbage on the
raw wires in that branch. The failure summand may be unused. Only interpreting the
computed flag and discarding garbage are free. All computation of the flag is charged.
For a coherent output in the two summands one can pinch by
$Z\mapsto P_{\rm ok}ZP_{\rm ok}+(I-P_{\rm ok})Z(I-P_{\rm ok})$ in the comparison.
This fixes honest outputs, maps ideal channels to ideal channels and contracts the norm.
Reading a raw bit on a valid basis message needs no additional flag calculation.
When projecting a dilation in the redundancy bound we compress to success
\emph{and} project onto the indicated environment span, as in
Proposition~\ref{prop:rank}. Environment projection alone need not remove failure.
There is no free classical decoding of a distributed transcript.

\paragraph{Gate and depth conventions.}
Use Section~\ref{sec:gates} with $b=g\ge2$, fixed. Each gate has at most $b$ qubit
inputs and $b$ qubit outputs. Gates in a layer have disjoint ports. Their channels
can use mutually commuting local algebras, with arbitrary input-independent prior
state. Local records may be kept. All active links, including classical controls,
routing information and memory passed between gates, are counted. A repeated access to
a common laboratory requires its causal wires. Postselection and free fan-out are
excluded. Depth is worst case. The converses use only particular allowed channels.
A depth bound on the decoder means a circuit for its full action on every carrier
state. The model allows arbitrary operations on the stated ports unless we specify
a gate library.

\paragraph{Parallel tracks.}
Use the open box $\{0,\ldots,L-1\}^D$ with graph distance $\ell_1$ and one physical
qubit per site. There are polynomially many work wires. A gate occupies one site or
the two endpoints of one nearest-neighbor edge. Its input and output ports can be
placed at either endpoint. An idle wire can move one edge per layer, for instance by
a swap with a fresh wire. Multiple tracks at the same site or across the same edge
are permitted within the polynomial work bound, including collocated logical output
ports. No separate edge congestion bound is imposed in this model. An additional
\emph{unplaced} implementation, when required, realizes the same decoder with
arbitrary wiring, the same port bound and polynomially many work wires.
We write $C_D(a,t)$ for the supremum of limiting lower rates under budgets
$d/L\to a$ and $T/L\to t$. Bounds for the subclass with unplaced depth $o(L)$
are stated explicitly. The rates below hold with the indicated limiting budgets,
including sublinear changes at the endpoints.

\paragraph{Effective parameters.}
Use integer budgets and round depth bounds down. A dyadic integer is a power of two.
The design powers $c,\delta$ are rational whenever a uniform construction uses their
exact exponents. For $u/v\ge0$ in lowest terms, comparisons of $j^v$ with $n^u$
implement all floors, ceilings and adjacent powers of two for $n^{u/v}$.
Clear denominators for rational prefactors. Thus $\lfloor c\log_b n\rfloor$ is obtained
by testing $b^{jv}\le n^u$ for $c=u/v$. Fixed positive slack constants may be decreased
to dyadics. This does not change a power of $n$. A real strict depth bound may be
covered by a larger rational coefficient in the same open range, with the exponent
evaluated at that coefficient. At finitely many initial lengths where a construction
does not fit, use the zero-message code. All descriptions are public and may be
known to the tampering circuit.

\subsection{Exact single and double cone counts}\label{sec:tree}

With $b$ input and output ports per gate and $d$ layers, one output has at most $b^d$ input
ancestors, and one input reaches at most $b^d$ outputs. The number of gates in the past of $n$
designated outputs is at most $n(b^d-1)/(b-1)$, by counting at each depth. Ignore idle vertices.
The single-cone bounds are attained by a tree and its reverse. In particular the first depth
allowing a single bit to depend on all $n$ inputs is $\lceil\log_b n\rceil$, with literal parity
implemented by a reduction tree. For $n=b^d$ the $d$ layers that mix all values of one base-$b$
digit at a time give all-to-all reachability. This last assertion is graph-theoretic. It does not
clone unknown qubits.

Here is a sharper count for the union of the backwards cones of outputs reached by \emph{one}
input. Include the input itself. With enough wires the exact maximum is
\begin{equation}\label{eq:intersection}
 1+\frac{b^{2d}-1}{b+1}.
\end{equation}
At layer $j$, at most $b^{j-1}$ already reached wires enter gates. Each such gate can add at most
$b-1$ previously unreached predecessor wires, each with at most $b^{j-1}$ ancestors. Charging an
ancestor at its first contact gives $1+(b-1)\sum_{j=1}^d b^{2j-2}$. To attain it, keep every
forward branch and at layer $j$ supply each reached wire with $b-1$ fresh disjoint backward trees
of height $j-1$ on new inputs. Retain the $b^d$ final descendants. Additional wires may be
discarded. All counted inputs share at least one designated descendant with the original input.
This proves equality without a gate-independence assumption. For a finite input budget also take
the trivial cap by the number of inputs. Taking a union over $w$ marked inputs costs at most $w$
times \eqref{eq:intersection}.

Thus the generic guarantee that one such double cone has size $o(n)$ stops at coefficient $1/2$ in
$\log_b n$. For a single cone it stops at 1. The two statements have different meanings. Neither
count is a converse for arbitrary codes. For example, coloring intersecting backwards cones gives
disjointness within colors only. Two staggered layers on a connected path, each gate having both
incoming wires as ancestors of both outputs, already connect all adjacent pairs. Such a diagram
need not admit any nontrivial partition of the wires into isolated input-output laboratories. The
ordering in Section~\ref{sec:single-block} is used separately for each input block.

\section{What a decoded bit can control}\label{sec:control}

\subsection{A conditional replacement inequality}\label{sec:conditional}

Let one binary test distinguish the encodings of two orthogonal states $u,v$, with difference
$q\ge0$ in its probabilities of outcome 1. Suppose it is possible to use that bit to supply one of
two carrier states $\rho_0,\rho_1$ to the decoder, in either assignment. For every output effect
$H$,
\begin{equation}\label{eq:assignment}
 q\,|\operatorname{Tr}H D_0(\rho_0-\rho_1)|\ \le\ \epsilon.
\end{equation}
Indeed order $u,v$ by the expectation of $H$ on their ideal messages. Choose the assignment that
makes the actual difference have the opposite sign. Any ideal difference is $p$ times the original
ordered difference. Each probability changes by at most $\epsilon/2$ by \eqref{eq:criterion},
proving \eqref{eq:assignment}. The proof also works when the two physical preparations use a
common prior and only the operation on a specified set of wires changes. This is an inequality for
arbitrary priors, including invalid inputs to the decoder.

In particular for $q=1$, two preparations differing by a prescribed product of Pauli gates on
accessible sites have decoded trace distance at most $2\epsilon$ in full norm. For a cover by $m$
accessible sets, apply \eqref{eq:assignment} successively on disjoint refinements of those sets.
Each intermediate state can be chosen as a new prior. The distinguishing test and even the two
messages can differ between steps. For every state $\rho$, erasing the union $U$ to the maximally
mixed state by random Paulis therefore changes $D_0(\rho)$ by at most $2m\epsilon$ in full trace
norm. We will only use this last assertion on ordinary states, including each basis codeword
separately.

\subsection{Arbitrary wiring}\label{sec:channel}

\begin{result}[One additional layer]\label{thm:channel}
For arbitrary wiring, suppose an exactly correct code with $k>0$ has a CPTP decoder of depth at
most $d$ in the sense of Section~\ref{sec:interface}. Against tampering of depth $d+1$ its full
error satisfies
\begin{equation}\label{eq:one-layer}
 \epsilon\ge (1-2^{-k})/\lceil n/k\rceil .
\end{equation}
\end{result}
\begin{proof}
Run the honest decoder. On the encodings of the two complementary computational strings $0^k,1^k$,
every raw logical wire carries the common bit. Use $k$ controlled single-qubit Paulis in one layer
on a fresh prior, in either polarity, for any set of at most $k$ positions. Thus
\eqref{eq:assignment} applies with $q=1$ and $m=\lceil n/k\rceil$. Choose a basis message whose
probability under $D_0(I/2^n)$ is at most $2^{-k}$. Erasing its entire encoding changes this
probability by at least $1-2^{-k}$ and at most $m\epsilon$.

There is no copy of the encoder in the depth count. With arbitrary $b$-port gates, the same proof
works with $m=\lceil n/(k(b-1)b^j)\rceil$ at depth $d+j+1$, by copying each computational bit to
$b^j$ wires first. A single multi-target controlled product acts on at most $b-1$ targets. For a
restricted gate library, include the cost of compiling these controlled gates. The bound applies
to arbitrary channel decoders with the specified interface. In particular the class of all $O(\log
n)$ tampering depths has zero capacity for all $O(\log n)$-depth decoders.
\end{proof}

\subsection{A coherent converse}\label{sec:coherent}

Let a unitary circuit $U$ with initialized work wires implement the decoder before its final
discard, and include a purification of all initial work. If $V$ dilates the encoding, exactness
implies
\begin{equation}\label{eq:product-env}
 (U\otimes I)(V\otimes|0\rangle)|\psi\rangle
                     =|\psi\rangle|\eta\rangle
\end{equation}
in the accepting coordinates, with the same environment vector for all inputs. Purity gives
factorization on basis vectors and linearity on pairwise sums makes their environment vectors
identical. A phase $Z$ on a raw output qubit followed by the inverse implementation therefore
returns precisely the encoding of the phase-changed message on the physical wires. This conclusion
holds for mixed encoders and does not require an inverse to a channel that has already discarded
information.

For $d\ge1$ and arbitrary local unitaries, fuse the last layer, the phase and the inverse last
layer on the gate containing the selected wire. The resulting depth is at most $2d-1$ in the same
geometry. With a fixed gate library one may use $2d+1$ if $Z$ and inverse gates are available. On
a maximally entangled input of dimension $m=2^k$ the resulting state is orthogonal to the
unchanged Bell vector, and has overlap at most $m^{-2}$ with any replacement. Hence
\begin{equation}\label{eq:inverse}
 \epsilon\ \ge\ 2(1-4^{-k}).
\end{equation}
For a general circuit count the coherent dilation depth in this assertion.
Equations~\eqref{eq:assignment}--\eqref{eq:one-layer} do not require coherent inversion.

\section{Geometric upper bounds}\label{sec:upper}

\begin{result}[Positive-rate thresholds on the box]\label{thm:box}
Fix $D\ge1$ and $a>0$. In the parallel-track model,
\[
 \begin{aligned}
 C_D(a,t)&>0 &&\text{if }0\le t<\min(2a,D),\\
 C_D(a,t)&=0 &&\text{if }t\ge\min\{2a,D-1/2+\max(a,1/2)\}.
\end{aligned}
\]
For $a\le D/2$ the threshold is $2a$, and for $0<a<D/2$ the capacity is
$\Theta_{D,a}(2a-t)$ as $t\uparrow2a$. If the same decoder must also have
unplaced depth $o(L)$ with polynomial work, the threshold is $\min(2a,D)$ for
every $a>0$. In this subclass, for $a\ge D/2$ the capacity is
$\Theta_D((D-t)^D)$ as $t\uparrow D$. Each threshold includes zero rate at equality.
\end{result}
We prove the upper bounds first. The lower bounds in Section~\ref{sec:placement}
use two regions which are too far apart to exchange an input, but close enough
to gather their contents at one decoding site.

Write $B_r(x)$ for a closed graph ball intersected with the box. Let $S$ be the set of distinct
raw logical output locations. For a set $A$, write $A_r=\bigcup_{x\in A} B_r(x)$. Let $d$ be an
upper bound on the actual decoder depth and $T$ the adversarial depth.

\subsection{Removing interiors}\label{sec:cores}

For an output at $x$, copying its computational value to $n$ work wires takes $\lceil\log_b
n\rceil$ layers at $x$. Route one copy to each selected site of $B_r(x)$ in at most $r$ layers
using separate tracks, and use a final controlled Pauli layer. Thus for
\begin{equation}\label{eq:radius}
 r+d+\lceil\log_b n\rceil+1\le T
\end{equation}
every such ball is accessible in \eqref{eq:assignment}. Choose \emph{any} $m$ centers from $S$,
and let $U$ be the union of their radius-$r$ balls. Then
\begin{equation}\label{eq:volume}
 1-m\epsilon\ \le\ 2^{\,|S_d\setminus U|-k}.
\end{equation}
To see this, erase $U$ on a basis encoding. Its correct output probability is at least
$1-m\epsilon$. Measuring the raw bits while ignoring the flag succeeds at least as often. All the
raw bits jointly have their backwards cone in $S_d$. The other input wires there after erasure are
independent and fixed. A system of $w$ qubits with fixed additional ancillas cannot identify $2^k$
equiprobable strings with success exceeding $2^{w-k}$. Indeed for the induced POVM $M_x$, the sum
of $\operatorname{Tr} M_x\rho_x$ is at most $\sum_x\operatorname{Tr} M_x=2^w$. This proves
\eqref{eq:volume} without a dimension loss from a trace-norm to diamond-norm conversion.

For $d/L\to a>0,\ T/L\to t>a$, partition the box into cells of graph diameter at most $\eta L$,
with $O_D(\eta^{-D})$ cells for each fixed $\eta>0$. Take one occupied center per cell. Then
$U\supset S_{r-\lceil\eta L\rceil}$. We get
\begin{equation}\label{eq:shell}
 R\le 1-\min\left\{1,
                        \left(\frac{t-a}{a}\right)^D\right\}.
\end{equation}
Here and below the same upper bound holds on the limit superior of the rates. To justify the
volume step, replace lattice points by unit cubes and use continuous $\ell_1$ balls about their
centers. Partition the box by nearest center in $S$, breaking ties by index. Each part is
star-shaped at its center by the triangle inequality, including strict priority for earlier ties.
Contraction toward that center by $u/v$ maps the part within distance $v$ into the part within
$u$, with volume ratio $(u/v)^D$. The union of the lattice cells of $S_d$ lies inside the
continuous $d+D/2$ neighbourhood, and contains the continuous $d-D/2$ neighbourhood. Thus for
$D/2<q\le d$,
\[
 |S_q|\ge \left(\frac{q-D/2}{d+D/2}\right)^D |S_d|.
\]
Use $q=\min(d,r-\lceil\eta L\rceil)$, first let $L$ increase at fixed $\eta$, then let $\eta$ tend
to zero. This order permits arbitrarily slow vanishing of $\epsilon$. It proves zero rate even at
$T=2d-o(L)$, where literal uncomputation might not fit. The proof also works for a depth budget
$d$ larger than the actual depth.

\subsection{Other consequences of the cones}\label{sec:midpoint}

If the success flag at $f$ and one output at $x$ are local wires, erase everything outside
$B_d(f)\cup B_d(x)$ in one layer. On basis messages the flag and the selected bit are still
correct. The difference of the probabilities of accepting with bit zero on two opposite inputs
forces $p\ge 1-\epsilon$ in \eqref{eq:criterion}. All basis messages then have correct-output
probability at least $1-3\epsilon/2$. The dimension argument in \eqref{eq:volume} gives
\begin{equation}\label{eq:flag}
 1-3\epsilon/2 \le 2^{|B_d(f)\cup B_d(x)|-k}.
\end{equation}
In particular for $d=o(L)$ positive rate is impossible already at tampering depth one. If the raw
output is a fixed realization of the entire decoded state, including a fixed failure encoding, one
ball suffices by testing a raw bit. These assertions require the stated output convention. A
global free AND of local flags would change \eqref{eq:flag}.

There is a further bound when the same decoder admits a polynomial-work arbitrary-wiring
implementation of depth $h$. Gather every input to a center $z$ using independent work tracks,
spend $h$ layers there and send the common bit back to any selected sites. Put
$e(z)=\max_y\operatorname{dist}(z,y)$. An accessible set now consists of any sites within distance
\begin{equation}\label{eq:central-radius}
 T-e(z)-h-\lceil\log_b n\rceil-1
\end{equation}
of $z$. Unlike \eqref{eq:radius}, this needs no original logical port at $z$. If $T\ge
2e(z)+h+\lceil\log_b n\rceil+1$, all sites can be erased in \eqref{eq:assignment} with one
comparison. Use a midpoint of the box, so $e(z)=D\lfloor L/2\rfloor$. If $h/L\to u$, the fraction
left outside \eqref{eq:central-radius} tends to
\begin{equation}\label{eq:corners}
 F_D(t-u)=\operatorname{vol}\{x\in[-1/2,1/2]^D:
                                     \|x\|_1>t-u-D/2\}.
\end{equation}
At negative radii use the full box. Just as in \eqref{eq:volume}, $R\le F_D(t-u)$. For $0\le
D-(t-u)\le 1/2$ the complement of the ball consists, up to boundaries, of $2^D$ corner simplices,
giving $F_D(t-u)=2^D(D-t+u)^D/D!$. This proves the zero-rate assertion at $t=D$ for unplaced depth
$o(L)$, including $o(L)$ deficits in the adversarial budget. For an arbitrary honest decoder,
$h\le d$ by ignoring locations, so the unconditional zero-rate threshold is at most
$\min(2a,D+a)$. The projection onto a central line in Section~\ref{sec:retime} improves the latter
endpoint to $D-1/2+a$ for $a\ge 1/2$. A spatial radius alone says nothing about the time needed to
perform an arbitrary computation at the center.

\subsection{Retiming on a central line}\label{sec:retime}

For a graph with graph-distance-one gates the first radius permitting a common meeting point is
its radius, whereas the first path between furthest vertices costs its diameter. For the
$D$-dimensional open box these numbers are $D\lfloor L/2\rfloor$ and $D(L-1)$, respectively, by
summing coordinate eccentricities. For a box with diagonal moves of unit cost the figures would be
different. The constants in Theorem~\ref{thm:box} use the first convention, unlimited polynomial
parallel tracks, and collocated output wires.

At fixed $a\le D/2$ with $a>0$, \eqref{eq:shell} and \eqref{eq:region} close the positive-rate
threshold, including sequences differing by $o(L)$ from $2aL$. For arbitrary $a>D/2$, the
remaining interval for a threshold is $[D,\min(2a,D-1/2+a)]$, reduced to $D$ with a sublinear
unplaced implementation. The area upper bound~\eqref{eq:shell} also gives the necessary condition
$t\le a(1+\xi^{1/D})$ at rate $1-\xi$ when $t>a>0$. This does not match the sufficient $1/M$ in
Section~\ref{sec:layout}. Fixed-rate, positive-rate and unrestricted-decoder questions have
separate quantifiers.

One can improve the upper endpoint by running part of the routing at the same time as the decoder.
In dimension one this gives a zero-rate upper threshold $a+1/2$ for $a\ge1/2$. Number sites
$0,\ldots,L-1$, choose a midpoint $m$ and at layer $j$ clamp each position to
\[
 [\min(j,m),\,\max(L-1-j,m)] .
\]
For an original gate on two neighbouring sites, the union of its clamped input positions at layer
$j-1$ and output positions at layer $j$ has diameter at most one. This follows because either both
endpoints stay fixed, or the moving boundary advances one step and the two old clamped positions
are on it or one step inside it. At the final singleton the same assertion follows from the
preceding interval. The layer can therefore be executed in place on separate tracks with the same
number of gate ports, using the convention permitting a gate's outputs to occupy either endpoint.
Idle wires move by one step when needed. By depth $\max(d,\lceil(L-1)/2\rceil)$ the decoder is at
the midpoint. Broadcast from it as in \eqref{eq:radius}. At the stated upper threshold the
complement has $o(L)$ sites, giving zero rate. This retiming does not assert the analogous
simultaneous coordinate clamps for the nearest-neighbour $\ell_1$ metric in larger dimensions.

In every dimension one can first gather onto the central line parallel to the first axis. Project
each site onto this line, keeping its first coordinate, at cost $(D-1)\lfloor L/2\rfloor$. Each
original gate projects to a gate at one point or on two adjacent points. Each work wire gets its
own track. Execute the projected decoder while clamping along this line exactly as above, padding
by idles if necessary. Its raw ports are then at the box center. The depth before broadcasting is
at most
\[
 (D-1)\lfloor L/2\rfloor+\max(d,\lfloor L/2\rfloor).
\]
Equation~\eqref{eq:assignment} now allows erasing the portion reached by the broadcast, with
logarithmic fan-out cost. At $t\ge D-1/2+\max(a,1/2)$ only $o(n)$ sites can be missed. More
generally the remaining fraction is bounded by $F_D(t-\max(a-1/2,0))$ in \eqref{eq:corners}. This
proves the improved interval above. The construction requires the parallel work tracks of the
stated metric model.

\section{A matching geometric construction}\label{sec:placement}

\subsection{The coding input and its parallel implementation}\label{sec:parallel}

Apply Lemma~\ref{thm:qq}, proved in
Appendices~\ref{sec:qq}--\ref{sec:qqend}, with per-share length $w$
and rate slack $\xi=\zeta/2$. For every fixed $0<\zeta<1$ the
two isolated commuting laboratories admit an exactly recoverable code
with $k\ge(1-\zeta)w$ and full diamond error $2^{-\Omega_\zeta(w)}$.
All header and padding positions count in $2w$.
The proof uses the two-sided key of Lemma~\ref{lem:twoarms}, the
purity test of Lemma~\ref{lem:purity}, the ordered projections of
Lemma~\ref{lem:constant}, and the four-row test of
Lemma~\ref{lem:fourrows}. The mixed gauge and Clifford are given in
\eqref{eq:gauge}--\eqref{eq:data} and Section~\ref{sec:null}.
We check the parallel complexity of these particular maps.

Use the computational source words of Appendix~\ref{sec:qq} with
the optional outer Bell coupling disabled. The local switch there
is zero, independently of the present rate slack.
The encoder samples the two words and a public index, derives
the adjusted key, combines the message with a mixed gauge and applies the
index-dependent data unitary. It adds the four rows, the Bell transform and
the two local purity encodings. The decoder measures words and index, derives
the adjusted returned key, inverts and checks the local purity encodings, undoes
the Bell transform, and inverts and checks the four rows in order. It inverts
the indexed data circuit and discards the gauge. The failure bits are combined
by a bounded-fan-in tree. This fixes the operations to be scheduled, including on
a malformed input. The following parallelization concerns the same map. All classical
outcomes used for a branch can be kept in orthogonal records until
the final trace, so every inverse is defined even for a key or an
index that could not have arisen in an honest execution.

\begin{lemma}[Depth of the two-share code]\label{lem:parallel}
The encoder and decoder just specified have polynomial-time uniform implementations
with polynomial work, bounded fan-in and fan-out, and unplaced depth $\log^{O(1)}w$.
\end{lemma}
\begin{proof}

\textit{Static tables and arithmetic.} Field bases, multiplication tensors, linear maps of the
ordered-position list, graph paths and the finite lists of fixed linear pencils can all be
computed by the ordinary polynomial-time circuit generator. They do not depend on the word being
decoded. Multiplication in a binary field is bilinear, Frobenius powers are linear, and inversion
off zero is the product of at most the binary degree many precomputed Frobenius powers. Use
balanced trees. This covers the polynomial evaluations, traces and grids of
Appendix~\ref{app:header} and the header advice. The number of successive grid stages, alternating
transfers in the formula for the key, rows of checks and batches of the public-index sampler in
Section~\ref{sec:null} are bounded at fixed slack. The constant-size pencil with advice-dependent
coefficients can be reduced by rank tests and linear systems. The list in Lemma~\ref{lem:constant}
consists of fixed binary linear maps. The generator orders its paths using rational
comparisons. The spectral cuts on a laboratory state occur only in the
proof and play no role in this generator. The sampler has to select a symplectic basis from an input-dependent
array. It never tests the exponentially many good-index conditions in the proof.

\textit{Linear systems.} For clarity, ranks over a finite field can be taken in parallel. For a
matrix $A$ take the degree in $z$ of
\[
 \det(I+z D_1 A D_2 A^{\mathsf T}),\qquad
  D_1=\operatorname{diag}(s^i),\quad D_2=\operatorname{diag}(t^j).
\]
Cauchy--Binet gives squared minors weighted by the two index sums. At maximum rank the
minimum-weight row and column bases are each unique by greedy selection with distinct weights, and
their intersection minor is nonsingular by a rank factorization. Its term cannot cancel. This
includes characteristic two. The degrees are polynomial, so use division-free parallel determinant
as in Berkowitz~\cite{Berk} over coefficient arrays. Here is the needed
recurrence. If $A_0=\left(\begin{smallmatrix}a&r\\u&C\end{smallmatrix}\right)$
has order $m$ and $p_C(y)=\det(yI-C)$, the Schur complement gives
\[
 p_{A_0}(y)=
 \left[p_C(y)\left(y-a-\sum_{j=0}^{m-2}(rC^ju)y^{-j-1}\right)\right]_{\ge0},
\]
where the bracket retains nonnegative powers. Expand the resolvent at
infinity to see that later powers do not contribute. This is a polynomial
identity, so it holds over the coefficient ring even in characteristic
two. For every trailing principal submatrix, form all powers and the
resulting linear map on the coefficient vector of its child in parallel.
Balanced multiplication of these rectangular matrices, starting from
the empty determinant $1$, gives the coefficients including the desired
constant term up to sign. There are only three indeterminates $z,s,t$
in the entries, all degrees in this computation are polynomial and
convolution uses balanced sums. Prefix ranks give independent columns
or rows. Minors and inverses give nullspaces and solutions with free
coordinates fixed to zero, or to successive unit vectors in a kernel
basis. These routines have polynomial size and polylogarithmic depth.

\textit{Alternating forms.} In an independent basis let $F_i$ be its prefix spaces, and
$N_i=F_i\cap F_i^\perp$. Form $P=\sum_i N_i$ in parallel. It is isotropic, since a later radical
is orthogonal to every earlier prefix. On adding a vector to a prefix, either its pairing on the
old radical is nonzero, in which case rank increases by two and the new radical lies in the old
one, or its pairing vanishes there. In the latter case subtract a vector of the old space to make
the new vector orthogonal to the whole old space. The radical then grows by one. Thus $P$ contains
the final radical and has dimension $l-r/2$ for total dimension $l$ and rank $r$. Complete the
radical inside $P$ by $p_1,\dots,p_{r/2}$. Find all partners $q_j$ by $[p_i,q_j]=\delta_{ij}$ in
parallel. The system is onto since the $p_i$ are independent modulo the radical. In characteristic
two, replace $q_j$ by $q_j+\sum_{i<j}[q_i,q_j]p_i$, using the old pairings throughout. The new
partners are mutually orthogonal. This gives the required pairs without a long sequence of pivots.
Complete selected pairs by the same procedure on their orthogonal complement, keeping the
prescribed logical and control slots. Use the identity on the sampler's rank failure. This is a
permissible deterministic basis choice in Section~\ref{sec:null}, where the estimates hold for any
such selection from the sampled span.

\textit{Quantum implementation.} Compute classical parameters reversibly with fan-out trees,
copying computational controls, then uncomputing when necessary. For a basis permutation given by
a parallel function with parallel inverse, compute into fresh wires and erase the input by the
inverse. This implements the local purity checks and the bilinear additions in the four specified
bases. Switching bases and pairing tags cost constant layers per row. The mixed gauge mask has
polynomially many independent field powers and products.

For the variable Clifford, prepare its Bell state from the signed binary stabilizer array
$(P_i^{\mathsf T},U_0 P_i U_0^*)$ on generating $X,Z$ directions. Any consistent signs on a
symplectic basis specify a Clifford up to scalar, and the same choice is used for inversion. Here
is a parallel preparation algorithm for any pure stabilizer state. Row-reduce the translation
coordinates by the linear systems above, tracking every row product by parallel Pauli
multiplication. Use the phase-only generators to solve for a base point $x_0$. Their independent
equations cut out exactly the coset of the translation span, by commutation and the count of
generators. Take Hadamards on the translation coefficients $u_i$, and on that superposition
compute the scalar of the ordered product of the selected generators on $|x_0\rangle$. It is a
power of $i$ with a linear term from each generator and twice a binary bilinear term for each
ordered crossing of a phase and a translation. Apply this phase and uncompute the exponent. Map
$u$ reversibly to $x_0+\sum u_i x_i$ using the independent translations $x_i$ and their left
inverse. Each amplitude is exactly the one prescribed by the commuting generators. Bell
measurements into this state and linearly computed Pauli corrections implement the Clifford. The
measurements may be stored coherently until discard. All classical fan-out, parity, AND and
controlled changes take polylogarithmic depth with polynomial work. This proves the lemma. No
analytic filter, entropy test or optimization over strategies from the security proof has been put
in the decoding circuit.
\end{proof}

\subsection{Why separating the input and output regions suffices}\label{sec:separate}

Take disjoint physical regions $A,B$, store only padding outside them, and ignore all returned
padding. If $\operatorname{dist}(A,B)>T$, the induced channel on the two regions is an allowed
commuting split-state channel. In the backwards circuit retain only vertices reaching the two sets
of output ports. Mark each vertex by which of the two output sets it reaches. The vertices marked
by both are closed under taking predecessors. No live input can reach such a vertex, since it
would then have a path to the opposite region. Run this entire part on padding and prior resources
first. Keep its outgoing finite wires as part of the new prior, assigned to the appropriate
remaining side. The vertices marked only by $A$ and only by $B$ have no wires between the two
classes. Their coefficient algebras commute and their outgoing-wire matrix factors are disjoint.
The new state on these algebras and wires is a positive functional of mass one by the column
identities. This is precisely a commuting strategy, irrespective of whether its state is spatial.
Erasing gates with no path to a tested output is valid by pulling observables backwards through
unital maps. It is unnecessary to demand disjoint backwards cones of the outputs.

\subsection{Locations, rates and sharpness}\label{sec:lower}

Set $Q=[-1/2,1/2]^D$, let $0<t<\min(2a,D)$, and choose $a'<a,\ t'>t$ with $t'<\min(2a',D)$. The
same construction works at $t=0<a$. At scale $L$ use the opposite regions
\[
 A=\{x\in Q:\|x\|_1\le a',\ \sum_i x_i>t'/2\},\qquad B=-A .
\]
Use lattice points centered at the box midpoint with coordinates divided by $L$. The two sets have
equal cardinality and positive limiting density. Dotting the difference with the all-ones vector
proves distance $>t'L$. Their sites can all send their qubits simultaneously to one midpoint in at
most $a'L+O(D)$ layers by independent tracks. Apply the lemma there. Distinct output sites would
require additional distribution time. The stated constants use collocated logical work and output
ports.

Taking the supremum over strict choices and the coding slack gives the explicit lower bound
\begin{equation}\label{eq:region}
 C_D(a,t)\ \ge\
 V_D(a,t):=\operatorname{vol}\{x\in Q:\|x\|_1\le a,\
                                           \sum_i x_i>t/2\}.
\end{equation}
Here $C_D$ denotes capacity under the decoder budget. Boundary hyperplanes have zero volume.
Vanishingly small strict geometric slack is taken after the length limit. Each particular positive
rate strictly below \eqref{eq:region} uses a fixed design and has error $2^{-\Omega(n)}$. The
construction also satisfies the additional unplaced depth condition.

For $0<a<D/2$, the all-positive face at coordinate sum $a$ has a relatively open patch in the
interior of the cube, about $(a/D,\ldots,a/D)$. Fix a sufficiently small open box in the first
$D-1$ coordinates there. The last coordinate can range through an interval of length $a-t/2$ for
$t$ sufficiently close to $2a$. This applies with the empty product in dimension one.
Equation~\eqref{eq:shell} supplies a matching upper order. For $a\ge D/2$ and $D-t\le1$,
\eqref{eq:region} is the volume of one corner simplex,
\[
 V_D(a,t)=\frac{(D-t)^D}{2^D D!}.
\]
Equation~\eqref{eq:corners} gives the other order bound when $h=o(L)$. In particular the line at
$a=1/2$ supports every rate below $(1-t)/2$ for $t<1$, and has zero capacity at $t=1$. A radius of
half the side suffices to meet for decoding. It does not suffice for one input end to signal to
the other.
Together with the upper bounds of Section~\ref{sec:upper}, this proves Theorem~\ref{thm:box}.

\section{Which complexity separation follows?}\label{sec:criterion}

\subsection{An exact test with no unknown simulator}\label{sec:covariance}

Fix a physical circuit and write $\Phi=D_0 T E$, $m=2^k\ge2$, $\tau=I_m/m$, $\mu=\Phi(\tau)$,
$L_\Phi=\Phi-R_\mu$. Use the normalized input Bell state and let $J$ be its output under $\Phi$ on
the message half. Let $P$ be the accepting Bell projector and $\Pi$ the accepting output
projection. Put
\[
 f=\operatorname{Tr}(P J),\qquad b_0=\operatorname{Tr}(\Pi\mu),\qquad
 c=\frac{m^2 f-b_0}{m^2-1}.
\]
Let $\mathcal C$ be a finite Clifford lift consisting of one pair
$\pm U$ per projective Clifford. Define
\[
 \begin{gathered}
 D(U)=\| L_\Phi\operatorname{Ad}_U-
            \operatorname{Ad}_{U\oplus1} L_\Phi\|_\diamond,\\
 \Delta_{\rm all}=\sup_{U\in\mathrm U(m)}D(U),\qquad
 \Delta_{\rm Cl}=\max_{U\in\mathcal C}D(U).
 \end{gathered}
\]
The finite maximum can be strictly smaller than the unrestricted supremum.
With $\nu=\nu(\Phi)$ as in \eqref{eq:criterion}, we have
\begin{equation}\label{eq:centered}
 \Delta_{\rm Cl}\le\Delta_{\rm all}\le4\nu,\qquad (-c)_+\le2\nu,
 \qquad \nu\le3\Delta_{\rm Cl}+6(-c)_+ .
\end{equation}
Thus existence of a code is equivalent, at matching asymptotic rate and vanishing error, to
simultaneous bounds on a \emph{centered covariance test} and a scalar Bell statistic for the same
public encoding and readout. There is no optimization over a replacement state in these two tests.

Indeed average over the signed Clifford lift by input conjugation and
inverse output conjugation of $L_\Phi$. Scalar signs remove the
off-diagonal failure blocks. Pauli signs make the message action diagonal on traceless Paulis and
force any scalar output on them to vanish. Cliffords act transitively on nonidentity Pauli labels,
by single-qubit basis changes and controlled additions. The input identity is killed by centering.
The twirl is therefore $c(\iota-R_{\iota(\tau)})$, with its coefficient determined by the Bell
overlap. Its norm difference from $L_\Phi$ is at most $\Delta_{\rm Cl}$
by convexity and unitary invariance. Centering costs at most a factor two
on differences, and subtracting the two compositions costs at most another
factor two for every unitary. Ideal channels have zero defect and scalar $p\ge0$. Evaluating $m^2
f-b_0$ on a difference gives absolute coefficient at most $(m^2+1)/(m^2-1)$ times its diamond
norm. These give the first two estimates. Conversely $c\le1$ since $f\le b_0$. Put $p=\max(c,0)$,
$\theta=\mu-p\iota(\tau)$. The comparison $p\iota+R_\theta$ costs $e\le\Delta_{\rm Cl}+2(-c)_+$, but
$\theta$ could be indefinite. Its trace is $1-p\ge0$, so there are at most $m$ negative
eigenvalues. Split an orthonormal negative eigenbasis into two groups of at most $m-1$ vectors
each. For each group take a unit input perpendicular to all its projected accepting vectors. The
comparison on that input assigns the group minus its negative mass. Since the actual output is
positive and both operators have trace one, this mass is at most $e/2$. The total negative mass is
at most $e$. Keeping only the positive part and scaling it to trace $1-p$ costs at most $2e$,
proving \eqref{eq:centered}.

\paragraph{A strict gap on one qubit.}
Measure along $v=(2,-1,0)/\sqrt5$ and prepare the corresponding
sign eigenstate along $a=(1,2,3)/\sqrt{14}$, with no failure.
For the rotation $R$ induced by $U$, the difference kills the identity
and has Bloch matrix $M=a(R^{\mathsf T}v)^{\mathsf T}-(Ra)v^{\mathsf T}$.
Proper rotations reduce it to $\operatorname{diag}(s,t,0)$ with
$s\ge t\ge0$. The four Pauli conjugation coefficients are
$(s+t,s-t,-s+t,-s-t)/4$ with absolute sum $s$, attained in trace
norm on a state along the first axis. Thus $D(U)=s$.
For $u=a^{\mathsf T}Ra$ and $w=v^{\mathsf T}Rv$ the two largest squared
singular values have sum $2(1-uw)$ and product $(1-u^2)(1-w^2)$,
so $s^2=1-uw+|u-w|$. A half-turn about $a$ gives $s=2$ since
$a\perp v$. Enumerating the 24 orientation-preserving signed
permutations gives $\Delta_{\rm Cl}^2=243/70<4=\Delta_{\rm all}^2$.

\paragraph{Efficient Bell test.}
There is also an efficient version for computational comparisons at growing $k$. Run $\Phi$ once
on half of a Bell pair and test $P$. On success request the unchanged message, otherwise use the
output marginal of the failed test literally. This is a channel of the ideal form, with identity
probability $f$. For a true identity channel it is exact. On $R_\sigma$ the success probability is
at most $m^{-2}$, and
\[
 \operatorname{Tr}_{\rm ref}\!\left[(I-P)(\sigma\otimes\tau)(I-P)\right]
 =\sigma-\frac{\Pi\sigma+\sigma\Pi}{m^2}
                  +\frac{\operatorname{Tr}(\Pi\sigma)}{m^2}\iota(\tau).
\]
Thus it changes an ideal channel by at most $4/m^2$ in diamond norm. The sampling operation is
contractive on channel differences by composition on one fresh input. Consequently the gap to this
explicit simulator lies between $\nu(\Phi)$ and $2\nu(\Phi)+4/m^2$. The same test is complete for
computational security up to negligible loss when $k/\log n\to\infty$. Each use of the replacement
experiment is a single efficient use on a known Bell input with efficient postprocessing. This
also specifies a concrete comparison experiment for a circuit lower bound. Its readout includes
the deep decoder.

\subsection{Necessary and sufficient complexity statements of different strengths}\label{sec:promise}

\begin{itemize}
\item Every binary measurement on the carrier implementable by the adversary, with enough extra
depth to broadcast and select two prior encodings, distinguishes the two encoded orthogonal
messages with probability gap at most $\epsilon$, by \eqref{eq:assignment}. For a decision
measurement in arbitrary-wiring depth $s$, the extra depth is $\lceil\log_b n\rceil+O(1)$ with
arbitrary prior states. The two answer states can be prepared in advance and selected by parallel
controlled swaps. No efficient preparation by the shallow circuit is assumed. For a uniform
attacker with no advice the same conclusion needs shallow preparations or another way to implement
the selection.
\item Hence any explicit polynomial-time family with vanishing error in \eqref{eq:criterion} for
the union of all logarithmic depths separates \emph{efficient quantum-input measurements} from
logarithmic-depth measurements on its encoded-state promise, against the stated advice convention.
With coherent inversion one needs no output advice, even for an inverse-polynomial measurement
gap, by \eqref{eq:witness} below. For a purely computational version with shallow attackers and
efficient tests, \eqref{eq:assignment} uses efficient output tests when the two targets are
standard basis messages.
\item For arbitrary quantum encodings the inputs to the promise are quantum states. A
classical-input decision algorithm for descriptions of state-preparation circuits does not thereby
implement a channel on one unknown specimen. A language-class inclusion alone is not the needed
compiler. For a family with a total classical-input BQP predicate on the stored classical strings
separating the two encoding distributions with nonvanishing gap, and with the above selection
capability, the usual language separation follows. With a promise predicate one obtains the
corresponding promise-class conclusion.
\item Conversely, the measurement lower bound by itself does not supply a code. For example, one
can hide the value of a bit in two distributions while a fixed simple permutation exchanges their
supports. The next subsection gives the construction. By \eqref{eq:centered},
statistical security is equivalent to uniform convergence of both
$\Delta_{\rm Cl}$ and $(-c)_+$ to zero. For computational
security the explicit Bell experiment gives an equivalent negligible-advantage test under the
growth condition above. An advantage of inverse-polynomial order is compatible with vanishing
statistical error but violates a negligible computational tolerance. Both criteria concern
transformations on the carrier. Neither is equivalent here to a bare language separation.
\end{itemize}

\subsection{A coherent measurement witness}\label{sec:measurement}

There is a direct witness for a binary measurement even without advice for output preparations.
Suppose a coherent circuit $W$ of depth $s$ computes a bit with probability difference $q$ on the
encodings of two orthogonal pure messages $u,v$. It may have workspace, kept during the
computation. Let $Z$ be the sign on this bit. Consider the two circuits
\[
 W^*\exp(\pm i\pi Z/4)W
\]
with the ordinary initialized work later discarded. They have depth $2s+1$, or $2s-1$ after fusion
for $s\ge1$ with arbitrary local gates. Define
\[
 |+\rangle=(|u,0\rangle+|v,1\rangle)/\sqrt2,\qquad
        |-\rangle=(|u,0\rangle-|v,1\rangle)/\sqrt2 .
\]
Use $|+\rangle$ as the input with a reference qubit. In the dilated decoded output, let $\psi$ be
the vector from the untouched operation and $\phi$ that from $W^* ZW$. Then
$\psi=|+\rangle|\eta\rangle$ by exact recovery, and
\[
 |\langle -,\eta|\phi\rangle|=q .
\]
Indeed the signed overlap equals half the difference of the two sign expectations, by applying the
adjoint of the decoder isometry on the two untampered branches. It is real. The Hermitian test
$i(|-\rangle\langle+|-|+\rangle\langle-|)$ has norm one and zero expectation on the ideal identity
and every replacement, since the off-diagonal entry in this pair for a replacement is real. The
two physical vectors $(\psi\pm i\phi)/\sqrt2$ have test expectations differing by $2q$. Thus
\begin{equation}\label{eq:witness}
 \epsilon\ge q .
\end{equation}
This needs only the coherent measurement and its inverse. It does not convert an arbitrary channel
with already destroyed workspace into an inverse channel. For computational security take
efficiently preparable and testable $u,v$, for example computational basis messages. The argument
gives a quantum-input circuit lower bound even for nonconstant inverse-polynomial gaps.

The measurement property cannot characterize non-malleability. For any family with the shallow
measurement hiding property, append a uniform bit $r$ and encode $X_1^r\rho X_1^r$ in the original
code. Undo the correction using the returned bit. Any two orthogonal messages remain hidden from
the same tests that may initialize one extra fixed bit, by conditioning on $r$. Yet flipping the
appended bit realizes the logical $X_1$ with certainty. This implication is nonvacuous in the
ordinary polynomial-budget setting by the Haar example and \eqref{eq:witness}, allowing the budget
for the composed measurement. For a classical example below the full light-cone depth, uniform
strings of a specified parity have identical marginals on every proper subset and a single bit
flip changes that parity. The channel test in \eqref{eq:centered} detects transformations that a
single-message hiding criterion misses.

For a classical-input promise or language consequence one must supply the appropriate classical
representation and predicate. Quantum-input measurement hardness by itself does not establish
$\mathsf{BQP}\not\subseteq\mathsf{QNC}^1$ under the usual classical-string language definitions. A
compiler preserving the action of the decoder on quantum inputs would suffice to contradict
\eqref{eq:witness}. Conversely a separating language supplies no transformation guarantee of the
form \eqref{eq:centered}. In a computational model permitting all polynomial-time global circuits,
efficient public encoding and decoding themselves suffice to implement a logical phase by
composition, regardless of LWE. An efficient test then distinguishes the result from every ideal
channel in \eqref{eq:criterion} with constant advantage. The cut in Section~\ref{sec:cutcode} and
depth in Section~\ref{sec:half} are substantive restrictions.

\section{Pure exponential error for a polynomial gate budget}\label{sec:ordinary}

We use a Gaussian comparison to pass from a random frame to a circuit sampler. An exhaustive
search for a random subspace would not give small honest circuits. The extra step here is to
\emph{keep the entire physical output in the large spectral part}. Its order majorant can then be
fixed before sampling the code. Three matrix moments of low-degree polynomials suffice. This
permits a polynomial-size unitary design in place of an exponentially large random encoding
matrix.

\subsection{Statement}\label{sec:budget}

\begin{result}[Polynomial gate budgets]\label{thm:ordinary}
Fix the arity $b$. Let $s_0(n)\ge n$ be a polynomially bounded integer gate budget and let
$h=h(n)$ be a positive integer. Supply both integers to the sampler or generate them in polynomial
time from $1^n$. Suppose
\[
 h/\log n\longrightarrow\infty,\qquad h\le n/10,\qquad
 k=n-5h,\quad N=2^n,\quad m=2^k,\quad G=2^h .
\]
There is a polynomial-time public sampler for polynomial-size encoder and decoder circuits.
For each fixed description the encoder uses $h$ fresh private fair bits per message.
The circuits are exactly correct for \emph{every} draw. With probability $1-o(1)$ over the draw, simultaneously
for all circuits of at most $s_0(n)$ gates of arity at most $b$, arbitrary wiring and arbitrary
input-independent finite-wire quantum advice, the criterion \eqref{eq:criterion} is at most
$\epsilon$, where
\begin{equation}\label{eq:design}
 \epsilon=O(2^{-h/128}).
\end{equation}
The gates here are ordinary finite-dimensional channels. The program state may depend on the
entire sampled circuit description. In addition, allow $q$ of the gates to use arbitrary
commuting-operator resources, possibly jointly correlated with the finite initial program. The
resulting bound is
\begin{equation}\label{eq:exceptional}
 O\left(2^{8bq-h/128}+4^{-k}\right),
\end{equation}
in particular $O(2^{-h/256})$ if $2048bq\le h$. There is no embedding assumption in this
extension. Neither the dimension nor a tracial approximation of the exceptional algebras enters
\eqref{eq:exceptional}. It is a bound on their number.
\end{result}

For ordinary gates one can take arbitrary-wiring depth $\lfloor c\log_b n\rfloor$ for \emph{any
fixed} $c$, by choosing $s_0$ to dominate the cone count in Section~\ref{sec:tree}. For example
$h=\lfloor\min(\xi/5,1/10)n\rfloor$ gives rate at least $1-\xi$ and pure exponential error. The
polynomial of the sampler depends on the budget. This does not put the resulting decoder in
logarithmic depth, nor give one polynomial-size code for the union over all $c$. The sampler
selects the \emph{public code} before the adversary is chosen. Fixing one good description at each
length gives nonuniform codes without setup. The private label in
Section~\ref{sec:moments} is still sampled on each use.

\subsection{Three tests for an isometry}\label{sec:moments}

Let $V=[V_1,\ldots,V_G]$ be the first $mG$ columns of a unitary on $N$ coordinates. Encode with a
uniform mixed label $j$ via $V_j$. Project onto the column space, invert and discard the label,
rejecting off that space. Fix a contraction
\[
 U:X A\longrightarrow Y B,\qquad |X|=|Y|=N ,
\]
where vertical bars on registers denote dimension throughout Section~\ref{sec:ordinary}. Keep the
initial program $A$ variable and let $B$ include every unused output. The estimates are uniform
over all program states. Write $\mathcal U$ for the CP map with dilation $U$ discarding $B$, and
use analogous notation for other letters. Set
\[
 \begin{gathered}
 H=N^{-1}\sum_x U_{xx},\qquad
 F_y=N^{-1/2}\sum_x|x\rangle_{X'}\otimes U_{yx},\\
 R=N^{-1}\sum_y F_y F_y^*,\qquad
 \gamma=2^{-h/8},\qquad W=\gamma^{-1}.
 \end{gathered}
\]
Then $\sum F_y^* F_y\le I$ and $\operatorname{Tr}_{X'}R\le I/N$, by the two contraction
inequalities. Let $P=\mathbf1_{[\gamma,\infty)}(R)$, $Q=I-P$. Define $S$ by replacing $F_y$ by
$PF_y$ and unfolding the copy index. Set $L=U-S$. We have
\begin{equation}\label{eq:majorant}
 QRQ\le\gamma I,\quad N\operatorname{Tr}_{X'}P\le W I,\quad
 \mathcal S\le_{\rm cp} W\,\mathcal G\circ\operatorname{Tr}_X,\qquad
 \mathcal G(a)=\mathcal U(I_X/N\otimes a).
\end{equation}
Indeed first insert a Bell half into $U$, then on $XX'B$ use the row with $x$-block $\sqrt
N(\langle x|_{X'}\otimes I)P$. Its squared norm is at most $W$, and expansion gives $S$. Replacing
the row's effect on discarded systems by $W I$ proves \eqref{eq:majorant}, including with any
extension. In particular $\|S\|\le\sqrt W$, $\|L\|\le1+\sqrt W$.

For a channel matrix $J_m$ normalize only the message Bell pair, leaving the program pair
unnormalized. Let $\Gamma_U$ be the unnormalized channel matrix of $\mathcal G$, and $\Gamma_S$
that of $a\mapsto\mathcal S(I_X/N\otimes a)$. Order tensor factors consistently and set
$B_*=\tau_m\otimes\Gamma_U$. For any matrix $V_j$ let $\mathcal S_j$ denote precomposition with
$V_j$ on the message input. By \eqref{eq:majorant},
\[
 0\le J_m(\mathcal S_j)\le W\|V_j\|^2 B_*.
\]
Use $B_*^{-1/2}$ on its support only. Suppress identity factors and define
\begin{equation}\label{eq:moments}
 \begin{aligned}
 C_j&=V_j^* U V_j-I_m\otimes H,\qquad
 M_1=G^{-1}\sum_j C_j^* C_j,\\
 M_2&=B_*^{-1/2}\left[G^{-1}\sum_j J_m(\mathcal S_j)
                          -\tau_m\otimes\Gamma_S\right]B_*^{-1/2},\\
 M_3&=G^{-1}\sum_{i\ne j}(V_i^* L V_j)^*(V_i^* L V_j).
 \end{aligned}
\end{equation}
These Hermitian matrices are polynomials of respective bidegrees at most $(2,2),(1,1),(2,2)$ in
the unitary entries and their conjugates. In particular no coefficient in the middle polynomial
depends on target columns.

Suppose $\|M_i\|\le v\le1$ for all three tests. On equal labels, the stacked dilation differs from
the constant identity action with program map $H$ by at most $\sqrt v$ in operator norm. This
costs $2\sqrt v$ on the accepted map. On distinct labels, replacing $U$ by $S$ costs at most
$(2+\sqrt v)\sqrt v$, by $M_3$. The averaged full $S$ map differs from discarding the message and
using $\Gamma_S$ by at most $v$ in diamond norm. Indeed the difference is between $\pm v B_*$ in
channel-matrix order. On positive extended inputs use the corresponding CP upper and lower bounds,
and $\mathcal G$ is trace nonincreasing. One may now apply the entire accepting decoder to this
comparison.

We must subtract the equal-label $S$ part that this last comparison includes. Its averaged CP norm
is at most $W/G$. By \eqref{eq:majorant} the probability for each $j$ is bounded by $W$ times the
probability that $\mathcal G$ lands in $V_j V_j^*$ on the same program marginal. Sum the
orthogonal projections. For any fixed program state this proves an accepted comparison by a
positive identity multiple plus a positive replacement, of error at most
\begin{equation}\label{eq:positive}
 2\sqrt v+(2+\sqrt v)\sqrt v+v+W/G.
\end{equation}
For a trace-preserving experiment apply Section~\ref{sec:completion} to
\eqref{eq:positive}. An accepted error $e$ gives full error at most $4e$.
Here two amplitude columns $A_1,A_2$ give distance at most
$(\|A_1\|+\|A_2\|)\|A_1-A_2\|$ by expanding on purified inputs.

\subsection{Haar moments}\label{sec:haar}

Take $p=(n+s_0+10)^6$, $l=p^2$ (round the budget up). The dimensions of the matrices in
\eqref{eq:moments} are $\le2^{O_b(n+s_0)}$. We show that for each fixed contraction and a Haar
unitary,
\begin{equation}\label{eq:haar}
 \Pr\{\max_i\|M_i\|>2^{-h/32}\}\le 2^{-c h l}
\end{equation}
eventually, with an absolute $c>0$. We include the concentration details since the number of
program states cannot be bounded by a polynomial-size net.

Two elementary bounds will be used. Independent centered Hermitian matrices $H_j$ of size $d_*$,
norm at most $K$, satisfy
\begin{equation}\label{eq:trace-moment}
 \Pr\{\|r^{-1}\sum_{j=1}^r H_j\|>x\}
 \le d_* l\left(\frac{Kl}{x\sqrt r}\right)^{2l}.
\end{equation}
In the $2l$-th trace moment, a word with a singleton index has expectation zero, and the others
number at most $\sum_{i=1}^l r^i i^{2l}$. For a rectangular Gaussian sum with variance matrices
both bounded by $v_0 I$, the bound for exceeding $z$ is
\begin{equation}\label{eq:gaussian}
 d_{\rm sum}(2l v_0/z^2)^l ,
\end{equation}
where $d_{\rm sum}$ is the sum of the two dimensions. Hermitize the sum and write it as $Y=\sum
g_i A_i$ with standard real normals and $\sum A_i^2\le v_0 I$. In $\mathbb
E\operatorname{Tr}Y^{2l}$, Gaussian integration by parts gives the sum over $i$ and
$j=0,\dots,2l-2$ of $\mathbb E\operatorname{Tr} A_i Y^j A_i Y^{2l-2-j}$. In an eigenbasis of $Y$,
weighted arithmetic-geometric mean and symmetry of $|(A_i)_{uv}|^2$ bound each by $\mathbb
E\operatorname{Tr} A_i^2 |Y|^{2l-2}$. Recursion and Markov prove \eqref{eq:gaussian}, including
circular complex Gaussians by splitting real and imaginary parts.

First take independent block isometries $V_j$, obtained by polar-normalizing independent circular
Gaussian matrices $Z_j$ of entry variance $1/N$. Write $Z$ for their concatenation. With failure
at most $2^{-\Omega(N2^{-h})}$,
\begin{equation}\label{eq:frame}
 \|Z^*Z-I\|\le2\cdot2^{-h/2},\qquad
 \|V-\widehat V\|\le20\cdot2^{-h/2},\qquad \|V\|\le 2,
\end{equation}
where $\widehat V$ is the isometric polar factor of $V$. For a fixed unit vector the squared image
under $Z$ is the mean of $N$ mean-one exponentials. Its tails at $x=2^{-h/2}$ are at most
$2e^{-Nx^2/4}$ by the exponential moment. Take a $1/4$-net of size $9^{2mG}$ by packing.
Approximating a maximal quadratic form costs a factor two. Here $mG/N=2^{-4h}$. The same spectral
bounds hold on every diagonal block. Multiplication by the inverse block square roots gives
\eqref{eq:frame} by the singular value bounds, and all block normalizers have norm at most two.
Left invariance makes $\widehat V$ a Haar frame.

For $M_1$ the common block expectation is at most
\[
 \left((m-1)/(N-1)+1/(N+1)\right)I .
\]
Column phases remove the off-diagonal blocks. Given one column $v$, each other column has
conditional mean projector $(I-vv^*)/(N-1)$. On a unit program vector $a$, the centered variance
of $\langle v|U|v\rangle a$ is
\[
 \frac{\sum_{xy}\|U_{yx}a\|^2}{N(N+1)}-\frac{\|Ha\|^2}{N+1}.
\]
This follows from $\mathbb E(vv^*)^{\otimes2}=(I+\mathrm{Swap})/(N(N+1))$, by unitary invariance
and trace. For $M_2$ the centered mean is zero by $\mathbb E V_j|i\rangle\langle
i'|V_j^*=\delta_{ii'}I/N$. The normalized summands before centering have norm at most $W$. Apply
\eqref{eq:trace-moment} to both averages with $x=\gamma$ and centered bounds $8,2W$, respectively.

For $M_3$ use directed cuts $I,J$ defined by a nonconstant linear binary form on the $h$ label
bits and a choice of its value on $I$, with $J=I^c$. Each side has $G/2$ labels. For the targets
$J$, put $L_J=V_J^* L$. On insertion of the normalized Bell half its blocks are those of
\[
 \sum_{\alpha,y}\overline{(Z_J)_{y\alpha}}\,
                                  |\alpha\rangle\otimes QF_y
\]
followed by the block normalizer adjoint. The two variance matrices before normalization are
$I_{m|J|}\otimes QRQ$ and $(m|J|/N)\sum_y F_y^*QF_y$, both bounded by $\gamma I$. Here $|J|$
denotes cardinality. Apply \eqref{eq:gaussian} with $z=2^{-h/32}$. On success with good target
normalizers,
\[
 N^{-1}\operatorname{Tr}_X L_J^*L_J\le4z^2 I .
\]
Now freeze \emph{only} the targets with these bounds and $\|V_J\|\le2$. The input blocks in $I$
are independent. The average of $V_j^*L_J^*L_J V_j$ has mean norm at most $4z^2$, and the centered
norm of a summand is at most $32W$. Apply \eqref{eq:trace-moment} with $x=\gamma$. The probability
of failure and good targets is bounded by integrating this conditional estimate. No conditioning
on \eqref{eq:frame} for the input blocks is needed. Each ordered distinct pair occurs in $G/2$
directed cuts. Consequently $M_3$ is the sum of these $|I|^{-1}$-averages divided by $G$, giving
$2(4z^2+\gamma)$ as a bound. There are $2(G-1)$ cuts.

In \eqref{eq:gaussian}, $2l\gamma/z^2=2^{-h/16+o(h)}$. In \eqref{eq:trace-moment} the worst ratio
is $32Wl/(\gamma\sqrt{G/2})=2^{-h/4+o(h)}$. All logarithmic dimension and counting costs are
$O_b(n+s_0+h)=o(hl)$. Moving from $V$ to $\widehat V$ changes all three norms by at most
$O(W\|V-\widehat V\|)$. For $M_1$ expand the differences. For $M_2$ polarize the positive
quadratic map bounded by $W\|V_j\|^2 I$, or use Cauchy--Schwarz on its scalar quadratic forms. For
$M_3$, at each $j$ stack the target blocks except $j$ as the corresponding projection of $V^* L
V_j$, with norm at most $4\|L\|$, and expand the squared difference. This proves \eqref{eq:haar}
since $W2^{-h/2}=2^{-3h/8}$ and $z^2=2^{-h/16}$.

\subsection{Replacing Haar by polynomial-size circuits}\label{sec:design}

Use the local random-circuit unitary-design theorem of Brand\~ao, Harrow and
Horodecki~\cite[Corollary 7]{BHH}. The input needed is its polynomial mixing bound for the
balanced moment operator, with a fixed finite inverse-closed gate set of algebraic two-qubit
unitaries in $\mathrm{SU}(4)$, universal up to global phase. For moment order $r=\mathrm{poly}(n)$
and precision $\delta$, polynomially many gates in $n,r,\log(1/\delta)$ suffice to approximate the
Haar expectation of $U^{\otimes r}\otimes\overline U^{\otimes r}$ in operator norm to $\delta$. We
are in the large-$n$ range $n\gg\log r$. One can use a common sufficiently long walk for all
orders $1\le r\le4p$, with $\delta=2^{-p^2}$. Discretizing the finite random step probabilities to
total variation at most $\delta$ over the walk only doubles the precision allowance. Every sampled
gate can be inverted exactly in the honest library.

Here are details of the moment transfer. On an isometry $\|M_i\|\le O(W)$ deterministically. By \eqref{eq:haar},
\begin{equation}\label{eq:transfer-moment}
 \mathbb E_{\rm Haar}\operatorname{Tr}M_i^{2p}
 \le 2^{O_b(n+s_0)}\left(2^{-hp/16}
                          + O(W)^{2p}2^{-chl}\right).
\end{equation}
Each polynomial under the trace has absolute coefficient sum at most $2^{O_b(p(n+s_0))}$. For
$M_1,M_3$ this follows by expanding matrix products with at most a constant number of matrix
indices per factor, each ranging over at most $2^{O_b(n+s_0)}$ choices, and entry sizes $O(W)$ for
the constant matrices or their products of bounded degree in $W$. For $M_2$ \emph{do not} bound
$B_*^{-1/2}$ separately. Each coefficient of a normalized quadratic block is bounded by $4W$ by
evaluating on matrix units and their sums with phases $1,i,-1,-i$, using \eqref{eq:majorant}. The
normalized constant term has norm at most $W$ as well. This proves the same coefficient bound even
for an arbitrarily ill-conditioned program marginal. All monomials are balanced of order at most
$4p$, and each is a matrix entry of the moment operator. Thus the added error in
\eqref{eq:transfer-moment} is at most $2^{-p^2+O_b(p(n+s_0))}$.

Markov's inequality at $v=2^{-h/64}$ now gives failure $2^{-\Omega(hp)}$ per test. By
\eqref{eq:positive} this yields \eqref{eq:design}. To see simultaneity, discard unused wires. At
most $O_b(n+s_0)$ ordinary input and environment wires matter, even if arbitrarily many other
initial wires were entangled with them. A channel on bounded ports has a dilation with at most the
product of input and output dimensions in Kraus operators. Net the isometries at mesh
$2^{-4n}/(1+s_0)$ in operator norm by packing in a bounded-dimensional real space. Relabel active
wires, list gate positions and designate the outputs. The total log count is
$O_b((n+s_0)(n+\log(n+s_0)))$. Telescoping gives at most $2^{-4n}$ dilation error. No net of
program states is taken. The failure probability after the union bound tends to zero. This also
proves the corresponding Haar-frame assertion without the design input.

\subsection{Unrestricted commuting operations at designated gates}\label{sec:exceptions}

Delete irrelevant gates, and absorb any ancestral subcircuit with no path from an input into the
arbitrary prior. The latter operation is valid even in the commuting setting by the argument of
Section~\ref{sec:separate}. Count $q$ after this step. At an exceptional gate with input and
output dimensions $i,o\le2^b$, a square-root column on the finite ports can have its environment
index taken of size $io$. Thus it is a sum of at most $i^2o^2\le2^{4b}$ matrix units tensored with
algebra contractions. Keep all environment coordinates. Expanding those gates on one arm gives
\[
 \sum_{\alpha=1}^{M} U_\alpha\otimes a_\alpha,
                   \qquad M\le 2^{4bq}.
\]
Here every $U_\alpha$ is an ordinary contraction on finite wires, and $a_\alpha$ is a product of
contractions in the given representation. This notation uses only the tensor factor of the
\emph{finite port matrices}. The laboratory algebras need no joint spatial representation.

For a pair of arms the initial program block is a functional $Z\mapsto\omega(Z\otimes
a_\beta^*a_\alpha)$ on the finite program matrices, of norm at most one. Its real and imaginary
Jordan decompositions express it as a linear combination of states of total coefficient magnitude
at most two. The cross map between $U_\alpha,U_\beta$ is a sum of four CP maps of contractions
$(U_\alpha+i^j U_\beta)/2$ with weights $i^j$, $0\le j<4$, by polarization. Include these fixed
contractions in the tests at the ordinary-gate net points. This adds only $O_b(s_0+q)$ bits to the
log count, including choices of exceptional positions. For the actual channel one can round the
ordinary gates \emph{before} expanding any columns, since the entire dilation is isometric. The
telescoping cost is unchanged.

By \eqref{eq:positive} we get an accepted comparison $p\iota+R_\theta$ with error
$e=O(2^{8bq-h/128}+2^{-4n})$. Take Hermitian parts, so $p$ is real and $\theta$ Hermitian. These
quantities need not yet be positive. On an accepting Bell test positivity gives
\[
 p+\operatorname{Tr}\theta/m^2\ge-e,\qquad
                 p+\operatorname{Tr}\theta\le1+e .
\]
Thus $p\ge-[e+(1+e)/m^2]/(1-1/m^2)$. The negative mass of $\theta$ is at most $2e$ by splitting an
eigenbasis into two groups and taking perpendicular inputs as in Section~\ref{sec:criterion} (the
accepted difference need not have trace zero here). Replace $p,\theta$ by positive parts and
normalize once as in \eqref{eq:positive}. This proves \eqref{eq:exceptional}, using the trivial
full bound two when the estimate is large. No independent choices of program states on different
output tests have been made.

\subsection{Redundancy and unrestricted honest computation}\label{sec:haarlimits}

The proof of Proposition~\ref{prop:rank} applies to the ordinary gate model as well.
Writing $N=2^n$, $m=2^k$ and $r$ for the encoder rank, we have
$rN/m^2\le N^2/m^3$. For $k-2n/3\to\infty$, \eqref{eq:rank} therefore gives
$\epsilon\ge(2-o(1))2^{-(n-k)}$. At fixed positive rate loss below one third,
the linear order of the exponent in \eqref{eq:design} is optimal. This leaves its best
constant undetermined.

The Haar construction in Section~\ref{sec:haar} uses $mG$ orthonormal columns and a uniformly
mixed label. Its exact decoder accepts their joint span and discards that label. The argument is
for a random frame of a Haar unitary. No assertion about a single pure-codeword ensemble is
needed.

For example, $h=\lfloor\sqrt n\rfloor$ and polynomial ordinary gate budgets give rate tending to
one and error $O(2^{-h/128})$. There is even a single inefficient sequence covering all fixed
polynomial ordinary gate budgets. Use the proof of \eqref{eq:haar} with moment parameter $l=\lceil
2^{h/128}\rceil$, and allow $s_0=\lfloor2^{h/512}\rfloor$ gates, omitting the unitary-design step.
Now $2l\gamma/z^2\le 2^{-h/32}$ and $32Wl/(\gamma\sqrt{G/2})\le2^{-h/8}$ eventually. The gate-net
log count and the log dimensions are $O_b((n+s_0)(n+\log(n+s_0)))=o(hl)$. The frame
bound~\eqref{eq:frame} is stronger still. The same argument gives exponentially small error at
fixed slack by taking $h=\Theta(n)$. Hence polynomial-depth or logarithmic-depth zero capacity for
\emph{unrestricted honest complexity and ordinary gate tampering} would be false. Each code can be
fixed after the existence argument. Efficiency of the resulting sequence is not asserted.

A union bound over $2^{2^{\Omega(n)}}$ arbitrary maps is not a statement with a valid universal
quantifier. The growth constant must fit the actual tail bound, and a net of the entire set of
channels at fixed precision would include approximations to decode-and-reencode maps. For instance
a net at small constant isometry error for isometries from $N$ to $N^3$ has at most $2^{O(N^4\log
N)}$ elements by entry grids and packing, and covers all channels $N\to N$ after discarding the
environment. It rules out every nontrivial code by \eqref{eq:inverse} or by composition with a
logical phase. Also, a net of the ordinary gates, even with arbitrary advice states, gives no net
of all independent commuting-algebra operations at the gates. Failure of a converse for the
smaller tampering class is logically insufficient to prove its failure for that larger class. The
quantified extension in Section~\ref{sec:exceptions} is the part proved here. None of these
qualifications permits an unrestricted converse by light-cone coverage.

\section{A two-region computational construction}\label{sec:cutcode}

We now impose a resource restriction on communication alone. It allows a small region to send
almost its entire size in one direction. This is a structured model of circuits, including
unrestricted polynomial local depth. It excludes circuits with enough cross-region communication
to implement arbitrary global operations.

\subsection{Computational experiment and generator}\label{sec:generator}

\paragraph{Real and ideal experiments.}
Here and in Section~\ref{sec:half}, fix the public description and
security parameter $\nu$. For every allowed uniform quantum
polynomial-time strategy $\mathcal A$ there is one efficient simulator
$S_{\mathcal A}$, also uniform, chosen before the preparation and final
binary test. Both of the latter are uniform quantum polynomial-time
algorithms. Prepare $\rho_{MF}$ independently of the strategy's private
resource and the hidden coins. The laboratories of $\mathcal A$ may
share polynomially many qubits of efficiently generated prior
correlation among themselves.

In the real game encode $M$, run $\mathcal A$ and decode. In the ideal
game $S_{\mathcal A}$ uses fresh randomness and the public description,
without $MF$, to signal delivery or produce a replacement on the
decoded space, possibly failure. Delivery forwards $M$ unchanged.
Replacement discards $M$ and leaves $F$ in state $\rho_F$. In both
games the test sees precisely the decoded register and $F$. We require
for every such preparation and test and every fixed $j>0$ that
\[
 \big|\Pr[1\mid{\rm real}]-\Pr[1\mid{\rm ideal}]\big|=o(\nu^{-j}).
\]
This parameter $\nu$ is distinct from the channel distance
$\nu(\Phi)$ of \eqref{eq:criterion}.
The proofs also apply with polynomial-size nonuniform circuits and polynomial
quantum advice independent of the challenge if that same convention is imposed on
the assumption. Advice is used once in the reduction. The statistical comparisons
allow general commuting resources. Only efficient resources can be included in the
computational hybrid under the stated assumption.

\paragraph{A sufficient decisional assumption.}
For $\nu\ge2$, set $d_q=\lceil3\log_2\nu\rceil$, $q=2^{d_q}$ and $m=4\nu$.
Draw $A\in\mathbb Z_q^{m\times\nu}$, $s\in\mathbb Z_q^\nu$ and
$u\in\mathbb Z_q^m$ independently uniformly. Independently draw $m$ integer
errors with one-coordinate mass proportional to $\exp(-\pi x^2/\nu^2)$.
Assume quantum computational indistinguishability of
\[
 (A,As+e\bmod q)\qquad\text{and}\qquad(A,u)
\]
under the convention above. This is a decisional learning-with-errors (LWE)
assumption for one matrix of $m$ samples and one secret. No sequential hardness
assumption is used.

\paragraph{Binary coins and stretch.}
Use $d_q$ bits per residue. Let $B=\lceil\nu\log_2\nu\rceil$ and set
\begin{equation}\label{eq:seed-length}
 L_e=\left\lceil\log_2((2B+1)^m)\right\rceil+\nu,\qquad
 \ell(\nu)=(m\nu+\nu)d_q+L_e .
\end{equation}
The first $(m\nu+\nu)d_q$ bits sample $A,s$ exactly.
Truncation of all errors to $[-B,B]$ costs
$O(m\exp(-\Omega(\log^2\nu)))$ in total variation by the Gaussian tail.
For bounded running time compute nonnegative dyadic approximations to the
unnormalized weights with absolute errors at most $2^{-3\nu}$, and normalize
their sum exactly. The term at zero is one, so this changes the product law by
$O(m(2B+1)2^{-3\nu})$. Such approximations use polynomial precision, for instance
by range reduction and the exponential series. Use one uniform point
$j/2^{L_e}$ in $[0,1)$ and subdivide successively by the rational cumulative
probabilities, using half-open intervals. Every endpoint has polynomial bit
length since there are $m$ stages with a common one-coordinate denominator.
The grid discrepancy is at most $(2B+1)^m2^{-L_e}\le2^{-\nu}$.
The algorithm uses exactly $L_e$ bits for the full error vector and has no
unbounded rejection loop.

Output the matrix and sample vector in binary. The excess length is
\[
 (m-\nu)d_q-L_e
       = 5\nu\log_2\nu-O(\nu\log\log\nu)>0
\]
eventually. Truncate to $\ell(\nu)+1$ bits. Treat the first $\ell(\nu)$ bits as
the next seed and emit the final bit. Iterate for the desired polynomial output
length, discarding the last seed. In the hybrid replacing the first $i$ steps
by uniform pairs, the next seed is fresh and independent of the emitted prefix.
A uniform choice of the next hybrid position loses at most the polynomial
number of steps, up to negligible sampling error. The suffix is evaluated
publicly. This proves the required generator guarantee from the assumption.
Only this polynomial-stretch property is needed below.

\subsection{Parameters and inputs}\label{sec:cutparams}

\begin{result}[Two regions]\label{thm:cutcode}
Under the decisional assumption of Section~\ref{sec:generator}, for every fixed
$0<\rho<1$ there is a $c_\rho>0$ and a uniform keyless code of rate tending to
one, with exact recovery and negligible computational distinguishing advantage
under the two worst-case outgoing budgets \eqref{eq:cut}. Local processing may
use arbitrary polynomial time and the messages may be interleaved.
\end{result}

Let $\lambda$ be a security parameter and $0<\rho<1$ fixed. Take two independent uniform words
$X,Y$ of $H$ bits each. Use the one-sided short-key comparison~\eqref{eq:H} of
Theorem~\ref{thm:header-direction} with Alice holding $X$, Bob holding $Y$, and budgets
\begin{equation}\label{eq:cut}
 B_A\le(1-\rho)H,\qquad B_B\le c_\rho H .
\end{equation}
These are worst-case outgoing classical bits plus twice outgoing qubits per direction. All routing
information counts. The projection of the theorem used here is as follows. For a polynomial-time
computable $K(X,Y)$ of length $\ell\le c'_\rho H$, the joint state of $K$, the equality flag
$F=\mathbf1[(X',Y')=(X,Y)]$, the report $J=K(X',Y')$ on change and a star otherwise, and the
retained Bob registers is within $2^{-\beta_\rho H}$ in full norm of a uniform independent key
times the true remaining marginal. The constants are positive, with $c'_\rho$ decreased to be at
most $\beta_\rho/2$. Indeed the entropy surplus in Section~\ref{app:direction} is
$\min(H-B_A,H)\ge\rho H$. Choose $c_\rho H\le p/4$, $\ell\le s$ in that theorem. Bob may start
with an arbitrary fixed payload and reference independent of $X,Y$. The bound permits arbitrary
returned words. This step is statistical and permits unrestricted commuting resources.

Use the generator of Section~\ref{sec:generator} with $\nu=\lambda$, seed length
$\ell=\ell(\lambda)$ as in \eqref{eq:seed-length} and $H=\lambda^2(\ell+1)$. Thus eventually
$\ell\le c'_\rho H$. Set
\[
 k=\lambda H,\quad l=k+2\lambda,\quad
 n=k+2\lambda+2H,\qquad k/n\longrightarrow1 .
\]
Take $H$ at successive integer parameters. By \eqref{eq:seed-length} one has
$n(\lambda+1)/n(\lambda)\to1$, so fixed ignored padding to intermediate lengths preserves the
rate. Padding belongs to Bob. No secret, public key, obfuscation or oracle is supplied to the
decoder.

\subsection{Encoder and decoder}\label{sec:cutencoder}

Expand the key to independent-looking binary matrices $A,B$ of shape $\lambda\times k$, $C$ of
shape $\lambda\times\lambda$, and $2l$ Pauli pad bits. The actual length needed is $2\lambda
k+\lambda^2+2l$. Append $|0^\lambda\rangle|+^\lambda\rangle$ to the message, apply the reversible
binary transformation
\[
 (x,z,s)\longmapsto(x+B^\top s,z+Ax+Cs,s),
\]
then the pad. Store only $X$ at Alice, and $Y$ and all $l$ transmitted qubits at Bob. Measure the
two returned classical words, derive the returned key, undo the pad and transformation, and check
the two tags in their initial bases. Return the message or failure. This is exactly correct. For
related checks in complementary bases see Section~\ref{sec:checks}.

\subsection{Security and an efficient simulator}\label{sec:cutproof}

For each \emph{fixed} $\ell$-bit guess $v$, prepare the payload from the actual test input using
$v$. This is an allowed independent Bob input for the header comparison. On the two sides of that
comparison select the block $K=v$, use $v$ for decoding on equality and $J$ on change, and sum
over $v$. The first side gives the real experiment. The second uses a uniform independent seed for
the payload and equality decoding, and the actual returned seed on change. The full statistical
cost is
\begin{equation}\label{eq:guess}
 2^\ell 2^{-\beta_\rho H}.
\end{equation}
This is a mathematical sum only. The independent experiment can be run directly. In particular an
efficient reduction need not guess a seed. Replace its expanded string by uniform using one
generator challenge. Every other expanded string on a changed report is computed publicly from
that report, even in the event of a numerical seed collision. This simulation uses the challenge
only in the independent-seed roles.

In the uniform experiment the changed-report branch is an exact positive replacement. For fixed
original words its operation and final decoding on change are independent of the uniform pad as a
map on the transmitted qubits. Averaging the pad gives $I/2^l$ tensored with the reference
marginal. On equality, stack that subinstrument before tag verification and expand its dilation as
$\sum_P P\otimes V_P$, with $\sum V_P^*V_P\le I$ by Pauli orthogonality. The pad eliminates cross
terms between different Paulis in the \emph{channel}, since it is forgotten. For a Pauli with
shifts $(u,v,w)$ and phases $(f,g,h')$, its two tested syndromes are
\begin{equation}\label{eq:syndromes}
 v+A(u+B^\top w)+Cw,\qquad h'+B f+C^\top g.
\end{equation}
If $w\ne0$, the first is uniform by $C$. Otherwise use $A$ when $u\ne0$, and a nonzero remaining
$v$ fails. For pure phases use $C^\top$ if $g\ne0$, then $B$ if $f\ne0$, and the remaining nonzero
$h'$ fails. Every nonidentity term therefore passes with probability at most $2^{-\lambda}$. The
identity term contributes a fixed nonnegative multiple of the identity channel. Replacing
nonidentity successes on equality by rejection costs at most $2^{1-\lambda}$ in full diamond norm,
since the sum of their weights is at most one. The rejection probabilities on this branch are then
input independent.

For an explicit ideal sampler, run the \emph{uniform expanded-string experiment} on a dummy
message. On equality and successful verification, signal delivery of the actual input. Otherwise
output the literal dummy result, including failure. The replacement part on change is exact and on
equality the extra delivery mass is at most $2^{-\lambda}$, so the uniform-experiment gap to this
sampler is at most $2^{1-\lambda}$ by direct comparison of the nonidentity successes with
delivery. The complete distinguishing bound is \eqref{eq:guess} plus the generator advantage plus
$2^{1-\lambda}$. All simulation and reduction operations are efficient for the stated
computational adversaries. The sampler runs the strategy once,
including one use of its permitted advice. The $2^{1-\lambda}$ term
pays directly for substituting delivery on nonscalar successes.
The earlier comparison to rejection is an alternative estimate of
the same mass and contributes no further term.

If a shallow circuit is realized across this cut with \eqref{eq:cut}, the result applies
regardless of its depth coefficient. A mere depth restriction does not imply \eqref{eq:cut}. Even
a permutation layer can send the whole small region to the other one. This theorem does not derive
unrestricted computational security against all of $\mathsf{QNC}^1$ from LWE.

\section{Overlapping output cones in the full commuting model}\label{sec:overlap}

This construction supplies a quantitative high-rate bound in the geometric model. It also isolates
a sufficient hypothesis for the fractional-log case. Two small header regions will be separated
from the payload and from each other. \emph{Within the payload} every gate can use its own
unrestricted commuting algebra, and its input and output cones can overlap arbitrarily. A separate
calculation for each input block avoids having to decompose the payload circuit into a product or
to split different cones simultaneously.

\subsection{A criterion for the data circuit}\label{sec:outer}

Write $N_0$ for the number of active payload qubits, with the same positions at output. Partition
the input into $p$ nonempty blocks $C_i$ of at most $w$ bits. For each block take the forward
descendants of $C_i$ in the circuit pruned to the payload outputs. Let $F_i$ be the set of reached
output qubits. Put $B_i$ equal to $C_i$ together with all payload inputs reaching \emph{any gate
of those descendants}. In the pruned diagram every such gate reaches a member of $F_i$, so
$B_i\subseteq C_i\cup\operatorname{past}(F_i)$. Include idle wires as paths. In particular
\begin{equation}\label{eq:reach}
 |F_i|\le w b^d,\qquad |B_i|\le w(1+b^{2d}).
\end{equation}
These worst-case estimates will be replaced by actual neighbourhoods on a lattice.

Assume a fixed outer stabilizer isometry $V$ encoding $K_0$ qubits into $N_0$ with
property~\eqref{eq:outer} on \emph{every} set $S=B_i,F_i$ for the diagrams being protected.
\begin{equation}\label{eq:outer}
 V^* O_S V=2^{-|S|}\operatorname{Tr}(O_S)I .
\end{equation}
In particular the entire reduced state is tracial and independent of a message reference. Place
inside it the two-tag purity encoding of Section~\ref{sec:cutcode} with tag widths $v$ and logical
length $k=K_0-2v>0$, but with the following shorter matrix seed. Choose $A,B$ independently by
$x\mapsto a P_x(b')$ over the $v$-bit binary field, with two uniform field elements per map and
$x$ padded into consecutive field coefficients. Take $C$ to be multiplication by a fifth uniform
field element. Use the same binary coordinate systems for inversion and transpose. For any fixed
nonidentity Pauli on the $K_0$ coordinates its probability to pass is at most
\begin{equation}\label{eq:passing}
 \beta=(K_0+1)2^{-v}.
\end{equation}
In \eqref{eq:syndromes} use the root bound followed by uniform multiplication for a nonzero
argument to $A$ or $B$. Multiplication and its transpose on fixed nonzero arguments are uniform by
nondegeneracy of the field trace pairing. Conjugating a physical Pauli through the outer code
either fails, acts by a scalar, or gives a nonidentity inner Pauli. The bare composite is a
stabilizer isometry for each matrix choice.

Independently on each $C_i$ use a Pauli pad whose $2|C_i|$-bit label is the required prefix of
\[
 (u z,u z^2,\ldots,u z^{\lceil2|C_i|/\mu\rceil})
\]
for two uniform $\mu$-bit field elements. Every nontrivial character has bias at most
$\theta=\lceil2w/\mu\rceil 2^{-\mu}$. To see this, identify the functional by field traces,
average over $u$, and count roots of a nonzero polynomial with no constant term. The total key
length is
\begin{equation}\label{eq:pad-length}
 \ell=5v+2p\mu .
\end{equation}
Use two isolated computational words of length $H$ each to generate this key by \eqref{eq:K} of
Section~\ref{app:endings} at zero communication. This special case is also the two-sided key
of Lemma~\ref{lem:twoarms}. By \eqref{eq:qreport} there is a fixed $c_H>0$ such that $\ell\le c_H
H$ gives error $e_{\rm head}\le2^{-c_H H}$, decreasing $c_H$ if necessary. Isolation means no path
between distinct regions among the three (first word, second word, payload) in either
input-to-output direction. Shared resources are unrestricted. As in Section~\ref{sec:separate},
the subdiagram reaching multiple regions can be prepared in the prior. The remaining payload
diagram is kept gate by gate.

Apply \eqref{eq:guess} with the second word and the whole payload grouped at Bob, now guessing the
information-theoretic key. The full comparison cost is $2^\ell e_{\rm head}$. In the independent
experiment first perform the two header operations, which commute with the payload operations and
share no wires with them. Conditional on the original and returned words, the state on the
remaining gate algebras is a fixed prior independent of the independent key and of the message.
This assertion uses the independence \emph{after} the header comparison. In particular on change
the decoding key is fixed before the payload calculation. Averages over these priors require no
union bound.

\subsection{The single-block calculation}\label{sec:single-block}

Fix $i$ and write $X=C_i$, $Y=F_i$, with dimensions $d_X,d_Y$. Run the non-descendant gates first.
This leaves the untouched $X$, the other outputs, and boundary wires entering the descendants. Let
$A$ denote the joint system of boundary wires and the descendants' resource algebra, and $U:XA\to
YB$ their column, retaining work in $B$. This notation denotes finite matrices over the algebra,
without requiring it to be spatial. The ordering is legal because all outgoing arcs of descendants
remain among descendants or end at outputs. If $Y$ is empty the returned state already ignores
$X$.

At this intermediate point the marginal on $X,A$ is precisely $\tau_X\otimes\omega_A$, even with
fixed other pads and fixed matrices. Indeed pull back any product of a boundary test and a
descendants' algebra element through the earlier gates. The algebra element commutes through, and
the only physical inputs that occur are in $B_i\setminus X$. Equation~\eqref{eq:outer} gives the
assertion on all matrix entries. This argument is about a marginal. There may be strong
correlations with the other outputs.

Here is the resulting pad estimate. For any $B_1$ on $X,A$ and any Pauli character $\chi$, put
\[
 D_\chi=(\mathbb E_{\rm short}-\mathbb E_{\rm full})
                                  \chi(r) P_r^* B_1 P_r .
\]
Expanding $B_1=\sum_L L\otimes B_L$ in Hermitian Paulis on $X$, the matching coefficient cancels
and all other coefficients are multiplied by scalars of modulus at most $\theta$. Thus
\begin{equation}\label{eq:variance}
 d_X^{-1}\operatorname{Tr}_X D_\chi^*D_\chi
         \le\theta^2\sum_L B_L^*B_L\le\theta^2\|B_1\|^2 I .
\end{equation}
On the intermediate vector this gives a norm bound $\theta\|B_1\|$. An arbitrary contraction on
the far left of the pairing is allowed. A product Pauli observable of the output has its other
factor on the untouched other outputs, so the difference factor can indeed be put on the right.
This is why overlap with the cones of \emph{other input blocks} is harmless.

\paragraph{Unchanged words.} For fixed matrices write $V_0$ for the composite bare isometry and
$P$ for the whole pad. Let $A_0$ denote the accepted logical amplitude with all independent coins
stacked as orthogonal records. For each logical Pauli $Q$ consider $(Q\otimes I)A_0-A_0Q$. Its
squared norm on a vector expands into four expectations. The middle output operators in bare
coordinates are $V_0 V_0^*$ or $V_0 Q V_0^*$, since $Q$ can also be applied to the input vector.
Both have expansions of absolute coefficient sum one in product Paulis, by the normalized
stabilizer sum and a physical representative of $Q$. Physical conjugation by $P$ gives just a
character for each term. With all other pads fixed, apply \eqref{eq:variance} to $U^*(M_Y\otimes
I)U$ for the output Pauli restricted to $Y$, leaving the other Pauli factor on the left. On either
input arm \eqref{eq:outer} still holds. Replacing all pads one at a time changes the squared
comparison by at most $4p\theta$.

With full pads, expand the \emph{whole} payload column in Paulis before taking the pad average, as
in Section~\ref{sec:cutcode}. Orthogonality leaves one Pauli at a time, with weights summing to at
most one, independent of the matrices. Scalar actions commute, and every nonscalar passing term
costs at most four times its probability in \eqref{eq:passing}. Hence the commutator norm is at
most $a_1=2\sqrt{p\theta+\beta}$. Average $(Q^*\otimes I)A_0 Q$ over logical Paulis. Its distance
from $A_0$ is at most $a_1$, it is contractive, and it equals identity tensored with one vector by
Pauli orthogonality. The accepted comparison costs at most $2a_1$.

\paragraph{Changed words.} A full output test with reference need not have a short product
expansion. We first use the product expansion only for the acceptance probability of one part of
one block. For the column $U$ above define
\[
 W_y=d_X^{-1/2}\sum_x |x\rangle_{\widetilde X}\otimes U_{yx},
 \quad M=\sum_y W_yW_y^*,\quad
 P_h=\mathbf1_{(d_Y2^{-r},\infty)}(M),\quad P_l=I-P_h
\]
with $r>0$. Write $W_h,W_l$ for the columns with blocks $P_h W_y,P_l W_y$. Unfolding the copy
index yields $U=U_h+U_l$. Both prepared columns have norm at most one. The high column first
prepares $W_h$, then acts on $X,\widetilde X,B$, leaving $Y$ alone, by the row $K$ with $x$-block
$K_x=\sqrt{d_X}(\langle x|_{\widetilde X}\otimes I)P_h$.
For later use distinguish the internal copy $\widetilde X$ from an
external label $C$. With $W_{h,y}=P_hW_y$ the amplitude identity is
\begin{equation*}\tag{EL}\label{eq:external-label}
 \begin{aligned}
 K_x W_{h,y}
   &=\sqrt{d_X}(\langle x|_{\widetilde X}\otimes I)P_h^2 W_y
     =\sqrt{d_X}(\langle x|_{\widetilde X}\otimes I)W_{h,y},\\
 d_X^{-1/2}\sum_x |x\rangle_C\otimes K_x W_{h,y}
   &=(R_{\widetilde X\to C}\otimes I)W_{h,y},
 \end{aligned}
\end{equation*}
where $R_{\widetilde X\to C}=\sum_x |x\rangle_C\langle x|_{\widetilde X}$
just renames the index. This is an equality before any label filter.
The spectral projection can act on $\widetilde X$ and need not commute
with its basis projections. We have
\begin{equation}\label{eq:column}
 KK^*=d_X\operatorname{Tr}_{\widetilde X}P_h
 \le (d_X/d_Y)2^r\operatorname{Tr}_{\widetilde X}M
 \le2^r I,\qquad
       \|U_l\|\le 1+2^{r/2}=:L_r .
\end{equation}
The last trace inequality uses $\sum_x U_{yx}U_{yx}^*\le I$ for each $y$. Unequal input and output
sizes cause no loss.

For the fixed returned isometry $V'$, condition~\eqref{eq:outer} on $Y$ gives
$V'=(I_Y\otimes J)(|\Phi_{d_Y}\rangle\otimes I)$ with $J$ an isometry into the other output
coordinates. Indeed the maps $\sqrt{d_Y}\langle y|V'$ are isometries with orthogonal ranges.
Consequently
\begin{equation}\label{eq:split-bound}
 \|(V'^*\otimes I)(W_l\otimes I)\|^2
                       \le \|P_l M P_l\|/d_Y\le2^{-r}.
\end{equation}
The Bell bra after $J^*$ is the horizontal row of low blocks divided by $\sqrt{d_Y}$. The estimate
allows arbitrary entanglement between boundary wires and other outputs.

On the full pad on $X$, the actual input is depolarized and independent of everything else, so
\eqref{eq:split-bound} bounds the squared accepted low amplitude. On the short pad apply
\eqref{eq:variance} to the low acceptance probability. The fixed accepting projector has a
normalized stabilizer expansion even for the changed key. Use $B_1=U_l^* M_Y U_l$, of norm at most
$L_r^2$. Thus the squared norm in \emph{either} experiment is at most
\begin{equation}\label{eq:commutator}
 a_2^2=2^{-r}+\theta L_r^2 .
\end{equation}
This bound holds on any message with reference. Deleting the low amplitude costs $(2+a_2)a_2$ per
experiment, including all interference with the high part. No measurement of a spectral branch has
been assumed.

For the high part pull any accepting output and reference test of norm one back through the fixed
decoder. It acts on $Y$, other outputs and the reference. It commutes with the remaining $K$ in
the wire sense. On the prepared vector after $W_h$, the marginal on $X$ and the systems of $K$ is
still tracial on $X$ times a substate, by the intermediate marginal above. Move the pulled-back
test to the far left. The pad difference now concerns just $K^*K$, and \eqref{eq:variance} costs
at most $\theta 2^r$. Thus a change of one pad in the \emph{original} accepted channel costs at
most
\begin{equation}\label{eq:high-part}
 2(2+a_2)a_2+\theta 2^r .
\end{equation}
Restore the original full circuit after this comparison, and make a fresh split for the next
block. There is no product of spectral norm losses and no requirement that splits for different
$i$ commute. When every pad is full, the original input has been completely depolarized and the
changed decoder is independent of it. This gives a positive replacement. Combining the two
branches and normalizing as in Section~\ref{sec:moments} gives the bound
\begin{equation}\label{eq:short-cost}
 4\left[2^\ell e_{\rm head}+2a_1+
                  p\{2(2+a_2)a_2+\theta 2^r\}\right].
\end{equation}
All spectral projections are taken in the von Neumann closure for the single comparison at hand.
The commutations with untampered wires and other algebras persist in that closure.

\subsection{Explicit parameters}\label{sec:layout}

We recall the outer code for use in both placements. On $l_0$ field positions choose $u_0<l_0/2$
check rows on distinct $\alpha_i\in\mathbb F_{2^z}$, $l_0\le2^z$. Set
\[
 H_{ji}=v_i\alpha_i^j,\quad 0\le j<u_0,\qquad
 v_i^2=\left(\prod_{a\ne i}(\alpha_i-\alpha_a)\right)^{-1}.
\]
Interpolation of monomials of degree at most $2u_0-2<l_0-1$ shows $HH^{\mathsf T}=0$. Every $u_0$
columns are independent by Vandermonde. Use the CSS isometry for the row space $S\subset S^\perp$,
sending a coset in $S^\perp/S$ to its uniform superposition. Its $l_0-2u_0$ logical symbols are
exact. A nonidentity Pauli on at most $u_0$ positions fails a shift or a phase check, by column
independence and the nondegenerate field trace pairing. This proves \eqref{eq:outer} by linear
expansion, also on subsets of bits of those positions. With several independent columns of the
same code, \eqref{eq:outer} holds on the union of any $u_0$ whole rows. The linear circuits are
parallel as in Section~\ref{sec:parallel}. For binary fields of power-of-two degree one can use a
tower of quadratic extensions, choosing a trace-one constant for $Z^2+Z+a$ by testing basis
vectors. The image of $x^2+x$ is exactly the trace-zero subspace. Static tables are
polynomial-time computable.

In \eqref{eq:short-cost} use $v=\mu$, $r=\lfloor\mu/3\rfloor$, with $\mu$ dyadic and $(5+2p)\mu\le
c_H H/2$. If $\mu/\log n\to\infty$, the errors $\theta,\beta$ are $2^{-\mu+O(\log n)}$, $a_2^2\le
2^{-\mu/3+O(\log n)}$ and the whole error is $2^{-\mu/6+O(\log n)}$ as an upper bound. We only
need the weaker $2^{-\Omega(\mu)}$. The following choices use private randomness only.

\begin{result}[High rate on parallel tracks]\label{thm:high}
Fix $0<\xi<1$ and the dimension $D$. In the full commuting model the open box
admits uniform, exactly correct codes of rate at least $1-\xi$ and error
$2^{-\Omega_{D,\xi}(n)}$ whenever $t<1/M$, with $M$ as below. They admit
decoding in depth $(D/2+o(1))L$ and polylogarithmic unplaced depth.
\end{result}
Put
\[
 A_D=2^{D+1}+2\cdot5^D,\qquad
 M=\max\{5,\lceil(4A_D/\xi)^{1/D}\rceil\},\qquad
 s=\lfloor L/M\rfloor .
\]
Use $M^D$ cells of side $s$, ignoring leftover strips. Use the two opposite corner cells as
headers of length $H=s^D$ each. At each of these corners reserve the entire adjacent $2^D$-cell
subbox, padding everything there except its header. The other $p=M^D-2^{D+1}$ cells are data. For
$T\le s-1$ no live path can cross between different regions among the two headers and the payload.
A payload block is the active part of one data cell. Its reached outputs are within graph distance
$T$, and $B_i$ is within $2T$ of that cell. Thus each set meets at most $5^D$ data cells,
including near the boundary. This uses no restriction on a gate within its causal neighbourhood.

Take $l_0=p,\ u_0=5^D$, with a constant dyadic binary degree $z$ large enough for the field. Use
$w=z\lfloor H/z\rfloor$ active bits per cell and $w/z$ parallel columns. Choose $\mu$ the largest
power of two satisfying the displayed key bound and $2\mu\le \xi n/4$. It is linear in $n$ at
fixed $D,\xi$. Then
\[
 k=(p-2\cdot5^D)w-2\mu
                \ \ge\ (1-\xi/2-o(1))n .
\]
In particular for \emph{every} $t<1/M$ the rate is eventually at least $1-\xi$ and the full error
is $2^{-\Omega_{D,\xi}(n)}$ in unrestricted $\qc$. The decoder may gather at the midpoint and use
polylogarithmic further depth. This proves an explicit sufficient coefficient
$\Omega_D(\xi^{1/D})$, without identifying the optimal coefficient. Equivalently the achieved rate
loss is $O_D(t^D)$ for small fixed $t$. If a strict decoder budget $a=D/2$ has no lower-order
routing allowance, ignore the lattice points in $o(L)$-thick extreme corner layers and use a
slightly smaller centered cube to leave room for the parallel circuit. This affects the rate by
$o(1)$.

\paragraph{Two isolated headers, arbitrary wiring on the data.} Let $H=\lfloor \xi n/16\rfloor$
per word, $z$ the least dyadic integer at least $\log_2 n$, $l_0=\lfloor(n-2H)/z\rfloor$,
$u_0=\lfloor\xi l_0/16\rfloor$, $N_0=l_0 z$. Use one outer column. With $s_b=b^d$ choose
\[
 w=\lfloor u_0/(1+s_b^2)\rfloor,\qquad p=\lceil N_0/w\rceil.
\]
Ignore the immaterial initial lengths where these do not fit. Partition the data arbitrarily into
$p$ such blocks, with the last one possibly short. Each set in \eqref{eq:reach} meets at most
$u_0$ field positions, even for completely scattered wires. Choose the largest dyadic $\mu$
satisfying the same two key and tag constraints as in the lattice placement. Whenever $s_b^2(\log
n)^2=o(n)$,
\begin{equation}\label{eq:isolated}
 k\ge(1-\xi)n,\qquad
 \mu=\Omega_\xi(n/((1+s_b^2)\log n)),\qquad
 \epsilon\le 2^{-\Omega_\xi(n/((1+s_b^2)\log n))}.
\end{equation}
Indeed $p=O_\xi((1+s_b^2)\log n)$, and losses are at most $2H+z+2u_0z+2\mu$. This gives all fixed
$d\le c\log_b n$, $c<1/2$, in this structured model with unrestricted commuting gates on the data.
Even the two header laboratories may perform arbitrary operations individually. No claim about a
path from a header to a data output is contained in \eqref{eq:isolated}. A single arbitrary-wiring
swap between regions violates that hypothesis.

\section{Arbitrary wiring with unrestricted commuting resources}\label{sec:listcode}

\begin{result}[A private list of pairs]\label{thm:initial}
For every fixed rational $0<c<1/5$ and $0<\xi<1$, a uniform polynomial-time public, keyless,
exactly correct code on $n$ qubits has $k\ge(1-\xi)n$ eventually and, simultaneously for arbitrary
wirings of depth $d\le c\log_b n$,
\begin{equation}\label{eq:initial}
 \epsilon\le 2^{-\Omega_{c,\xi}\left(n^{(1-5c)/2}/(\log n)^{16}\right)} .
\end{equation}
\end{result}
Every gate may have unrestricted commuting resources. The constants also depend on the fixed
arity. One can cover real strict coefficients by a rational upper coefficient below $1/5$. The
input is the directional header theorem in Section~\ref{app:direction}. No independent-header
condition on the wiring occurs in \eqref{eq:initial}. This improves the range of depth
coefficients. Section~\ref{sec:distance} removes the logarithmic loss and allows shrinking slack.
Section~\ref{sec:several} further improves the power at smaller depths. Table~\ref{tab:arbitrary}
compares both estimates to Theorem~\ref{thm:a} at its own coefficient $c_A$.
Section~\ref{sec:fixed} makes a different tradeoff using a single public list.

The construction uses two facts about the same error-correcting packet. An arbitrary small block
of data inputs can affect too few returned coordinates to choose the packet's value. Yet an entire
\emph{input packet} can reach enough outputs to affect some returned packets. We select two such
inputs for analysis using a random list of pairs \emph{stored in the codeword}. The returned list
can be entirely different. It has only as many slots as the original list. With high probability
many original pairs cannot share a returned slot with one another, and this leaves a pair
responsible for at most one interaction across the two sides.

\subsection{A two-word primitive and a shift calculation}\label{sec:shift}

Use independent uniform $X\in\{0,1\}^{2\lambda}$, $Y\in\{0,1\}^{\lambda}$. We use the following
consequence of Theorem~\ref{thm:header-direction}, specialized at the end of
Appendix~\ref{app:header}. For a constant $\gamma>0$ there is a deterministic polynomial-time
function $f(X,Y)$ of $m_0$ bits, with $m_0$ the largest dyadic integer at most
$\gamma\lambda/100$, having full error at most $2^{-\gamma\lambda}$ against Bob, with Alice
emissions at most $5\lambda/4$ bits and Bob emissions at most $\gamma\lambda$ bits. The comparison
replaces this value by independent uniform given Bob's retained systems, the flag whether the two
returned words equal their originals, and the returned value of $f$ on change. Restricting to a
specified success branch recorded at Bob is allowed. Indeed $\Delta_0\ge3\lambda/4$ in that
theorem, so decrease $\gamma$ to satisfy its seed, budget and error bounds. Fix it dyadic and at
most $1/16$. The two unequal input lengths matter for reversing an edge.

In the binary field of degree $m_0$ put
\[
 g(z)=\pi_\ell(z^7)
\]
with a fixed surjective binary projection and $\ell=o(m_0)$. For uniform $Z$ and any fixed nonzero $\delta$,
\begin{equation}\label{eq:shift}
 \|\mathcal L(g(Z),g(Z+\delta))-U_{2\ell}\|_1
                  \le 2^\ell\cdot 2^{2-m_0/4}.
\end{equation}
The same bound suffices for the single marginal. Here is an elementary argument. In a nonzero
Fourier test the trace polynomial is $a z^7+b'(z+\delta)^7$ with $a,b'$ not both zero. Under
absolute trace, halve each even exponent taking the square root of its coefficient. If $a=b'$, the
highest remaining odd term has degree five with coefficient $b'\delta^2\ne0$. A quadratic trace
phase of the form $\operatorname{Tr}(A z^5+B z^3+Cz+D)$, $A\ne0$, has absolute bias at most
$4\cdot 2^{-m_0/2}$. Indeed square the bias and average differences at $z,z+u$. The linear
coefficient in trace is
\[
 A u^4+(A u)^{1/4}+B u^2+(B u)^{1/2}.
\]
Its fourth power is a nonzero polynomial of degree 16, so at most 16 increments survive. If $a\ne
b'$, first difference the degree-seven phase at any nonzero increment $u$. Its reduced degree-five
coefficient is $(a+b')u^2$. Lower odd powers at most five contribute only lower degrees after
differencing. The zero increment costs $2^{-m_0}$ in squared bias. Taking square roots and using
Fourier Parseval and Cauchy--Schwarz gives \eqref{eq:shift}. All bounds here are for sufficiently
large fields.

Consider the following local experiment. After two local operations with independent prior, the
two quantities of interest are
\begin{equation}\label{eq:reports}
 Z=f(X,Y)+a_A+a_B,\qquad
        Z'=a'_A+a'_B+\text{one optional term}.
\end{equation}
Each subscript denotes an arbitrary local classical report of $m_0$ bits, allowing dependence on
all records and the public conditioning. The optional term is either $f(X',Y')$ with $X'$ from
Alice and $Y'$ from Bob, or $f(X',Y')$ with the reverse assignment. Include two local success bits
and any supplementary consistency communication of total length $o(\lambda)$. For this statement
the test only uses success and the quantities
\[
 g(Z),\qquad F=\mathbf1[Z=Z'],\qquad
       J=\begin{cases} * &F=1,\\ g(Z') & F=0.\end{cases}
\]
In their successful subdistribution the first coordinate can be made independent uniform, keeping
the \emph{actual} other marginal, at full cost at most $2^{-m_0/8}$ eventually.

To prove this, send the two Alice reports and success bit to Bob. In the forward case use the
returned words in the primitive. On equality of this pair, $Z'=Z+\delta$ for a known
report-dependent shift. After the primitive replacement $Z$ is uniform conditional on the reports.
Use \eqref{eq:shift} on nonzero shift and the single marginal on zero shift. On a changed pair
$Z'$ is known while $Z$ is uniform. In the reverse case Alice can send the whole $\lambda$-bit
second argument to Bob. He computes the optional term himself and the primitive is used with dummy
unchanged returns. The same applies for no term. All sends fit the directional allowances. When
$Z'$ is known, accidental equality has probability $2^{-m_0}$ in the uniform experiment. Dropping
it and restoring the required marginal costs at most $4\cdot2^{-m_0}$, in addition to twice the
single-marginal bound. Restoring actual marginals can at most double a comparison error. These
estimates imply the claimed $2^{-m_0/8}$. It is essential to use the primitive's returned-pair
equality inside the proof and the aggregate equality $F$ in the conclusion.

\subsection{Lengths and storage}\label{sec:packets}

Take $s=\lceil n^c\rceil$, $z$ the least power of two at least $\log_2(8n)$, and $M$ the least
power of two at least $n^{(1+3c)/4}$. Define
\begin{equation}\label{eq:lengths}
 \lambda=\left\lfloor\frac{n}{M z^4}\right\rfloor,\quad
 w=\left\lfloor\frac{\lambda}{16zs}\right\rfloor,\qquad
 \mu=\text{largest power of two at most }
                    n^{(1-5c)/2}/z^{16},\quad E_*=\mu .
\end{equation}
At the finitely many lengths where parameters do not yet fit take no payload. Rational powers can
be rounded by integer comparisons. Use $M$ independent $2\lambda$-bit words and $M$ independent
$\lambda$-bit words, all uniform. Denote them by $X_i,Y_j$. Independently sample a list $G$ of
$E_*$ pairs $(i,j)$, uniformly with replacement, using $2E_*\log_2 M$ bits. Put
\begin{equation}\label{eq:aggregate}
 Z=\sum_{(i,j)\in G} f(X_i,Y_j),\qquad K=g(Z),
\end{equation}
counting repetitions, with sums in the binary field. No list is fixed as public advice. Pad the
list with zeros to $M\lambda$ bits before protecting it.

Protect each of these $2M+1$ classical packets separately. For $l$ raw bits, pad to $j=\lceil
l/z\rceil$ field symbols and evaluate the polynomial of degree below $j$ on $2j$ distinct points
of the $z$-bit field. Storage is $2jz\le4l$ for $l\ge z$, and the binary distance is at least
$j+1>l/z$ by the root bound. Decode by exact membership only, testing all padding. Erasing fewer
than $l/z$ coordinates leaves at most one completion. The packet and list lengths fit because
$E_*\log M=o(M\lambda)$. Total header length $h_{\rm all}\le16M\lambda$.

Fill the remaining positions up to a multiple of $z$ with $N_0=l_0 z$ data qubits, padding any
remainder. Take the outer code of Section~\ref{sec:layout} with $u_0=\lfloor\xi l_0/8\rfloor$
check rows, $l_0=\lfloor(n-h_{\rm all})/z\rfloor$. Partition the payload arbitrarily into
$p=\lceil N_0/w\rceil$ blocks. Use Section~\ref{sec:outer} with $v=\mu/64$, $\ell=5v+2p\mu$ and
key \eqref{eq:aggregate}. The decoder rejects on invalid header packets, otherwise derives the new
key from the returned list and words, undoes the pads and checks the two quantum layers. This is
exactly correct, and uses only uniform polynomial-time operations.

We will use the following margins throughout.
\begin{equation}\label{eq:margins}
 \begin{array}{ll}
 p=O(Ms z^5),&\ell/\lambda=O(z^{-7}),\\
 M/s^2\ \text{grows as a positive power of } n,
    & E_*s^4z^4/M^2=O(z^{-12}),\\
 h_{\rm all}=O(n/z^4),&
 \lambda s=O(ns/(M z^4)),\quad
 w(1+s^2)=O(ns/(M z^5)).
 \end{array}
\end{equation}
In particular $\mu/\log n\to\infty$, all three quantities in the last line are $o(u_0)$, and
$k=(l_0-2u_0)z-2v\ge(1-\xi)n$ eventually. For the key bound substitute $M^2s n^{(1-5c)/2}=O(n)$.
All constants are independent of the circuit.

\subsection{Choosing one pair after the list is returned}\label{sec:choose}

Fix a wiring, pruning to the designated outputs. Work on the $2M$ source packets and the $2M$
return packets other than the list. For source $i$ let $c_{ia}$ count coordinates of returned
packet $a$ reachable from it. Call $a$ heavy for $i$ if $c_{ia}\ge\lambda/(4z)$, and denote its
set by $H_i$. The row and column sums of the $c_{ia}$ matrix are at most $8\lambda s$, by the two
cone counts. Thus both degrees of the heavy relation are at most
\[
 K_*=32zs.
\]
Use globally distinct names for the left and right vertices.

For a potential original pair $i,j$, let $q_{ij}$ count wire edges from a gate reached from $i$
alone (of the two) into a gate reached by both, including input-wire edges. A shared gate can be
assigned to the $j$-side at the cost of precisely these crossings. All its successors are shared.
For fixed $i$, there are $O_b(\lambda s)$ wire edges in its forward cone by the geometric sum in
depth, and the destination of each is reached from at most $s$ different source packets. Therefore
$\sum_j q_{ij}=O_b(\lambda s^2)$. Put
\begin{equation}\label{eq:bad-pair}
 b_{ij}=q_{ij}+\sum_{a\in H_i}c_{ja}
                              +\sum_{a\in H_j}c_{ia}.
\end{equation}
For fixed $i$, the two further sums over $j$ are at most $8K_*\lambda s$ each. A uniform pair thus
has $b_{ij}>\lambda/z$ with probability $O_b(z^2 s^2/M)=o(1)$. A common heavy packet has
probability at most $K_*^2/M=o(1)$. Call either defect bad.

The possible returned edges of a pair are the directed left-right slots with one endpoint in $H_i$
and one in $H_j$, in either assignment. Call two original pairs conflicting if they are identical
or if their sets of possible returned edges intersect. For a fixed pair at most $1+2K_*^4$ pairs
conflict with it, by choosing the two output vertices, the assignment, and the two preimages. This
count is independent of any actual label values.

Except with probability $2^{-\Omega(E_*)}$ over $G$, more than half its slots are nonbad and
conflict with no \emph{other} slot. Here is a tail bound that allows repeated pairs and high
multiplicities. The chance of at least $E_*/4$ bad slots is at most
$2^{E_*}\Pr[\text{bad}]^{E_*/4}$. If at least $E_*/4$ slots have a conflict, fix one neighbour for
each. Independently marking slots red or blue gives in expectation at least $E_*/16$ red slots
with a chosen blue neighbour. Thus some subset of blue slots witnesses this many hits. For a fixed
subset expose its pairs first. Each remaining independent slot hits the blue set with probability
at most $E_*(1+2K_*^4)/M^2=o(1)$. A union bound over blue sets and designated hitting sets costs
at most $4^{E_*}$. This proves the assertion by \eqref{eq:margins}. We may discard the bad-list
event at its actual probability, before making any key guesses.

For every good $G$ and \emph{every} returned list $G'$ of length $E_*$, at least one of the
surviving slots has at most one incident returned slot in its set of possible edges. Otherwise
more than $E_*$ slots would be needed, since these sets are disjoint. Select the first such
original slot in list order. This rule need not be run by either honest party. The location of the
slot depends on both lists and the wiring. The next step justifies use of this rule without
conditioning the two fresh input words on a future event.

\subsection{Comparing the original key with an independent one}\label{sec:replacement}

The comparison experiment samples the same words and list, uses a fresh uniform $\ell$-bit key for
encoding the payload, and runs the actual circuit. It rejects invalid returned headers. It decodes
using the fresh key on $Z'=Z$, and the actual $g(Z')$ otherwise. We show that its accepted channel
differs from the real accepted channel by at most
\begin{equation}\label{eq:independent}
 2^{-\Omega(E_*)}+2^{-\Omega(\lambda)} .
\end{equation}
The statement is about the decoded system with reference, not a claim to hide the key from the
whole physical output.

Fix a pure input with reference, a Hermitian test of norm one on the accepted message and
reference, and a good $G$. Sum over the candidate original slots surviving
Section~\ref{sec:choose}, keeping only the event that this slot is selected and the header is
valid. For each candidate fix all original words other than its two independent inputs
$X=X_i,Y=Y_j$. For each guessed encoding key $v_0$ and guessed decoding key $v_1$ prepare the
\emph{fixed} $v_0$-encoded payload, and use the accepting test pulled through the \emph{fixed}
$v_1$ decoder. We will compare the subweights with
\begin{equation}\label{eq:filters}
 \begin{array}{ll}
 \text{real}&
  \mathbf1[g(Z)=v_0]\big(F\mathbf1[v_0=v_1]+(1-F)\mathbf1[J=v_1]\big),\\
 \text{independent}&
  2^{-\ell}\big(F\mathbf1[v_0=v_1]+(1-F)\mathbf1[J=v_1]\big).
 \end{array}
\end{equation}
These are bounded filters, not normalized conditional probabilities. The sum over both guesses
recovers the two accepted expectations. We bound a difference before summing.

\paragraph{Separation of the circuit.} Run all vertices reached by neither input packet first.
They include any earlier processing of the fixed payload. The finite wires they supply, other
outputs, reference and remaining resource algebras constitute an arbitrary prior independent of
$X,Y$. Measure the returned classical coordinates produced in this part and make their labels
available to both later sides. This operation can be made here since they are terminal, and
conditioning on their values preserves independence of $X,Y$. The omitted part of the returned
list packet has at most $16\lambda s$ bits, less than $M\lambda/z$ eventually. Consequently the
already measured coordinates uniquely determine its only possible valid completion. If none exists
discard this summand. Check the candidate selection rule on this completion. At the end require
\emph{all} remaining list bits to match it. No actual label or guessed value depending on both
active inputs has been fixed in obtaining the public prior.

Assign $i$-only gates to Alice, and $j$-only and shared gates to Bob. Any output of a wire path is
assigned according to its last vertex, including direct returns. This is one-way communication of
$q_{ij}$ qubits from Alice to Bob. Implement it by teleportation with fresh Bell pairs, then use a
uniform public tape of $2q_{ij}$ bits as the proposed correction record, filtering Alice's
operations for consistency. For each tape we have two commuting local contractions. The whole
experiment with the filter, averaged over the tape, is the true subinstrument scaled by
$2^{-2q_{ij}}$. This identity follows for each Bell outcome by the usual matrix-unit teleportation
identity and the uniform guess. It holds with every further output test, with no assumption about
conditional probabilities. We restore the factor $2^{2q_{ij}}$ once, at the end.

For each remaining output packet there are three cases.

\begin{itemize}
\item If neither source is heavy, the outside bits already determine at most one candidate, as
fewer than $\lambda/(2z)$ bits were omitted. Each side checks its own returned bits.
\item If $i$ is heavy, Alice can determine the only possible valid candidate using the public
coordinates and her own. Bob's missing bits number at most $c_{ja}<\lambda/(4z)$. Alice can send
their predicted values for him to check.
\item If $j$ is heavy the roles reverse. There is no double-heavy packet.
\end{itemize}

The cross-check messages have total length at most the last two sums of \eqref{eq:bad-pair}. A
failed completion gives a local failure flag and arbitrary dummy labels. Requiring the flags and
all consistency tests is exactly validity. Candidate words can be computed locally \emph{before}
exchanging the missing bits. All checks also enforce the padding. In the original sum
\eqref{eq:aggregate} only one term involves both fresh inputs, since the selected pair is unique.
In the new sum at most one term involves both parties' candidate words. Thus the two sums have
precisely form \eqref{eq:reports}. The univariate contributions can be aggregated locally even if
their individual lists are long. The terms involving only public data may be put on either side.

\paragraph{Keeping the quantum output.} The previous reduction alone would not permit an arbitrary
joint test of the two sides' quantum returns in the header theorem. Let $Y_A,Y_B$ be the payload
outputs from the two active regions of gates. Each has at most $8\lambda s$ qubits (shared
descendants are reached from $j$). All other payload outputs are in the prior. For each local
contraction, include in its work the measured-word registers, consistency and all instrument
records, with no later classical cross-check imposed yet. View the map from the \emph{raw} $X$ or
$Y$ label as a column. Prepare its classical packet, retain an orthogonal label copy and run the
corresponding local strategy. Its return for purposes of the split is only $Y_A$ or $Y_B$. Raw
labels are uniform and independent of the current prior. The two columns commute across sides,
also with the public tape fixed. Use \eqref{eq:column}--\eqref{eq:split-bound} on each, at
\[
 r_*=\lfloor m_0/128\rfloor .
\]
For empty return the same formulas with $d_Y=1$ apply. The accepting isometry at $v_1$ satisfies
\eqref{eq:outer} on either return by \eqref{eq:margins}. Crucially it is fixed, even though the
labels specifying which branch to use are still to be tested.

Purifying each uniform label gives the prepared column $W$ of
Section~\ref{sec:single-block}. Before any diagonal tests, use
\eqref{eq:external-label} on each side with separate external labels
$C_A,C_B$. In the actual column the corresponding identity is
$d_X^{-1/2}\sum_x |x\rangle_C\otimes U_{yx}
=(R_{\widetilde X\to C}\otimes I)W_y$ in the local notation there.
Thus the actual and two-high amplitudes use the same final label
coordinates. Their difference can first be bounded without filters.
The low component on Alice, with Bob's whole prepared column, has
accepted norm at most $2^{-r_*/2}$ by \eqref{eq:split-bound}. The low component on Bob, with
Alice's high prepared column, has the same bound since the other prepared column is contractive
and can be applied first by commutation. Their sum is exactly the difference from the two-high
column. Now apply the same diagonal contractions on $C_A,C_B$ and the
work to both amplitudes. They commute with the fixed accepting decoder.
No filter is moved through a spectral projection. Retain local duplicates
if a measured label is to be dephased. Thus these
estimates hold with the square roots of either weight \eqref{eq:filters} and with the full success
predicate inserted. The two prepared high columns are contractions as well. The total expectation
error for both sides of \eqref{eq:filters} from deleting the low components is at most $8\cdot
2^{-r_*/2}$.

In the unfolded expression on the left of the second line of
\eqref{eq:external-label}, diagonal testing of the external labels gives
the same expectation as feeding independent classical $X,Y$ to the rows
$K_A,K_B$ after preparation and keeping the originals for \eqref{eq:filters}.
In this representation the two high preparations, including all payload returns, have
no dependence on either fresh label. The remaining rows never touch these returns. Their norms are
at most $2^{r_*/2}$ each. Divide by this bound and complete each contraction with a local failure
outcome. At the end multiply the successful expectation by $2^{2r_*}$.

The fixed Hermitian quantum test, pulled back through the decoder at $v_1$, now acts \emph{only on
prepared payload returns and reference}. It commutes with the remaining rows and all local
reports. Split the test into positive and negative parts. Apply each part's square root before the
remaining rows, giving a subnormalized prior of mass at most one, independent of $X,Y$. This
licenses the scalar two-word comparison~\eqref{eq:reports} for each part. All remaining
cross-check bits cost $O(\lambda/z)=o(\lambda)$. On returning to \eqref{eq:filters}, multiplying
the scaling factors and summing the guesses and candidate slots, the error for a good list is at
most
\begin{equation}\label{eq:word-cost}
 E_*\,2^{2\ell+2\lambda/z}
       \left(8\cdot2^{-r_*/2}
                    +2^{1+2r_*}2^{-m_0/8}\right)
                   =2^{-\Omega(\lambda)} .
\end{equation}
This uses $m_0=\Theta(\lambda)$ and $\ell=o(\lambda)$. Constants can be small. For the discarded
list event use at most twice its probability on the two original experiments. The bound is uniform
in the input, reference and test, proving \eqref{eq:independent}. Nothing here sums over a guessed
transcript of the \emph{header theorem} or over candidate values of the returned list. The small
teleportation factor is for actual shared gates in the wiring.

\subsection{The independent experiment with data-dependent headers}\label{sec:dependent}

Fix the original words and list. They are now independent of the data key. The equality and change
events and returned control may depend on the data. On equality the commutator argument of
Section~\ref{sec:single-block} applies with one modification. The equality and validity projection
on output header registers is independent of the data key as an operator and commutes with the
logical Paulis and the quantum decoder. Drop the projection when upper bounding the \emph{squared
norm of the commutator}. The unrestricted comparison is exactly the payload-only experiment with
fixed classical inputs, all other outputs kept as work. Use its bound $a_1$, then average the
original restricted amplitude over logical Paulis. This yields the identity comparison including
its correct subnormalization. It is not permissible simply to omit the flag in the accepted
channel.

On change, compare one block $C_i$ at a time as in Section~\ref{sec:single-block}. First run the
non-descendant gates of that block. The number of returned header coordinates still to be
supplied, across all packets, is at most $ws<\lambda/z$. Their complements thus uniquely determine
all candidate words and the list, or rule out acceptance. Work on the direct sum of the already
measured outside labels. On each summand test the aggregate inequality using the candidates.
Require the remaining bits to match the prescribed values by a \emph{local contraction on the
descendants}. Their only remaining quantum return is the reached payload $F_i$. When this is
empty, take $d_Y=1$ and retain the classical instrument. The accepting decoder on that block is
now fixed by the outside label. Invalid completions are given zero contraction.

A direct attempt to condition the tracial marginal on the entire outside header would charge
$h_{\rm all}s$ causal ancestors. The following estimate avoids this cost. Use \emph{all} local
outcomes $z_0$ for the affected header bits, with contractions $U_{z_0}$ obtained from the
descendants as an instrument, so $\sum U_{z_0}^*U_{z_0}\le I$. Use a separate split
\eqref{eq:column} for each $U_{z_0}$. The prepared columns satisfy
\begin{equation}\label{eq:orthogonal-labels}
 \sum_{z_0} W_{h,z_0}^* W_{h,z_0}\le I,\qquad
 \sum_{z_0} W_{l,z_0}^* W_{l,z_0}\le I,\qquad
 d_X^{-1}\operatorname{Tr}_X\sum_{z_0} U_{l,z_0}^* U_{l,z_0}\le I .
\end{equation}
The last inequality is the second one after unfolding. The individual operator norms of
$U_{l,z_0}$ are bounded by $L_r$. We do not use an operator norm bound $L_r$ for their stack.

Let $\Pi_{z_0}$ denote the outside label projection predicting $z_0$ with a valid changed control.
These are mutually orthogonal because completion is unique. Use the intermediate vector
\emph{before selecting any such projection}. Its marginal on $X=C_i$ and the descendants' boundary
and algebra is exactly tracial times a state by \eqref{eq:outer}, since $w(1+s^2)=o(u_0)$. It
suffices to pull back boundary tests alone. The fixed computational input packets are part of the
prior. In particular \eqref{eq:variance} holds on this vector. On the full pad, $X$ is completely
independent, including from the outside controls. Apply \eqref{eq:split-bound} for the selected
outcome conditional on each outside label, then sum with its marginal probability. The resulting
low probability is at most $2^{-r}$.

For the short-pad difference of this probability, group outside labels by their $5v$ matrix bits.
For each matrix tuple the accepting projection is a normalized stabilizer sum in which the
returned pad changes only the signs. For each term put the signs and the other output Pauli in
outside contractions $T_{z_0}$ supported on the corresponding orthogonal predictions, so $\sum
T_{z_0}T_{z_0}^*\le I$. Put
\[
 B_{z_0}=U_{l,z_0}^* M_Y U_{l,z_0},\qquad
 D_{z_0}=(\mathbb E_{\rm short}-\mathbb E_{\rm full})
                                      P_x^* B_{z_0} P_x ,
\]
where $M_Y$ is the term on the local payload output and $P_x$ the input block pad. On the
unconditioned intermediate unit vector $\psi$,
\begin{equation}\label{eq:with-labels}
 \begin{aligned}
 \left|\sum_{z_0}\langle\psi,T_{z_0}D_{z_0}\psi\rangle\right|
 &\le \left(\sum_{z_0}\|D_{z_0}\psi\|^2\right)^{1/2}
 \le \theta L_r .
 \end{aligned}
\end{equation}
Indeed \eqref{eq:variance} bounds the sum of squares by the evaluation of
$\theta^2 d_X^{-1}\operatorname{Tr}_X\sum B_{z_0}^*B_{z_0}$, which is at most $\theta^2 L_r^2 I$
by $B_{z_0}^*B_{z_0}\le L_r^2 U_{l,z_0}^*U_{l,z_0}$ and \eqref{eq:orthogonal-labels}. This costs
$2^{5v}$ for matrix tuples, with \emph{no} count of predicted strings or returned pads. We can use
\begin{equation}\label{eq:high-cost}
 \widehat a_2^2=2^{-r}+2^{5v}\theta L_r
\end{equation}
in the low deletion bound in both experiments.

For the high part prepare $W_{h,z_0}$ for each local outcome, at this stage still without
selecting an outside projection. Its prepared vector retains the tracial $X$ marginal times a
substate on the row's systems. The sum of the substate masses is at most one by
\eqref{eq:orthogonal-labels}. For each outcome the arbitrary decoded test controlled by the
outside label, including $\Pi_{z_0}$, is a single contraction on the prepared payload outputs,
untouched outputs, outside controls and reference. It commutes with $K_{z_0}$. Move the test to
the left and apply \eqref{eq:variance} to $K_{z_0}^* K_{z_0}$, costing $\theta 2^r$ times the
corresponding substate mass. Summation thus costs at most $\theta 2^r$. This uses an ordinary
classical sum over the measured local outcome, with fresh orthogonal records. Discarding the
records introduces no cross term.

This proves \eqref{eq:high-part} with $\widehat a_2$ for the controlled channel. Restore the full
circuit after each comparison. Once the data are fully depolarized the changed control uses no
secret data key, so the comparison is a positive replacement. Combining \eqref{eq:independent},
\eqref{eq:with-labels}--\eqref{eq:high-cost} and the equality estimate proves the analogue of
\eqref{eq:short-cost}. For $v=\mu/64,\ r=\lfloor\mu/3\rfloor$, the exponent of the second term in
\eqref{eq:high-cost} is at most
\[
 (5/64-1+1/6)\mu+O(\log n),
\]
and $\beta\le 2^{-\mu/64+O(\log n)}$. The entire error is $2^{-\Omega(\mu)}$, proving
\eqref{eq:initial}. This uses different cuts for the original word comparison and for each
data-pad comparison. All operations on split algebras used commuting columns, prior-state
restrictions, or local spectral projections.

For comparison, the simpler conditional argument works at $c<1/7$. Take $M\asymp n^{(1+c)/4}$,
$\lambda\asymp n/(Ms z^4)$, $\mu\asymp n^{(1-7c)/2}/z^{16}$. Then $h_{\rm all}s=O(n/z^4)$. Pulling
back the entire outside header projector together with the boundary still fits \eqref{eq:outer}.
The unmodified single-block estimate can then be used with each outside-label mass. The
improvement to $1/5$ uses \eqref{eq:orthogonal-labels}--\eqref{eq:with-labels}.

\subsection{Constant relative distance removes the logarithmic loss}\label{sec:distance}

\begin{result}[One selected slot]\label{thm:single}
Fix rational numbers $c,\delta$ with $0<c<1/5$ and $0\le\delta<(1-5c)/2$, and any $0<\xi<1$. With
the same full commuting adversary as in \eqref{eq:initial}, there is one uniform polynomial-time
family with
\begin{equation}\label{eq:one-slot}
 k\ge n-\xi n^{1-\delta},\qquad
    \epsilon\le 2^{-\Omega_{b,c,\delta,\xi}(n^{(1-5c)/2-\delta})} .
\end{equation}
\end{result}
The fixed-slack case uses $\delta=0$. Every strict positive $\delta$ in the indicated range gives
rate tending to one. The family has private coins, no preshared key and exact correctness. In
proving the bound take a smaller rational design slack if necessary.

Use the same field degree $z$ as in Section~\ref{sec:packets}. Concatenate each of the $2j$
evaluated symbols of a packet of $l\ge z$ bits with a binary code on $2^z$ symbols of length $8z$
and distance at least $z$. Select codewords greedily in lexicographic order. With $x=1/8$,
\[
 \sum_{i<z}\binom{8z}{i}\le x^{-z}(1+x)^{8z}< 2^{5z}.
\]
Even $2^z$ balls cannot exhaust the space. Enumeration is polynomial in $n$ since $z=O(\log n)$.
The packet has length at most $32l$ and distance at least $(j+1)z>l$. Exact membership and all
padding are still checked. Unique completion from a partial packet is only used in the proof. It
can be arbitrary on inconsistent inputs.

Keep the list and field operations \eqref{eq:aggregate}, and take
\begin{equation}\label{eq:single-lengths}
 \begin{gathered}
 e=(1-5c)/2-\delta,\quad a=(1+3c-2\delta)/4,\quad
 s=\lceil n^c\rceil,\quad M=2^{\lceil a\log_2 n\rceil},\\
 \lambda=\lfloor\alpha n^{1-\delta}/M\rfloor,\quad
 w=\lfloor\lambda/(4s)\rfloor,\quad
 \mu=E_* = 2^{\lfloor\log_2(\kappa n^e)\rfloor},\quad
 v=\mu/64,\quad u_0=\lfloor\xi n^{1-\delta}/(8z)\rfloor .
 \end{gathered}
\end{equation}
Here $\alpha\le\xi/512$ and $\kappa$ are fixed positive dyadics. Choose $\kappa$ last. The
following identities explain the balance.
\[
 a-2c=e/2>0,\qquad 2a-4c=e,\qquad 2a+c+e=1-2\delta .
\]
In particular $\mu=o(\lambda)$, $E_*\log M=o(M\lambda)$, and
\[
 \lambda s+w(1+s^2)=O(n^{1-\delta}s/M)=o(u_0).
\]
The data code still uses $l_0=\lfloor(n-h_{\rm all})/z\rfloor$, $N_0=l_0z$, $p=\lceil
N_0/w\rceil$. The total header length is at most $128M\lambda$, so the loss is at most
$128M\lambda+z+2u_0z+2v\le\xi n^{1-\delta}$ eventually. The number of blocks is $O(ns/\lambda)$
and hence
\[
 \ell/\lambda=O(ns\mu/\lambda^2)=O(\kappa/\alpha^2).
\]
The constants in the last estimate are absolute, including dyadic rounding. We need a small constant here.

In Section~\ref{sec:choose} use threshold $\lambda/4$ for heaviness. The row and column sums are
at most $64\lambda s$, so $K_*=256s$ suffices. Two active packets omit at most $128\lambda
s<M\lambda$ bits of the list. The two-packet completion arguments now use the distance $>\lambda$.
Equation~\eqref{eq:bad-pair} gives $\sum_j b_{ij}=O_b(\lambda s^2)$. Declare a pair bad for common
heaviness or $b_{ij}>\omega\lambda$, with a fixed small positive dyadic $\omega$. The bad-pair
probability is $O_b((1+\omega^{-1})s^2/M)=o(1)$. The conflict estimate becomes
\[
 E_*(1+2K_*^4)/M^2=O(\kappa).
\]
Make this at most $2^{-96}$ by the choice of $\kappa$. Eventually the bad-pair probability is at
most $2^{-64}$. The two tail estimates in Section~\ref{sec:choose} then give failure at most
$2^{-15 E_*}+2^{-4 E_*}$.

Finally $m_0>\gamma\lambda/200$. Choose $\omega$, then decrease $\kappa$ if necessary, so that
both $\omega\lambda$ and $\ell$ are at most $m_0/8192$. With this constant allowance in place of
the little-oh bounds of Section~\ref{sec:shift}, the extra reports still fit both directional
budgets, including the $\lambda$-bit transmission in the reverse case. Indeed
$2m_0+\omega\lambda+O(1)\le\min(\gamma\lambda,\lambda/4)$. Equation~\eqref{eq:shift} still gives
the error claimed in \eqref{eq:reports}, since $\ell+2-m_0/4\le -m_0/8-\Omega(m_0)$. In
\eqref{eq:word-cost} replace $2\lambda/z$ by $2\omega\lambda$. The total overhead in the exponent,
apart from $\log_2 E_*+O(1)$, is at most $m_0/2048$, below $r_*/2=m_0/256-O(1)$. Each local
payload return in that proof has at most $64\lambda s=o(u_0)$ qubits. In
Section~\ref{sec:dependent} the reached header bits are at most $ws\le\lambda/4$. This is below
every packet distance, and the marginal estimate uses only $w(1+s^2)=o(u_0)$. Thus
\eqref{eq:orthogonal-labels}--\eqref{eq:high-cost} apply without paying the full header length.
The list and payload terms are $2^{-\Omega(\mu)}$ and the word comparison term is
$2^{-\Omega(\lambda)}$, proving \eqref{eq:one-slot}.

\subsection{Using several entries of the list}\label{sec:several}

A further improvement at smaller depth coefficients comes from recovering a vector of independent
field elements from many usable slots. A slot can stay fixed under tampering. Replacing its value
only in the encoder would then destroy exact recovery even on the identity channel. The
construction below copies a new value on just the corresponding fixed return. A linear map handles
an unknown set of such copies. A nonlinear map deals with a possible additive difference after
this linear map.

\begin{result}[Several selected slots]\label{thm:several}
Put
\[
 A=(1+2c-2\delta)/3,\qquad B=2A-4c,\qquad
 e_2=\min\{B,\,1-6c-2\delta\}.
\]
For rational $c,\delta$ with $c>0$, $\delta\ge0$ and $e_2>0$ and fixed $0<\xi<1$, in the full
model of \eqref{eq:one-slot} there is a uniform exactly correct family with
\begin{equation}\label{eq:many-slots}
 k\ge n-\xi n^{1-\delta},\qquad
       \epsilon\le 2^{-\Omega_{b,c,\delta,\xi}(n^{e_2})}.
\end{equation}
\end{result}
At fixed slack this gives the power $(2-8c)/3$ up to $c=1/10$, and $1-6c$ from $1/10$ to $1/6$
exclusively at the right endpoint. Use the better of \eqref{eq:one-slot} and
\eqref{eq:many-slots}. The improvement in \eqref{eq:many-slots} over \eqref{eq:one-slot} is strict
for $0<c<1/7$ at fixed slack. The admissible range of $c$ for \eqref{eq:one-slot} is larger.

\subsubsection{Lengths and the list law}

Use \eqref{eq:single-lengths} with the exponent $A$ in place of $a$ for $M$. Keep the
constant-distance packets, $\alpha,s,z,\lambda,w,p,u_0,l_0$ and $N_0$ as in
Section~\ref{sec:distance}. Now take $E_*$ to be the largest dyadic integer at most $\kappa n^B$,
and $\mu$ the largest dyadic integer at most $\kappa' n^{e_2}$, with $v=\mu/64$. Constants will be
selected in order. In particular
\[
 \frac{M}{s^2}=\Omega(n^{B/2}),\qquad
 1-\delta-A-B=2c+\delta>0,\qquad
 \lambda s+w(1+s^2)=o(u_0).
\]
Thus $E_*\log M=o(\lambda)$. The list still occupies one protected packet padded to $M\lambda$ raw bits.

Require both the original and the returned list to have degree at most
\[
 D_* =16\max(1,E_*/M)
\]
on each of the two sets of $M$ vertices, counting occurrences. This is integral. Generate the two
endpoint streams separately. For a new endpoint take the first unsaturated vertex in $E_*$
independent uniform trials, defaulting to the least unsaturated vertex if all fail. There are
always at most $M/16$ saturated vertices. Each conditional point probability is at most
$16/(15M)+16^{-E_*}\le 2/M$ eventually. Consequently probabilities of arbitrary list events are
bounded by $4^{E_*}$ times their probabilities under the independent list law. This is a
bounded-time procedure with no failed encoding. Returned list validity includes the degree test.

Use the same heavy relation $K_*=256s$ and bad-pair cutoff $\omega\lambda$ as in
Section~\ref{sec:distance}. Choose $\omega>0$ small and then $\kappa>0$ small enough that
$E_*(1+2K_*^4)/M^2\le 2^{-384}$ eventually. The bad-pair probability for a uniform pair is
eventually at most $2^{-192}$. Apply the argument of Section~\ref{sec:choose} at thresholds
$E_*/8$ for bad slots and $E_*/8$ for slots with a conflict. In the coloring argument some
$E_*/32$ slots hit a blue set. Including the density ratio just proved, the exceptional
probability is at most
\[
 4^{E_*}\left(2^{E_*}2^{-192 E_*/8}+4^{E_*}2^{-384 E_*/32}\right)
 \le 2^{-7E_*}
\]
eventually. On a good list more than $3E_*/4$ slots are nonbad and conflict-free. For \emph{every}
valid returned list at most $E_*/2$ of these have two or more possible returned interactions.
Select the first $E_*/4$ of the others. Denote this set by $S$. It depends just on the wiring and
the two lists. Invalid lists give rejection.

\subsubsection{Deriving the key}

Put $r_0=E_*/8$. Let $u$ be the largest power of two at most
\[
 \zeta\lambda/(K_* D_*).
\]
Here $\zeta>0$ is a small fixed dyadic. By the length estimates below $u$ grows as a positive
power and $E_*\le 2^u$. Use the same $f$ as in Section~\ref{sec:shift}, taking $2u\le m_0$ of its
bits as two field elements $a_i,b_i$ at the endpoints of slot $i$. The subscript is a \emph{slot
number}, not a vertex. Choose distinct public $\alpha_i\in\mathbb F_{2^u}$. Define
\begin{equation}\label{eq:slot-map}
 P_i=a_i+\alpha_i b_i,\quad
  T=\sum_{i=1}^{E_*}(1,\alpha_i,\ldots,\alpha_i^{r_0-1})^{\mathsf T}P_i,
  \qquad K=\pi_\ell(T^7).
\end{equation}
The input of $f$ is the pair of raw words in that slot, with the same function at all slots.
Identify the binary coordinates of $T$ with a field of degree $d_*=r_0u$ for the last power. Both
degrees are dyadic. The decoder computes the corresponding values $P'_j,T',K'$ using the returned
words and list. It uses the same payload checks as before. Correctness is exact.

We require $\ell=5v+2p\mu\le d_*/32$. Indeed $p=O(ns/\lambda)$ and, for the fixed constants already chosen,
\[
 d_*=\Theta\!\left(\frac{\lambda}{s}\min(E_*,M)\right),\qquad
 \frac{d_*}{p}=\Omega\!\left(n^{1-2\delta-2A-2c+\min(A,B)}\right)
                =\Omega(n^{e_2}).
\]
For $A\le B$ the last exponent equals $B$ and for $B\le A$ it equals $1-6c-2\delta$. Also $u$ has
exponent $1-\delta-A-c-\max(0,B-A)>0$, as follows from $B<1-\delta-A$ and $A>2c$. Choose $\kappa'$
small after $\zeta$ to obtain the required inequality. The rate calculation is unchanged since
$\mu=o(\lambda)$.

\subsubsection{Replacing the selected entries}

Fix good $G$. For purposes of the proof only, branch on the \emph{value of the entire returned
list}. This costs at most $M^{2E_*}=2^{o(\lambda)}$ in the comparison to follow. In each branch
insert its list-membership test, with no normalization. Thus $S$ is fixed before any replacements.
We will sum the resulting ideal branches exactly.

For $i\in S$ call the slot fixed if its unique possible returned interaction exists, is at slot
$i$, has the forward assignment of heavy owners, and both returned raw words there equal their
respective originals at slot $i$. This predicate need not test any other labels. Replace the
\emph{encoder entry} $P_i$ by an independent uniform $u$-bit $R_i$, and the \emph{decoder entry}
$P'_i$ by that same $R_i$ when fixed. Leave $P'_i$ actual otherwise. Never change the stored
packets or the tests of their labels. Do this successively for the $2r_0$ selected entries. Each
step costs $2^{-\Omega(\lambda)}$ on the accepting subchannel in the branch.

Here are details of the one-step bound. Fix all the other original source words and all earlier
independent values. The active words $X,Y$ are independent. The pair is unique in $G$ since the
slot is conflict-free. Of the original projected entries other than $i$, at most $2D_*$ depend on
$X$ or $Y$, each unilaterally. Use the separation and completion in Section~\ref{sec:replacement}
for the return. At most $2K_*D_*$ returned slots have an endpoint in either heavy set, by the
imposed degree limit. All the other candidates are determined by public outside coordinates, with
separate local consistency checks. Of those touched slots at most one involves both owners. All
remaining projected entries can be computed unilaterally, even when both endpoints are held by the
same owner.

The fixed predicates of earlier replacements can also be checked with short reports. Only a slot
incident to an active original word or an owned returned word can have a nonpublic predicate. If
an earlier slot uses the active word $X$ and can be fixed, its returned first endpoint must be
heavy for that same source, hence owned by Alice. She checks equality locally. The same argument
puts a comparison to $Y$ at Bob. All other original words are public in this step. The test of two
local equalities costs two bits. This observation prevents a hidden transmission of a long word
for every previous replacement.

For precision set $L_*=4+2D_*+2K_*D_*$. Guess the variable \emph{projected} entries needed for
encoding, the touched projected returns and the variable predicate bits. Use at most $8L_*(u+1)$
guessed bits, counting the active original entry and the optional returned entry as well.
Previously replaced inputs are already fixed. The new independent experiment averages a fresh
$R_i$ at the active input. On a fixed active return it uses this value there too. Equivalently
guess the active value used and apply its uniform weight in that experiment. On the real side
filter the guess by the true active projection. On either side filter every other guess for
consistency, with the return of any fixed earlier slot set to its earlier independent value.

For each guess the encoding key is fixed \emph{before} running the circuit. The untouched return
entries determined by the outside coordinates can be computed after running the gates reached by
neither active word. For each resulting outside record the decoding key is fixed too. We restrict
the selected returned list by testing all its coordinates. The remaining short validity checks use
at most $\omega\lambda$ bits by \eqref{eq:bad-pair}. Teleportation and the two prepared columns in
Section~\ref{sec:replacement} work for this test with the very same norm bounds. In particular
each active payload return has at most $64\lambda s=o(u_0)$ qubits. The fixed acceptance test
passes to the prior after the two high preparations. It remains to compare scalar filters of the
reports. Send the unilateral reports and success bits to Bob. Their length apart from validity and
a possible reverse word is at most $8L_*(u+1)$.

For a forward optional interaction at slot $j$, invoke the directional primitive on that pair of
returned words. On a changed pair the projected return is known in its comparison, and the
original projection becomes uniform. On an unchanged pair the two projections are $a+\alpha_i b$
and $a+\alpha_j b$ on the same input to $f$. For $j\ne i$ these are exactly independent uniform
elements in the comparison, since the two linear forms are independent. For $j=i$ the slot is
fixed, precisely the case where the independent value is copied. In a reverse interaction Alice
transmits the single $\lambda$-bit argument to Bob as in Section~\ref{sec:shift}, so that the
returned projection is known to him. Use unchanged dummy returns for the primitive in this case
and when there is no optional term. There is no fixed active slot in these last two cases. The
retained information here includes the other reports and the local flags. It need not include the
entire raw value of the optional term on an unchanged pair. The test on that pair uses only its
projected entry and the equality flag. Applying the primitive on each side of the desired
comparison therefore costs at most $2\cdot2^{-\gamma\lambda}$. In particular a small marginal bias
of order $2^{-u}$ would be inadequate for this step. The projections used here are exactly
independent in the uniform experiment.

Choose $\omega$ and $\zeta$ small enough that $2\omega\lambda+8L_*(u+1)\le m_0/2048$ eventually,
possible since $L_*=O(K_*D_*)=o(\lambda)$. This fits the directional allowances even with the
reverse word. The proof of \eqref{eq:word-cost}, with these guesses and reports, now bounds each
step by
\[
 2^{2\omega\lambda+8L_*(u+1)}
 \left(8\cdot 2^{-r_*/2}+2^{2+2r_*-\gamma\lambda}\right)
                =2^{-\Omega(\lambda)},\qquad r_*=\lfloor m_0/128\rfloor .
\]
The factors from all $2r_0$ steps and all possible returned lists are absorbed. The bad original
list was removed before this argument.

\subsubsection{Summing the branches}

There is a potential conditioning problem here. $S$ was chosen using a future output, and the
fixed predicates can depend on the payload. To see what the replacements accomplish, fix the
original words and list, and examine one valid string $y$ of all returned labels. For this
calculation $S$ and the fixed subset $I\subseteq S$ are determined. Write $J=S\setminus I$. The
vector $T$ is now uniform because any $r_0$ columns in \eqref{eq:slot-map} are independent by
Vandermonde. For each $T$ the physical substate with outcome $y$, including the reference, depends
on these new variables \emph{only} through the key $\pi_\ell(T^7)$ used for encoding. The
averaging identities below are identities before multiplying by this substate. They make no
assertion of uniformity conditional on observing $y$.

\begin{itemize}
\item If $|J|\ge r_0$, all the new values on $I$ are independent of $T$. Thus the decoder can use
fresh independent values on $I$ and the actual entries elsewhere. Its resulting key is sampled
from a law depending just on the specified classical labels and the wiring.
\item If $|J|<r_0$, there are at least $r_0$ fixed slots. All the new values on $J$ are
independent of $T$. The difference $T'-T$ contains no new value on $I$, by cancellation. Compute
this difference $\Delta_y$ with fresh independent values on $J$ in the encoder sum, the actual
projected returns at these slots, and the actual terms outside $S$. Thus $T'=T+\Delta_y$ with the
shift sampled independently of $T$ in this identity. On zero shift use the original key. On
nonzero shift use \eqref{eq:shift} in degree $d_*$.
\end{itemize}

In detail, \eqref{eq:shift} gives error $b_*=2^{\ell+2-d_*/4}$ on a single key and on every
nonzero-shift pair. For each individual first key, the distance of its joint row to its actual
marginal times uniform is at most $2b_*$. Its marginal is at least $2^{-\ell}-b_*$. Thus the
conditional second-key error is at most $2^{\ell+2} b_*$ eventually, uniformly over the first key
and the shift. This is $2^{-\Omega(d_*)}$. It can be multiplied by the actual trace of each
physical substate at the given first key and then summed, since for that key the sum over all $y$
has mass at most one. Replacing the common first-key marginal by uniform costs at most $b_*$ once.
No multiplicity of possible labels occurs in either error.

We have obtained a single independent experiment with a uniform encoding key. On a classical event
it decodes with that same key, and otherwise uses a key sampled using only independent coins and
the original and returned labels. This is the form required in Section~\ref{sec:dependent}. Indeed
fix the extra coins when predicting the control from outside labels, and use the event as the
key-independent flag in the commutator bound. All data-block omissions are below the packet
distance. The data calculation costs $2^{-\Omega(\mu)}$, the list failures cost
$2^{-\Omega(E_*)}$, and the other comparisons cost $2^{-\Omega(\lambda)}+2^{-\Omega(d_*)}$. This
proves \eqref{eq:many-slots} because all four scales dominate $n^{e_2}$. At no point does the
encoder have to predict the returned list.

\subsection{Choosing the list once}\label{sec:fixed}

\begin{result}[A single public list]\label{thm:fixed}
For every fixed depth and arity, the full commuting model admits deterministic uniform code
descriptions, private encoding coins, rate at least $1-\xi$ and \emph{pure exponential error}.
More quantitatively let
\[
 s=\max\{s_{\min},b^d\},\qquad s^9\log n=o(n).
\]
At fixed $\xi>0$ there are polynomial-size codes in this model with
\begin{equation}\label{eq:public-list}
 k\ge(1-\xi)n,\qquad
                 \epsilon\le 2^{-\Omega_{b,\xi}(n/s^8)}.
\end{equation}
Supply the public sampler with $1^n$ and the depth budget $d$ (or $s$),
or compute the budget in polynomial time from $1^n$. The sampler runs
in polynomial time and succeeds with probability at least $1-2^{-\Omega_{b,\xi}(s^8)}$.
The good description is fixed before tampering and the error bound refers to each good
description. For a polynomial-time computable depth budget the choice is deterministic uniform
when $s^8\log s=O(\log n)$. For general $s$ in \eqref{eq:public-list} the proof gives a nonuniform
choice or randomized public selection. In particular for fixed rational $0<c<1/9$ it gives the
power $1-8c$ at depth $\lfloor c\log_b n\rfloor$ with this qualification. At $c=1/512$ this power
is $63/64$. The selection guarantee matters when comparing with a uniform construction.
\end{result}

\subsubsection{A binary outer code with linearly many tracial coordinates}

For $s=n^{\Omega(1)}$, the outer Reed--Solomon construction suffices in the argument below. To
include fixed $s$, we need \eqref{eq:outer} on an arbitrarily small fixed \emph{linear} fraction
of individual bits. We supply the coding details. At every fixed slack $\rho>0$ and budget $N$,
one can reserve at most $N$ bits for a stabilizer isometry carrying at least $(1-\rho)N$ qubits,
with \eqref{eq:outer} on any $\eta_\rho N$ active bits for some $\eta_\rho>0$, eventually. Unused
padding is ignored. We use the genus bound for the Garcia--Stichtenoth tower~\cite{GS} and
Riemann--Roch. Below we give the finite linear-algebra algorithm for constructing a basis. The
classical packets use a separate field degree.

Choose a sufficiently large fixed power of two $q$, and set $z=2\log_2 q$. Over $\mathbb F_{q^2}$
start with $x_1=x$ and use
\[
 x_{i+1}^q+x_{i+1}=\frac{x_i^q}{x_i^{q-1}+1}.
\]
At level $j$ the genus $g\le q^j$, there is a unique rational place $P$ above infinity, and
$l=(q-1)q^j$ split evaluation points over $x\notin\mathbb F_q$. Indeed the right side has a simple
pole at infinity at each step, giving total ramification and the next simple pole. At the
indicated finite places it is the norm divided by the trace, a nonzero subfield element, giving
$q$ unramified choices outside the subfield. Choose $1/(q-1)\le\rho/256$ and $1/q^2\le\rho/64$,
taking $0<\rho<1$. Put $v_0=\lfloor\rho l/32\rfloor$.

The evaluation of $\mathcal L(2v_0P)$ has distance at least $l-2v_0>1$ by pole counting. Its dual
therefore projects onto every individual coordinate. A uniform word of this dual has at most
$l/q^2$ zeros in expectation. Choose such a word $a$ by conditional expectation, setting
coefficients in a basis one at a time. Ignore its zero positions. On the remaining positions
evaluate $\mathcal L(v_0P)$ and multiply coordinate $i$ by $\sqrt{a_i}$. The resulting row space
is self-orthogonal because products of two functions lie in $\mathcal L(2v_0P)$. Projection onto
any $v_0-2g+1$ nonzero positions is surjective by Riemann--Roch applied before and after
subtracting those places. Thus the CSS proof of \eqref{eq:outer} in Section~\ref{sec:layout}
applies to any such set of symbols. There are at most $v_0+1$ check rows of each type.

Take the largest level with $zl\le \rho N/8$ and use $\lfloor N/(zl)\rfloor$ parallel copies. The
unused remainder is at most $\rho N/8$, and the zero positions and the two sets of checks cost at
most $(q^{-2}+2(v_0+1)/l)N$. This gives the stated rate. Since $zl>\rho N/(8q)$, even an arbitrary
scattering of $\eta_\rho N$ bits meets at most $v_0-2g+1$ positions per copy for sufficiently
small fixed $\eta_\rho$.

For clarity, uniformity can be obtained without an oracle for divisors. Let $m=q^{j-1}$ be the
degree over the rational field. Use the monomials in $x_2,\ldots,x_j$ with each exponent below
$q$. Each variable has pole divisor of degree at most $m$, by the degree bound in either variable
of each successive equation. Finite poles occur only over $x\in\mathbb F_q$, as is also clear from
the split fibers. With $J=jqm$, multiplying each monomial by $(x^q+x)^J$ gives a basis $b_i$
integral away from infinity, with pole orders there at most $H=J+qJm$. The trace matrix of the
$b_i$ is invertible by separability and has polynomial entries of degree at most $2H$. In fact the
trace of a function regular away from $P$ of pole order at most $h$ has degree at most $\lfloor
h/m\rfloor$, by unique total ramification. The trace dual basis $b_i^\vee$ has each pole order
bounded by $B_0=H+2H(m+1)^2$, by the cofactor formula.

For $e\ge0$ take the span $W(e)$ of $x^a b_i^\vee$ for $0\le a\le\lfloor(e+H)/m\rfloor$. It
contains $\mathcal L(eP)$ by tracing against the $b_i$. Finite pole orders on $W(e)$ are bounded
by $B_0$ and that at infinity by $e+H+B_0$. For the least power $p_0$ of $q^2$ exceeding
$H+B_0+1$, the linear test $f\in W(e),\ f^{p_0}\in W(p_0e)$ cuts out exactly $\mathcal L(eP)$. A
forbidden pole would violate one of the two bounds. All dimensions and degrees are polynomial for
$e\le 2v_0$. To form the multiplication tables, reduce the tower equations successively over the
rational field, solving for the denominators at the preceding level. The reduced coefficients for
$b_i b_j$ are the inverse trace matrix applied to traces of triple products of degree at most
$3H$. This bounds the reduced degrees at every level, also after undoing the common basis scaling.
Each level uses bounded powers for fixed $q$ and polynomial-sized systems, with fractions reduced
between levels. For the power test one can clear a common denominator for the table and initial
entries, so degrees grow at most linearly in $p_0$ times a polynomial. At the split points the
monomial evaluation matrix is invertible by successive Vandermonde interpolation and the scaling
is nonzero, hence the trace dual basis is evaluable there. This proves polynomial-time generation.

\subsubsection{A list good for every wiring}

Fix the small constants in the one-step argument of Section~\ref{sec:several}. Let $M$ and $E_*$
be the least powers of two above or equal to $C_2s^6$ and $C_1 M s^2$, respectively. Choose $C_1$
large first, then $C_2$ much larger. Use the capped sampler of Section~\ref{sec:several}. We claim
a list can be chosen so that \emph{for every} relation of heaviness of maximum row and column
degrees $K_*=256s$, fewer than $E_*/8$ slots have conflicts, including duplicate pairs. For a
fixed relation the bound $E_*(1+2K_*^4)/M^2\le 2^{-384}$ follows by increasing $C_2$. The conflict
estimate including the density ratio is at most $2^{-8E_*}$. There are at most $(2M+1)^{2M K_*}$
relations, by listing the images of each source with blank entries. The logarithm is $O(Ms\log
M)=o(E_*)$ as $s\to\infty$. Increase the fixed $s_{\min}$ so the union bound is at most
$2^{-7E_*}$ throughout. This property can also be tested exhaustively. Enumeration of all lists
and relations takes $2^{O(s^8\log s)}$ operations.

Now fix such a list \emph{publicly}, use it for both sums in \eqref{eq:slot-map}, and store no
list packet. For any actual circuit the number of bad \emph{distinct pairs} is at most
$C_{b,\omega} M s^2$ by summing \eqref{eq:bad-pair} and counting common heavy neighbours. In fact
the row sum of $q_{ij}$ is at most $128\lambda s^2$ by summing the forward wire counts, and the
two other sums together are at most $128K_*\lambda s$. Counting common heaviness adds at most
$K_*^2$ pairs per row. Choose $C_1$ so the bad distinct pairs number at most $E_*/8$. Every
conflict-free slot occurs just once. Consequently there are always enough usable slots, with no
bad-list term in the coding error and no branching on different returned lists. This argument
requires no independence between the circuit description and the public list.

\subsubsection{Final scales}

Use $\lambda=\lfloor\alpha n/M\rfloor$ with fixed $\alpha\le\xi/512$. The packet field degree is
still of order $\log n$. Use the preceding binary outer code on the available data budget with
$\rho=\xi/4$. Partition its active qubits at $w=\lfloor\lambda/(4s)\rfloor$. Both $64\lambda s$
and $w(1+s^2)$ are $O(n/s^5)$, which fit its tracial allowance after increasing $s_{\min}$. The
missing header bits are still below every packet distance. Now
\[
 p=O(s^7),\qquad D_*=O(s^2),\qquad
 u=\Theta(n/s^9),\qquad d_*=\Theta(n/s).
\]
Take the largest dyadic $\mu\le c_* n/s^8$, with $c_*>0$ sufficiently small, and $v=\mu/64$. The
key length satisfies \eqref{eq:pad-length} and $\ell\le d_*/32$, and the rate loss from headers,
checks and tags is below $\xi$. We have $u/\log n\to\infty$, so the slot projections exist, the
fixed report overhead is absorbed and the sum over single-entry comparisons costs
$2^{-\Omega(\lambda)}$. The final averaging and data calculation of Section~\ref{sec:several} cost
$2^{-\Omega(d_*)}+2^{-\Omega(\mu)}$. This proves \eqref{eq:public-list}. For $s=n^{\Omega(1)}$,
$s^5\gg\log n$ and even the single Reed--Solomon column has sufficient tracial allowance. For
constant $s$ the list search is finite independent of the block length. All constants here are
existence constants and the enumeration is impractical even in the constant-depth case.

\paragraph{Isolated headers.} The same outer code also gives a uniform refinement of
\eqref{eq:isolated} when the headers are isolated. Allocate the two headers as in
\eqref{eq:isolated}, use the binary outer code above at slack $\xi/4$, and choose
$w=\lfloor\eta_{\xi/4}(n-2H)/(1+s_b^2)\rfloor$. Then $p=O_\xi(1+s_b^2)$ and \eqref{eq:reach} fits
\eqref{eq:outer} exactly. With $v=\mu$ and the key and tag bounds of Section~\ref{sec:layout},
\eqref{eq:short-cost} gives error $2^{-\Omega_\xi(n/(1+s_b^2))}$ whenever $(1+s_b^2)\log n=o(n)$.
This still uses the isolation assumption.

\subsection{Limits of the list parameters}\label{sec:exponents}

In the single-entry construction of Sections~\ref{sec:shift}--\ref{sec:distance} let
$s=n^{c+o(1)}$, $M=n^{a+o(1)}$, $\lambda=n^{l+o(1)}$ and let $n^{e+o(1)}$ be the common lower
scale sought for the error exponent in the list and the data estimates. The \emph{particular
sufficient tests} for that construction impose
\begin{equation}\label{eq:constraints}
 l\le1-a,\qquad e\le2a-4c,\qquad e\le 2l-1-c.
\end{equation}
The first inequality counts storage. The second uses $E_*s^4/M^2$ bounded and enough list slots to
give an exponent of this order via the bad-list estimate. The last follows from $w=O(\lambda/s)$,
at least order $n/w$ independent pads, and a total pad seed of order at most $\lambda$. Therefore
\[
 e\le \min(2a-4c,1-2a-c)\le(1-5c)/2 .
\]
The intersection $a=(1+3c)/4$ is the optimum of this calculation, attained without a logarithmic
loss by \eqref{eq:one-slot}--\eqref{eq:single-lengths}. If the header budget is reduced to
$O(n^{1-\delta})$, substitute $l\le 1-\delta-a$ to obtain the optimum $e=(1-5c)/2-\delta$ of these
tests, also attained in \eqref{eq:one-slot}. The conditional marginal argument of
Section~\ref{sec:dependent} would add $l\le1-a-c$ and give $(1-7c)/2$. These optimizations are
exact for the displayed inequalities only. They do not imply that an arbitrary coding theorem
cannot reach linear exponent. The communication isolation in \eqref{eq:isolated} is an extra
restriction, absent from \eqref{eq:initial}.

Equation~\eqref{eq:many-slots} avoids the last constraint in \eqref{eq:constraints} by supplying
several new values. Write $B$ for the power of the list length. With fixed slack it uses $B\le
2a-4c$ and attains a power given by the smaller of $B$ and $1-2a-2c+\min(B,a)$. Thus the two upper
bounds $e\le\min(2a-4c,1-a-2c)$ and $e\le 1-6c$ hold for these budgets. Their joint optimum is
$\min((2-8c)/3,1-6c)$ by intersecting the increasing and decreasing lines. The construction sets
$a=(1+2c)/3$. Its list length satisfies $B<1-a$, allowing the sum over the returned list. The
$1/10$ breakpoint is where $B=a$. At $1/7$ the power crosses that of \eqref{eq:one-slot}. These
are bounds on the respective proofs.

For a fixed public list, bad pairs can be charged by their \emph{distinct} count $O(Ms^2)$, while
the conflict probability test asks for $E_*s^4/M^2$ small. Taking $E_*$ a sufficiently large
multiple of $Ms^2$ and $M$ a still larger multiple of $s^6$ fits both requirements. The list
failure term then belongs to the process of choosing a public code. It is absent from the error on
any successful choice. Averaging over a fresh unverified list inside every encoding would
reintroduce that term. For $s=n^c$ the guarantee in \eqref{eq:public-list} for a good list has
exponent power $1-8c$, whereas this sampling analysis only bounds selection failure by
$2^{-\Omega(n^{8c})}$. The exhaustive search used at constant depth is superpolynomial for every
fixed $c>0$. At $c=1/512$ the resulting power is $63/64$ for a good draw. Theorem~\ref{thm:a}
supplies a deterministic uniform description and logarithmic decoding depth at the smaller
coefficient $c_A$. No fractional-log converse follows from this loss.

In the computational proof only a small generator seed must fit. The two restrictions $a>2c,\ a<1$
leave an interval exactly when $c<1/2$. At or above half a logarithm the present worst-case
overlap estimates no longer supply that interval. The use of LWE here supplies stretch. It implies
no lower bound in this argument for parallel evaluation of the honest algorithms.

\section{Computational arbitrary wiring up to half the logarithm}\label{sec:half}

\begin{result}[Computational arbitrary wiring]\label{thm:computational}
Under the decisional LWE assumption of Section~\ref{sec:generator}, for every fixed $c<1/2$ there
is a uniform, exactly correct, computational quantum non-malleable code of rate tending to one for
arbitrary wiring of depth at most $c\log_b n$. There is no cut restriction here. The computational
quantifiers and the distinction between statistical commuting comparisons and efficient reductions
are those of Section~\ref{sec:cutcode}. The code is parameterized by the LWE security parameter.
This is not an assumption of sequential hardness for LWE.
\end{result}

Take $c$ rational and positive, using a larger rational coefficient for smaller bounds. Put
\[
 a=(1+2c)/2,\quad \delta=1-a>0,\quad
 M\asymp n^a,\quad \lambda=\lfloor n/(Mz^4)\rfloor,\quad
 E_*=\lfloor n^{\delta/2}\rfloor ,
\]
where $M$ is the least power of two at least $n^a$, $s=\lceil n^c\rceil$ and
$z$ is the least power of two at least $\log_2(8n)$. Let the LWE parameter be $\nu$ and take
$n=\nu^C$ for a fixed integer $C$ with $C\delta>2$. By \eqref{eq:seed-length} the seed has length
$\ell=O(\nu^2\log\nu)=o(\lambda)$ and $\nu=o(n)$. The lengths have successive ratio tending to
one. The relevant margins are
\[
 M/s^2=\Omega(n^\delta),\qquad
   E_*s^4z^4/M^2=O(n^{-3\delta/2} z^4),\qquad
   \lambda s=O(n^{1/2}/z^4).
\]
Store the same header and list as in Section~\ref{sec:packets}, deriving only the generator seed
$g(Z)$. Use the fixed outer CSS code of Section~\ref{sec:layout} with $u_0=\lfloor l_0/z\rfloor$,
and inside it use the two tags of Section~\ref{sec:cutcode}, each of width $\nu$. The expanded key
specifies the three full matrices and a \emph{full Pauli pad over the entire outer physical data
block}. This rate tends to one since $h_{\rm all}=O(n/z^4)$, $u_0/l_0\to0$ and $2\nu/n\to0$. Exact
recovery is immediate.
In particular $k=(l_0-2u_0)z-2\nu$, and the output length of the generator is
$2\nu k+\nu^2+2N_0$. This is polynomial in $\nu$ for the chosen $C$.

Use the independent preparation and the two games of Section~\ref{sec:generator}.
The argument through \eqref{eq:word-cost} uses only the outer tracial property on at most
$8\lambda s$ bits, the short length $\ell$ of the guessed value, and the three displayed margins.
In particular it never guesses the expanded string. The proof therefore gives
\eqref{eq:independent} in the full $\qc$ model for every deterministic expansion. In the
independent experiment replace the expansion of the fresh seed by uniform as in
Section~\ref{sec:cutcode}. The reduction computes $Z,Z'$ itself, and uses the returned seed's
actual expansion only on aggregate change. It needs neither to find the selected edge nor to
execute any spectral projection.

On change, full pad averaging gives an exact positive replacement even when the header was
produced from the data. On equality, restrict the operation to equality before the key average.
This subinstrument is independent of the uniform expansion as a map on the padded data. Twirling
cancels distinct Pauli terms. A physical Pauli either fails the outer code, acts as a scalar
there, or induces a nonidentity inner Pauli. Only the last case can pass incorrectly, with
probability at most $2^{-\nu}$ by \eqref{eq:syndromes}. The efficient dummy experiment of
Section~\ref{sec:cutcode} with delivery on aggregate equality and successful verification
runs the strategy once. The equality test compares $Z,Z'$ even
when different aggregates give the same numerical seed. Every other
outcome returns the literal dummy output, including failure.
The sampler consequently has distinguishing gap at most
\[
 O(2^{-\Omega(E_*)}+2^{-\Omega(\lambda)})
                       +\operatorname{Adv}_{\rm gen}+2^{1-\nu}.
\]
The full uniform pad eliminates the need for \eqref{eq:with-labels} and the condition
$ws<\lambda/z$, which permits the larger depth coefficient.
Every term in the displayed distinguishing bound is negligible in $\nu$ under the stated
assumption. The conclusion concerns efficient preparations and tests, with no claim of negligible
diamond distance against general commuting resources.

\section{Rate one below the single-output light-cone depth}\label{sec:scattered}

\begin{result}[Arbitrary wiring below the light-cone depth]\label{thm:subcone}
Fix a gate arity $b\ge2$ and $0\le c<1$. In the full commuting-operator
model $\qc$ of Section~\ref{sec:gates} there are uniform polynomial-time
public keyless codes on $n$ qubits with $DE=\iota$ exactly and
\begin{equation}\label{eq:subcone}
 \begin{gathered}
 k=n-o(n),\qquad k/n\longrightarrow1,\\
 \sup_{T:\,d(T)\le c\log_b n}\ \inf_{0\le p\le1,\,\sigma}
 \|DTE-p\iota-(1-p)R_\sigma\|_\diamond
       \le 2^{-\Omega(n^\zeta)}
 \end{gathered}
\end{equation}
for some $\zeta=\zeta(c)>0$. In particular the capacity is one.
\end{result}

Here $R_\sigma(x)=\Tr(x)\sigma$, where $\sigma$ is a state on the
decoded space including failure. The diamond norm is full and permits
an arbitrary reference. For each attack one pair $(p,\sigma)$ works
on the entire channel. The conclusion is statistical and requires no
assumption on the implementation of an adversary beyond the circuit
model. We impose no logarithmic depth bound on the honest algorithms.
The capacity upper bound follows because exact recovery requires the
$2^k$ images of orthogonal basis messages to have pairwise orthogonal
supports in dimension $2^n$. At $c=1$ a single output can have all
inputs in its past, for instance when $n$ is a power of $b$. Whether a general converse holds at this endpoint
with an unrestricted decoder remains open. Proposition~\ref{prop:iso-endpoint}
explains the limitations of a converse based on reachability
or on the largest weight in the encoder spectrum.

It suffices to use a positive rational design coefficient below one,
increasing $c$ if necessary. Below we write $c$ for this coefficient.
The proof uses only that both one-way cone sizes are at most
$s=\lceil n^c\rceil$. The column identities and cross-commutations
of Section~\ref{sec:gates} continue to hold under pruning. No bound
on an auxiliary algebra dimension enters the proof.

\subsection{Why a different comparison is needed}
Two fresh words can influence many of the same returned qubits. Cutting every wire into their common
future can cost more than the entropy in both words. Instead we take a whole collection of fresh words.
On their combined, small output region, a fixed accepting decoder can be implemented by a product of Bell
tests against systems prepared from the exterior. A signed interpolation formula approximates this
conjunction by conjunctions that omit all common outputs for at least one pair from the chosen matching.
The pair can differ between terms. Only now do we separate its two laboratories.

A second application of the formula saves key length. On a scattered block of $w$ data qubits, the
conjunction can be approximated by tests of strictly sublinear numbers of Pauli labels. Limited
independence then suffices. The code stores independent random words in physical order and uses a hidden
random partition to produce these short block seeds. The partition is itself obtained from a smaller
header. On a change of that header, an adaptive read of a few output wires lets us account for
exceptional blocks by erasure. On equality, we analyze the larger operation obtained by forcing the
correct header throughout, then restrict its accepted amplitude.

All signed expressions below compare tests. The final identity and replacement maps come from positive operations.

Table~\ref{tab:comparisons} tracks the replacements. A \emph{copy} in the table means equality of the
relevant sums in \eqref{eq:aggregate-key}, which can hold even for different lists of words.

\begin{table}[tbp]
\centering\small
\caption{The three comparisons in the proof of Theorem~\ref{thm:subcone}.}\label{tab:comparisons}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.255\linewidth}>{\raggedright\arraybackslash}p{.354\linewidth}>{\raggedright\arraybackslash}p{.335\linewidth}@{}}
\toprule
Comparison & Encoding randomness after the step & Decoding rule in the comparison\\
\midrule
First header, Section~\ref{sec:replace-first} & One independent first key & Reuse on first copy,
otherwise read the return\\
First key forced, Section~\ref{sec:forced} & Independent group seeds, then independent full Pauli masks &
Reuse separately on each group copy, otherwise read that group's return\\
First sum changed, Section~\ref{sec:changed-first} & Independent group seeds, then independent full masks
outside the marked groups & Read the return everywhere\\
\bottomrule
\end{tabular}
\end{table}
The physical encoder and decoder in Section~\ref{sec:scatter-code} compute no comparison flags.

\subsection{Preparing a test from the exterior}\label{sec:exterior-test}
Suppose $V$ is the fixed isometry being inverted at acceptance and $Y$ is a set of data output wires for which
\begin{equation}\label{eq:scatter-erasure}
 V^*(O_Y\otimes I)V=2^{-|Y|}\operatorname{Tr}(O_Y)I .
\end{equation}
With $d_Y=2^{|Y|}$, the maps $\sqrt{d_Y}\langle y|V$ have orthogonal ranges and are isometries. Thus for
an isometry $J:\widetilde Y\otimes M\to Y^c$,
\begin{equation}\label{eq:scatter-bell}
 V=(I_Y\otimes J)(|\Phi_{d_Y}\rangle_{Y\widetilde Y}\otimes I_M).
\end{equation}
Apply the contraction $J^*$ to the exterior, and test the resulting $M$ and reference with the positive
or negative part of a Hermitian contraction. Explicitly, for such a part $H$, the pullback is
\[
 (I_Y\otimes J\otimes I_{\rm ref})
 \left(\bigotimes_{j\in Y}|\Phi_2\rangle\langle\Phi_2|_{j,\tilde j}
 \ \otimes H\right)
 (I_Y\otimes J^*\otimes I_{\rm ref}).
\]
For $Y=\varnothing$ this means just the exterior operation. The factorization retains the arbitrary
decoded test, including its reference.

We include the decoder's classical controls and physical Pauli corrections in the diagram \emph{before}
\eqref{eq:scatter-bell}. These operations need no depth bound. Their actual dependencies will be counted.
We can fix guesses for short keys with diagonal filters enforcing the guesses later. Let $Y$ contain
every corrected data output reachable from the variables under comparison with those guesses fixed. The
exterior and the reference operation can then be performed before using the variables. A test that a
classical bit equals a prescribed bit is another terminal projection. All terminal projections commute,
using copies of measured records where necessary. This remains true in the presence of a final diagonal
filter on the records.

Here and below a variable can control several preparations, such as the input and output Paulis on one
site. A terminal test has support the set of variables with a path to it. On deleting some tests, a
probability with the remaining tests depends only on the union of their supports and the supports of any
filters still used. Indeed, vertices reaching no retained result cancel in reverse order by the isometry
identity and commutation. Vertices reached by none of the fresh variables can be run first. The boundary
wires, remaining commuting algebras and exterior systems then form a prior independent of those
variables. If only two variables remain free and no retained terminal or raw report is reached by both,
no shared descendant survives pruning. The two remaining operations act on commuting algebras and
disjoint boundary wires. This conclusion allows entanglement in the prior. A joint classical function of
separate raw reports is evaluated \emph{after} this separation.

Here $|\Phi_d\rangle=d^{-1/2}\sum_{j=1}^d|j,j\rangle$.
In the application to a pair, the contraction on the exterior
is included in the prior. Each retained projection reached by one
endpoint is a local success test. A physical terminal controlled by
measured words uses separate classical copies, so the effects on the
remaining endpoints are still local when a final filter is deferred.

\subsection{Interpolating a conjunction}\label{sec:thin}
\begin{lemma}[Signed deletion of indices]\label{lem:thinning}
Fix an integer $r\ge1$. Suppose every terminal test is annotated by a subset of a set of $v$ indices, of
size at most $r$. The indices can be variables or edges of a matching. Deleting indices removes every
test whose annotation meets the deletion set. For any integer $l\ge1$, there is a signed combination of
such thinned conjunctions with sum of absolute coefficients at most $B^l$, $B=12^r$, deleting at least
$q_0 v/2$ indices in every term, with uniform error
\begin{equation}\label{eq:thin}
 2^{-3l}+B^l\exp(-q_0 v/8),\qquad q_0=(16r B)^{-1}.
\end{equation}
The terminal tests here are commuting projections. An inequality on a deletion count is interpreted
literally, including integer rounding.
\end{lemma}
\begin{proof}
Fix a full string of success and failure outcomes. Delete indices independently with probability
$q\in[q_0,2q_0]$. A thinned test succeeds if every failed annotation is hit. A failed empty annotation
makes success impossible. To decide success take the first unhit failed annotation and expose its
previously unexamined indices. Stop with failure if none is deleted. Stop successfully if all failures
have been hit. Truncate after $l$ successful exposures, answering zero if undecided. The truncated
probability is a polynomial of degree at most $rl$, agrees with the full conjunction at $q=0$, and
differs from the untruncated probability by at most $(2rq_0)^l$ on the interval. This follows by
conditioning at each exposure, even for overlapping annotations.

Interpolate at zero on the $m+1$ equally spaced points of this interval, $m=rl$. The absolute coefficient
sum is bounded by
$\sum_{j=0}^m(2m)^m/(j!(m-j)!)\le(4e)^m\le B^l$.
Use the untruncated deletion experiments at the nodes, dropping samples with fewer than $q_0 v/2$
deletions by the binomial lower tail. This proves \eqref{eq:thin}. The coefficients and subsets do not
depend on the outcome or on the tested state. The scalar inequality holds in operator norm by the joint
spectral decomposition. In an expectation with an additional commuting positive filter, the error is
multiplied by the mass passing that filter before imposing the conjunction. For clarity, if $\Pi$ is the
original conjunction,
$\widetilde\Pi$ its signed approximation, $A$ the filter and $\rho$
the state, commutation gives
\[
 |\Tr\,\rho A(\Pi-\widetilde\Pi)|
 \le \|\Pi-\widetilde\Pi\|\,\Tr(\rho A).
\]
We use this inequality before summing over key guesses.
\end{proof}

We use two consequences.
\begin{enumerate}
\item For fixed $r$, if $v$ grows and there are $v$ disjoint candidate pairs, mark a test by the pairs for which both
endpoints reach it. With $l=\lfloor\sqrt v\rfloor$, every term loses all the common tests of at least one
pair. The error is $2^{-\Omega(\sqrt v)}$ and the coefficient cost is $2^{O_r(\sqrt v)}$.
\item There is a rational $\eta>0$ such that on $w$ variables, $k_*=\lceil W^{1-\eta}\rceil$-wise
independence gives the same expectation as full independence to error $2^{-\Omega(W^{1/4})}$ when $w\sim
W$, provided the supports have size at most $r$ after setting aside at most $W^{1/3}$ exceptional
variables. Here the only dependence of the measurement on the variables is through the circuit paths just
described. The prior and any fixed filters outside the conjunction are independent of them.
\end{enumerate}
For the second assertion keep the exceptional variables throughout. Annotate by the remaining variables.
Put $a=1-q_0/2$, $\beta=\log_2 B$, and choose an integer $C>4(\beta+1)$. Choose a positive rational
$\eta<1/8$ so small that
\begin{equation}\label{eq:thin-order}
 \eta\log C/(-\log a)<1/8.
\end{equation}
For instance it suffices to take $\eta=q_0/(64 C)$. Apply \eqref{eq:thin} successively to the still
present regular indices with $l_j=\lceil W^{1/4}\rceil C^j$, starting at $j=0$, stopping each term once
at most $k_*/2$ regular indices remain. At most $1+\lceil\log(2w/k_*)/(-\log a)\rceil$ stages are used.
The largest order is $O_r(W^{3/8})$ by \eqref{eq:thin-order}. Before
stage $j$ the sum of absolute weights is at most $2^{\beta l_j/(C-1)}$,
counting stopped terms as unchanged. Indeed the earlier orders sum to at
most $l_j/(C-1)$. At an active stage $v>k_*/2$, so the error from that
stage is bounded by
\[
 2^{\beta l_j/(C-1)}
 \left(2^{-3l_j}+2^{\beta l_j}\exp(-q_0 k_*/16)\right).
\]
Here $\beta/(C-1)<1/4$ and $k_*\ge W^{7/8}$. Summing over stages
gives $2^{-\Omega(W^{1/4})}$. Each surviving conjunction depends on at most
$k_*/2+W^{1/3}\le k_*$ labels including the exceptions. Every signed term has exactly equal expectations
under the two laws by pruning. This proves the assertion without expanding an arbitrary output observable
in Paulis.

\subsection{Two-word extraction and a shift calculation}\label{sec:pair-extraction}
Use Lemma~\ref{lem:twoarms} at $h=L$ with the construction
\eqref{eq:q12} and \eqref{eq:qkey}. In that lemma choose the
auxiliary allowance $b_*$ as a fixed sufficiently small fraction
of $L$, then the grid lengths, then the fingerprint length $p$.
For $m$ use the largest power of two below a sufficiently small fixed
dyadic multiple of $L$ so that $2m\le s$ in that lemma.
All these choices are independent of the cone coefficient.
Define $f_L(X,Y)$ to be the key $K$ in \eqref{eq:qkey} with $\ell=2m$.
For independent uniform $L$-bit words $X,Y$, two commuting local instruments with independent prior
produce $X',Y'$, one word per side. The function $f_L$ is uniform polynomial-time and $m=\Theta(L)$. Its
value is within $2^{-\Omega(L)}$ in full norm of fresh uniform given Bob's retained laboratory, the pair
equality flag, and the returned function value on pair change. This holds on subnormalized successes and
allows up to $\lfloor L/4\rfloor$ idle qubits transferred from Alice after the operations. We need only
classical copies of two reports of $2m$ bits and a success bit, so take $4m+1\le L/4$.

View the range as $\mathbb F_{2^m}^2$, with componentwise addition. For $e=o(L)$ let
\[
 g_e(a,b)=\pi_e(ab)
\]
with a surjective binary coordinate projection. For uniform $Z=(a,b)$ and every fixed nonzero shift $\delta=(u,v)$,
\begin{equation}\label{eq:shift-group}
 \|\mathcal L(g_e(Z),g_e(Z+\delta))-U_{2e}\|_1\le 2^{e-m}.
\end{equation}
A nonzero Fourier test has trace phase $\alpha ab+\alpha'(a+u)(b+v)$. For unequal coefficients averaging
first over $b$ leaves at most one $a$, giving bias at most $2^{-m}$. Equal nonzero coefficients give a
nonconstant linear phase. Parseval and Cauchy--Schwarz prove \eqref{eq:shift-group}, also giving the
single marginal estimate.

For a simple ordered bipartite graph $G$ on words $x_i$ define
\begin{equation}\label{eq:aggregate-key}
 Z_G(x)=\sum_{ij\in E(G)} f_L(x_i,x_j), \qquad K_G(x)=g_e(Z_G(x)).
\end{equation}
Every edge is ordered left to right. The decoder can use a new word list $x'$ in the same graph. Copy is
the event $F=[Z_G(x')=Z_G(x)]$, and $J=K_G(x')$ off copy, a star on copy. We also allow no return, in
which case there is no $F,J$ test.

Fix all input words except the endpoints of one edge. Suppose the two local operations for those
endpoints have separate success tests and the two sums take the form
\begin{equation}\label{eq:pair-reports}
 Z=f_L(X,Y)+a_A+a_B,\qquad Z'=a'_A+a'_B+
             \lambda f_L(X',Y').
\end{equation}
The switch $\lambda\in\{0,1\}$ is fixed before the local operations.
Alice computes $a_A,a'_A$ and Bob computes $a_B,a'_B$. Each report
has $2m$ bits and can depend on many local words. On joint success $g_e(Z)$ can be replaced by
independent uniform given $F,J$, keeping their actual subdistribution, with error $2^{-\Omega(L)}$.
Indeed transfer Alice's two reports and success flag. When $\lambda=1$ use \eqref{eq:qreport}. On pair
copy the new sum is the original sum plus a report-dependent shift. After replacement of $f_L$ the sum is
uniform conditional on the reports.
For zero shift $F=1$ and only the marginal of \eqref{eq:shift-group}
is needed. For nonzero shift $F=0$ and the two coordinates of
\eqref{eq:shift-group} give the encoding seed and $J$. On pair change the new sum is known and accidental
aggregate equality costs at most $2^{-2m}$ in the uniform calculation. When $\lambda=0$ use dummy
unchanged words in the lemma and the known-sum calculation. Restoring the actual marginal can at most
double the accumulated error. With no return only the marginal is needed.

\subsection{Replacing a seed inside the channel}\label{sec:seed-rule}
The incidence bound $r$ in the following lemma is fixed as the lengths
grow. The finite estimate in its proof keeps the dependence on $r$
explicit for use in Corollary~\ref{cor:universal}.

\begin{lemma}[Seed replacement with terminal tests]\label{lem:pair-replace}
A collection of fresh independent uniform words produces an $e$-bit seed by \eqref{eq:aggregate-key}. In
the new experiment use an independent uniform seed at encoding, use it again on aggregate copy, and use
the actual returned seed on change. With no return replace just the encoding seed. The original words and
the physical operation remain in place.

Suppose there are $v$ disjoint edges of $G$ such that for each one, after fixing all the other original
words, the following conditions hold.
\begin{enumerate}
\item No raw returned word used by \eqref{eq:aggregate-key} is reached by both endpoints. At most one
returned edge joins an Alice-dependent and a Bob-dependent word. If present its orientation is Alice to Bob.
\item For fixed guesses of the encoding and decoding seeds, \eqref{eq:scatter-bell} applies to the
affected data. Each remaining terminal projection, including consistency tests, is reached by both
endpoints of at most $r$ candidate edges. The only joint computation on the raw reports outside these
projections is the seed filter.
\end{enumerate}
The first condition is void in a comparison without a returned seed. The candidates may depend on the
wiring, on exterior labels fixed independently of the fresh words, and on the guesses if the estimates
hold for each guess. Assume $v\to\infty$, $e=o(L)$ and $\sqrt v=o(L)$.
Then the full diamond error on the accepted channel from this
replacement is at most $2^{-\Omega(\sqrt v)}+2^{-\Omega(L)}$.
Here the prior and the available guesses obey the exterior
independence of Section~\ref{sec:exterior-test}. The raw record used
for the returned seed precedes any decoding controlled by a guess.
\end{lemma}
\begin{proof}
For a fixed input with reference and a Hermitian contraction as test, guess encoding and decoding values
$u,u'$ and apply those fixed operations. Weight the resulting test respectively by
\begin{equation}\label{eq:guess-filter}
 \begin{split}
 &\mathbf{1}[K_G(x)=u]\big(F\mathbf{1}[u'=u]+(1-F)\mathbf{1}[J=u']\big),\\
 &2^{-e}\big(F\mathbf{1}[u'=u]+(1-F)\mathbf{1}[J=u']\big).
 \end{split}
\end{equation}
For no return omit the parenthesis and $u'$. These are diagonal filters on actual records. Apply
\eqref{eq:thin} with the matching annotations to the conjunction, leaving \eqref{eq:guess-filter}
untouched. For each signed term take one deleted edge. Fix all other input words. After pruning, the two
remaining parties are separated by Section~\ref{sec:exterior-test}. Raw reports reached by neither party
can be measured in the prior. The original graph is simple, so the selected input edge occurs exactly
once. The exterior operation, including one positive part of the decoded test, gives a subnormalized
prior independent of $X,Y$. In \eqref{eq:pair-reports}, put every term depending on one
endpoint in its local report. Assign constant terms to Alice. The
possible returned cross edge supplies $f_L(X',Y')$ with the correct
orientation. The comparison following \eqref{eq:pair-reports} now
bounds the difference for this term, since the remaining decoding
filter is a function of $F,J$ for the fixed guesses. Summing the signed weights and guesses costs at most
$2^{2e}B^l 2^{-\Omega(L)}$ for $B=12^r$ and $l=\lfloor\sqrt v\rfloor$.
The exponential constant comes from the single selected pair. It is
independent of the number of possible selections.

For the \emph{interpolation error}, the full measurement error bound is multiplied by the trace passing
\eqref{eq:guess-filter} before the conjunction. Bound this trace by ignoring the exterior contraction as
well. For fixed original words and $u$, the sum over $u'$ of the parenthesis is one, with the same raw
physical distribution since decoding preserves separate copies of the raw records. Summing over $u$ now
costs one on either side. This saves a factor exponential in $e$ even if $e\gg v$. A numerical exterior
branch of mass $a$ determined before the fresh inputs and independent of the guesses scales all these
bounds by $a$. Thus, up to an absolute factor, the finite comparison
cost is bounded by
\[
 \underbrace{2^{-3l}+B^l\exp(-q_0v/8)}_{\text{deletion}}
 \;+\;\underbrace{2^{2e}B^l\,\varepsilon_{\rm pair}(L)}_{\text{extraction}},
 \qquad q_0=(16rB)^{-1},
\]
where $\varepsilon_{\rm pair}(L)$ bounds the preceding single-pair
comparison, including restoration of the true marginal. It is at most
$2^{-\Omega(L)}$ for the chosen word parameters. The second deletion
term is at most $2^{-3l}$ once $q_0v/8\ge l(\ln B+3\ln 2)$.
For fixed $r$ this holds eventually and $2e+l\log B=o(L)$.
More generally $q_0\sqrt v/r\to\infty$ and $e+r\sqrt v=o(L)$ suffice
with the same single-pair bound. We obtain
\begin{equation}\label{eq:seed-loss}
 2^{-\Omega(\sqrt v)}+2^{-\Omega(L)}
\end{equation}
on the accepted comparison. The argument also works after fixing some input words in advance and choosing
the matching on the rest. The terms involving a fixed endpoint simply contribute local reports.
Throughout, the choice of a deleted edge precedes fixing the other fresh words and uses no outcome of the
thinned tests.
\end{proof}

\subsection{A graph for the first header}\label{sec:header-graph}
The returned address can select a different physical word at each vertex. We need a deterministic graph
tolerant of this selection. The following construction uses only enumeration on small graphs.

\begin{lemma}[A matching for every returned address list]\label{lem:header-graph}
For fixed $r$, at target size $N$ there is a polynomial-time constructible simple bipartite graph with
$R\sim N$ vertices having the following property. Remove at most $R/1000$ vertices from the input side of
the comparison. Assign to each returned vertex an arbitrary list of at most $r$ remaining input vertices.
There is a matching of $\Omega_r(R)$ original edges on remaining vertices satisfying condition 1 of
Lemma~\ref{lem:pair-replace}, interpreting list membership as reachability.
\end{lemma}
\begin{proof}
Use disjoint blocks each with $h$ left and $h$ right vertices. Put $\tau=1/(1000r)$, and choose a fixed
rational $0<p_0<\tau/(1000r)$. Each block graph has at least $p_0h^2/2$ edges and maximum degree at most
$2p_0 h$. Require the following for every ordered pair of blocks, including each block with itself. Give
the vertices of the returned block lists of size at most $r$ in the input block, with $m_1$ total links.
Count \emph{distinct} input edges covered by a returned edge via two links in either order, excluding
coverage by the very same edge in the same block. Require the count to be at most
\begin{equation}\label{eq:graph-overlap}
                  \tau p_0 h m_1.
\end{equation}

Here are details of existence and uniformity. Use independent Bernoulli $p_0$ edges. The degree and size
conditions have probability tending to one by binomial tails. For $m_1\le\tau p_0h$, the bound $m_1^2$
suffices. Otherwise, for fixed lists and a returned graph of the required maximum degree, at most $2p_0hr
m_1$ possible targets occur, by summing over the first link, the incident edge and the second list. In an
independent input graph the probability that more than $\tau p_0hm_1/8$ targets occur is
$\exp(-\Omega_r(h^2))$, by the binomial upper tail and the choice of $p_0$.

For self-comparison, in a violating graph choose one different witness edge per covered target.
Independently color all possible edges red or blue. With probability at least $1/8$, at least one eighth
of the covered
targets are blue with a red witness. Indeed the expected fraction is
$1/4$ and each realization is at most one. Thus the probability of
violation is at most eight times the joint probability of violation
and such a coloring. For fixed colors expose the red edges first. If their degree bound fails the
original graph is ineligible. Otherwise the preceding binomial estimate applies to the blue targets.
There are $\exp(O_r(h\log h))$ lists. Thus a graph passes the individual checks with probability tending
to one, and two independent eligible graphs conflict in either direction with probability
$\exp(-\Omega_r(h^2))$ or less. Two identical graphs used in different blocks conflict under identity lists.

Enumerate the eligible graphs in lexicographic order, assigning weight proportional to the Bernoulli
probability. If there are none, proceed to the next trial size. Join conflicting graphs, with loops for
equality. In this normalized distribution let $d_0$ be the weight of ordered conflicts. At least half the
mass is on graphs whose conflict neighbourhood has mass at most $2d_0$. Greedy selection there in the
same order, deleting each chosen neighbourhood, gives at least $1/(4d_0)$ graphs. All weights are
rational. Starting at $h=\lceil\log_2\log_2(N+4)\rceil$, increase $h$ until the procedure supplies
$\lceil N/(2h)\rceil$ blocks. It succeeds by $O_r(\sqrt{\log N})$, hence pair and list enumeration and
exact arithmetic are polynomial in $N$ for fixed $r$. Take $R=2h\lceil N/(2h)\rceil$.

There are at least $p_0 hR/4$ original edges. Removed vertices cost at most $2p_0hR/1000$ edges. Summing
\eqref{eq:graph-overlap} costs at most $\tau p_0 h rR$, since each link occurs in one block pair. Edges
with both endpoints in one list cost at most $r^2R$. Also discard every edge with an endpoint listed at
the returned position of the other, costing at most $rR$. The remaining $\Omega(p_0hR)$ edges can only
have a joint returned interaction at their own edge in the correct orientation. Greedy matching with the
maximum degree bound proves the lemma.
\end{proof}

\section{The code on scattered groups}\label{sec:scatter-code}
\subsection{Physical lengths and private randomness}
Use the following parameters, with $q_0=(16r\,12^r)^{-1}$ as in
Lemma~\ref{lem:thinning}.
\[
 \begin{gathered}
 \epsilon_0=1-c,\qquad \alpha=\epsilon_0/100,\qquad
 r=32(\lceil 10/\epsilon_0\rceil+4),\\
 P=2^{\lfloor (1-\alpha)\log_2 n\rfloor},\qquad W=\lfloor n/P\rfloor .
 \end{gathered}
\]
Use $C=16r+8$ and $\eta=q_0/(64C)$ in \eqref{eq:thin-order}. Thus $W=\Theta(n^\alpha)$ and
$sW^{20}=o(P)$. All field sizes below are specified by their binary \emph{degrees}. All private samples
use independent unbiased bits unless a dependence is specified.

Table~\ref{tab:scattered} charges all storage, including the addresses
that protect the first header.
\begin{table}[tbp]
\centering\small
\caption{Storage and mask parameters for the scattered groups.}\label{tab:scattered}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.248\linewidth}>{\raggedright\arraybackslash}p{.713\linewidth}@{}}
\toprule
Part & Parameters\\
\midrule
First header & Graph from Lemma~\ref{lem:header-graph} with target $W^3$, $R\sim W^3$ vertices, $M$ the
largest power of two at most $n/W^9$ addresses per vertex, $L_0=W^4$ bits per word, seed length $e_0=W^2$\\
Address protection & Each of the $R\log_2 M$ address bits repeated $D_0=\lceil sW^{12}\rceil$ times\\
Second header & $t$ rows of $P$ independent $L$-bit words, $t$ the largest even integer at most
$W^{\eta/4}$, $L=\lfloor W^{1-\eta/2}\rfloor$\\
Data & $w$ rows of $P$ qubits, $w$ maximal after charging both headers including all banks\\
Data erasure allowance & $u=\lceil s W^{15}\rceil$ qubits\\
Block mask & $k_*=\lceil W^{1-\eta}\rceil$, degree $z_1$ the least power of two at least $\log_2(4W)$,
seed length $e_1=k_* z_1$\\
\bottomrule
\end{tabular}
\end{table}

Indeed the first header uses $RML_0+D_0R\log_2 M=O(n/W^2+sW^{15}\log n)=o(n)$ bits. The second uses
$PtL=O(n W^{-\eta/4})=o(n)$. Thus $w\sim W$, $e_1=o(L)$ and $u\log n=o(n)$. Ignore the unused physical
positions at decoding and initialize them to zero. Use an empty message for the finitely many infeasible
lengths. Rational powers and dyadic sizes can be computed by integer comparisons.

\subsection{Generating the keys}\label{sec:scatter-keys}
For the first header choose an independent uniform address at each vertex and store the repeated address
bits. In that vertex's bank store a uniform independent word at that address and zeros elsewhere. The
first key $K$ consists of the $e_0$ bits in \eqref{eq:aggregate-key} on the selected words. At decoding
require all repetitions to agree. Read the indicated returned words, ignoring all unselected entries.
There is no membership test on a raw word. Apply \eqref{eq:aggregate-key} to this new list.

Parse the first key into disjoint bit strings. In the comparison with uniform $K$ these strings are independent.
\begin{itemize}
\item In each of the $w+t$ physical rows, choose a separate affine permutation $i\mapsto a i+b'$ of
$\mathbb F_P$ from two field elements, mapping a zero multiplier to one. The $i$-th group takes one item
per row, at the image of $i$. Write $C_i$ for the $w$ data positions and $X_i$ for the $t$ second-header
words. Physical second-header words are independent and uniform \emph{before} grouping. For any $i$ its
positions are independent and uniform over rows. Conditional on another group's positions, its point in
each row has mass at most $2/P$ at any site, independently over rows. This follows by first conditioning
on the image of the other label, which leaves the multiplier law unchanged.
\item Allocate five independent field elements of dyadic degree $v_0$, the largest power of two at most
$W$, for the tags below, and two more for a Pauli offset. All these fields fit since $2(w+t)\log_2
P+7v_0=o(e_0)$. Ignore spare bits.
\end{itemize}
For group $i$, sum $f_L$ over the fixed matching of consecutive rows of $X_i$, in increasing order within
pairs. Write $Z_i$ for the sum and $U_i=g_{e_1}(Z_i)$. Use the $k_*$ field elements of $U_i$ as
coefficients of a polynomial of degree below $k_*$ in the $z_1$-bit field. Evaluate at $w$ distinct
points and take two binary coordinates per result as a Pauli label. For uniform $U_i$ these labels are
$k_*$-wise independent uniform by Vandermonde interpolation. Apply them to $C_i$ in row order. Decoding
computes the analogous groups and masks with the \emph{returned} first key and second-header words. It
does not test any copy flags.

\subsection{The data isometry and the accepting inverse}\label{sec:scatter-data}
Let $z$ be the least dyadic integer at least $\log_2(4n)$. Use $N=Pw$ physical data bits and $l=N/z$
field sites, an integer eventually. For distinct $\alpha_i$ in the field take the $u$ rows
\[
 H_{ji}=d_i\alpha_i^j,\quad 0\le j<u,\qquad
 d_i^2=\left(\prod_{a\ne i}(\alpha_i-\alpha_a)\right)^{-1}.
\]
The coefficient of degree $l-1$ in the Lagrange formula for
$X^a$, $0\le a\le 2u-2<l-1$, gives $\sum_i d_i^2\alpha_i^a=0$.
Thus the row space $S$ is self-orthogonal. Send each coset of $S$ in $S^\perp$ to its uniform
superposition, choosing a binary linear identification of cosets. This CSS isometry has $K_0=(l-2u)z$
logical qubits. Every $u$ columns are independent. With the trace pairing for phases, every nontrivial
Pauli on at most $u$ field sites fails a shift or phase check, proving \eqref{eq:scatter-erasure} on any
$u$ \emph{bits} as well. Any physical Pauli fails, acts as a scalar, or induces a fixed nonidentity Pauli
on the $K_0$ logical qubits. This follows by translating the cosets and evaluating characters on them.

Inside the CSS isometry use $k=K_0-2v_0$ message qubits and tags $|0^{v_0}\rangle,|+^{v_0}\rangle$. On
these three registers apply the binary reversible map
\[
 (x,z',y)\longmapsto (x+B^\top y,\ z'+Ax+Cy,\ y).
\]
Use disjoint fields of the first key, independent uniform in the comparison experiment. Take $A,B$ of the
form $x\mapsto a P_x(b')$, packing the zero-padded input into field coefficients in degree $v_0$, and $C$
multiplication by the fifth element. Transposes use the binary coordinates of the circuit. For shifts
$(a_1,a_2,a_3)$ and phases $(b_1,b_2,b_3)$ the tested syndromes are
\[
 a_2+A(a_1+B^\top a_3)+Ca_3,\qquad b_3+B b_1+C^\top b_2 .
\]
For nonzero $a_3$ use uniform multiplication by $C$, otherwise use the polynomial root bound and uniform
multiplier for nonzero $a_1$, then the deterministic $a_2$ check. For pure phases use $C^\top$ on nonzero
$b_2$, uniform by nondegeneracy of the field trace, then $B$ on $b_1$, then $b_3$. Thus under the uniform
first key each fixed nonidentity induced Pauli passes with probability at most
\begin{equation}\label{eq:tag-failure}
                      \beta_0=(K_0+1)2^{-v_0}.
\end{equation}
Write $V_K$ for the bare composite isometry. The CSS checks
and the transported tag checks are commuting signed Paulis.
Their joint projector is the average of the stabilizer group,
by expanding the product of their $(I+P)/2$ factors. Composing
the outer code on the input side with an isometry preserves
\eqref{eq:scatter-erasure}.

Finally apply a physical Pauli offset $Q_K$ and the $P$ block masks. The $2N$ bits of $Q_K$ are the
required prefix of $(a b',a(b')^2,\ldots)$ in degree $v_0$, from the two extra field elements. Under that
same uniform-key law each nontrivial character has absolute expectation at most
\begin{equation}\label{eq:offset-bias}
                      \theta=\lceil 2N/v_0\rceil 2^{-v_0}
\end{equation}
by averaging over $a$ and counting roots of a nonzero polynomial with no constant term. Physical Pauli
phases are immaterial. Undo both types of Paulis and apply $V_{K'}^*$ on acceptance at the received key
$K'$, rejecting on the complement. This proves exact recovery. The rate tends to one. Binary field
arithmetic in dyadic degrees can use successive quadratic extensions by $x^2+x+a$ with a trace-one $a$
found by testing basis vectors. The affine permutations in degree $\log_2 P=O(\log n)$ can also use an
irreducible polynomial found by enumeration in polynomial time. All procedures, including the graph
search and the pair functions of Section~\ref{sec:pair-extraction}, are uniform for the fixed design
constants.

More explicitly, $z\mid P$ eventually because both are powers of two
and $z=O(\log n)$. With $H$ the total number of header positions,
$0\le n-H-Pw<P$ and hence
\[
 n-k=H+(n-H-Pw)+2uz+2v_0=O(nW^{-\eta/4}).
\]
The encoder prepares the CSS coset using a uniform superposition
on a basis for $S$ followed by an invertible linear change of
coordinates. Its inverse tests these ancillas and the fixed zero
coordinates, then inverts the inner transformation and tests
the two tags. On invalid addresses or any failed test it produces
the common failure symbol. All measured classical fields are dephased.

\subsection{Bounds on supports}\label{sec:scatter-support}
Fix the wiring throughout. All support estimates refer to graph reachability, with no dependence on
numeric measurement outcomes. We write $2^{-n^{\Omega(1)}}$ for a bound with constants depending on the
fixed design parameters, and allow polynomial factors in such bounds.

Consider one comparison involving a set of $b_1$ independently located items, each chosen in its own row
or bank, with point masses at most $2/B_1$, where $B_1=P$ or $M$. We allow a catalogue of up to $O(n^2)$
potential tests, including every combination of a raw data wire and a controller when their assignment is
still random. Each uses at most $O(W^4)$ physical \emph{output} wires of $T$, comprising a data bit and
possibly its whole controlling group of $tL$ returned bits, a single pointer bit, or one $L_0$-bit word.
All the $RM$ first-header word positions can be included at once. Hence the number of possible ancestor
items of a test is at most $O(sW^4)$, by counting physical input wires, regardless of how many bits an
item contains. For the data-label comparison there may also be one direct output correction using the
label on that particular site. We account for that one extra label separately.

As $b_1=O(W^3)$, uniformly
\begin{equation}\label{eq:support-one}
 b_1 O(sW^4)/B_1=O(sW^{16}/n)\le n^{-\epsilon_0/2}
\end{equation}
eventually. Greedily remove disjoint sets of $r$ items having a common test until impossible. The
probability of finding $j$ disjoint witnesses is at most
\begin{equation}\label{eq:support-tail}
 \left[O(n^2)\big(b_1 O(sW^4)/B_1\big)^r\right]^j\le n^{-2j}.
\end{equation}
For specified tests and disjoint ordered tuples the item draws used in the events are independent. This
is why the tail remains valid with no independence among tests. Removing all witnessed items leaves
support less than $r$, or at most $r$ with the direct correction. The following are the precise uses of
this estimate.

\begin{enumerate}
\item \emph{First header.} The items are the $R$ selected input words. Include every possible returned
first-header word separately, every address bit, and each data output corrected under one fixed numerical
decoding key $u'$ with the corresponding second-header controls. With probability $1-2^{-n^{\Omega(1)}}$,
for every $u'$ at most $R/1000$ vertices need be set aside, possibly a different set for each $u'$. Apply
\eqref{eq:support-tail} with $j=\lfloor R/(1000r)\rfloor$ and union bound over $2^{e_0}$ choices, using
$e_0=o(R)$. The selector itself need not be guessed.
\item \emph{One independent uniform first key, same partition at decoding.} Fix an input group $i$. For
its $w$ data items include the corrected outputs for every group, with at most one extra direct label per
output. Condition on the second-header layout, which is independent of the data layout. Include every
pairing of a raw data wire with a group controller in the catalogue before drawing the data layout. This
bounds the physical hits whatever pairing is realized. The direct correction at a site adds at most one
variable after the draw. At most $W^{1/3}$ exceptional items suffice except with probability
$2^{-n^{\Omega(1)}}$. For its $t$ second-header items, freeze the numerical correction on data group $i$,
and include the other groups' corrected outputs and all raw data outputs. For a single group $j\ne i$,
one could condition on the data layout and the locations of $X_j$. For many controllers at once use the
row argument below. We need at most $t/100$ exceptions here. In addition discard sources in $X_i$ that
can reach any \emph{different} returned word in $X_i$.
\item \emph{One independent uniform first key and an arbitrary fixed decoding layout.} For fixed returned
key $K'$, consider the full corrected data outputs with that layout, and the individual address checks.
Use \eqref{eq:support-tail} on each original $X_i$ and $C_i$ with thresholds $t/100$ and $W^{1/3}$. Here
the decoder has no direct dependence on any fresh original mask. The name \emph{change} refers to the
sums. The fixed layout can numerically coincide with the original layout on some draws. These estimates
hold for each fixed decoding layout. They will be averaged with a key-independent law, without a union
over all returned keys.
\end{enumerate}
We justify the simultaneous estimate in item 2. The rows are independent, but conditioning on all other
columns of an affine permutation would reveal the missing column. Use the following separation of source
and target \emph{rows} instead. For a returned controller of group $j\ne i$, it may be reached via many
different rows of $X_j$. For each source hitting a controller choose a single witnessing target row. The
witnesses can have the same row as the source, and those require separate care.

More explicitly, condition first on the data layout. Suppose $J_0=\lfloor t/(100r)\rfloor$ disjoint
$r$-tuples have witnesses. Count hits via the fixed raw data wire with the same-row hits. If at least
half the tuples have at least $r/2$ such hits, retain $r/2$ of these sources in each of those tuples. For
specified output tests, a source row need only be exposed jointly with the one other group's target in
that row. Given that target the bound $2/P$ holds, and no source row is used twice. Thus
\eqref{eq:support-tail} applies to these shorter tuples. It holds with any tuple size at least $r/32$ by
our choice of $r$.

Otherwise at least half the tuples have at least $r/2$ directed hits to different rows. Color rows
independently red or blue. Within each such tuple at least $r/8$ hits go from red to blue in expectation.
Some coloring gives at least $r/16$ red-to-blue hits in at least a constant fraction of the $J_0$ tuples,
by summing expectations and bounding each count by $r$. For a fixed coloring expose \emph{all blue rows
only}. Every specified target's blue portion is fixed and the red source rows are independent. Apply
\eqref{eq:support-tail} to the extracted tuples and sum over at most $2^t$ colorings. The loss is
absorbed by $n^{-\Omega_r(t)}$. This proves the desired tail.

For hits to different words within $X_i$ itself, if $t/100$ sources hit, choose one different target per
hitting source. Some coloring has at least $t/400$ red-to-blue hits. Expose the blue rows and use the
bound $O(tsL/P)$ per red source to hit any blue word of this group. A union bound over colorings and
hitting sources costs at most $4^t$, giving $n^{-\Omega(t)}$. Hence after the two removals in item 2 at
least $t/2-2t/100$ matching edges still have both endpoints, and each fresh endpoint can reach only its
own raw returned word within that group. All item 2 and 3 bounds can be summed over $P$ groups.

For all comparisons, one active set has at most $O(W^7)$ physical input bits. In the graph for a fixed
decoding layout, a returned second-header bit can control at most $w$ data corrections. Thus the affected
set $Y$ of corrected outputs has size $O(s W^8)$, including direct output pad sites. This fits $u$. When
one special group uses a guessed seed we take its raw returned words as reports and remove its control
edges into the data corrections. There is no union of a forward cone with all its input ancestors in this
estimate.

\section{A simulator for the scattered groups}\label{sec:comparison-end}

\paragraph{Hypotheses for the diagonal comparison.}
We give one argument for two diagrams. Here the first addresses,
selected words and physical second array have their independent
classical law. In Section~\ref{sec:iso-diagonal} they have this law
after dephasing, conditional on a layout label. Let $s$ in this
section bound both physical pasts and futures of the diagram in use.
The proof uses the following facts.
\begin{enumerate}
\item The exterior read is possible because $RL_0s<D_0$. For every
numerical decoding guess the first-header lists admit
$\Omega_r(R)$ disjoint candidate edges as in Lemma~\ref{lem:pair-replace}.
Only that conclusion of the graph construction is needed.
\item For the forced partition and for each fixed decoding partition,
the support estimates of Section~\ref{sec:scatter-support} supply
$\Omega(t)$ pairs, at most $W^{1/3}$ exceptional mask sites and
the exterior erasure bound. The query past marks fewer than $u$
data sites even after whole groups are marked.
\item At fixed physical headers the raw instrument on data is
independent of the fresh key as a map. Its outcome probabilities
may depend on the data. The bare code satisfies \eqref{eq:scatter-erasure},
\eqref{eq:tag-failure} and \eqref{eq:offset-bias}.
\end{enumerate}
The exceptions to the support bounds are charged in
\eqref{eq:subcone-budget}. The proof first changes the first key,
then obtains two positive maps, and only at the end completes the
channel. Every comparison up to completion concerns accepted maps.

\subsection{Replacing the first key}\label{sec:replace-first}
Fix the message and reference, and a Hermitian contraction on the accepted output. For the physical
experiment use the first header of Section~\ref{sec:scatter-code}. In the comparison keep its actual
original words, use a fresh independent $K$ for the data and second-header grouping, and use $K$ again at
decoding if the original and returned first sums coincide. On change decode with the actual first key
computed from the return. Validity of the repeated address is always required.

Discard the exceptional original addresses of Section~\ref{sec:scatter-support} item 1 on both sides at
twice their probability. For fixed good addresses and the guesses of \eqref{eq:guess-filter}, the
physical data are prepared using the guessed key and the physical second-header words, which we can fix.
For each address bit choose a returned copy outside the entire forward cone of the selected original
first words. This is possible since $RL_0s<D_0$. Measure these copies in the exterior. They prescribe the
only possible valid returned addresses. Test every other copy against the prescribed bit at its own
terminal. On an invalid return the prescribed value has no effect on the accepted operation.

For each such exterior outcome, take the returned words at the prescribed addresses. Item 1 gives lists
of surviving parents of size at most $r$ for every such word simultaneously, and a bound on the supports
of the separate tests. In the present diagram Lemma~\ref{lem:header-graph}
supplies the required matching. Fix the set-aside inputs before
using \eqref{eq:seed-loss}. The prescriptions were obtained without touching \emph{any} selected input,
and the expurgation can be made from the guessed layout and wiring alone. Summing over prescriptions
costs their actual prior masses for each fixed guess. For the interpolation errors one can equivalently
sum the filters first on the full output transcript. The returned address read, the raw words and the
copy event are independent of the numerical decoding guess as functions of this transcript. On invalid
transcripts use the same exterior prescription for every guess.

Equation \eqref{eq:seed-loss} with $v=\Omega_r(R)$, $L_0=W^4$ and $e_0=W^2$ now bounds the accepted
difference by $2^{-n^{\Omega(1)}}$. The first-key comparison is statistical even for an arbitrary input
with reference. No computation of a cone, matching or signed formula is required of either honest party.

\subsection{Forcing the same first key}\label{sec:forced}
Fix the original first header in the independent experiment. The physical array of the second header,
denoted by $X$, consists of independent uniform words independent of $K$. The data are encoded using
$K,X$. The raw return array is $X'$. We analyze the two branches of the first comparison differently.

\paragraph{Force before restricting.}
First ignore the returned first header entirely and always decode using $K$. The true copy branch of
Section~\ref{sec:replace-first} is a suboperation of this forced decoder. We will restrict to it only
after proving closeness to a multiple of the identity.

Use the high-probability layouts of Section~\ref{sec:scatter-support} item 2. In this forced experiment
replace the group seeds one at a time. After replacement in group $i$, take independent uniform $U_i^*$
at encoding. At decoding compute the classical flag
\begin{equation}\label{eq:group-event}
              F_i=[Z_i(X_i)=Z_i(X'_i)] .
\end{equation}
Use $U_i^*$ for group $i$ on this event and use the ordinary returned group seed otherwise. The notation
in \eqref{eq:group-event} uses the same partition on both arrays. These extra classical controls and the
originals are available only in the proof. The physical tampering channel is unchanged.

\paragraph{Charge a seed against its passing records.}
For a step at $i$, fix all other original words and all earlier fresh seeds. Guess the encoding and
decoding seeds for $i$ as in \eqref{eq:guess-filter}. Operations at other groups can be incorporated into
the corrected data outputs. They use fixed original words, their own returned groups and any fixed
earlier fresh seeds. At $i$ the returned group is read only as raw reports and the correction uses the
guess. After setting aside the exceptional words of item 2, the surviving matching has linear size in
$t$, with the orientation and uniqueness in Lemma~\ref{lem:pair-replace}. The separate Bell projections
have the required support bound. Equation \eqref{eq:seed-loss} applies with $e_1=o(L)$ and $\sqrt
t=o(L)$. In particular the interpolation loss is charged against the passing filter as in
\eqref{eq:guess-filter}. It would not suffice to sum that loss over all possible seeds.

\paragraph{Replace the masks locally.}
After all $P$ steps, replace the independent polynomial masks one at a time by full independent uniform
Pauli masks $R_i$ on $C_i$, retaining the same mask on the output if $F_i=1$. Fix $X$ and all other
masks. Each variable is a two-bit Pauli label applied at its input site and, on $F_i=1$, undone at the
corresponding output. On $F_i=0$ the correction is computed from $X'_i$. The entire controlled correction
on one site needs its raw data output, the returned words in one group, and at most one direct label. In
particular \emph{no global flag} of whether any group changed is used here. Apply \eqref{eq:scatter-bell}
to the affected corrected data, then the second consequence of \eqref{eq:thin} with the exceptional
variables of Section~\ref{sec:scatter-support}. The exterior test is independent of the active data
labels because they act by local Paulis on a fixed bare encoding. The error is $2^{-\Omega(W^{1/4})}$ per
step. Restore the actual experiment after each comparison. The total error from both sequences and the
exceptional layouts is $2^{-n^{\Omega(1)}}$. At the end we may use the full original layout distribution,
since both actual and comparison experiments are contractive on the discarded layouts.

We analyze this final forced experiment. Fix $X$, the layout, and the original first header. Instruments
returning $X'$, and hence the pattern of \eqref{eq:group-event}, are independent of tags, offset and
uniform masks \emph{as maps on the transmitted data}. They can depend on the actual data state.

\paragraph{All groups copy.}
The subinstrument for this event is twirled by the full uniform physical pad and its inverse. Expanding
its column in Hermitian physical Paulis as $\sum_E E\otimes B_E$, averaging cancels distinct Paulis in
the channel. The weights sum to at most one by normalized trace of the column inequality, and do not
depend on the tag matrices. The offset changes only Pauli signs. The CSS and inner checks give a
nonnegative multiple of identity from scalar actions and accepted mass at most $\beta_0$ from other
actions by \eqref{eq:tag-failure}.

\paragraph{Some group changes.}
For each fixed raw record let $B$ be the union of the changed groups. The uniform pads on $B$ are not
undone. Averaging them at the input depolarizes $B$, removing any input offset on $B$, even with the
other qubits and reference retained. On $B^c$ absorb the offset into the uniform pads, which are undone.
Hence just before the residual offset correction on $B$, the substate for this record, including its
mass, is independent of the entire offset seed. This change of variables can be done separately in the
linear sum for each record. The actual returned corrections on $B$ use the fixed layout and raw record only.

For the bare projector $\Pi=V_KV_K^*$ at fixed tag matrices, averaging the conjugation by this residual
offset differs from averaging a uniform Pauli on $B$ by at most $\theta$ in operator norm. Indeed the
normalized stabilizer expansion has absolute coefficient sum one and \eqref{eq:offset-bias} applies to
each term nontrivial on $B$. Depolarization of the projector on even one changed group $C_i$ has norm
$4^{-w}$, since \eqref{eq:scatter-bell} gives
\[
 \operatorname{Dep}_{C_i}(\Pi)=
       I_{C_i}\otimes JJ^*/4^w .
\]
Further depolarization is unital and contractive. Consequently the accepted mass summed over all changed
records is at most $4^{-w}+\theta$. The preprojection masses sum to at most one. In particular we pay no
factor for the number of patterns.

This proves that the forced accepted channel is within $\delta=2^{-n^{\Omega(1)}}$ in diamond norm of
$p_0'\operatorname{id}$, with a single nonnegative coefficient. All norm comparisons above are uniform on
states with arbitrary reference, which suffices for Hermiticity-preserving maps by the Hermitian block
embedding and Jordan decomposition.

\paragraph{Restriction to the real copy branch.}
Let $A$ be an accepted dilation of the original forced experiment with all coins and returned first
records retained orthogonally. For a logical Pauli $Q$,
\begin{equation}\label{eq:commutator-column}
                  \|(Q\otimes I)A-AQ\|^2\le4\delta .
\end{equation}
Expand the square on a unit vector. Its four terms are pairings of the forced channel on rank-one inputs
of trace norm one with contractions. They cancel for $p_0'\operatorname{id}$. Project the environment
onto validity and first-sum equality. This can only decrease the commutator norm, and realizes the
desired suboperation because the physical records are the same. For the restricted column $A_c$,
averaging $(Q^*\otimes I)A_cQ$ over logical Paulis gives $I\otimes|\eta_c\rangle$ by Pauli orthogonality,
at distance at most $2\sqrt\delta$ in operator norm. Both are contractions. Thus the copy branch is
within $4\sqrt\delta$ of a positive multiple of identity in diamond norm. This step does not condition
the estimates for the random partitions on returned equality.

\subsection{When the first sum changes}\label{sec:changed-first}
In this branch the decoder uses the actual returned key, even if it happens numerically to equal the
independent encoding key. The following way to read the first header uses a small number of wires before
checking consistency. Read one specified copy of each address bit. Then read the raw returned words
indicated by these bits. Call the joint record $h$ and its computed key $K'(h)$. Defer checking \emph{all
other} repeated bits. On a fixed transcript the queried physical outputs number $R(\log_2 M+L_0)=O(W^7)$.
Their joint past contains at most $O(s W^7)$ data or second-header inputs. The fact that the second query
was adaptive causes no cost here. For each numerical transcript its effect is the joint outcome projector
on the two specified sets.

\paragraph{The distribution used to select a layout.}
For fixed original first header and physical $X$, the law of $h$ is independent of $K$ and the logical
message. Indeed the data marginal on this past is precisely tracial by \eqref{eq:scatter-erasure},
unchanged by every physical pad. The tampering prior is independent of the encoding. The same marginal
statement holds with arbitrary fixed values of replacement seeds or Pauli labels. It also shows that
after averaging the independent uniform physical array $X$, $h$ is independent of the grouping randomness
of $K$. The consistency tests are still deferred.

For each $h$ with changed first sum, use the layout at $K'(h)$ as a fixed decoding layout in
Section~\ref{sec:scatter-support} item 3. The averaged total mass of bad pairs $(K,h)$ is
$2^{-n^{\Omega(1)}}$ by the preceding law. We may drop them. For every retained pair mark all original
groups $i$ for which $X_i$ or $C_i$ meets the past of either query. The union $B_h$ of their data
positions satisfies
\begin{equation}\label{eq:marked-groups}
             |B_h|\le O(sW^7) w < u .
\end{equation}
The set also depends on the original grouping. All marked groups are left unchanged in the comparisons.

For the remaining groups, first replace the group seeds by independent uniform seeds at the \emph{input
only}. All output masks are obtained from $X'$ at the fixed layout $K'(h)$. There is no special returned
group in a step at $i$. Include every such control in the corrected data diagram and test each remaining
repetition separately against its prescribed value. Use Lemma~\ref{lem:pair-replace} with no return, the
matching of the original $t$ rows and the support estimates of item 3. There are no joint raw reports
from the active pair. Then replace each new group mask at the input by a full uniform Pauli, by the
second consequence of \eqref{eq:thin}. In this comparison there is no direct output label. In both
comparisons the corrected outputs and the individual repetition tests have the stated support bounds.

\paragraph{One unit of query mass per group.}
For clarity about summation, at every step run the two queries for this numerical $h$ before the fresh
variables. No fresh word or site reaches them. Their subnormalized prior mass is the same for every
guess. For a word step this mass depends at most on the fixed physical words outside the active group,
since no active word is in the queried past and the data marginal there is tracial. For a mask step fix
the physical array. The exterior contraction in \eqref{eq:scatter-bell} can only lower the mass. Thus the
error for a branch is bounded by its query probability times the uniform step bound, before requiring the
remaining repetitions. Averaging the other words and summing over $h$ costs at most one for each group
index. Inactive steps can be skipped in a common order of group indices. There is no cost exponential in
the transcript or in the length of $K'$.

\paragraph{Replacement before the query effect.}
On a retained branch all positions off $B_h$ are now depolarized at the input, with their masks never
used again. The remaining data on $B_h$ were tracial and decoupled from the reference by
\eqref{eq:scatter-erasure} and \eqref{eq:marked-groups}, even for fixed original array and keys.
Consequently the data input for evaluating that transcript's submap can be replaced by $I/2^N$ tensored
with the reference marginal. This is a linear identity \emph{before} applying the query effect. The
original physical operation, the query, consistency checks and decoding on this branch give a positive
replacement. Summing these positive maps proves that the changed accepted channel is within
$2^{-n^{\Omega(1)}}$ of $R_\omega$ for one positive subnormalized $\omega$. In fact on fully mixed data
the summed query probabilities are still at most one. This step permits completely different output
partitions and data-dependent selection of the returned header.

\subsection{Combining the two positive maps}\label{sec:scatter-end}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:subcone}]
Average the two conclusions over the original first header. Together with Section~\ref{sec:replace-first} they give
\[
 \|\Phi_{\rm acc}-p\,\operatorname{id}-R_\omega\|_\diamond\le \Delta,
 \qquad p\ge0,\quad\omega\ge0,\qquad \Delta=2^{-n^{\Omega(1)}}.
\]
The accepted maps above, with these same coefficients for every
reference, are the conclusion needed in Section~\ref{sec:iso-end}.
For the present code Section~\ref{sec:completion} gives the full
error $4\Delta$ in \eqref{eq:subcone}. No computational assumption
or public random setup is used.

For an explicit summary of the losses, let $E_{\rm lay}$ be the sum of
the three layout exceptions, averaging the last as in
Section~\ref{sec:changed-first}. Equations~\eqref{eq:support-one}--\eqref{eq:support-tail}
and the row cut give
\[
 E_{\rm lay}\le 2^{-\Omega(t\log n)}
      +2^{-\Omega(W^{1/3}\log n)}+2^{-\Omega(R\log n)}.
\]
Up to constant factors, both the accepted error and the full error
are bounded by the square root of
\begin{equation}\label{eq:subcone-budget}
 \begin{aligned}
 & E_{\rm lay}+2^{-\Omega(\sqrt R)}+2^{-\Omega(L_0)}
       +\beta_0+\theta+4^{-w}\\
 &\quad +P\left(2^{-\Omega(\sqrt t)}+2^{-\Omega(L)}
       +2^{-\Omega(W^{1/4})}\right).
 \end{aligned}
\end{equation}
The first two key losses come from $v=\Omega_r(R)$ in \eqref{eq:seed-loss}.
The three terms multiplied by $P$ pay for seed replacement with
$v=\Omega(t)$ and mask replacement in each group. The forced error
also includes $\beta_0$ and $4^{-w}+\theta$. Projection in
\eqref{eq:commutator-column} costs a square root. When fixed
headers have different errors, average the resulting coefficients
and use $\sum_i p_i\sqrt{\delta_i}\le\sqrt{\sum_i p_i\delta_i}$ for
their probabilities $p_i$. The same bound absorbs the linear
replacement errors once the budget is below one. The slowest displayed
power is from $\sqrt t$, and $n-k=O(nW^{-\eta/4})$.
For example take $\zeta=\alpha\eta/16$. Indeed $\sqrt t$ has order
$n^{\alpha\eta/8}$, and a polynomial factor and a final square root
are absorbed by reducing the implicit exponential constant.
The subnormalized simulations were chosen independently of the
input, reference and test, so \eqref{eq:subcone} follows.
\end{proof}

\subsection{One family independent of the rate gap}\label{sec:universal}

\begin{corollary}[A universal family without a prescribed gap]\label{cor:universal}
For any fixed $0<c_*<1$ one $\xi$-free uniform family suffices
simultaneously for every arity and depth with $b^{d(T)}\le n^{c_*}$.
It has the rate and stretched-exponential error of
Theorem~\ref{thm:subcone}, with constants chosen for $c_*$ alone.
In particular for every $\xi>0$ it eventually has rate at least
$1-\xi$. Only this last length threshold needs to depend on $\xi$.

There is also a single uniform polynomial-time family independent
of $b,c$ and $\xi$ with exact recovery such that, for every fixed
$b\ge2$, $0\le c<1$ and $0<\lambda<1$, eventually
\begin{equation}\label{eq:universal-scattered}
 1-k/n\le 2^{-(\log n)^\lambda},\qquad
 \epsilon\le 2^{-2^{(\log n)^\lambda}}
 \quad\text{for }d(T)\le c\log_b n .
\end{equation}
This simultaneous estimate makes no claim of a fixed positive power
of $n$ in the exponent. For each fixed pair of constant arity and
depth bounds, the single family of Theorem~\ref{thm:c} gives the
stronger error estimate \eqref{eq:constant}.
\end{corollary}

\begin{proof}
The first assertion follows because the two cone bounds are the
only circuit parameters in the construction. Choose one rational
upper coefficient in $(c_*,1)$ and use the same code for every
smaller cone. The proof of Theorem~\ref{thm:subcone} gives
$1-k/n\le A W^{-\eta/4}$ eventually, so it suffices that
$W\ge(A/\xi)^{4/\eta}$ beyond the original threshold.

We give explicit growing parameters for the second assertion.
This requires uniform control of the search for the graph.
Set $x=\log_2 n$ and, for large $n$, take
\[
 j=\lfloor\log_2\log_2 x\rfloor,\qquad
 c_n=1-1/j,\quad s=\lceil n^{c_n}\rceil,\quad
 r=32(10j+4),\quad \alpha=1/(100j^{10}).
\]
Use $P,W,C,q_0,\eta$ and the lengths of
Section~\ref{sec:scatter-code} with this smaller $\alpha$.
The two-word functions have fixed constants for all $j$.
For small lengths use the empty message if $j<2$ or a size or
search test fails. We have
\[
 \log W=\alpha x+O(1),\qquad
 1/\eta=2^{O(r)}=x^{o(1)},\qquad
 \eta\log W=x^{1-o(1)}.
\]
In particular $sW^{20}=o(P)$ and
$\log t=(\eta/4)\log W+O(1)$. Rounding the iterated logarithm
uses integer power comparisons. The denominators of all rational
exponents here are at most $x^{o(1)}$, so integer powering and
comparison take polynomial time.

\paragraph{Uniform graph search.}
Use $\tau=1/(1000r)$, $p_0=\tau/(2000r)$ and the block construction
in Lemma~\ref{lem:header-graph} at target $W^3$. It suffices to
use the single block half-size $h=\lfloor\sqrt{x}\rfloor$.
For $m_1>\tau p_0 h$ the binomial upper tail in that proof is at
most $\exp(-a\tau p_0 h m_1)$ for an absolute $a>0$. Indeed the
mean is at most $2p_0^2hrm_1$, a fixed fraction of the threshold
$\tau p_0 h m_1/8$. The self-comparison costs at most a factor
eight by coloring. The logarithm of the count of lists is at most
$O(rh\log h)=o(h^2/r^6)$. The degree and size conditions hold with
probability tending to one since $p_0 h\gg\log h$. Thus eligible
graphs have mass tending to one and the normalized conflict weight
is at most $\exp(-\Omega(h^2/r^6))$, with absolute constants.
This includes coincident graphs in different blocks.
Since $\log(W^3)=O(x/j^{10})=o(h^2/r^6)$, greedy selection supplies
enough blocks. Also $r^2=o(p_0 h)$, so the final edge count and
maximum degree give a matching of size at least an absolute
positive fraction of $R$. Enumerating pairs of graphs costs at most
$2^{2h^2}$ pairs. Enumeration of lists costs $2^{o(x)}$ per pair,
and all Bernoulli weights have a common denominator of bit length
$O(h^2\log r)$ before normalization. This is polynomial work with
one fixed degree.

\paragraph{Uniform errors.}
For \eqref{eq:support-one} use $n^{-1/(2j)}$, which absorbs all
fixed factors because $\alpha\le1/(100j)$. Even at tuple size
$r/32$ the bracket in \eqref{eq:support-tail} is at most $n^{-2}$
eventually. The row coloring incurs at most $4^t$, absorbed by
$n^{-\Omega(t/r)}$. The analogous disjoint counts for the first
header and data give exponents of order at least $R x/r$ and
$W^{1/3}x/r$ respectively, absorbing $2^{e_0}$ where needed and
the polynomial number of groups. Also
$tsL/P\le n^{-1/(2j)}$ eventually. These bounds use no constants
depending on a fixed layout.

Use the finite estimate in the proof of Lemma~\ref{lem:pair-replace}
before simplifying at fixed $r$. For a matching with $v$ of order $R$ or $t$, we have
$q_0\sqrt v/r\to\infty$ and hence the second term of \eqref{eq:thin}
at order $\lfloor\sqrt v\rfloor$ is at most $2^{-3\lfloor\sqrt v\rfloor}$
eventually. The guessing cost and signed coefficients have binary
logarithm $O(e_i+r\sqrt v)$, which is $o(L_0)$ or $o(L)$ as
appropriate. Here $e_1/L=O(W^{-\eta/2}\log W)=o(1)$.
For the iterated deletion, putting $a=1-q_0/2$ gives
$\eta\log C/(-\log a)\le1/32$. The largest order is bounded by
\[
 \lceil W^{1/4}\rceil C^{\,2+\log(2w/k_*)/(-\log a)}
 \le W^{1/4+1/32+o(1)} .
\]
Indeed $\log C/q_0=x^{o(1)}=o(\log W)$. Before the last
deletion the number of regular indices exceeds $k_*/2$.
Thus $q_0 k_*$ dominates $r$ times the largest order, while
$\beta/(C-1)<1/4$ bounds the propagation of earlier weights.
Summing over the $O(q_0^{-1}\log W)$ possible stages preserves
the error $2^{-\Omega(W^{1/4})}$. All bounds have absolute
constants after fixing the two-word functions.

Consequently the losses in \eqref{eq:subcone-budget}, including
polynomial factors and the square root, give error at most
$2^{-t^{1/3}}$ eventually. The storage bound remains
$O(W^{-\eta/4})$ in relative units. Both $\log(t^{1/3})$ and
$(\eta/4)\log W$ dominate $x^\lambda$ for every fixed $\lambda<1$.
Since $c_n$ eventually exceeds each fixed $c<1$, this proves
\eqref{eq:universal-scattered}.
\end{proof}

In a fixed-dimensional nearest-neighbor layout one physical input or
output has at most $(2d+1)^D$ physical ports of the opposite kind
within depth $d$, with one stored qubit per site. Thus the same
gap-independent family also works at each fixed polynomial depth
$n^\nu$ with $\nu<1/D$, if the honest decoder is unrestricted.
For pure exponential error at fixed gap and a bounded-traffic
geometric decoder, use Theorem~\ref{thm:b} with its gap-dependent
depth coefficient.

\section{A deterministic isometric encoder with zero random coins}\label{sec:isometric}

\begin{result}[Zero-random-coin keyless encoding]\label{thm:isometric}
Fix $b\ge2$ and $0\le c<1$. There is a deterministic uniform
polynomial-time construction of a public isometry
$U_n:(\mathbb C^2)^{\otimes k}\to(\mathbb C^2)^{\otimes n}$ and a
polynomial-time detecting decoder $D_n$. The keyless encoding channel
is exactly $\mathcal E_n(X)=U_n X U_n^*$. Its circuit uses zero sampled
bits, no measurements and no discarded environment. It returns every
temporary register to zero. For some $\zeta=\zeta(c)>0$,
\begin{equation}\label{eq:iso-theorem}
 \begin{gathered}
 D_n\mathcal E_n=\iota,\qquad k/n=1-O(n^{-\zeta}),\\
 \sup_{T:\,d(T)\le\lfloor c\log_b n\rfloor}
 \ \inf_{0\le p\le1,\,\sigma}
 \|D_nT\mathcal E_n-p\iota-(1-p)R_\sigma\|_\diamond
       \le 2^{-\Omega(n^\zeta)} .
 \end{gathered}
\end{equation}
Here $T$ ranges over the full commuting-operator model of
Section~\ref{sec:gates}. It suffices that each physical output has at
most $\lceil n^c\rceil$ physical input ancestors and that each physical
input reaches at most $\lceil n^c\rceil$ physical outputs.
\end{result}

As in \eqref{eq:security}, $R_\sigma(X)=\Tr(X)\sigma$ includes the
possibility of rejection. For each $T$ the same $p$ and density matrix
$\sigma$ work for every message and reference in the full diamond norm.
The depth bound applies to tampering. The fast decoder of
Theorem~\ref{thm:a} is a separate guarantee.

\paragraph{Which randomness is removed?}
In Theorem~\ref{thm:subcone} private randomness specifies the headers
and thereby the data isometry. Here we prepare all these choices
coherently. Even the label that specifies the locations of the new
check symbols is part of the transmitted state. No public random
selection of a code or list is required. This deterministic zero-coin
scheme does not subsume the private-coin ordinary-gate budget theorem
(Theorem~\ref{thm:ordinary}). That theorem selects a public circuit
and then mixes over $2^h$ private labels on each use. It gives pure
exponential error at fixed gap for a prescribed polynomial budget,
including ordinary circuits beyond the depth range of
\eqref{eq:iso-theorem}. We make no claim of derandomizing the
samplers of Theorems~\ref{thm:ordinary} and~\ref{thm:fixed}.

\subsection{The physical registers}\label{sec:iso-registers}

Choose a fixed rational design coefficient in $[c,1)$. The resulting
code covers all smaller cone bounds. In the proof we use $c$ for
this chosen coefficient. Put
\[
 \begin{gathered}
 \epsilon_0=1-c,\qquad \alpha=\epsilon_0/100,\qquad
 r=32(\lceil10/\epsilon_0\rceil+4),\\
 s=\lceil n^c\rceil,\quad P=2^{\lfloor(1-\alpha)\log n\rfloor},\quad
 W=\lfloor n/P\rfloor,\quad S=sW^{11},\\
 B=12^r,\quad q_0=(16rB)^{-1},\quad C=16r+8,\quad
 \eta=q_0/(64C),\quad \zeta=\alpha\eta/16 .
 \end{gathered}
\]
\paragraph{Local notation.}
The original wiring has cone bound $s$. The larger bound $S$ applies
only after recomputing checks in the diagonal comparison. The array
width is $A$ and its layout label is $a$. Below, $m$ counts chunk
bits and $d$ denotes the field degree of the two-word extractor.
We have $W=\Theta(n^\alpha)$
and $S W^{20}=o(P)$ since $c+32\alpha<1$. Let $z$ be the least power
of two at least $\log(4n)$. Use the following allocation in place of
Table~\ref{tab:scattered}.

\begin{description}[style=nextline]
\item[First header.] Use the ordered bipartite graph specified in
Section~\ref{sec:iso-graph} with $R\sim W^3$ vertices. Each vertex has
$M$ slots of $L_0=W^4$ bits, where $M$ is the largest power of two at
most $n/W^9$. Place one word at its specified address and fill the
other slots with zeros. Store each of the $R\log M$ pointer bits in
$D_0=SW^{12}$ copies.
\item[Second header.] Use $t$ rows of $P$ words of length
$L=\lfloor W^{1-\eta/2}\rfloor$, where $t$ is the largest even integer
at most $W^{\eta/4}$.
\item[Markers and checks.] Use $T_0=W^9$ rows, each with $A$ marker
bits and $A$ separate $z$-bit check cells. Take $A$ to be the largest
power of two at most $n/(T_0 W^{\eta/8})$.
\item[Data and padding.] Reserve $N=Pw$ qubits in $w$ rows, with $w$
maximal after charging all preceding registers. Fill the remaining
fewer than $P$ positions with zeros. Set $u=SW^{15}$.
\end{description}

Let $x$ be the entire physical header string, including pointers and
unselected slots. Its length is
\begin{equation}\label{eq:iso-header}
 H_0=RML_0+D_0R\log M+PtL=O(nW^{-\eta/4}) .
\end{equation}
Indeed the first two terms are $O(n/W^2+SW^{15}\log n)$.
Let $\mathcal X$ be the image of the tuple of addresses, selected words
and physical second-header words. The map to $x$ is injective, even
when a selected word is zero, since the pointer still identifies it.
Thus $|\mathcal X|$ is a power of two.

\subsection{Polynomial evaluations in translated cells}\label{sec:iso-arrays}

Set
\[
 q=W^8,\qquad m=\lfloor T_0/z\rfloor,\qquad
 J_0=\lceil H_0/m\rceil,\qquad k_c=\lceil m/z\rceil .
\]
Thus a chunk of $m$ bits of $x$ occupies $k_c$ field symbols.
The extraction degree $d$ was called $m$ in Section~\ref{sec:pair-extraction}.
Eventually $q<T_0\le A$ and
\[
 J_0/A=O(H_0z W^{\eta/8}/n+1/A)=o(1).
\]
Pad $x$ within the computation to $J_0$ chunks of $m$ bits. Interpret
chunk $j$ as the coefficients of a polynomial $p_j$ of degree below
$k_c$ over $\mathbb F_{2^z}$, using successive $z$-bit groups and
zero padding in the last group. Choose $T_0$ distinct points $\beta_i$
in that field. Distinct chunks differ in their evaluations on at least
$T_0-k_c+1$ rows.

A layout label $a\in\mathbb F_A^q$ gives the coefficients of a
polynomial of degree below $q$. Denote its evaluations at $T_0$
distinct points in $\mathbb F_A$ by $a_i$. Choose distinct
$\lambda_1,\ldots,\lambda_{J_0}$ in $\mathbb F_A$. In row $i$ and
column $y\in\mathbb F_A$, the marker and check entries are
\[
 M(a)_{i,y}=\mathbf1[y=a_i],\qquad
 C(a,x)_{i,y}=
 \begin{cases}
   p_j(\beta_i) & y=a_i+\lambda_j\text{ for some }j,\\
   0 & \text{otherwise}.
 \end{cases}
\]
In particular the marker and the check occupy separate registers
even for a zero translation. Use the fixed binary order for all point
and translation lists. The first $q$ marker locations recover $a$ by
interpolation. Two different layouts disagree in location on at least
$T_0-q+1$ rows.

\subsection{One encoding circuit and its inverse on valid words}\label{sec:iso-circuit}

For a fixed header $x$ define $V_x^{\rm enc}$ by the data operations
of Sections~\ref{sec:scatter-keys} and~\ref{sec:scatter-data} at the
lengths just specified. We recall the controls to make explicit which
operations depend on the coherent registers.

\begin{enumerate}
\item Compute $K=g_{e_0}(Z_G)$ by \eqref{eq:aggregate-key} on the selected
first words, with $e_0=W^2$. The first fields of $K$ specify an affine
permutation of $\mathbb F_P$ in each of the $w+t$ rows, mapping a zero
slope to one. The images of $i$ give the data sites $C_i$ and
second-header words $X_i$. Five more fields of degree $v_0$, the
largest power of two at most $W$, specify the tag maps, and two
specify the offset. They fit since $2(w+t)\log P+7v_0=o(e_0)$.
\item Pair consecutive rows of $X_i$ in order. Use \eqref{eq:aggregate-key}
on this matching to form $Z_i$ and $U_i=g_{e_1}(Z_i)$, with
$k_*=\lceil W^{1-\eta}\rceil$, $z_1$ the least power of two at least
$\log(4W)$ and $e_1=k_*z_1=o(L)$. Evaluate the polynomial with these
$k_*$ coefficients in $\mathbb F_{2^{z_1}}$ at $w$ distinct points,
taking two bits per value for the Pauli on the corresponding site of
$C_i$. A uniform seed gives $k_*$-wise independent uniform labels.
\item Use the $u$ scaled Vandermonde rows of Section~\ref{sec:scatter-data}
on $N/z$ field sites. Its CSS isometry has $K_0=N-2uz$ logical qubits.
Inside it apply the binary tag transformation of that section to the
$k=K_0-2v_0$ message qubits and the two tags
$\ket{0^{v_0}},\ket{+^{v_0}}$. Write $V_K$ for this bare isometry.
Then apply the offset $Q_K$ followed by the group Paulis. For each
Pauli label implement the shift first and the phase second. This fixes
the relative phases between header sectors.
\end{enumerate}

The code uses a single linear map,
\begin{equation}\label{eq:iso-encoding}
 U_n\ket{\psi}=
 \frac{1}{\sqrt{A^q|\mathcal X|}}
 \sum_{a\in\mathbb F_A^q}\sum_{x\in\mathcal X}
 \ket{M(a)}\ket{C(a,x)}\ket{x}\,
 V_x^{\rm enc}\ket{\psi}\otimes\ket{0_{\rm pad}} .
\end{equation}
Distinct labels have orthogonal marker or header registers. Each data
map preserves inner products, so $U_n^*U_n=I$. Hadamards on the
coefficient and raw tuple registers give the displayed amplitudes.
Reversibly compute the three displayed classical strings and the data
controls. Prepare the CSS coset with Hadamards on its row coordinates
and an invertible binary linear completion of the coset map. The tag
and CSS Hadamards have fixed positions. Reversible controls suffice
for all variable binary maps and Paulis.

Reverse the control computations while retaining the inputs they need.
Interpolate from the first $q$ marker positions and xor the recovered
coefficients into the initial coefficient register. Recover the raw
tuple from $x$ and xor it into its initial register. Uncompute both
inverse computations using their unchanged physical inputs. Extend
these classical inverse functions by zero on invalid strings. Thus
no copy of a label remains outside the $n$ qubits. Hadamard, Toffoli,
controlled-NOT and bit flips suffice, with phase flips obtained by
Hadamard conjugation. The classical field and graph algorithms have
polynomial-size reversible implementations. Use the quadratic towers
of Section~\ref{sec:scatter-data} in dyadic degrees and enumeration of
irreducible polynomials for address fields of degree $O(\log n)$.
Rational powers are rounded by integer comparisons. Use the empty
message at infeasible small sizes, checking the register and field
size conditions in the construction.

The decoder ignores the marker, check and padding registers. It measures
the headers, checks every repetition, and reads the indicated first
words. With the returned keys it undoes the group Paulis and offset
and inverts the bare isometry, testing the CSS ancillas and both tags.
Any failure produces the same orthogonal flag. On an honest word each
measurement outcome uses the matching inverse, so recovery is exact
also with an entangled reference.

Finally $T_0A(1+z)=O(nzW^{-\eta/8})$, $w\sim W$, and $z$ divides $P$
eventually. We have $2uz=o(N)$, so the column independence and
self-orthogonality proof in Section~\ref{sec:scatter-data} applies.
In particular \eqref{eq:scatter-erasure} holds on any $u$ individual
data qubits. With $p_{\rm pad}=n-H_0-T_0A(1+z)-N$ padding qubits,
$0\le p_{\rm pad}<P$. Charging all registers gives
\begin{equation}\label{eq:iso-rate}
 \begin{aligned}
 n-k&=H_0+T_0A(1+z)+p_{\rm pad}+2uz+2v_0\\
    &=O(nW^{-\eta/16})=O(n^{1-\zeta}).
 \end{aligned}
\end{equation}

\subsection{A direct enumeration for the first header}\label{sec:iso-graph}

We give an alternative implementation of Lemma~\ref{lem:header-graph}
for the fixed parameter $r$ of Theorem~\ref{thm:isometric}. This one
appends the first eligible block in a digit enumeration. It also
explains why counting distinct covered edges in the two orientations
requires care.

\begin{lemma}[Ordered blocks]\label{lem:iso-graph}
At target size $N_g=W^3$ the algorithm below deterministically gives
$R\sim N_g$ vertices in polynomial time. After at most $R/1000$ input
vertices are set aside, assign to each returned vertex any list of
at most $r$ remaining input vertices. There is a matching of
$\Omega_r(R)$ input edges on the remaining vertices. For each
matched edge no one list contains both endpoints, and at most one
returned edge links its endpoints through the lists. Such a link
preserves the order.
\end{lemma}

\begin{proof}
Set
\[
 K_b=4000r,\qquad \tau=1/(1000r),\qquad
 d_b=\lceil10^5 K_b^3/\tau\rceil,\qquad p_b=1/d_b .
\]
All edges run from left to right inside blocks of $h$ vertices on each
side. Enumerate $h^2$ digits in base $d_b$, with zero denoting an edge.
Require at least $p_b h^2/2$ edges and maximum degree at most $2p_bh$.
For every ordered pair of blocks, including a block paired with itself,
test every relation of $m_1$ links from returned to input vertices
with at most $K_b$ incident links at each vertex on either side of
the relation. A returned edge witnesses an input edge when its two
ends link to the two input ends in either order. In a self-pair ignore
the identical edge as a witness. Require that at most $\tau p_b h m_1$
\emph{distinct} input edges have witnesses.

Start at $h=\lceil\log\log(N_g+4)\rceil$. Append the first block
passing the size, degree and self tests and both tests with every
earlier block. If stuck, restart at $h+1$. Stop on reaching
$\lceil N_g/(2h)\rceil$ blocks, so $R=2h\lceil N_g/(2h)\rceil$.

To bound the search, count fractions in the digit enumeration. If $Z$
is the number of zeros in $m_2$ specified cells, the average of $y^Z$
is $(1-p_b+p_by)^{m_2}$. Use $y=2$ for each row and column and $y=1/2$
for the full array. The fraction failing size or degree is at most
\[
 2h(e/4)^{p_bh}+(2/e)^{p_bh^2/2}.
\]
For a previous block as the returned block and the new one as input,
it suffices to prove the stronger threshold $\tau' p_bhm_1$ with
$\tau'=\tau/K_b^2$. Indeed each covered new edge can use at most
$K_b^2$ distinct old witnesses. Transposing the links therefore gives
the required threshold in the other direction. For self-pairs set
$\tau'=\tau$.

If $m_1\le\tau'p_bh$, the trivial bound $m_1^2$ suffices. Otherwise
fix the links. An eligible old graph gives at most $2p_bhK_bm_1$
possible input cells, by choosing a first link, an incident edge and
a second link. For $j=\lceil\tau'p_bhm_1/4\rceil$, the fraction having
at least $j$ edges among these cells is bounded by
\[
 \binom{\lfloor2p_bhK_bm_1\rfloor}{j}p_b^j
 \le (8eK_bp_b/\tau')^j .
\]
For a self-pair give the $h^2$ cells distinct binary names of length
$\lceil\log(h^2)\rceil$. Use every binary linear form and its
complement as a coloring. Exactly a quarter of them color any ordered
pair of distinct cells blue then red. In a violation choose a
different-from-target witness for each target. Some coloring retains
at least a quarter of the targets in blue with a red witness.
Fix the red digits. If their degrees already exceed the bound the
array is ineligible. Otherwise the same count applies to the still
free blue cells. There are only $O(h^2)$ colorings.

In both cases the bound per nontrivial link choice is
$\exp(-\Omega_r(h^2))$, since $8eK_bp_b/\tau'<1/2$ and $m_1$
exceeds a fixed positive multiple of $h$. There are
$\exp(O_r(h\log h))$ possible link lists. Even after summing over
all earlier blocks, an eligible choice exists at every step by
$h=O_r(\sqrt{\log N_g})$ with a sufficiently large constant.
Consequently the digit and relation enumerations take polynomial time
for fixed $r$, and $R\sim N_g$.

Finally remove input vertices listed more than $K_b$ times, at most
$rR/K_b$ vertices. The remaining links obey both degree bounds.
Of at least $p_bhR/4$ edges, the two vertex removals cost at most
$2p_bh(R/1000+rR/K_b)$. Summing the overlap bounds over block pairs
costs at most $\tau p_bhrR$ more. Discard edges with both endpoints
in one list and those with either endpoint listed at the returned
position of the other, costing at most $r^2R+rR$ edges. The second
discard prevents a reversal at the identical edge. Since $h$ tends to
infinity, $\Omega(p_bhR)$ edges remain. Greedy matching removes at
most $4p_bh$ edges per choice.
\end{proof}

\section{From coherent headers to one simulator}\label{sec:iso-security}

A measurement by the honest decoder cannot justify dephasing the
input of $T$. We first compare the \emph{accepted channels} with
and without input dephasing. We then evaluate the diagonal channel
including the copies of the header information in the check array.

\subsection{Off-diagonal tests at a fixed transcript}\label{sec:iso-terminal}

Fix a numerical first-header transcript $h$. It gives one prescribed
copy of each pointer bit, then the words read at the indicated
addresses. Impose the specified bits and all remaining pointer
copies by individual equality tests. This enforces exactly that
valid transcript. Ignore unselected slots. The decoding key $K'(h)$
is now fixed. Each data output has a fixed offset correction and a
group correction controlled by its own $tL$ measured raw bits.
Classical controls can be copied in the computational basis with
a retained record to implement dephasing.

For physical input wires $I$ let $Y$ contain all corrected data
outputs reachable from $I$, including these control paths. Use
\eqref{eq:scatter-erasure} for the isometry being inverted at the
given key. By \eqref{eq:scatter-bell} apply $J^*$ on the exterior
only. A Hermitian contraction on decoded message and reference can
then be tested there, leaving one Bell projection per wire in $Y$
and the individual classical tests. This includes $Y=\varnothing$.
The fixed transcript contributes terminals, with no extra control
path to the exterior. For each integer $r\ge1$ write
\[
 B_r=12^r,\qquad q_{0,r}=\frac{1}{16rB_r},\qquad
 d_r(v,l)=2^{-3l}+B_r^l\exp(-q_{0,r}v/8)
\]
for the constants and deletion error in \eqref{eq:thin} at that ancestor bound.

\begin{lemma}[Opposite basis sectors]\label{lem:iso-cross}
On each of $v\ge1$ wires in $I$ two unit vectors have opposite
computational basis values. Elsewhere, including on the reference,
they are arbitrary. If each terminal has at most $r$ ancestors in $I$
and the exterior factorization above applies, the absolute matrix
element between these vectors of the accepted test for $h$ is at
most $d_r(v,l)$ for every integer $l\ge1$.
\end{lemma}

\begin{proof}
Annotate each terminal by its ancestors in $I$ and use
Lemma~\ref{lem:thinning}. The exterior contraction acts on different
registers from the terminal tests after the factorization.
Multiplication by it and pullback through the physical channel do
not increase the operator norm error. Every retained conjunction
omits all tested descendants of at least one wire of $I$. The
exterior has no such ancestor. Cancellation of gates in reverse
order, as in Section~\ref{sec:exterior-test}, leaves the identity
on this wire. The matrix element vanishes since its two basis values
are opposite. This cancellation uses the commuting column identities
even with an entangled prior. The sum of absolute coefficients
therefore costs nothing on the retained terms.
\end{proof}

For fixed $r$, take $l=\lfloor q_{0,r}v/(32\ln B_r)\rfloor$ when $v$ is
large. Then $B_r^l\exp(-q_{0,r}v/8)\le\exp(-3q_{0,r}v/32)$, whence
$d_r(v,l)=2^{-\Omega_r(v)}$. This use of deletion allows a linear
order in $v$ because every retained term vanishes exactly.

\subsection{A finite bound for dephasing two labels}\label{sec:iso-finite}

The next comparison holds for arbitrary fixed amplitudes on legal
headers. This generality matters even for the uniform amplitudes
in \eqref{eq:iso-encoding}. After some chunks have been specified,
the remaining legal values can be strongly correlated.

\begin{proposition}[Sequential dephasing]\label{prop:iso-finite}
In \eqref{eq:iso-encoding} replace the uniform amplitudes on distinct
strings $x$ by any fixed amplitudes of total squared modulus one and
allow arbitrary data isometries controlled by $x$. Keep the uniform
layout amplitudes. Use the arrays of Section~\ref{sec:iso-arrays}
with $J_0$ chunks of at most $m$ bits, distinct coefficient strings
for distinct chunk values, and polynomial degrees below $q$ and $k_c$,
respectively.

Suppose the accepted test splits into at most $2^{h_*}$ transcripts as
in Section~\ref{sec:iso-terminal}. Require \eqref{eq:scatter-erasure}
on the reachable corrected outputs for any choice of at most $T_0$
active wires from the marker array or from one chunk's check cells.
Let $D_*$ catalogues each contain at most $N_*$ sets of at most $s_*$
physical input wires. For each transcript choose one catalogue
independently of the layout label. Every possible terminal past for
that transcript must be contained in some set of this catalogue.
For integers $j,r\ge1$ with $jr\le q$, use $d_r$ above for this same
$r$ and put
\[
 \begin{aligned}
 \rho&=\min\{1,(J_0+1)D_*\,[N_*(T_0s_*/A)^r]^j\},\\
 v_*&=T_0-\max(q-1,k_c-1)-(j-1)r .
 \end{aligned}
\]
If $v_*>0$, the diamond distance $\Delta_{\rm coh}$ between the
accepted channel and its counterpart with $a,x$ dephased at the
input to the physical operation satisfies, for every integer $l\ge1$,
\begin{equation}\label{eq:iso-finite}
 \Delta_{\rm coh}\le 2\sqrt{\rho}+\rho+
        (A^q+J_0 2^m)\,2^{h_*}d_r(v_*,l).
\end{equation}
\end{proposition}

\begin{proof}
Fix a catalogue and either the marker locations or the translated
locations for a single chunk. Count a cell as hit whenever a set
contains even one of its bits. In the uniform count over $a$, the
locations on any $q$ distinct rows are independent uniform by
Vandermonde interpolation followed by translation. A given set
hits the selected cells on $r$ specified rows with probability at
most $(s_*/A)^r$. The product bound holds for different specified
sets on disjoint tuples of rows up to $jr\le q$.

Greedily remove disjoint $r$-tuples whose selected cells meet a common
set. The fraction admitting $j$ removals is at most
$[N_*(T_0s_*/A)^r]^j$, by listing a set and an ordered tuple for
each witness. No independence among the tests is needed. Summing
over arrays and catalogues bounds the bad fraction by $\rho$.
For every remaining layout, at most $(j-1)r$ exceptional rows
per array and catalogue suffice to leave fewer than $r$ hits in
each set. Those rows may depend on all three choices.

Fix a transcript and a Hermitian contraction on the decoded message
and any reference. Apply Lemma~\ref{lem:iso-cross} in two ways.
\begin{enumerate}
\item For distinct layouts $a,a'$ keep the entire superposition over
$x$ in each sector. At the locations selected by $a$, its marker
is one and the other marker is zero except on at most $q-1$ rows.
After removing the exceptional rows for $a$, at least $v_*$
opposite basis bits remain.
\item At a single good layout fix just one chunk's value in each
sector, allowing arbitrary common restrictions from earlier chunks.
Different values give different symbols except on at most $k_c-1$
rows. On each differing nonexceptional row choose one differing bit.
The cell count bounds the number of these bits in any terminal past.
There are again at least $v_*$ such bits.
\end{enumerate}
Since $d_r(v,l)$ is nonincreasing in $v$ for fixed $r,l$, summing over
transcripts gives an absolute cross bound
$\Lambda=2^{h_*}d_r(v_*,l)$ between normalized sectors in either case.

For an input purification, remove the bad layout components from
the vector without renormalizing. Their squared norm is at most
$\rho$. Expanding the difference of the two outer products bounds
the trace cost by $2\sqrt{\rho}$. For $s'$ orthogonal components
$\psi_i$ of total squared norm at most one, the cost of deleting
cross terms is at most
\[
 \Lambda\sum_{i\ne j}\|\psi_i\|\,\|\psi_j\|
 \le \Lambda s'\sum_i\|\psi_i\|^2\le\Lambda s'.
\]
Dephase the remaining layouts at cost at most $A^q\Lambda$.
Within each layout dephase the chunks successively. For each
prefix of earlier values use the normalized conditional vector,
then multiply by its mass. These masses sum to at most one at
each step, and a single step has at most $2^m$ values. This gives
$J_0 2^m\Lambda$ in total. After the last chunk all distinct $x$
are separated. Restore the fully diagonal bad components at cost
at most $\rho$. The bounds hold on all purifications and for
every Hermitian contraction, hence in full diamond norm by the
block argument of Section~\ref{sec:model}.
\end{proof}

\subsection{Uniform control over the physical wiring}\label{sec:iso-layout}

Fix any wiring. For each numerical decoding key $K'$ take one
catalogue containing every first-header bit test, with each possible
slot and pointer copy included separately. For each data output
include the union of its raw past and the pasts of the $tL$ raw
bits controlling its group correction. Thus $D_*=2^{e_0}$,
$N_*=O(n^2)$ and $s_*=O(sW^4)$. The catalogue for $K'(h)$ covers
the whole transcript. The transcript length is
$h_*=h_0=R(\log M+L_0)=O(W^7)$. At most $T_0$ active input wires
can reach at most $sT_0(1+w)$ corrected data outputs, since a raw
second-header bit controls at most $w$ sites. This is less than $u$,
as required for the exterior test.

\paragraph{Following one returned address.}
Suppose a pointer to slot $i$ returns slot $j\ne i$. Read the word
in slot $j$ and test each remaining pointer copy separately. A
disagreement gives no accepted contribution. Complete the transcript
$h$ and use the catalogue of $K'(h)$, even if the encoding key is
different. Changing the address alone does not decide whether the
sums agree. In the diagonal comparison, if they agree, only
$u'=u$ survives in \eqref{eq:guess-filter}. Otherwise only
$u'=J$ survives, including when $J=u$. The sum of those decoding
weights on a raw record is one. The cross-term bound below pays
$2^{h_0}$ for the transcripts. The later diagonal comparison will
instead charge each query its actual probability.

With $j=\lfloor q/r\rfloor$, the witness count per catalogue and
array is bounded by
\begin{equation}\label{eq:iso-witness}
 \left[O(n^2)\big(T_0 O(sW^4)/A\big)^r\right]^j\le n^{-2j}.
\end{equation}
Indeed $A\ge n/W^{10}$ eventually, so the inner ratio is
$O(sW^{23}/n)\le n^{-\epsilon_0/2}$. The union over $2^{e_0}$ keys
and $J_0+1$ arrays gives $\rho\le 2^{-\Omega_r(q\log n)}$ since
$e_0=W^2=o(q)$. For different layouts at least $T_0-2q$ opposite bits
remain. For different chunks at a fixed layout the count is at least
$T_0-\lceil m/z\rceil+1-q$. Both are at least $T_0/2$ eventually.
With the linear choice of $l$ at $v_*$, the cross bound is
\begin{equation}\label{eq:iso-cross}
 \Lambda=2^{h_0-\Omega_r(T_0)}=2^{-\Omega_r(T_0)}.
\end{equation}
Here $\nu$ denotes only the actual bad layout mass, bounded by
$\rho$ in Proposition~\ref{prop:iso-finite}. With this convention
\begin{equation}\label{eq:iso-cost}
 \Delta_{\rm coh}\le 2\sqrt{\nu}+\nu+(A^q+J_0 2^m)\Lambda
     \le 2^{-\Omega_r(q\log n)}+2^{-\Omega_r(T_0)} .
\end{equation}
Here $q\log A=O(W^8\log n)=o(T_0)$ and $m=o(T_0)$. We paid for
the values of one chunk at each step. The number of full headers
never multiplies the cross bound. The encoder uses the entire
superposition, with no knowledge of the wiring.

\subsection{Accounting for the extra inputs after dephasing}\label{sec:iso-diagonal}

The diagonal law of $x$ is exactly the independent uniform law of
the original addresses, selected words and physical second-header
bits, by injectivity. Fix $a$, including any layout restored in
\eqref{eq:iso-cost}. Compute the extra registers from the
\emph{physical} header bits in the computational basis. For each
chunk use a separate linear circuit computing its evaluations and
route them to the cells specified by $a$. Initialize the markers and
unused positions to constants. This reproduces the diagonal input
to the original physical operation, including all correlations
with the data. In particular the checks cannot be supplied as
input-independent advice.

Each simulated bit receives at most $m$ original bits. One original
header bit reaches at most $1+T_0 z$ simulated bits including itself.
The data wires pass straight through. In the composed diagram both
one-way counts, between original input wires and used raw outputs,
are consequently bounded by
\begin{equation}\label{eq:iso-cones}
 s\max\{m,1+T_0z\}\le sW^{11}=S .
\end{equation}
The circuit that computes the checks uses ordinary gates on counted
wires. The additional depth need not be small. The pruning and
commutation identities of Section~\ref{sec:gates} still hold.
In particular we need no joint read of a whole bank to recover a
selected word during this computation.

We verify the hypotheses of Sections~\ref{sec:scatter-support}
and~\ref{sec:comparison-end} with $S$ in place of their cone bound
$s$. This substitution is made only in those estimates and in
$D_0,u$. The powers of $W$ and the length of the data block are
those of Section~\ref{sec:iso-registers}.

\paragraph{Incidence.}
For $b_1=O(W^3)$ items in distinct rows or banks of widths $B_1=P$
or $M$, each test in the catalogue of Section~\ref{sec:scatter-support}
has at most $O(SW^4)$ ancestor items. A hit of a whole word still
requires at least one wire. The inclusion of a direct output mask
can add one label separately. Under the independent draws with point
masses at most $2/B_1$, the probability of $j$ disjoint witnesses
of size $r'$ is bounded by
\begin{equation}\label{eq:iso-incidence}
 \left[O(n^2)\big(b_1 O(SW^4)/B_1\big)^{r'}\right]^j
 \le n^{-2j},\qquad r'\ge r/32,
\end{equation}
for the tuple sizes in that section. In fact $SW^{16}/n=
O(n^{-\epsilon_0+27\alpha})$, which absorbs all constants at
$n^{-\epsilon_0/2}$. An active comparison uses $O(W^7)$ input
wires and reaches $O(SW^8)<u$ corrected outputs, including direct
corrections. The guessed seed of an active group removes its own
control paths, leaving its raw words available as reports.

For the first header use $j=\lfloor R/(1000r)\rfloor$ and sum over
$2^{e_0}$ numerical decoding keys. Since $e_0=o(R)$, the cost is
$n^{-\Omega_r(R)}$ and at most $R/1000$ selected input words need
be set aside for any one key. For data groups, condition on the
second-header layout and include all pairings of raw data wires
with controllers. This gives at most $W^{1/3}$ exceptions at cost
$n^{-\Omega_r(W^{1/3})}$ per group.

For same-layout word comparisons one must account for the correlation
of two columns of an affine permutation. Conditional on another
label's image in a row, each possible source image has probability
at most $2/P$. In the row argument of
Section~\ref{sec:scatter-support}, retain at least $r/2$ raw or
same-row hits in each of half the witnessing tuples when possible.
Otherwise a cut retains at least $r/16$ hits from red to blue in a
constant fraction of the tuples. Expose only the blue rows in the
latter case. In both cases the retained source rows allow
\eqref{eq:iso-incidence}. For hits to different words of the same
group the per-source bound after exposing blue rows is $O(tSL/P)$,
at most $n^{-\epsilon_0/2}$ eventually. The factor at most $4^t$ for
the cuts and choices of sources is absorbed. Thus at most $t/100$
words are lost in each of the two removals at cost $n^{-\Omega_r(t)}$
per group. At least $t/2-2t/100$ matching edges survive. For a fixed
decoding layout independent of the encoding layout, use
\eqref{eq:iso-incidence} directly, including every pointer check.
Write $E_{\rm lay}$ for the sum of the three layout exception masses,
averaging the last with the independent law below. It is bounded by
a polynomial factor times
\[
 n^{-\Omega_r(R)}+n^{-\Omega_r(t)}+n^{-\Omega_r(W^{1/3})}.
\]

\paragraph{The common two-word estimate.}
For clarity, the only extraction assertion needed here is the
classical-report case of Lemma~\ref{lem:twoarms}. Take word length
$L$ or $L_0$ and use \eqref{eq:q12} and \eqref{eq:qkey} with
$\ell=2d$ as in Section~\ref{sec:pair-extraction}. The two reports
and success bit of Alice in \eqref{eq:pair-reports} fit the idle
allowance $4d+1\le L/4$ for local length $L$. Dephasing the reports
and retaining Bob's classical records in \eqref{eq:qreport} gives
the actual successful marginal, including the equality flag and the
changed key on change. Appendices~\ref{app:header} and~\ref{app:keys}
prove this estimate for arbitrary commuting priors. Applying the
shift estimate \eqref{eq:shift-group} to this marginal gives the
comparison of Lemma~\ref{lem:pair-replace}. In particular its filters
\eqref{eq:guess-filter} are summed on the raw transcript before
charging the interpolation error.

\subsection{The two positive branches and the error bound}\label{sec:iso-end}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:isometric}]
Fix $a$ in the diagonal channel. We check the three hypotheses
of Section~\ref{sec:comparison-end} for \eqref{eq:iso-cones}.

\paragraph{Exterior read and graph.}
The original header law follows from injectivity. Since $RL_0S<D_0$,
one returned copy of every pointer bit lies outside the joint future
of the selected first words. Use the same copies for all guesses,
including on invalid returns. The remaining copies are individual
tests. For every guess \eqref{eq:iso-incidence} leaves lists to which
the ordered graph of Lemma~\ref{lem:iso-graph} applies in place of
Lemma~\ref{lem:header-graph}. This gives $\Omega_r(R)$ edges, with
$e_0=o(L_0)$ and $\sqrt R=o(L_0)$. The raw sum flag precedes the
decoding guess, so the prescription weights sum as in
Section~\ref{sec:replace-first}.

\paragraph{Support for the two partitions.}
For the forced partition the row calculation above gives
$t/2-2t/100$ surviving edges or more, with $e_1=o(L)$ and
$\sqrt t=o(L)$. The $W^{1/3}$ exception bound includes the direct
correction. The mask parameters $C,\eta$ are unchanged.
For the other partition the first read selects the second, but each
numerical $h$ tests fixed outputs with at most $S h_0$ original
ancestors. At fixed physical headers and $a$, the data marginal
there is tracial and decoupled by \eqref{eq:scatter-erasure} for
every choice of pads and tags. Thus the law of $h$ is independent
of the fresh $K$ and the input, also after averaging the second
array. This justifies the fixed-layout estimate at $K'(h)$ in
$E_{\rm lay}$. Marking whole groups leaves $|B_h|\le S h_0 w<u$.
Unmarked steps therefore carry the query weights of
Section~\ref{sec:changed-first}, without a factor $2^{h_0}$.

\paragraph{The two accepted maps.}
For fixed headers and $a$ every extra check cell is fixed. The raw
subinstrument on data consequently has the same independence from
the fresh tag, offset and mask parameters as in
Section~\ref{sec:forced}. The data code and its erasure, tag and bias
estimates are unchanged. On first-sum equality we may thus use the
positive identity coefficient obtained by restricting the original
forced column in \eqref{eq:commutator-column}. The forced error
$\delta$ contributes $4\sqrt{\delta}$, including the effects of
$\beta_0$ and $4^{-w}+\theta$ inside $\delta$. On change we obtain
the positive replacement of Section~\ref{sec:changed-first}.
This proves the accepted estimate of Section~\ref{sec:scatter-end}
with the present $E_{\rm lay}$.

\paragraph{One completion.}
Average the positive coefficients over the original first header and
all layouts $a$. Write $\Phi_{\rm acc}$ for the accepted map of the
actual coherent code. Combining \eqref{eq:iso-cost} with the
preceding bounds gives one $p\ge0$ and $\omega\ge0$ with
\begin{equation}\label{eq:iso-error}
 \begin{aligned}
 \|\Phi_{\rm acc}-p\id-R_\omega\|_\diamond
   &\le \Delta_{\rm coh}+O(\sqrt{\Gamma}),\\
 \Gamma&=E_{\rm lay}+2^{-\Omega_r(\sqrt R)}+2^{-\Omega(L_0)}
             +\beta_0+\theta+4^{-w}\\
 &\quad +P\big(2^{-\Omega_r(\sqrt t)}+2^{-\Omega(L)}
                         +2^{-\Omega_r(W^{1/4})}\big).
 \end{aligned}
\end{equation}
The square root pays for the restricted column. Let $\Delta$ be
the right side of the first line. The coherent loss enters only once,
outside that square root. All coefficients are independent of the
input, reference and final test. For an input-independent mixture
of wirings average the positive coefficients with the wiring
probabilities. Section~\ref{sec:completion} gives full error at most
$4\Delta$, with rejection in the replacement sector.

Since $\sqrt t=\Theta(W^{\eta/8})$ and $W=\Theta(n^\alpha)$,
polynomial factors and the square root leave an error at most
$2^{-\Omega(n^\zeta)}$ for $\zeta=\alpha\eta/16$.
Equation~\eqref{eq:iso-rate} gives the same power in the rate loss.
This proves \eqref{eq:iso-theorem}.
\end{proof}

\section{Architectural bounds and open questions}\label{sec:obstructions}

Two questions remain open in the full commuting-operator model with
arbitrary wiring. Is there a general converse at $c=1$ with unrestricted
decoder complexity? At fixed positive rate gap and a fixed positive
fraction of logarithmic depth below that endpoint, can one obtain
pure exponential error $2^{-\Omega(n)}$? We give a reachability
obstruction and two exact approximation bounds. Their scope is the
architecture and the proof steps used above.

\subsection{Full reach and the quantifiers at the endpoint}\label{sec:iso-endpoint}

The spectrum assertion below is the qubit case of Nayak and Sen's
characterization of reversible channels~\cite[Theorem 2.1]{NS}.
Their fixed ancillary state can be mixed. Its spectral decomposition
gives the orthogonal ranges used in Proposition~\ref{prop:rank}.
The Gram identity in the proof is the exact error-correction
condition of Knill and Laflamme~\cite[Theorem 3.2]{KL}.

\begin{proposition}[Endpoint reachability and encoder spectra]\label{prop:iso-endpoint}
At $n=b^j$ an arity-$b$ diagram of depth $j$ can have all $n$ inputs
in the past of every output and all $n$ outputs in the future of
every input. Separately, any exactly recoverable channel from $k$
to $n$ qubits is a mixture of at most $2^{n-k}$ orthogonal-range
isometries. The latter count is attained, even with equal weights.
\end{proposition}
\begin{proof}
Label the wires by $j$ base-$b$ digits. Layer $i$ groups the wires
that agree off digit $i$. After the first $i$ layers a wire's past
consists of all changes in digits $1,\ldots,i$, by induction.
Reversing the layers gives the forward assertion. This extends
the binary example in Section~\ref{sec:reach}.

For the second assertion let $A_i$ be encoder Kraus operators and
$B_j$ decoder Kraus operators. Exact recovery has Choi rank one, so
$B_jA_i=c_{ji}\iota$ with $\iota$ the inclusion isometry. Trace
preservation gives
\[
 A_i^*A_{i'}=\sum_j\overline{c_{ji}}c_{ji'}I .
\]
Diagonalize this positive Gram matrix by a change of Kraus basis.
Discard zero operators. The others have the form
$\sqrt{\lambda_i}V_i$ with $V_i^*V_{i'}=\delta_{ii'}I$ and
$\sum_i\lambda_i=1$. Dimension gives the bound as in
Proposition~\ref{prop:rank}. Adjoining $n-k$ maximally mixed qubits
and discarding them at recovery attains it with
$\lambda_i=2^{-(n-k)}$.
\end{proof}

Full reachability is a property of paths. The operations computable
on the ports are a separate question. Every terminal may now see every
selected row, and even one active input can make $Y$ in
\eqref{eq:scatter-bell} the whole data output. A nonzero-message
isometry cannot have the same tracial output for all messages.
Thus both sparse incidence and the exterior argument can fail
before the storage estimates enter.

The mixed-ancilla example concerns allowed encoder spectra only.
Its largest weight tends to zero for $n-k\to\infty$ even when
$n-k=o(n)$. The bound \eqref{eq:swap} at logarithmic depth can
therefore vanish for general exact encoders. For an isometry its
largest weight is one, but the depth order of that argument does
not fix the coefficient at one. Theorem~\ref{thm:channel} applies
at decoder depth plus one and supplies no bound on the decoder
depth itself. Finally both the code and $\zeta$ in
Theorem~\ref{thm:isometric} depend on the strict depth slack.
Taking $c$ up to one in that theorem gives no endpoint converse.

\subsection{Exact distance to operators omitting a coordinate}\label{sec:deletion-distance}

\begin{proposition}[Sharp deletion bound]\label{prop:deletion-distance}
On $v$ qubits let $\mathcal L_v$ be the linear span of operators
acting as identity on at least one of those qubits. Then
\begin{equation}\label{eq:deletion-distance}
 \inf_{L\in\mathcal L_v}
 \|(\ket{+}\bra{+})^{\otimes v}-L\|=2^{-v}
\end{equation}
in operator norm. More generally, for $g$ disjoint blocks of $r$
qubits with $v=rg$, let $X_{[i]}$ flip every bit of block $i$.
Then
\begin{equation}\label{eq:block-distance}
 \inf_{L\in\mathcal L_v}
 \left\|\prod_{i=1}^g\frac{I+X_{[i]}}{2}-L\right\|=2^{-g}.
\end{equation}
\end{proposition}
\begin{proof}
For every $L$ in the span, $\bra{1^v}L\ket{0^v}=0$. For the
block projection this matrix element is $2^{-g}$, a lower bound
on the distance. In the Pauli expansion omit the single term
$2^{-g}X^{\otimes v}$. Every remaining term acts by identity on
at least one block, and the omitted term has norm $2^{-g}$.
For $r=1$ this proves \eqref{eq:deletion-distance}.
\end{proof}

Arbitrary signed coefficients are already allowed in this span.
Thus an argument using only a missing coordinate on $v=o(n)$
distinguishing sites cannot guarantee a uniform $2^{-\Omega(n)}$
approximation for this class of tests. The marker comparison in
\eqref{eq:iso-encoding} uses at most one selected-side bit per row.
Distinct address evaluation points and the marker budget alone give
\begin{equation}\label{eq:marker-limit}
 T_0\le A,\qquad T_0A\le n,\qquad T_0\le\sqrt n .
\end{equation}
This applies even at fixed positive rate gap. Retuning the number
of rows cannot yield a linear exponent from this comparison alone.
The actual decoded test may have additional structure.

\subsection{Exact discrepancy of a multiplication seed}\label{sec:product-distance}

\begin{proposition}[Marginal of the product projection]\label{prop:product-distance}
Let $Z=(a,b)$ be uniform on $\mathbb F_{2^d}^2$ and let
$g_e(Z)=\pi_e(ab)$ for a surjective binary coordinate projection,
$1\le e\le d$. With $U_e$ the uniform law on $e$ bits,
\begin{equation}\label{eq:product-distance}
 \|\mathcal L(g_e(Z))-U_e\|_1=2^{1-d}(1-2^{-e}).
\end{equation}
\end{proposition}
\begin{proof}
Conditionally on $a\ne0$ the product is uniform. At $a=0$ it is
zero. The projected law is $(1-2^{-d})U_e+2^{-d}\delta_0$.
Since $\|\delta_0-U_e\|_1=2(1-2^{-e})$, the formula follows in the
full norm.
\end{proof}

Even a perfectly uniform pair of field elements incurs this exact
loss at the single-marginal replacement in
Section~\ref{sec:pair-extraction}. Charging it in absolute norm
requires $d=\Omega(n)$ for a linear error exponent. With $v$ disjoint
pairs of $L$-bit words, $2vL\le n$ and $d=O(L)$, so $v\to\infty$
forces $d=o(n)$. This obstruction is independent of the marker
array. Equations~\eqref{eq:deletion-distance}--\eqref{eq:product-distance}
bound intermediate approximations. They give no lower bound of this
size on the optimal non-malleability error of the code. At vanishing
rate loss the separate channel bound in Proposition~\ref{prop:rank}
already excludes a linear exponent.

\appendix
\section{The directional header estimate}\label{app:header}

A raw equality test can leave the original key unchanged. On any other outcome
the decoder needs the value of the key on the returned pair. Even a nearly
uniform key need not remain uniform once this information is recorded.
We give the construction and proof of the comparison used in
Sections~\ref{sec:cutcode}, \ref{sec:overlap}, \ref{sec:listcode} and
\ref{sec:half}. The tracial reduction, six-query calculation and two-sided
short key adapt the split-state construction of~\cite{Split} and the ordered rank argument
of \cite[Part II]{PWC}. We include those arguments here. The additional
conditioning in Section~\ref{app:direction} charges a long outgoing stream
to the entropy of its source.

\paragraph{Experiment.}
Here $n$ is an ambient size parameter, $a_X,a_Y\le n$ are both linear in $n$,
and $X,Y$ are independent uniform words of these lengths. Alice receives $X$
and Bob receives $Y$. They use commuting algebras and an input-independent
prior as in Section~\ref{sec:gates}. They may interact and apply local
suboperations, returning classical $X',Y'$ of the original respective lengths.
All analysis can keep the transcript. Charge each outgoing classical bit once
and each outgoing qubit twice to its sender. A fresh Bell pair and two classical
bits suffice to teleport each qubit. Contracting the input and the sending half
against each Bell bra gives half the input vector up to the indicated Pauli,
so correction and summation implement the identity with every spectator.
A route and speaker must be determined by preceding public history or their
control information is charged. Timing, silence and recipient choices cannot
signal for free. Finite histories can be padded with deterministic bits.

\begin{result}[Directional header]\label{thm:header-direction}
Let $B_0,B_1$ bound the worst-case outgoing costs of Alice and Bob, respectively.
Suppose $\Delta_0=\min(a_X-B_0,a_Y)\ge\eta n$ for fixed $\eta>0$.
There are fixed positive constants $c_1,c_2,c_3$ and a deterministic
polynomial-time function of the two raw words for each
$\ell\le c_2 n$ such that, if $B_1\le c_1 n$, the following holds.
Let $K$ be its output on $(X,Y)$, $F=\mathbf1[(X',Y')=(X,Y)]$, and
$J$ its output on $(X',Y')$ when $F=0$, with $J=\star$ otherwise.
For Bob's retained system $B$ the joint successful substate satisfies
\begin{equation*}\tag{H}\label{eq:H}
 \|\omega^{\rm ok}_{KFJB}-U_\ell\otimes\omega^{\rm ok}_{FJB}\|_1
 \le e_H\le 2^{-c_3 n}.
\end{equation*}
The same function is applied on return. It depends only on the design bounds
and lengths. Both sides of the comparison have the actual success mass.
\end{result}

Here $B$ may contain Bob's original and returned words, his entire retained
laboratory, the transcript and any prior spectators on the tested side which
commute with the opposite laboratory. The norm is the predual norm in the
vector representation. The marginal on the right is obtained by forgetting
$K$ in the real experiment. In particular, restricting a recorded outcome at
Bob costs no division by its probability. We also write $F_0$ for $F$ below.

We first prove \eqref{eq:H} with a small \emph{total} budget $b\le p/4$,
where $p$ is a linear fingerprint length fixed in Section~\ref{app:fresh}.
Section~\ref{app:tracial} gives the reduction and the rule for transferring a seed.
The guessing bound of Section~\ref{app:query} is applied in Section~\ref{app:fresh}
with both advice strings fixed before any consistency test. Section~\ref{app:endings}
then gives the following two choices of output.

\begin{enumerate}
\item For $\chi=\min(a_Y,a_X-2\ell)=\Omega(n)$ we allow a long key of length $\ell$ and have
$e_H\le 2^{-\gamma_H n}$ for some $\gamma_H>0$.
\item For equal lengths $h$ and a sufficiently short linear key, the same bound holds separately
in either direction, even with a specified idle register of up to $\lfloor h/4\rfloor$ qubits from
the opposite laboratory. The change flag and, on change, the returned key can be computed from the
local records by a deterministic protocol of arbitrarily small fixed positive linear budget $b_*$,
with the key length chosen after that budget. On equality only the flags are needed in that
protocol.
\end{enumerate}

These estimates concern one returned pair. The extra budget $b_*$ is for a deterministic
calculation in the proof, separate from $b$.

\subsection{Tracial arrays, guessing and seeded extraction}\label{app:tracial}

We use the faithful-state modular theorem, its KMS characterization and the tracial Radon--Nikodym
representation. Our crossed products follow the reduction method of Haagerup, Junge and
Xu~\cite{HJX}. Here is the reduction needed to use those facts with unrestricted commuting
resources. For reference the block conditions from Section~\ref{sec:gates} are
\begin{equation*}\tag{T1}\label{eq:T1}
 C_{ri,sj}=\Phi(|r\rangle\langle s|)_{ij},\qquad C\ge0,\qquad
 \sum_r C_{ri,rj}=\delta_{ij}I .
\end{equation*}

\begin{proposition}[Tracial reduction for a pair of laboratories]\label{prop:tracial}
At fixed wire sizes every two-laboratory channel in $\qc$ is a diamond limit of channels
represented by rectangular arrays over a finite tracial von Neumann algebra, with bounded initial
amplitudes. The two laboratories use left and right multiplication. The algebra may be diffuse.
\end{proposition}

\begin{proof} Restrict to the joint $C^*$-algebra generated by the two finite coefficient lists.
Its cyclic GNS representation is separable even for an originally singular state. The vector
$\psi$ induces a normal state on the commuting von Neumann closures. Choose a faithful normal
state on each separately by restricting a strictly positive trace-class density. These states need
not implement the strategy.

\subsubsection{Separate modular actions}
On two copies of the discrete group $\Gamma=\mathbb Z[1/2]$, with values in the GNS space, use multipliers
\[
 \pi_A(x)(s,t)=\sigma^A_{-s}(x),\qquad
 \pi_B(y)(s,t)=\sigma^B_{-t}(y),
\]
where $\sigma$ denotes the modular automorphism group of the corresponding faithful normal state.
We use the standard faithful-state modular theorem and its KMS characterization, with convention
$\phi(xy)=\phi(y\sigma_{-i}(x))$ for entire $x$. Adjoin to each side translations $\lambda(g)$ by
subtraction in its own variable. The two regular crossed products commute, and the vector at
$(0,0)$ with value $\psi$ gives the original coefficients. A common translation could move the
opposite multiplier.

On one side write $\widehat\phi$ for the faithful normal state $\phi$ after extracting the zeroth
Fourier coefficient. Compression at zero gives that expectation. If it vanishes on a positive
element, all diagonal compressions vanish by covariance, proving faithfulness. The modular action
restricts to $\sigma^\phi$ on multipliers and fixes translations. Indeed this action is normal in
the faithful regular representation. For analytic monomials $x\lambda(g),y\lambda(h)$ the KMS
identity vanishes unless $g+h=0$, when it reduces to
\[
 \phi(x\sigma_g(y))=\phi(y\sigma_{-g}(\sigma_{-i}(x))).
\]
Analytic smoothing and KMS uniqueness give the assertion.

Put $\delta=2^{-j}$, $u=\lambda(\delta)$, $b=\arg(u)\in[0,2\pi)$ and $c=\exp(-b/\delta)$ by Borel
calculus. They lie in the centralizer. Since $\widehat\sigma_\delta=\operatorname{Ad} u$, the
action
$\alpha_t=\operatorname{Ad}(\exp(-itb/\delta))\widehat\sigma_t$ has period $\delta$. Its period
average $E_j$ is a normal unital completely positive expectation onto the fixed algebra. There
$\widehat\sigma_t(x)=c^{-it}xc^{it}$ is entire. Applying KMS to $cx$ gives
$\widehat\phi(cxy)=\widehat\phi(yxc)=\widehat\phi(cyx)$. Normalizing by $\widehat\phi(c)$ yields a
faithful finite trace. Bounded invertibility of $c$ is needed only at fixed $j$.

For embedded $x$ and fixed integer $k$,
$\|[u^k,x]\|_{\widehat\phi}=\|\sigma_{k\delta}(x)-x\|_\phi\to0$, where $\|z\|_\phi^2=\phi(z^*z)$.
The law of $u$ is Haar by its moments. Approximate the argument by a single trigonometric
polynomial in Haar $L^2$. Its error $f(u)$ satisfies
\[
 \|xf\|_{\widehat\phi}\le\|x\|\|f\|_{\widehat\phi},\qquad
 \|fx\|_{\widehat\phi}=\|f\|_{\widehat\phi}\|x\|_\phi
\]
by extracting the constant coefficient in $x^*f^*fx$. Thus $\|[b,x]\|_{\widehat\phi}\to0$.
Integration of the conjugation gives, for $0\le t\le\delta$,
\[
 \|\alpha_t(x)-x\|_{\widehat\phi}
 \le \|\sigma_t(x)-x\|_\phi+(t/\delta)\|[b,x]\|_{\widehat\phi}.
\]
Every ultraweak cluster point of $(E_j(x)-x)^*(E_j(x)-x)$ is positive with zero faithful
expectation. Hence $E_j(x)\to x$ strongly by testing vector functionals.

Apply the amplified expectations to the whole local matrices in \eqref{eq:T1}. Positivity and
every diagonal sum survive, and bounded strong products converge. This gives diamond convergence
at fixed length. Indeed for any difference map $D$ on input dimension $d_{\rm in}$, each input
block is a compression by contractions, so
\[
 \|(D\otimes\mathrm{id})(X)\|_1\le d_{\rm in}^2\max_{ij}\|D(|{i}\rangle\langle{j}|)\|_1\,\|X\|_1.
\]
This dimension factor appears only in the fixed-length limit.

\subsubsection{Cyclic compression}
Fix a pair of approximants and write $N$ for Bob's finite algebra with normalized trace $\tau$.
The projection $e$ onto $\overline{N\psi}$ belongs to $N'$. Compress Alice's entire block by $e$.
Since $e\psi=\psi$, each pairing is preserved, as are positivity and the unit sum on the corner.
Compression need not preserve multiplication, so we take fresh dilations afterwards.

The tracial predual representation gives $h\in L^1_+(N,\tau)$ with $\langle
\psi,{x\psi}\rangle=\tau(hx)$. The map $x\psi\mapsto x\sqrt h$ is isometric into $L^2(N,\tau)$,
with reducing range for left multiplication. Extend Alice on its complement by a scalar channel.
Every operator $D$ commuting with left multiplication is right multiplication by $v=D\mathbf1$.
Indeed $\|pv\|_2^2\le\|D\|^2\tau(p)$ for projections $p$, so the spectral projection of $vv^*$
above $\|D\|^2+\epsilon$ vanishes. Thus $v\in N$, and equality holds on the dense set $N$. Writing
$Jx=x^*$ gives $R_a=JL_{a^*}J$, $R_aR_b=R_{ba}$ and
$\|L_bR_a X\|_2^2=\tau(a^*X^*b^*bXa)$. Alice takes her matrix root in the opposite algebra.
Finally truncate $\sqrt h$ spectrally and normalize. The vector error tends to zero in $L^2$, and
twice this error bounds the full trace norm after every amplification and channel. This proves the
proposition without a trace on the joint algebra.
\end{proof}

\subsubsection{Amplitudes and a hashing estimate}\label{sec:calc}
Write $\operatorname{tr}$ for $\tau$ times ordinary unnormalized finite matrix traces, summed on
classical direct sums. Rectangular arrays $X$ have squared norm $\operatorname{tr} X^*X$. Bob acts
on rows, Alice on columns, with densities $XX^*$ and $X^*X$ in their respective conventions.
Moving a wire from one side to the other reindexes its matrix coordinate and partially traces it
on the losing side. Finite input states may be purified by extra indices. We use bounded densities
at each fixed size, spectral projections in the Borel calculus and inverses on supports.
Logarithms are binary unless written $\ln$.

For positive blocks $D_w$ of total mass at most one, $H_{\min}(W|B)\ge h$ means $D_w\le2^{-h}R_0$
for a common trace-one density $R_0$. A classical refinement at the conditioning side costs at
most its length by tensoring the witness with a uniform density. A new quantum wire of dimension
$d$ costs $2\log d$ by pinching into $d$ diagonal blocks and bounding each by the partial trace.

For the finite-dimensional quantum leftover hash lemma, including
almost two-universal hashing, see Tomamichel, Schaffner, Smith and
Renner~\cite[Theorems 6--7]{TSSR}. We give the collision estimate
for a tracial register with the half trace distance convention.

\begin{lemma}[Hashing against a tracial register]\label{lem:tracial-hash}
A public independent hash to $\ell$ bits with pair collision probabilities at most $2^{-\ell}+a$
gives half trace distance from uniform times the seed and side marginal at most
\begin{equation*}\tag{T2}\label{eq:T2}
 \tfrac12\sqrt{2^\ell(2^{-h}+a)} .
\end{equation*}
\end{lemma}

\begin{proof} Set $G=\sum_wD_w$, $T=G+\epsilon I$. Testing a Hermitian $D$ by its sign and
inserting quarter powers gives
$\|D\|_1^2\le\operatorname{tr}(T)\operatorname{tr}(DT^{-1/2}DT^{-1/2})$ by Cauchy--Schwarz. The
pairings $\operatorname{tr}(D_wT^{-1/2}D_vT^{-1/2})$ are nonnegative, sum to at most one and have
diagonal sum at most $2^{-h}$ by testing $R_0$ against the sub-POVM $T^{-1/2}D_wT^{-1/2}$.
Centering each bin by $2^{-\ell}G$ gives coefficients equal to collision indicators minus
$2^{-\ell}$. Average over the seed, apply Cauchy--Schwarz over bins and let $\epsilon\downarrow0$.
\end{proof}

In particular, to pass from tracial estimates to the original model at any fixed length, average
over any finite public index and compose with the fixed encoder and decoder. These operations
contract diamond errors. The pairs $(p,\Omega)$ with $0\le p\le1$, $\Omega\ge0$,
$\operatorname{tr}\Omega=1-p$ on the finite decoded output form a compact set. Taking a convergent
subsequence gives one limiting simulator with the same bound for all inputs. This is a
fixed-length compactness argument.

\subsubsection{Factor distance and contraction}
Write $\Delta$ for half trace distance. For normalized densities let $D_p$ be the infimum of
$\|X-Y\|_2$ over common rectangular factors $XX^*=D$, $YY^*=D'$, allowing zero padding. Use
adjoints on the opposite side. For direct sums one can put row groups into separate column copies.
Two factors of the same density align by a padded column unitary. Indeed if $X=\sqrt D V$ with
$VV^*=\operatorname{supp} D$, then
\[
 [\sqrt D\ \ 0]\begin{pmatrix}V&I-VV^*\\ I-V^*V&-V^*\end{pmatrix}=[X\ \ 0].
\]
The block matrix is unitary with block sizes interchanged. Aligning a middle factor proves the
triangle inequality and allows prescribed factors to be compared up to arbitrary tolerance, also
with nontrivial center. We have
\begin{equation*}\tag{T3}\label{eq:T3}
 \Delta\le D_p\le\sqrt{2\Delta}.
\end{equation*}
Factor the difference for the first bound. For positive square roots $A,B$, testing $A^2-B^2$ by
$\operatorname{sign}(A-B)$ gives $\operatorname{tr} |A-B|(A+B)\ge\operatorname{tr}(A-B)^2$, using
$A+B\ge\pm(A-B)$ on the two spectral parts. This gives the second bound. Horizontal Kraus
concatenation proves contraction, including under partial trace. Reading a classical label by
projections and keeping the opposite density also contracts the array distance.

For suboperations add a complementary classical outcome before the reduction and restrict
afterwards. Positive coefficients in an accepted comparison as in \eqref{eq:positive} can also be
passed to the limit since their total is bounded by one plus the error.

For \eqref{eq:H} it suffices to preserve any fixed finite set of tests of the retained systems.
Include their pulled-back entries in the initial separable algebra, with the entries of the
instruments. The period averages also converge strongly on those entries and their adjoints. For
an explicit way to avoid multiplicativity issues at cyclic compression, keep the \emph{whole}
laboratory on the tested side as the left multiplication algebra $N$ and compress only the other
laboratory. On the latter keep every finite wire to be sent idle as an output of its channel,
compressing its full positive block. On the tested side use the period averages on instrument
columns (the column inequality is preserved by the unital Schwarz inequality), adding a failure
outcome. A contraction test stays contractive by matrix amplification. The resulting pairings
converge, since they are finite sums of bounded strong products. Idle wires can be sent after both
local operations. For the opposite test interchange the roles. Taking the supremum over finite
tests proves \eqref{eq:H} as a functional statement. In particular no dimension loss from a
fixed-length approximation enters an exponent. For a product of many laboratories we use this
reduction only on the two sides of a header comparison. Other arguments on those laboratories use
their actual commuting algebras.

If a classical word has guessing probability $p_g$ against a
tracial register, a seeded hash of collision excess $\epsilon$
to $b$ bits has strong half trace error at most
$\tfrac12\sqrt{2^b(p_g+\epsilon)}$. Indeed in the proof of \eqref{eq:T2} the diagonal
quadratic sum is the success of the sub-POVM
$(G+\lambda I)^{-1/2}D_x(G+\lambda I)^{-1/2}$ on the given
blocks. It is bounded by $p_g$ before taking the limit. A
domination witness of entropy $k$ implies $p_g\le2^{-k}$.
Disclosing $j$ more classical bits multiplies guessing probability
by at most $2^j$, by averaging the guessing measurements.
Subselection by fixed local transcript filters costs at most the
reciprocal retained mass. No infinite-dimensional SDP attainment
is needed.

\subsubsection{A linear grid and its rank guarantee}\label{sec:gridlinear}
The use of overlapping seed sets and a bound on the advice from other
outputs follows the quantum-proof Trevisan hybrid of De, Portmann,
Vidick and Renner~\cite[Proposition 4.4 and Theorem 4.6]{DPVR}.
Here the outputs are blocks and we also need rank bounds on subspaces.

\begin{lemma}[Linear seeded extraction]\label{lem:gridlinear}
For fixed positive fractions $a/n,b/n,\delta/n$ bounded away from
zero, on input length $N\le4n$ it extracts $b$ bits at min-entropy
$b+\delta$, with $a$ independent seed bits and exponentially small
strong trace error. All implicit constants can be chosen uniformly over closed positive ranges of
these fractions. If the input is uniform on a subspace of dimension
at least $b+\delta$, the output has full rank except on an exponentially
small fraction of seeds. On a subspace of dimension $z<b+\delta\le N$
the rank is at least $\min(z,b)-\delta$ except on such a fraction.
\end{lemma}
\begin{proof}

Divide the output into a bounded number of stages, each of length
$h\le\delta/256$, using separate seed blocks of linear length.
Within a stage use a grid of seed symbols. To spell out the sizing,
take a sufficiently large constant power of four $U$ and the
largest dyadic $v$ fitting $2vU^2$ bits in the stage seed. By
increasing $U$ we have
\[
 \lceil h/v\rceil\le U^3,\qquad
 2v\binom{U+2}{3}\ge N,\qquad 32v\le\delta/8.
\]
There are $U^3$ degree-at-most-two graphs on the indexing field
of size $U$. Use one symbol per point, of length $2v$. On each
chosen graph reserve the first symbol as a multiplier. Evaluate
the source polynomial of total degree at most three in the other
$U-1$ symbols over the $2v$-bit field, multiply, and keep $v$
bits, truncating the final output. Source coefficients use a fixed
monomial ordering and zero padding. Distinct inputs collide before
multiplication with probability at most $3\,2^{-2v}$. Else the
multiplier makes the truncated difference uniform. In the reverse
hybrid fix seed positions off the current graph. Each earlier
answer in this stage is determined by the current seed plus a
polynomial restriction to at most two variables, costing at most
$30v$ bits of coefficients since total degree including the
multiplier is at most four. This advice and earlier stages cost
at most $30(h+v)+b$ bits and are independent of the current seed
jointly with the source and register. The preceding hash estimate
now gives exponentially small error. The number of hybrids is
bounded. Each output is binary linear in the source. At entropy
$b+\delta$ on a uniform subspace the probability of rank below
$b$ is at most twice the strong error, since deficiency costs at
least $1/2$ in statistical distance. On smaller subspaces of
dimension $z$, enlargement to $b+\delta$ gives rank at least
$\min(z,b)-\delta$ with the same exception when the ambient
dimension permits.

More explicitly, $v$ is greater than the stage seed length divided by $4U^2$, so increasing $U$
makes both capacity inequalities hold. The fields indexing the graphs have polynomial order and
can use trial division. Distinct graphs meet in at most two points. In the last-to-first
replacement, after the advice the remaining guessing entropy is at least
$\delta-30(h+v)\ge\delta/2$. At most a constant number of hashes are used, each with half trace
error at most $\frac12\sqrt{2^v(2^{-\delta/2}+3\,2^{-2v})}$. This also treats sublinear final
truncations with a fixed linear seed and slack. Use $\operatorname{Ext}_j$ to denote this map with
the specified input, seed and output lengths, choosing a fixed maximum output when a later
truncation is needed.

For the smaller-subspace assertion, restricting a map from an enlargement
of dimension $b+\delta$ loses at most $b+\delta-z$ ranks. If $b$ is
a short last batch, restrict the same construction to the required
output, keeping the seed and the entropy surplus linear.
\end{proof}

\subsubsection{Transferring a seed with a retained copy}
We need a rule for using a copied label as a seed. If a seed at the sender is within factor
distance $u_0$ of uniform against the recipient, and the recipient's source is within factor
distance $v_0$ of a source satisfying the independent strong half trace bound $\varepsilon_0$
against the sender, then after copying the seed the output is fresh against the sender within
\begin{equation*}\tag{T5}\label{eq:T5}
 2u_0+2v_0+\sqrt{2\varepsilon_0}.
\end{equation*}
Indeed add the recipient's copy and compare with the old array tensored with a fresh entangled
seed pair. The recipient density is block diagonal in the seed since the sender retains a
duplicate. Align the two factors on the sender's side by the padded unitary above and evaluate on
the recipient's side. This costs $u_0$ for the joint state and $u_0$ for its marginal. On the
independent array the sender's seed is classical because the recipient keeps a copy. Apply the
independent estimate and \eqref{eq:T3}, using the triangle inequality twice for any smoothing of
the source. This proves \eqref{eq:T5}. We use $v_0=0$ except in Section~\ref{app:direction}.
Transmitting a classical copy whose label remains on the sending side costs its length in guessing
entropy. A quantum wire of $j$ qubits costs $2j$ in domination entropy. On any fixed transcript
the two consistency predicates are local filters, and normalization of its joint substate costs
the negative logarithm of its mass. There is no additional charge for rereading a fixed
transcript.

\subsection{The six-query calculation}\label{app:query}

\subsubsection{Step 1. The guessing game}

The inner function uses a query with a constant number of field
coordinates and an answer linear in the first input. The
constants in this construction are very large. They are independent of
the field degree, the strategy, and the Hilbert space. Throughout,
dyadic lengths, branching numbers and scale factors can be taken to
be powers of two, with negative exponents allowed for fractions.
All logarithms are binary.

\begin{result}[Six-query guessing bound]\label{thm:query}
For every sufficiently large dyadic integer $M$, put
$q=2^M$. There are deterministic, uniformly polynomial-time linear
maps $L_{a,t}$ with the following parameters.

\begin{itemize}
\item The advice index $a$ can encode any string of a fixed length of at most $M-3$ bits.
\item A query $t$ consists of $D=4096$ elements of $F=\mathbb F_q$.
  The input $x$ and the answer have respectively $C_X M,C_U M$
  bits for absolute integer constants $C_X,C_U$.
\item Fix \emph{any two different} indices $a,a'$ before the experiment.
  Alice receives uniform $x$ and returns $x'$. Independently Bob
  receives uniform $t$ and returns $u$. The laboratories can have
  arbitrary commuting prior correlations independent of $x,t$.
  Bob then receives $L_{a',u}x'$ and can measure his whole remaining
  laboratory to guess $L_{a,t}x$. His unconditional success is at
  most $q^{-1}$.
\end{itemize}
\end{result}

The basic difficulty is that if two changed answers coincide, an
entropy count can force the two honest answers to coincide. It gives
no implication in reverse. The construction will have \emph{colors} on
pairs of queries. For different changed colors $r,r'$ we can insert
a third color $b$ satisfying
\begin{equation*}\tag{R1}\label{eq:R1}
 (r+r')(r+b)(r'+b)\in\{1,\theta,1+\theta\}.
\end{equation*}
This forces three different colors on the honest side. The insertion
costs almost nothing because an inner product of two long independent
vectors has small nonconstant Fourier matrices. We will have to use
this fact on \emph{both} sides of a noncommuting product. The vector
bound on repeated answers supplies that step.

\subsubsection{Step 2. A finite color system}

Use the quadratic tower of binary fields, adjoining a root $z$ of
$z^2+z=\theta$ and replacing the trace-one element $\theta$ by
$\theta z$ at each doubling, starting at 1. The relative trace of
$z$ is one. The absolute trace of $y^2+y$ is zero. These facts prove
irreducibility and the trace invariant. Let $\theta$ now denote the
trace-one element of $F$. Since $M$ is a power of two, every proper
subfield lies in $\mathbb F_{2^{M/2}}$ and all its elements have
absolute trace zero. In particular $\theta$ has degree $M$.

Choose $a_0$ solving
$\operatorname{Tr}a_0=\operatorname{Tr}(\theta a_0)=1$ and put
$a_1=\theta a_0$. These are two independent binary equations by
nondegeneracy of the trace pairing. Assign distinct remaining
trace-one elements $a$ to the advice strings of the given length,
by enumerating the coordinates of the affine hyperplane and skipping
two indices. In particular all three parameters are nonzero.
On $F$ use the four involutions, in this order,
\[
 x\mapsto x+1,\qquad J_{a_0},\qquad J_{a_1},\qquad J_a,
        \qquad J_b(x)=b/x\ (x\ne0),\quad J_b(0)=0 .
\]
The polynomial relation for $J_b$ is $xy=b$. It is needed only on
moved pairs. Nonloop neighbors of a point under these involutions
are distinct. In particular $x(x+1)=b$ is impossible. Each $J_b$
has exactly two fixed points, $0$ and $\sqrt b$.

Write $T=F^D$, $N=q^D$, and $c(t,v)=t\cdot v\in F$. On six
different points take the fifteen colors of their unordered pairs.
The following six tests are ordered from highest to lowest priority.

\begin{enumerate}
\item Some three disjoint pairs have colors $r,b,r'$ satisfying \eqref{eq:R1}.
\item Two disjoint pairs have equal colors.
\item Two disjoint pairs have colors adding to 1.
\item Two disjoint pairs have colors with product $a_0$.
\item Two disjoint pairs have colors with product $a_1$.
\item Two disjoint pairs have colors with product $a$.
\end{enumerate}

The score is the sum of $32,16,8,4,2,1$ for the tests that hold,
counting each test once. For \eqref{eq:R1}, given $r\ne r'$, write
$d=r+r'$ and $b=r+dz$. The product is $d^3 z(z+1)$.
One of $1,\theta,1+\theta$ divided by $d^3$ has trace zero by
linearity. The map $z\mapsto z^2+z$ has the trace-zero space as its
image by counting its kernel. This proves the needed completion.

\subsubsection{Step 3. Realizing the score by a constant-size linear query}

We explain the construction because the degree in the field size
matters here. Each test is the vanishing of a symmetric polynomial
$P$ in the six vector arguments of bounded degree. For example, take
the product of the three differences from the targets in \eqref{eq:R1}, over
all partitions into three pairs. For each other test take the product
of the corresponding single factor over all two-edge matchings.
All operations are in characteristic two.

Use a field $E$ of binary degree $H=256DM$, extending $F$ through
the tower, and identify $t$ with a single element $z(t)$ of the
intermediate field of size $N$ by a fixed $F$-basis. Write
$h_0(t)=z(t)^6$ and $h_i(t)=t_i$ for $1\le i\le D$. At six distinct
arguments let $p_i$ be the degree at most five interpolant of $h_i$
in the variable $z$. Then $P$ is a fixed polynomial in the
coefficients $p_{ij}$ of these interpolants. Indeed substitute
$p_i(z_k)$ for every coordinate of the $k$-th argument. The result
is symmetric in the $z_k$ over the coefficient ring, and the elementary
symmetric functions are the coefficients of $Z^6-p_0(Z)$. The
symmetric polynomial reduction works over this ring by successive
leading-monomial subtraction. We never interpolate the coordinate
functions on all of $E$.

There is a square affine linear pencil
$B_0+\sum_{ij}B_{ij}p_{ij}$ of a fixed size $l$, invertible when
$P\ne0$ and of nullity exactly one when $P=0$. For instance a directed
acyclic path sum for the polynomial, made from its monomials with
linear edge labels, gives $P=e_s^*(I-A)^{-1}e_f$ with $A$ strictly
upper triangular. Border $I-A$ by the column $e_f$, row $e_s^*$
and corner 0. The Schur complement gives the assertion even at
multiple roots. Constant parameters can be kept as symbolic edge
weights until evaluation, so sizes do not depend on advice.

The input of one copy consists of $v\in E^l$ and vector polynomials
$Y_i$ of degree at most five, subject to the fixed equations
\[
 B_0v+\sum_{ij} B_{ij}Y_{ij}=0.
\]
The answer at $t$ is the list $Y_i(z(t))-h_i(t)v$ for all $i$.
At six different arguments a kernel vector must satisfy $Y_i=p_i v$.
Thus the stacked kernel has the claimed nullity. The fixed equations
have full row rank, since a specialization with invertible pencil
exists. To see existence, the fifteen off-diagonal dot products can
be prescribed arbitrarily. In the first six coordinates let vector
$j$ have coordinate $j$ equal to one and higher coordinates zero.
Its earlier coordinates are solved successively from its products
with vectors $1,\ldots,j-1$ by triangularity.
Independent uniform colors miss the test with positive probability
for large $q$ by the polynomial root bound. Hence the input dimension
of a copy is exactly six times its answer dimension. A fixed choice
of free coordinates by elimination implements it on independent
uniform field words.

Take the indicated numbers of independent copies and add 128
independent ordinary degree-five polynomials evaluated at $z(t)$.
If the total answer length is $B$ field words, the input has $6B$.
Thus $C_U=256DB$ and $C_X=6C_U$. On six distinct points the stacked
rank in $E$-units is $6B$ minus the score. On $j\le6$ distinct
points it is at least $jB-63$ by extending to six. On a tuple of
length $j$ with a repetition it is at most $(j-1)B$. In particular
the honest binary rank exceeds the changed rank by at least $H$
whenever the honest points are distinct and the changed ones repeat,
or at length six when both are distinct and the changed score is
larger. All polynomial manipulations of fixed size, field operations
and elimination have polynomial bit cost in $M$.

\subsubsection{Step 4. The ordered word estimate}

For each $x$ the left outputs give right positive functionals
$D_{x,x'}$ with $\sum_{x'}D_{x,x'}=D_*$ independent of $x$. The
right effects $G_{tu}(y\mid b)$ for the first response and second
guess sum over $y$ to $G_{tu}$ independent of $b$, and
$\sum_u G_{tu}=I$. These are the pulled-back effects, including any
retained memory. Form the direct sum of the cyclic representations
of $D_{x,x'}$, with their vectors multiplied by the square root of
the uniform weight of $x$. Call the resulting unit vector $w$. On a
summand put
\[
 P_{tu}=G_{tu}(L_{a,t}x\mid L_{a',u}x').
\]
Thus $P_{tu}\ge0$, $\sum_u P_{tu}\le I$. Put
$K=N^{-1}\sum_{tu}P_{tu}$, so $0\le K\le I$ and the winning
probability is $p=\langle w,Kw\rangle$.

For \emph{any ordered word} of length at most six, with binary ranks
$R,R'$ of the two stacks,
\begin{equation*}\tag{R2}\label{eq:R2}
 \|P_{t_1u_1}\cdots P_{t_j u_j}w\|^2\le 2^{R'-R}.
\end{equation*}
At fixed $x$ group the summands by their changed answer tuple.
Each group functional is dominated by $D_*$. The product being
tested is the word adjoint times the word, hence positive. Sum over
at most $2^{R'}$ changed tuples. The honest answer tuple has
probability at most $2^{-R}$, so one can sum over all honest
guesses. Successively eliminating guesses from the center uses
$\sum_y G_{tu}(y\mid b)^2\le I$. This proves \eqref{eq:R2} without requiring
a parent measurement for several queries. In the rank gaps of
Step 3 the norm is at most $\delta=N^{-128}$.

\subsubsection{Step 5. Moving a tensor through a cut}

Here is the point at which the norm estimate matters. Scalar
orthogonality at the initial vector alone would not suffice.
We work in real Hilbert spaces by taking real parts, with the
same word norms. Give each slot of a short word a prescribed subset
of honest letters, disjoint across slots. For $k\le5$ there are two
maps on scalar tensors, one in each direction,
\begin{equation*}\tag{R3}\label{eq:R3}
 \alpha(\mathbf t)\longmapsto
     \left(\sum_{\mathbf t}\alpha(\mathbf t)
       P_{t_1u_1}\cdots P_{t_k u_k}w\right)_{\mathbf u},
 \qquad
 \beta(\mathbf u)\longmapsto
     \left(\sum_{\mathbf u}\beta(\mathbf u)
       P_{t_1u_1}\cdots P_{t_k u_k}w\right)_{\mathbf t}.
\end{equation*}
Both have norm at most $1+N^{-40}$ in ordinary counting $\ell^2$.
We can also use any smaller fixed output or input domains.

For a unit input tensor, process the slots from the right, retaining
all free indices. At a step of the first map the input vectors are
$z_t$ with spectator indices suppressed. The contribution from
equal $t$ in $\sum_u\|\sum_tP_{tu}z_t\|^2$ is at most
$\sum_t\|z_t\|^2$. For distinct $t,v$ the cross term is bounded
using $P_{tu}P_{vu}z_v$. On each prior word the honest letters
are all distinct and $u$ repeats, so \eqref{eq:R2} applies, even though the
prior operators need not commute.

For the second map the row contraction gives
\[
 \sum_t\Big\|\sum_u P_{tu} z_u\Big\|^2
 \le \sum_u\sum_t\langle z_u,P_{tu}z_u\rangle .
\]
This follows by factoring each effect into two square roots. For
fixed $u$ and $z=z_u$, put $A=\sum_t\langle z,P_{tu}z\rangle$ and
$E_0=\sum_{t\ne v}|\langle P_{tu}z,P_{vu}z\rangle|$. Then
$A^2\le\|z\|^2(A+E_0)$, whence $A\le\|z\|^2+E_0$.
The same repeated-letter test bounds $E_0$. To track errors, each
prior vector is a sum of at most $N^5$ words with coefficients of
modulus at most one. A cross term is at most $N^{10}\delta$.
There are at most $N^5$ spectator choices and $N^3$ triples of
indices per step. The total squared-norm excess is at most
$5N^{18}\delta$. The longest repeated-letter test has length six.
These arguments also apply in the reversed order on the other
side of an inner product.

We record the precise cancellation consequence. In the sum
\begin{equation*}\tag{R4}\label{eq:R4}
 \mathcal L(f)=N^{-6}\sum_{\mathbf t\ {\rm distinct},\,\mathbf u}
 f(\mathbf t,\mathbf u)\,
 \operatorname{Re}\langle w,P_{t_1u_1}\cdots P_{t_6u_6}w\rangle
\end{equation*}
make a cut between two consecutive slots. Suppose on one alphabet
the factor is an additive character of a sum of edge colors, with a
nonzero coefficient on an edge crossing the cut. On the other
alphabet allow \emph{any} two separate factors of modulus at most one,
one on each half. Then
\begin{equation*}\tag{R5}\label{eq:R5}
 |\mathcal L(f)|\le 10^6 N^{-1/2}.
\end{equation*}
The same holds with the alphabets exchanged. Color the honest
letters independently with six colors and require color $i$ at
slot $i$. Averaging costs the constant $6^6$, and exactly enforces
distinctness. Feed the separate factors in \eqref{eq:R3} on each half, reversing
one half. Divide the resulting arrays by $N^{k/2}$ for a half of
length $k$. Both Hilbert norms are at most $1+N^{-40}$.

For clarity, the common witness at the cut is the matrix of inner
products of these two arrays. Its trace norm is at most
$(1+N^{-40})^2$ by Hilbert--Schmidt factorization, in arbitrary
Hilbert dimension. The metric projection onto the unit ball of the
dual of operator norm splits it into a trace-norm unit part and a
Hilbert--Schmidt remainder of norm at most $3N^{-40}$, by comparison
with radial scaling. This split works simultaneously for all phase
matrices at the cut. The phase matrix divided by $N^3$ has
Hilbert--Schmidt norm at most one and operator norm at most
$N^{-1/2}$. Indeed same-side phases act diagonally, and the crossing
coefficient matrix over $F$ has rank at least one. Orthogonality of
trace characters gives the normalized norm $N^{-r/2}$ at rank $r$
by reducing the bilinear form to $r$ dot products. Restrictions to
subsets only compress the matrix. Pairing the two pieces proves \eqref{eq:R5}.
In this scalar-index application the dual ball is just the trace
class ball. Direct trace duality gives the same bound. The substantive
extra input is \eqref{eq:R2} on the whole ordered history.

A useful variant needs only distinctness \emph{inside} each half.
For a cut into triples the difference made by imposing distinctness
also across the halves is at most $10^6 N^{-1/2}$ if the changed
factor separates there and the honest factor has modulus at most
one. Use independent slot colorings in the two halves and the second
map in \eqref{eq:R3}. The normalized honest matrix on cross repetitions has
Hilbert--Schmidt norm at most $3N^{-1/2}$ by counting. This proves
the variant including arbitrary signs on the repeated tuples.

\subsubsection{Step 6. A square array of vectors}

In a triple of slots put $P_i=P_{t_i u_i}$. Define
\[
 \begin{aligned}
 h&=N^{-3}\sum_{t_1,t_2,t_3\ {\rm distinct},\,u_1,u_2,u_3}
                     P_3P_2P_1 w,\\
 v_{sr}&=q N^{-3}\sum_{\substack{t_1,t_2,t_3\ {\rm distinct},\,u_1,u_2,u_3\\
                       c(t_1,t_2)=s,\ c(u_1,u_2)=r}} P_3P_2P_1 w .
 \end{aligned}
\]
Thus the Gram product of two entries uses the outer pairs $12,56$
of \eqref{eq:R4}, with slots 3 and 4 free. Summing unrestricted changed
letters first gives
\begin{equation*}\tag{R6}\label{eq:R6}
 \|h\|\le1,\qquad \|h-K^3w\|\le 3/N .
\end{equation*}
We give generous error bounds. Put $e=q^{-900}$. For all large $q$,
\begin{equation*}\tag{R7}\label{eq:R7}
 \left\|\sum_s v_{sr}-h\right\|,\quad
 \left\|\sum_r v_{sr}-h\right\|\le e,\qquad \|v_{sr}\|\le 27q .
\end{equation*}
For the first two assertions, square the norms. Each outer pair on
the corresponding alphabet carries $q\mathbf1[c=r]-1$ or its
$s$ version. Across the central cut each factor on the changed side
is separate. The cross-repetition variant of \eqref{eq:R5} therefore allows
full distinctness at cost $10^6 q^2 N^{-1/2}$. Expand the centered
factors into their $q-1$ nonconstant characters. Each term has a
nonzero coefficient on edge 12, so \eqref{eq:R5} at the cut after slot 1
applies in the indicated direction. This proves \eqref{eq:R7} since
$N=q^{4096}$. For the norm bound directly use \eqref{eq:R3} on the changed
pair indicator and pair the output with the honest indicator.
The product of the two scalar norms is at most $N^3$.
Using three slot colors costs $3^3$. In fact the first indicator
has squared norm at most $N^3(1/q+1/N)$ by conditioning on its
first point, so the small excess in \eqref{eq:R3} is harmless.

We use the following rule to compute small entries of the Gram
matrix. Always impose distinct honest letters as in \eqref{eq:R4}, with fixed
changed restrictions on disjoint designated pairs. A designated
pair is a block, and each leftover singleton is a block. The blocks
are consecutive. Fix the honest colors on the designated pairs.
If a changed test of priority $i$ is forced, and \emph{no honest test of
priority at least as high is forced using just the designated
edges}, the restricted sum is small provided each remaining test
involves an actual nonzero polynomial in the other colors. Here is
the precise argument.

Let $B$ be the indicator that one of these honest tests holds.
Outside $B$, \eqref{eq:R2} bounds the restricted sum by $N^6\delta$ in
absolute value, including repeated changed letters. On the fixed
honest colors, expand $B$ in characters of all the other edge
colors, treating them as independent field variables. Its constant
coefficient $b_0$ is at most $C/q$ by the root bound for the bounded
list of nonzero polynomials. Every other character crosses some
block boundary. Expanding the fixed honest color indicators adds
only internal phases, with Fourier absolute sum one. For \eqref{eq:R5} at
this boundary the changed restrictions separate. Thus if $Z$ is
the original restricted sum without outside scale factors,
\begin{equation*}\tag{R8}\label{eq:R8}
 |(1-b_0)Z|\le N^6\delta+10^6 q^{15}N^{-1/2}.
\end{equation*}
In particular the constant part is absorbed, rather than added as
an error of order $1/q$. This absorption is needed before summing
over colors. No positivity of the summands in \eqref{eq:R4} was used.

Here are the three uses of the rule, including the exceptional
specializations of the polynomials.

\begin{itemize}
\item If $r$ is the common changed color and $s\ne s'$, the honest
  equality on the two designated edges is impossible. A triple
  product using two of these different colors has nonzero quadratic
  leading coefficient in the third. With fewer fixed edges the
  product minus its nonzero target is still a nonzero polynomial.
  Equations~\eqref{eq:R8} and the cross-repetition variant give
  $|\langle v_{sr},v_{s'r}\rangle|\le e$.
\item If $r\ne r'$ and the honest colors are both $s$, complete the
  changed pair by $b$ as in \eqref{eq:R1}. In \eqref{eq:R4} insert
  $q\mathbf1[c(u_3,u_4)=b]$ in place of 1. The difference has
  only nonconstant changed phases across the cut $123\mid456$,
  where the honest restrictions separate. Expanding the other
  two changed indicators contributes only internal phases.
  Thus \eqref{eq:R5} bounds the insertion error before the outside $q^2$
  factor by $10^6 q N^{-1/2}$. Now split by the honest middle color
  in $q$ ways. On the three designated edges the triple product
  is zero. For any other matching, equal fixed colors give the
  constant zero product, which misses all three targets. Different
  fixed colors or at most one fixed color give the same nonzero
  polynomial check as before. Apply \eqref{eq:R8} to the highest priority
  alone. This proves $|\langle v_{sr},v_{sr'}\rangle|\le e$.
\item Suppose $r'$ is a moved neighbor of $r$ in the $i$-th changed
  involution. If $s'$ is neither $s$ nor any of its first $i$
  honest neighbors, the Gram entry has absolute value at most $e$.
  Use the two outer pairs only. The tests above the indicated one
  have just been treated, and a product test with one fixed zero
  argument misses its nonzero target identically. The other
  partially specified binary equations are nonzero polynomials.
\end{itemize}

For all these bounds even $10^{10}q^{20}N^{-1/2}$ is below $e$.
By \eqref{eq:R7} and column orthogonality we can now sharpen every vector
norm to at most 2 and have
\begin{equation*}\tag{R9}\label{eq:R9}
 \big|\langle v_{sr},h\rangle-\|v_{sr}\|^2\big|\le 40q e,
 \qquad
 \left|\sum_s\|v_{sr}\|^2-\|h\|^2\right|\le 5q^2 e .
\end{equation*}
The second bound also holds for every row.

\subsubsection{Step 7. Simultaneous transport and the resolvent}

Let $g_i,g'_i$ be the honest and changed involutions respectively.
We prove the following bound for the paired actions.
\begin{equation*}\tag{R10}\label{eq:R10}
 \|v_{sr}-v_{g_i(s),g'_i(r)}\|\le E_i,
 \qquad E_0=e,\qquad E_i=100q^2\sqrt{E_{i-1}}.
\end{equation*}
For $r'=g'_i(r)\ne r$, expand $\langle v_{sr},h\rangle$ in the
$r'$ column. The equal-$s$ term is small by the second use of \eqref{eq:R8}.
A term with $s'=g_j(s)$, $j<i$, differs by at most $2E_{i-1}$
from a row overlap at $g'_j(r),r'$. These indices are different
by distinctness of moved neighbors. All remaining terms except
possibly $s'=g_i(s)$ are small by the third use of \eqref{eq:R8}.
By \eqref{eq:R7} and \eqref{eq:R9},
\[
 |\|v_{sr}\|^2-\langle v_{sr},v_{g_i(s),r'}\rangle|
                         \le 60q E_{i-1}.
\]
The reverse comparison gives \eqref{eq:R10} on moved columns. If $s$ is
fixed, the remaining term itself has modulus at most $e$, so
$\|v_{sr}\|^2\le 61q E_{i-1}$ there.

To handle fixed columns let $S,R$ be the sets of fixed points of
$g_i,g'_i$. Their cardinalities agree. Subtracting the sum of \eqref{eq:R9}
over $S$ from the sum over $R$ shows that the squared mass in
$S^c\times R$ is at most the mass in $S\times R^c$ plus $10q^3e$.
The latter region was just estimated. Thus on fixed columns every
moved row has squared norm at most $71q^3 E_{i-1}$. Fixed rows
need no comparison there. This proves \eqref{eq:R10} by induction.

The group of paired permutations on $F^2$ is transitive. Indeed
$J_{a_1}J_{a_0}$ is multiplication by $\theta$ including at zero.
Conjugating the common translation by its powers gives all diagonal
translations since $\theta$ has degree $M$. The last involution
composed with $J_{a_0}$ gives simultaneous multiplication by
$(a/a_0,a'/a_0)$. Conjugation therefore supplies translations along
a second, independent $F$-line. The two lines span $F^2$ because $a\ne a^\prime$.

For the quantitative step set $L=q^2$ and let $T_0$ be half
identity plus one eighth of the sum of the four permutation
operators on the array. On centered arrays $I-T_0\ge(8L^2)^{-1}I$.
Indeed sum the squared differences of all ordered vertex pairs,
divided by $2L$, and join each by a simple path of length below $L$.
Path Cauchy--Schwarz and
$\langle v,(I-T_0)v\rangle=\frac1{16}\sum_{i,x} \|v_x-v_{g_i\times g'_i(x)}\|^2$ give the stated bound.
Since $0\le T_0\le I$, the Neumann resolvent on this subspace
sums in norm. Writing $\bar v$ for the constant mean array,
\[
 \|v-\bar v\|_2
 =\left\|\sum_{j\ge0}T_0^j(I-T_0)v\right\|_2
 \le 8L^2\sqrt L\,E_4.
\]
Here $E_4<q^{-50}$ eventually. Two different entries of one column
are within $16q^5 E_4$, yet their inner product has modulus at most
$e$. Their squared norms therefore sum to at most
$(16q^5 E_4)^2+2e$. Equation~\eqref{eq:R7} gives $\|h\|\le q^{-40}$ for
large $q$. Finally by spectral Jensen and \eqref{eq:R6},
\[
 p^3\le\langle w,K^3w\rangle\le\|h\|+3/N .
\]
This proves the inner theorem with room to spare. The proof uses only the stated assemblage of
functionals on Bob's algebra. It does not assume matricial
approximation of a trace.

\subsection{A fresh value with the changed partner available}\label{app:fresh}

All sizes here are measured against the ambient length $n$, with $a_X,a_Y\le n$. A dyadic length
means a power of two. Use the binary towers of Section~\ref{app:query}, Step 2. Let $\pi_j$ mean
the first $j$ bits. Write $P_A$ for the polynomial with the fixed-length string $A$ as consecutive
field coefficients, constant first and zero-padded at the end.

Choose a positive linear integer allowance $b_*\le2^{-24}\min(a_X,a_Y)$, also at most
$2^{-24}\chi$ in the long case. Take $M$ a dyadic linear length so
\[
 (2C_X+2C_U+10D)M<b_*/16,\qquad s=M/256,\qquad D=4096.
\]
For instance take the largest dyadic satisfying the strict inequality. We will choose a dyadic
fingerprint length $p$ with $4096p\le s$, $4p\le M-3$. The $4p$ advice bits are the two $p$-bit
prefixes and both whole-word polynomial evaluations at the sum of those prefixes in the $p$-bit
field. Interpret them by the advice injection of Section~\ref{app:query}.

Take $x=\pi_{C_X M}X$ and let $t$ be the $DM$ bits after $\pi_s Y$ in $Y$. Use the deterministic formulas
\begin{equation*}\tag{U}\label{eq:inner-key}
 \begin{aligned}
 U&=L_{a,t}x,& Z&=\operatorname{Ext}_{s}(X,\pi_sY),\\
 T&=\operatorname{Ext}_{8s}(Y,Z)=(r_0,t_0),&
 V&=\pi_s(t_0P_U(r_0)).
 \end{aligned}
\end{equation*}
Here $r_0,t_0$ lie in the $4s$-bit field. The same functions on the returned strings have primes,
with $u$ denoting the query $t'$ and $a'$ the returned advice index. Take the independent
extractor entropy requirements at most one third of the respective raw lengths, also for outputs
of up to $2s$ in the short ending below. Choose $p$ a sufficiently small \emph{positive linear}
dyadic length after these extractors, so all their strong half trace errors are at most
$2^{-200p}$. For the long ending impose the same condition on its final extractor, with the slack
specified below. The bounds after \eqref{eq:T5} and \eqref{eq:T2} allow this choice, since no seed
length or extractor grid depends on $p$. Use the largest power of two below a sufficiently small
fixed multiple of $n$.

\subsubsection{Raw entropy with an interactive transcript}

Here is a bound which also makes sense when the budget is a macroscopic fraction of a raw word.
For a uniform $a$-bit word $X$ initially independent of the opposite side, let $B$ denote that
side after interaction and include the classical history $T$. At every fixed length,
\begin{equation*}\tag{H1}\label{eq:H1}
 \omega_{XBT}\ \le\ 2^{-a+b} I_X\otimes \Sigma_{BT},
        \qquad \operatorname{tr}\Sigma_{BT}=1 .
\end{equation*}
This is order on positive functionals, including on the original commuting algebra. Start with the
independent marginal as witness. Local channels and local outgoing records at the conditioning
party push the witness forward by the same channel. At an incoming bit each of the two positive
blocks is bounded by the old block, since summing over the bit preserves the opposite marginal.
Use the old witness tensored with a fair bit, for a factor two. On a public-history-controlled
choice of sender do this on each history block and use the larger cost. The witnesses retain total
mass one. This proves \eqref{eq:H1} by induction, counting teleported qubits as in
Section~\ref{app:header}. When a coalition observes internal messages these are local records.
Restricting to final success decreases the blocks. For a one-sided retained marginal an additional
transfer of $l$ qubits costs $2l$ bits by pinching as in Section~\ref{app:tracial}.

In particular for any $a\ge\alpha N$ and $b\le(\alpha-\delta)N$, with fixed $\delta>0$, an
independent seed of any fixed positive linear length would suffice for the grid extractor of
Section~\ref{app:tracial} to produce $\lfloor\delta N/2\rfloor$ bits with exponentially small
strong error against this normalized marginal. For arbitrary commuting algebras one can either use
the tracial reduction for the finite tests or use the following direct calculation. In the cyclic
representation of the trace-one witness, each dominated block is given by a positive commutant
effect of norm at most $2^{-a+b}$, by the bounded form on vectors $A\psi$ induced by that block.
For a centered bin sum $C$ of these effects its induced functional has norm at most $\|C\psi\|$.
For a \emph{universal} hash with exact off-diagonal collision probability $2^{-l}$ the mean sum of
these squared norms is bounded by the diagonal sum $2^{-a+b}$. For the almost universal hashes in
the grid one instead uses the tracial calculation \eqref{eq:T2}. To justify this latter use
directly on an arbitrary conditioning algebra, approximate the finite tests by the period averages
of Section~\ref{app:tracial} on that algebra alone. Restrict the blocks and witness to the finite
tracial algebra at each stage by the same normal state extension at group coordinate zero.
Domination and the trace masses persist, and all pairings converge. A possibly unbounded tracial
density is handled by common increasing spectral cutoffs of the witness followed by the $L^1$
limit. Thus the independent-seed consequence uses no matrix approximation. The raw estimate alone
supplies neither an independent seed inside a stored word nor the joint change comparison. The
next step accounts for that dependence.

\subsubsection{A macroscopic estimate without an independent seed}

There is a second, direct estimate that uses \emph{both} raw words. This estimate replaces the
six-query step for ordinary extraction and for a restricted set of reports. We give the
restriction explicitly. The unrestricted-return argument below uses the six-query step.

Let $r$ be a dyadic field width, $m=r\lfloor\min(a_X,a_Y)/r\rfloor$ and $1\le l\le r\le m$. Read
the first $m$ bits on each side as vectors $x_*,y_*$ over the $r$-bit field, and set
\[
 G(x,y)=\pi_l\left(\sum_{j=1}^{m/r}x_j y_j\right).
\]
The remaining raw bits may still control the operations. For the actual normalized protocol of
cost $b$, including any final local suboperations, we have in \emph{full} norm
\begin{equation*}\tag{H2}\label{eq:H2}
 \left\|\omega^{\rm ok}_{G Y T B}
       - U_l\otimes\omega^{\rm ok}_{Y T B}\right\|_1
       \le \sqrt{(2^l-1)2^{b-m}} .
\end{equation*}
Here $T$ is the public record and $B$ is the entire retained side at Bob, including his output.
There is a separate estimate with the sides interchanged. No header or field seed is assumed
hidden in the prior. The statement concerns a single comparison on a substate, without
normalization by its success probability.

To prove this, use a common cyclic vector $\psi$ with local ancillary wires initialized. Pad the
binary protocol to depth $b$. Write $n_A(\tau),n_B(\tau)$ for the numbers of bits sent by the
respective parties on a path $\tau$. For a prescribed path, let $A_{\tau x},B_{\tau y}$ be the two
local columns with their filters and put $E_{\tau x}=A_{\tau x}^*A_{\tau x}$. The \emph{two
different weights} needed below satisfy
\begin{equation*}\tag{H3}\label{eq:H3}
 \begin{aligned}
  \sum_\tau 2^{-n_B(\tau)}\,\mathbb E_x\langle\psi,E_{\tau x}\psi\rangle&\le1,\\
  \sum_\tau 2^{-n_A(\tau)}\,\mathbb E_y\|B_{\tau y}\psi\|^2&\le1 .
 \end{aligned}
\end{equation*}
For the first inequality, supply Alice with a fresh fair incoming bit whenever Bob speaks.
Whenever Alice speaks, keep her actual instrument. These probabilities sum to at most one, even
when the next speaker depends on earlier bits. The other experiment reverses the roles. In the
joint experiment the actual mass uses both columns and has \emph{no} such weights. The weights in
\eqref{eq:H3} will be used only inside Cauchy--Schwarz.

A block test is a contraction $D_z(\tau,y)$ on Bob for each key value $z$. Suppress $\tau,y$ and
put $D^{[u]}=2^{-l}\sum_z(-1)^{u\cdot z}D_z$. Then $\sum_u(D^{[u]})^*D^{[u]}\le I$ by character
orthogonality. For $u\ne0$ put
\[
 P_{\tau u}(y)=\mathbb E_x\,(-1)^{u\cdot G(x,y)}E_{\tau x}.
\]
The bilinear form $u\cdot G$ is nondegenerate on the two $m$-bit spaces. For any nonzero
difference of $x_*$ the field sum as a function of $y_*$ is onto, so the corresponding nonzero
linear functional averages to zero. Orthogonality, Jensen on the unused bits and $E^2\le E$ yield
\[
 \mathbb E_y\|P_{\tau u}(y)\psi\|^2
 =2^{-m}\mathbb E_{x_*}\|(\mathbb E[E_{\tau x}\mid x_*])\psi\|^2
 \le 2^{-m}\mathbb E_x\langle\psi,E_{\tau x}\psi\rangle .
\]
The zero Fourier term cancels exactly against the comparison marginal. By commutation the
remaining tested difference is
\[
 \sum_{\tau,u\ne0}\mathbb E_y
 \left\langle P_{\tau u}(y)\psi,\,
 B_{\tau y}^*D^{[u]}(\tau,y) B_{\tau y}\psi\right\rangle .
\]
Weight the first vector by $2^{-n_B(\tau)/2}$ and the second by $2^{-n_A(\tau)/2}$. Their squared
list norms with the uniform $y$ measure are at most $(2^l-1)2^{-m}$ and $1$, respectively, by
\eqref{eq:H3}, contraction of $B_{\tau y}^*$ and the two orthogonality estimates. Undoing the
weights in the pairing costs exactly $2^{b/2}$ on every path. This proves \eqref{eq:H2} directly
in the original commuting representation. It bounds the actual probability-weighted sum of
conditional norms because the tests can depend on $(\tau,y)$. Only one Cauchy--Schwarz estimate is
used across the entire tree. There is no sum of fixed-history trace error estimates.

\paragraph{Which reports are covered.} Suppose the equality flag and the returned $G$ on change,
with a star on equality, can be made available on the tested side using $q$ more classical bits of
deterministic communication on the retained labels. Append that calculation, retain the desired
report and discard any extra records. Then \eqref{eq:H2} holds with $b+q$ in place of $b$. For
example if Alice's returned prefix $x'_*$ on change belongs to a known list of size at most $2^a$,
the two equality bits and its list position suffice for Bob, with $q\le a+2$. The list may be
specified by the public transcript. Local equality followed by a public change bit suffices to
schedule these messages. This comparison permits arbitrary local quantum processing subject to
that report condition. It does not provide the report at this price for unrestricted returns. A
transfer of $j$ idle qubits in such an experiment can be charged separately as $2j$.

For $\min(a_X,a_Y)-b-q\ge\delta N$ take the largest dyadic $r\le\delta N/4$ and $l=r$. Then
$m-l-b-q\ge\delta N/2$, so the right side is at most $2^{-\delta N/4}$. For example, with two raw
words of length $\lfloor N/2\rfloor$, one can take $r=l$ the largest dyadic at most $N/32$ and
$q=O(1)$. For $b=2N/5+O(1)$ the margin $m-l-b-q$ is at least $3N/80-O(1)$. Here the raw words
occupy essentially the whole storage. This numerical example demonstrates extraction, with no
positive payload rate asserted at this budget.

\subsubsection{The transcript in the header experiment}

The next estimates are on the actual normalized interactive experiment. Let $\tau$ be the padded
classical history after teleportation. Conditional on the numerical value $\tau$ \emph{before
imposing consistency}, there is a local contraction on each side which supplies the prescribed
incoming messages and filters outgoing values. This is the usual rectangle property of a
deterministic route once the history is fixed. A private strategy can retain extra coherent work.
To subselect one successful record we combine these filters with all local consistency tests for
the later record. Their joint mass is the original probability of that complete record, with no
public-string prefactor.

There is a small technical point about the tracial reduction in Section~\ref{app:tracial} for
interactive protocols. At fixed sizes the histories and the retained finite wire tests are finite.
Each local strategy with specified histories can be represented for the needed calculations by the
finite family of its local branch columns, including finite outcome labels. The local inequalities
on each such column suffice for calculations on fixed records. For calculations requiring
completeness of an instrument, complete the column before applying the reduction. Thus one may
work in the original model to count records, establish marginal domination and apply the guessing
bound, then use Section~\ref{app:tracial} separately for a fixed local completed pair and any
finite test of a retained record. The mass of this record converges. In normalized estimates one
can use its actual approximating mass in each division and take limits at positive mass. No
approximation of a normalized interactive tree by independently normalized leaves is required.

\subsubsection{Completion and selection with two local flags}\label{app:filter-order}

For antecedents of the two local outcome flags and the accounting
of communication between sources, see the quantum measurement and
communication models of Aggarwal, Boddu, Jain and
Obremski~\cite[Definitions 3--4]{ABJO}. Here we keep the unnormalized
successful functional when applying the commuting comparison.

We prove the common estimate for a physical transcript of cost $b$,
including the empty transcript at $b=0$. Here $b$ counts communication,
$F$ is an equality flag, and $L$ denotes a retained register or its
classical record as specified below. Neither $b$ nor $F$ denotes
the gate arity or the external reference in this argument. At $b=0$
the following calculation starts directly with two local suboperations.
It is independent of the directional smoothing argument.

For a successful instrument with rows $A_{x',e}$ at $X$, complete it by the row
\[
 A_{\rm fail}=(I-\sum_{x',e}A_{x',e}^*A_{x',e})^{1/2}
\]
with dummy returned word, separate environment and failure bit $f_A=1$. Put $f_A=0$ on all
original rows. Do the same with $f_B$ at Bob. The construction is local even for diffuse
resources. In the inner game the left functionals now sum to exactly $D_*$ and the right first
effects to $I$. The instruments before completion could have sums depending on the questions. The
proof on ordered words also allows sub-sums dominated by these two bounds. We use completion to
make the no-signalling marginals literal equalities. Write $\widetilde\omega$ for the full flagged
functional, $E_{00}$ for restriction to $(f_A,f_B)=(0,0)$ and $L$ for all registers retained
besides $K$ and the flags. Exactly
\[
 E_{00}\!\left(\widetilde\omega_{KLf_A f_B}-U_\ell\otimes\widetilde\omega_{Lf_A f_B}\right)
   =\omega^{\rm ok}_{KL}-U_\ell\otimes\omega^{\rm ok}_{L}.
\]
Here the label restriction is positive, trace nonincreasing and contracts the predual norm by
direct summation. All complementary and mixed outcomes lie in the other three summands. Neither
the honest encoding nor the adversary has to transmit the two bits.

For the physical protocol first complete the final filters at the actual history. For the proof on
a prescribed history one can use the same two flag coordinates for the completion of the full
local columns including transcript consistency. Only the $(0,0)$ part of this latter calculation
is used. All missing mass is assigned to failure. These two completions have identical successful
blocks.

The auxiliary record $L$ contains the four prefixes, four evaluations, two word equalities and two
local flags. Exchange prefixes before evaluations and pad failures. Thus
\begin{equation*}\tag{F}\label{eq:F}
 |L|=8p+4,\qquad
 \Pr_{\tau,L}\{\Pr[\tau,L]<2^{-32p}\}\le 2^{b+4-24p}.
\end{equation*}
This is a bound on the mass of rare \emph{records}, from the size of their alphabet. The original
two-bit increment contributes a factor four. It never changes the cutoff $32p$.

We detail the advice estimate because the opposite prefix need no longer be independent after the
protocol. The guessing probability of a uniform $p$-bit prefix at the opposite party, even given
its own original word, starts at $2^{-p}$. A received bit can multiply this probability by at most
two. To see this for adaptive public histories, condition on each old history. A complete
operation at the other end preserves the marginal summed over the new bit, by commutation.
Randomly choosing one of the two guessing measurements before receiving the bit achieves at least
half the refined success. A local operation cannot increase guessing probability when all its
outputs are retained. Add the old history probabilities and iterate. Thus the final probability is
at most $2^{b-p}$ in either direction. A list of at most $n$ candidates costs a further factor at
most $n$ by selecting a uniform list position with padding. On a changed word and equal advice the
prefixes agree. The difference of the two word polynomials is nonzero, and the roots translated by
the known prefix form such a list for the opposite original prefix. Apply the estimate to the
complete instruments before any success restrictions. Both sides together contribute at most
$2n2^{b-p}$ collision mass. This is the place where a communication budget comparable to the raw
source lengths would require a new estimate.

Hereafter take a successful, consistent record $(\tau,L)$ of probability $\lambda_0\ge 2^{-32p}$,
outside the collision set. The following calculation concerns its conditional state. The
fixed-history columns are used with both flags, and the only charge for normalization is
$-\log\lambda_0$. In particular for either original raw word of length $h$ the block domination
against the opposite laboratory before further sends is $2^{-h}/\lambda_0$ times a common state.
Indeed before the opposite filter every corresponding block is bounded by $2^{-h}$ times the
untouched marginal by completion and no signalling. Applying the opposite filter preserves
domination with a common substate which can be padded to a state. This accounts for the
interactive communication together with the auxiliary record.

\begin{enumerate}
\item \emph{Guessing $U$.} Freeze the numerical indices first, without imposing consistency. The
$x,t$ inputs are independent uniform. Other bits are local auxiliary inputs, which Bob may
generate coherently conditional on $t$. Copies of $t,u$ at Alice dephase these labels on Bob's
side. Tracing Alice dephases her original and returned labels. Thus Bob with the copy of $U'$ has
guessing probability at most $2^{-M}$ by Section~\ref{app:query}. On equality use a distinct dummy
index and discard the answer. Now impose the record. The Alice predicate selects positive
subblocks of this assemblage, while Bob's predicate is a filter on his retained labels. At fixed
$U'$ the latter can be folded into his guessing measurement, completing any missing effects. More
precisely, for an instrument branch $t,u$ with residual map $\mathcal B_{tu}$, Bob filter $Q$ and
guessing effects $M_y(b)$, the pulled-back effects are $\mathcal B_{tu}^*(Q^*M_y(b)Q)$. Their sum
is at most $\mathcal B_{tu}^*(I)$ and the missing effect may be assigned to any one guess. The
transcript is fixed, so the only numerical input supplied by Alice to this guessing measurement
that varies between summands is the changed answer. The extra Alice filter cannot increase the
resulting nonnegative success sum. Division by $\lambda_0$ therefore gives at most $2^{-M+32p}$.
In particular the index in this use of the game was fixed before the filters were applied.

\item \emph{First seed.} Bob sends copies of the original and, on change, returned $s$-bit
prefixes, then the query labels. For the freshness of $Z$ first run Alice's instrument and copy
her single consistency predicate to unprocessed Bob, using the prescribed record. This costs at
most one bit in the entropy of $X$, even though that predicate includes her success. Use the
independent original prefix as seed. Given it, generation of the remaining bits of $Y$, Bob's
instrument, his consistency filter and copying the returned prefix away are channels or
subchannels on the conditioning side. The original prefix copy retained by Alice removes
coherences between seeds there. The filters do not test $Z$ and have the same probability on both
comparison states. The half trace error after normalization is at most $2^{32p-200p}=2^{-168p}$,
giving factor error at most $2^{-83p}$. Further query copies away from Bob preserve this. For the
guessing estimate in step 1 the two prefix copies are channels on Bob, and can be made after the
query copies on that marginal.

\item \emph{Protecting the changed value.} Alice sends $Z$, and Bob forms $T$. Rule \eqref{eq:T5}
gives freshness of $T$ against Alice. Alice sends $Z',U'$ on change, so Bob can compute $T',V'$
before sending $T$. These sends preserve the bound against Alice. To bound the guessing
probability of $U$ against Bob, the $U'$ copy could have been given early and left idle. The extra
$Z,Z'$ cost at most $2s$ bits, giving
\[
 p_g(U)\le 2^{-M+32p+2s}.
\]
The polynomial-and-multiplier hash in \eqref{eq:inner-key} has collision excess at most
$2n2^{-4s}$. Hence its independent half trace error is at most
\[
 \tfrac12\sqrt{2^s(2^{-M+32p+2s}+2n2^{-4s})}\le2^{-s}
\]
eventually. Bob now sends $T$. By \eqref{eq:T5} Alice's $V$ is fresh against Bob including $V'$ on
change. On equality omit the primed computations after the record. For example the error of $T$ is
bounded by $2\cdot2^{-83p}+\sqrt{2}\,2^{-100p}$ and that of $V$ by twice this plus
$\sqrt{2}\,2^{-s/2}$, at most $2^{-79p}$ eventually.
\end{enumerate}

All computations in the schedule keep their classical controls. Each send copies a label, leaving
an untouched copy at its origin. The original and returned word registers are dephased at the end.
Within each block of all those labels every auxiliary value is fixed, so forgetting the extra
copies gives exactly the required retained laboratory, with no additional disturbance on that
block. In particular the proof does not reveal the entire other input to the guessing measurement.

For explicit accounting the messages through $T$ cost at most
\[
 |L|+2s+2DM+2s+C_U M+8s
 =8p+4+(2D+C_U)M+12s .
\]
Even adding $8s$ for short final messages gives less than $b_*/2$ eventually. This counts a
worst-case deterministic protocol on \emph{all} records, including the records dropped for
security estimates. The raw entropy deficit against the other laboratory at any stage is bounded
by $32p+b_*$, before an idle wire or a separate long report. This follows either by propagating
domination after fixing the initial record or by dividing the original subblocks by $\lambda_0$
and charging later classical sends. The bias and flag expenses are paid once. In particular they
do not multiply by the number of returns of the physical channel.

\subsection{Long keys and short two-sided keys}\label{app:endings}

\paragraph{Long output.} Take $S=\operatorname{Ext}_s(Y,V)$ and
$K=\operatorname{Ext}_{\ell}(X,S)$, the latter with required entropy $\ell+\lfloor\chi/2\rfloor$.
Include the former in the one-third entropy choices. On change Bob already knows $V'$. He sends
$S'=\operatorname{Ext}_s(Y',V')$ to Alice before receiving $V$. She can compute $J$ and must send
its \emph{entire} $\ell$ bits before receiving $S$. It suffices to do this after Bob forms $S$.
His $S$ is fresh against Alice with $S'$ there by \eqref{eq:T5}, and receiving $J$ cannot hurt
that estimate. At the last extraction the raw $X$ entropy against Bob is at least
\[
 a_X-32p-b_*-\ell\ \ge\ \ell+\chi/2 .
\]
This uses the one-bit-per-bit classical bound on the report. The inequality would generally fail
with an extra charge of $\ell$. On equality the report is the star and no primed sends are needed.
Another application of \eqref{eq:T5} proves the long comparison.

\paragraph{Short two-sided output.} For $a_X=a_Y=h$ use $\ell\le s$ and
\begin{equation*}\tag{K}\label{eq:K}
 (W_1,W_2)=\operatorname{Ext}_{\ell+s}(Y,V),\qquad
 K=W_1+\operatorname{Ext}_{\ell}(X,W_2),\qquad |W_1|=\ell .
\end{equation*}
Bob sends the primed pair on change before receiving $V$, enabling Alice to compute $J$. If Bob is
sending the idle wire, he sends it now. His $Y$ entropy against Alice is at least
\[
 h-2\lfloor h/4\rfloor-b_*-32p-4s>h/3 .
\]
After receiving $V$ the pair is fresh against Alice by \eqref{eq:T5}. For Alice as the tested
party, dephase her input and keep the second word in the comparison. The uniform first word then
masks the last summand exactly. For Bob as the tested party, Alice sends $J$ and the idle wire
before taking $W_2$. Bob sends a copy of $W_1$ first, retaining it. Freshness of $W_2$ against
Alice including this copy costs at most twice the pair error by comparing joint and marginal. The
same $h/3$ bound holds for $X$. The last transfer in \eqref{eq:T5} gives freshness of the last
summand against Bob including $W_1$, so adding it gives \eqref{eq:H}. Omit all primed steps on
equality. These are two separate estimates, never a simultaneous disclosure of both laboratories.
The only auxiliary communication that counts for the deterministic protocol computing change and
$J$ consists of the classical copies, of length less than $b_*$.

\paragraph{Averaging over the retained records.} After $V$, three transfers, a marginal comparison
and full-norm conversion cost at most $2^{-70p}$ on each retained normalized record for
sufficiently large lengths. The predual norm on classical records is the sum of block norms. With
$\Delta_{\tau,L}$ the normalized difference on that record we have
\begin{equation*}\tag{H4}\label{eq:averaged-header}
 \begin{aligned}
 e_H(b)&\le
   \sum_{\rm retained}\Pr[\tau,L]\,\|\Delta_{\tau,L}\|_1
       +2\Pr[\text{rare or collision}]\\
 &\le 2^{-70p}+2^{b+5-24p}+4n\,2^{b-p}\le 2^{-p/3}.
 \end{aligned}
\end{equation*}
The last inequality holds eventually for $b\le p/4$ and $4\lceil\log n\rceil\le p$. Neither the
kept-record term nor the full error at zero communication was multiplied by the number of
histories. The two terms involving $b$ come from record tails and prior guessing. The proof still
has a small positive coefficient because $p$ is a small fixed fraction of length, chosen after the
six-query and extractor constants. Taking $b=0$ gives the two-flag comparison for isolated
suboperations.

\subsection{A large allowance in one direction with unrestricted returns}\label{app:direction}

We now prove Theorem~\ref{thm:header-direction} for arbitrary interleaving. Alice can send $B_0$
bits, and the rest of the protocol can send $B_1$ bits. These are worst-case bounds, simultaneous
or interactive, after teleporting as in Section~\ref{app:header}. Include all messages except
Alice's in the latter budget. Assume
\[
 \Delta_0=\min(a_X-B_0,a_Y)=\Omega(n).
\]
We construct a different polynomial-time short key for which \eqref{eq:H} holds against Bob,
without idle wires, with $e_H\le 2^{-p/3}$ for some $p=\Omega(n)$, provided $B_1\le p/4$ and
$\ell\le s$. There is \emph{no restriction} on the returned words or requirement of short reports
for the function $G$ of \eqref{eq:H2}. The larger budget is charged against $a_X$ before choosing
the six-query sizes. The advice is changed. In particular its seed for testing $Y$ is not a short
prefix of $X$ available before Alice sends her messages.

\subsubsection{Key and order of scales}

Put $h_0=\lfloor\Delta_0/2\rfloor$. Choose $b_*,M,s$ as at the start of Section~\ref{app:fresh}
with $h_0$ in place of both lengths in the allowance constraint. All ordinary grid calls in
\eqref{eq:inner-key} and \eqref{eq:K} use the real raw input lengths and require entropy at most
$\lfloor h_0/3\rfloor$. Set their parameters first, using maximum outputs of $s,8s,2s,s$
respectively. Choose a positive linear dyadic seed width $\rho\le s/4096$ small enough that each
of these independent errors is at most $2^{-200\rho}$. Use consecutive disjoint fields in $Y$ of
lengths $s,DM,\rho,p$, denoted $S_0,t,R_0,\gamma$, so that $S_0=\pi_sY$. Define
\begin{equation*}\tag{D1}\label{eq:D1}
 x=\operatorname{Ext}_{C_X M}(X,R_0),\qquad
 v=\pi_p x,\qquad
 a=(R_0,\gamma,v,P_X(\gamma),P_Y(v)).
\end{equation*}
The new grid call on $X$ uses required entropy $\lfloor h_0/3\rfloor$, which exceeds $C_X M$ by a
linear amount. \emph{After} fixing that grid choose $p$ dyadic, positive linear, with
$p\le\rho/4096$ and its independent error at most $2^{-400p}$. The evaluation field has $p$ bits.
The advice has $\rho+4p\le M-3$ bits. Use these $x,a$ and the same $t$ in \eqref{eq:inner-key},
then \eqref{eq:K}, with the same formulas on returns. No part of the key uses the transcript.

\subsubsection{Conditioning the long messages}

For the analysis supply the messages from senders other than Alice from a fair tape $g$ of length
$B_1$. Give each original strategy just its usual view. At padded or inconsistent histories define
complete continuation instruments respecting the two stream lengths, since such extensions do not
alter a consistent block. Use all Alice emissions actually produced, padding the two streams with
deterministic zeros to their bounds. Holding $g$ fixed, run Alice's complete instrument alone
first, including her returned label, her flag and her emission stream $c$. We retain the flag
without imposing success. Deterministic routing from public history makes this possible. Execute
the other laboratory with prescribed inputs and filter its outputs for consistency with $g$,
including padding. Its success block for fixed $g,c$ is a local suboperation. The correct time
order gives the same products because the two sets of entries commute. This description works when
some of the other messages are internal to a coalition, by retaining their outcomes and imposing
the corresponding filters.

Write $p_g(c)$ for Alice's probability and $\nu(g,c)=2^{-B_1}p_g(c)$. These weights sum to one. On
the conditional state at $g,c$, write $q$ for any further joint success probability including
consistency. The corresponding \emph{actual} mass is $2^{B_1}\nu(g,c)q$. This follows by expanding
the two local columns at a prescribed history. Only one tape agrees with the non-Alice stream of
any completed history. Thus actual successful masses sum to at most one. All estimates below on
kept normalized records use those actual masses. In particular $B_0$ never appears as a multiplier
on a header error.

Discard streams with $p_g(c)<2^{-B_0-\lfloor\Delta_0/4\rfloor}$. Their total $\nu$-mass is at most
$2^{-\lfloor\Delta_0/4\rfloor}$. For each remaining stream before imposing the other filters, $Y$
is still independent uniform. Each $X$ block against the unprocessed opposite side is dominated by
$2^{-a_X}/p_g(c)$ times its initial marginal. This follows by dropping the single Alice effect at
fixed $X$. In particular the entropy of $X$ is at least $3\Delta_0/4$ up to rounding. The same
bound holds when $R_0$ is given. The large alphabet for $c$ has been paid for in this raw entropy
estimate.

For rigor one can now work on a tracial array at fixed $g,c$. On Alice approximate the completed
instrument for the whole stream for each $X$, keeping its designated block, and on Bob the
prescribed local filter and any tests, as in Section~\ref{app:tracial}. Normalize the former block
by its own probability, which tends to $p_g(c)$. There is slack to use entropy $h_0$. Before the
other filters the state has a coherent $X$ label at Alice, her outputs including $X'$, and all
laboratory environments. Keep duplicate copies of classical controls when tracing out Alice. The
estimates below are uniform on this conditional experiment, including after averaging over $R_0$.
The stream weights in the limit are the original ones. This avoids requiring consistent
approximants for distinct streams.

\subsubsection{An independent input for the inner game}

Send or fix the numerical value of $R_0$ in the proof. It is independent of the conditional state
just described. By the new grid estimate the average half trace error of $x$ against unprocessed
Bob given $R_0$ is at most $2^{-400p}$. Discard seed values with that conditional error greater
than $2^{-300p}$, of conditional mass at most $2^{-100p}$. The remaining bits of $Y$, including
$t,S_0,\gamma$, are still independent uniform before Bob's operation.

For a retained seed compare two arrays. The actual one has the new label $x$ computed on Alice,
kept separately from $X$. In the auxiliary array $x$ is uniform with exactly the same Bob density
at each $x$. They can be chosen to differ in Hilbert norm by at most $2^{-149p}$. To see this,
apply \eqref{eq:T3} to the block densities indexed by $x$ against Bob. Factor each actual block by
its portion of the actual array with $x$ kept on Alice. Match a factor of the desired block by the
padded right unitary of Section~\ref{app:tracial}, separately for every $x$, then take the direct
sum on Alice. This construction preserves the actual array up to zero padding. In the auxiliary
array every normalized $x$ block is obtainable from a single purification of the common Bob
density by a local isometry depending on $x$, by the same factor alignment with zero error.
Consequently it is a legitimate independent input to Section~\ref{app:query}. The auxiliary $X$
need not have its old distribution, nor need recomputing $x$ from it give the assigned label. All
subsequent operations use the separately retained original $x$ in \eqref{eq:D1} and $U$. The raw
$X$ is used for $Z$ and all the other original raw-word functions. These are well-defined
controlled operations on both arrays.

For advice collisions in the actual experiment, a change of $X$ with matching advice forces
$\gamma$ into the root list of $P_X-P_{X'}$. This costs at most $n2^{-p}$ before consistency since
$\gamma$ is independent of Alice at fixed $g,c,R_0$. A change of $Y$ with matching advice forces
$v$ into the root list for $Y,Y'$. Bob's state even with $Y$ is within half trace error
$2^{-300p}$ of having an independent uniform $v$ before he processes it. Completing the operation
and using the list test bounds this second mass by $n2^{-p}+2^{-300p}$. Taking positive subblocks
only decreases each bound. These estimates include changes of both words.

\subsubsection{Conditional smoothing without magnifying the new grid error}

After the two physical operations the proof record contains both advice strings, the two
equalities and the two completion flags. Exchange $R_0,R'_0,\gamma,\gamma'$ first, then the two
$v$ values, then evaluations. The predicates at fixed numerical record are local. Its size is at
most $2\rho+8p+4$. The conditional mass here is relative to $g,c,R_0$ before any Bob consistency
test. Drop successful records with conditional mass $q<2^{-8\rho}$. Their summed conditional mass
is at most $2^{8p+4-6\rho}$.

It would be incorrect to divide the grid error $2^{-400p}$ by this last cutoff. Instead run the
same record instrument on the two aligned arrays and let $\psi_i,\widetilde\psi_i$ be the
resulting unnormalized vectors at record $i$, before further sends. The entire column is
contractive, so
\[
 \sum_i\|\psi_i-\widetilde\psi_i\|^2\le2^{-298p}.
\]
Drop records with $\|\psi_i-\widetilde\psi_i\|>2^{-50p}\|\psi_i\|$. This costs actual conditional
mass at most $2^{-198p}$. On each remaining record the auxiliary mass is at least $q/2$ and the
two normalized vectors have distance at most $2^{1-50p}$ by the triangle inequality for their
norms. The bound persists under every subsequent common isometry and partial trace. It is a
smoothing bound for the source used at the $V$ step. We will use the actual source at all other
extraction steps.

In the auxiliary experiment freeze the two numerical advice indices and $R'_0$ \emph{before}
testing the predicates. Even the changed vector $x'=\operatorname{Ext}_{C_X M}(X',R'_0)$ is then
an Alice output. The true $x$ label is the independent game input, $t$ is uniform independent and
Bob can generate the remainder of $Y$ conditional on $t,R_0$. On change the two indices are
different by the record choice. On equality use the dummy comparison of Section~\ref{app:fresh}.
The inner theorem and the filtered measurement argument of step 1 of Section~\ref{app:fresh} apply
verbatim, since the auxiliary preparation at given $x$ acts only on Alice. They bound the guessing
probability of $U$ with the changed answer at Bob by $2^{-M+8\rho+1}$ on this normalized auxiliary
record. Disclosing $Z,Z'$ raises it to at most $2^{-M+8\rho+1+2s}$. The independent hash estimate
for $V$ is thus at most
\[
 \tfrac12\sqrt{2^s(2^{-M+8\rho+1+2s}+2n2^{-4s})}\le 2^{-s}.
\]
The distance $2^{1-50p}$ will be charged \emph{after} this estimate via \eqref{eq:T5}. It is never
multiplied by the number of possible $Z$ or $Z'$ values.

\subsubsection{The actual raw words and the ending}

For each retained record in the actual experiment use step 2 of Section~\ref{app:fresh} with $S_0$
as the initial seed. In detail, before Bob's operation at fixed $g,c,R_0$, Alice's record
predicate uses only local labels and numerical guesses. Its copied bit costs at most one bit of
the $h_0$ raw entropy. It does not inspect $S_0$. The other values at Bob can be generated
conditional on the independent $S_0$, including his filter for the stream. After restricting to
the selected record, the half error for $Z$ is at most $2^{8\rho-200\rho}$ and its factor error is
at most $2^{-95\rho}$. The original $Y$ had entropy $a_Y-\rho$ against Alice after $R_0$ was
fixed. Conditional domination on the two sides now gives at least
\[
 \min(h_0,a_Y-\rho)-8\rho-b_*>h_0/3
\]
for the raw words up to the final extraction. Indeed the consistency predicates are local at the
prescribed record, followed by the classical copy charges of
Sections~\ref{app:fresh}--\ref{app:endings}. The extra $2\rho$ in the record costs fit since
$s=M/256$ and $\rho\le s/4096$.

Use the same copy order as in steps 2 and 3 and the short ending of Section~\ref{app:endings}. The
$T$ factor error is at most $2\cdot2^{-95\rho}+\sqrt{2}\,2^{-100\rho}$. At the $V$ transfer the
source marginal at Bob with $U$ is within factor distance $2^{1-50p}$ of the auxiliary one just
estimated. Thus \eqref{eq:T5} bounds the new error by twice the $T$ error plus
$2^{2-50p}+\sqrt{2}\,2^{-s/2}$. No later step needs the auxiliary array. The remaining transfers
for \eqref{eq:K}, the marginal comparison and conversion to full norm give at most $2^{-40p}$
eventually on any kept record. Dephasing the original and returned labels and forgetting proof
copies recovers the requested physical block. Conditioning on the original $R_0$ is permitted
since it is a function of $Y$ at Bob.

Finally integrate with the true successful masses. The discarded masses above were bounded
relative to the normalized $\nu$ experiment before non-Alice consistency, hence their total actual
price in full norm gives
\begin{equation*}\tag{D2}\label{eq:D2}
 \begin{aligned}
 e_H\le {}&2^{-40p}+2^{1+B_1}\big(
 2^{-\lfloor\Delta_0/4\rfloor}+2^{-100p}
 +2n2^{-p}+2^{-300p}\\
 &\hspace{38mm}{}+2^{8p+4-6\rho}+2^{-198p}\big)
 \le 2^{-p/3}.
 \end{aligned}
\end{equation*}
All estimates at fixed streams can be passed to the limit before the finite weighted sum, using
the tracial reduction above. In particular the conditional conclusion concerns the physical
successful functional and its true marginal, irrespective of which intermediate records were
discarded in a tracial approximation. This proves the directional version of \eqref{eq:H}.
Swapping input roles gives a different design for the opposite large direction. There is no
assertion that the same encoder can be used for either choice after storage.

\paragraph{Choice of constants in the two applications.}
For the directional statement take a fixed dyadic lower bound on $\eta$ and
size the construction using the corresponding design surplus. Equations
\eqref{eq:D1} and \eqref{eq:K} together with \eqref{eq:inner-key} specify the
function on either input pair. All truncations and all orders of field
coordinates are fixed in advance. Each grid has a bounded number of stages
for fixed slack, and the linear pencil uses a fixed finite list and polynomial
field arithmetic. All calculations of the key are deterministic and take
polynomial time. Only the proof uses a tape, laboratory state or measurement.
If $p\ge p_*n$ and $s\ge s_*n$ eventually, choose
$c_1\le p_*/4$, $c_2\le s_*$ and $c_3\le p_*/3$.
The bound \eqref{eq:D2} proves Theorem~\ref{thm:header-direction}.

For the balanced application set $n=H$, $a_X=a_Y=H$. The surplus is at least
$\rho H$ under \eqref{eq:cut}, so we may take $c_\rho\le c_1$,
$\beta_\rho=c_3$ and $c'_\rho\le\min(c_2,\beta_\rho/2)$.
For the unequal application set $n=2\lambda$, $a_X=2\lambda$,
$a_Y=\lambda$ and $B_0\le5\lambda/4$. Now $\Delta_0\ge3\lambda/4$.
Use the constants for $\eta=3/8$ and fix a positive dyadic
$\gamma\le\min(1/16,2c_1,2c_3,200c_2)$.
The largest power of two $m_0\le\gamma\lambda/100$ then satisfies
$\gamma\lambda/200<m_0\le c_2 n$.
Thus $B_1\le\gamma\lambda$ gives error at most $2^{-\gamma\lambda}$.
The transmission of the shorter word on a reversed edge consumes $\lambda$
bits of Alice's allowance and leaves $\lambda/4$ for the other reports.
This uses unequal uniform sources throughout.

\section{Positive comparisons and two-sided keys}\label{app:keys}
This appendix and Appendices~\ref{sec:linear}--\ref{sec:qqend} develop the
two-laboratory construction of Peng and Wu~\cite{Split}. We give the details
for the same full norm and the same order of operations as in
Section~\ref{sec:gates}. The key lemma alone suffices for
Sections~\ref{sec:scattered}--\ref{sec:comparison-end}. The construction for
Section~\ref{sec:parallel} also needs a comparison on data held in the two
laboratories themselves. In particular we must control a test that acts
jointly on the decoded data and a reference.

Throughout these appendices $\tr$ uses the trace convention of
Section~\ref{app:tracial}, $\Delta$ denotes half trace distance on states,
and $\one$ denotes an identity or an indicator. A cost $b$ counts one
per classical bit and two per qubit, with the history convention of
Appendix~\ref{app:header}. It is unrelated to gate arity.
\subsection{Positive comparisons over a communication tree}\label{sec:lift}
Write $\mathcal A$ for the accepted decoded map, with codomain $M$. We will apply the following lemma to
each of the quantum constructions.
\begin{lemma}\label{lem:lift}
Suppose that for every product of commuting local suboperations there are a scalar $p\ge0$ and a positive
operator $\Omega$ on $M$ such that
\begin{equation}\label{eq:accepted}
 \|\mathcal A-p\,\id-\Omega\tr(\,\cdot\,)\|_\diamond\le\delta .
\end{equation}
Then every interactive channel of cost at most $b$ satisfies \eqref{eq:security} with error at most
$\min(2,4\cdot 2^b\delta)$.
\end{lemma}
\begin{proof}
Replace each transmitted qubit by teleportation on a fresh Bell pair. The four normalized Bell bras send
each basis input to a known Pauli applied to it with amplitude $1/2$. Linearity gives the identity with
references and commuting memories. The resulting classical decision tree has depth at most $b$ and at
most $2^b$ leaves. At a fixed leaf prescribe the incoming messages and select the prescribed outgoing
outcomes in each laboratory. The corresponding local suboperations commute, and summing their accepted
maps gives exactly the original accepted map. Sum the positive comparisons with no division by leaf
probabilities. This gives error $\Delta\le 2^b\delta$.

The sums $p,\Omega$ are positive and independent of the input.
Section~\ref{sec:completion} therefore gives full error at most
$\min(2,4\cdot 2^b\delta)$, including the original failure flag.
\end{proof}
In particular an accepted comparison survives a fixed-size limiting argument. The two coefficients in
\eqref{eq:accepted} have combined mass at most $1+\delta$ and belong to a compact finite-dimensional set.

\subsection{The isolated two-word experiment}\label{app:isolated}
For use on a fixed branch of a circuit, we spell out the key construction
with no messages during the physical operations. Its internal classical
messages only describe rectangles in the subsequent analysis. We use
the grid with the rank guarantee in Lemma~\ref{lem:gridlinear},
the guessing form of \eqref{eq:T2}, the distance bounds
\eqref{eq:T3} and the retained-copy transfer \eqref{eq:T5}.
For an idle output, include the entire output wire in the sending
instrument before cyclic compression as in Section~\ref{app:tracial}.
The two directions of the estimate may use different tracial
approximations. All fields, projections, truncations and advice indices
are chosen identically in the two directions.

We first obtain an intermediate $V$ close to uniform for Bob even given the corresponding changed $V'$.
It will supply a short key tested from either side, or a longer key tested against one side with the
other data laboratories included. When both shares contain data (the QQ case), either laboratory may
receive the whole changed key together with part of the opposite output. These are separate comparisons.
Use the towers, prefix map $\pi_j$ and coefficient polynomials $P_A$ of Section~\ref{app:fresh}. Take
independent uniform words $X,Y$, of lengths $a_X,a_Y$ linear in $n$ and at most $n$. They have lengths
$h,h$ in the QQ case. The long quantum key has length $\ell=\Theta(n)$ with
$\chi=\min(a_Y,a_X-2\ell)=\Omega(n)$. Here $D=4096$ as in Theorem~\ref{thm:query}. All lengths are linear
in $n$ unless stated otherwise. The labs return $X',Y'$ by instruments, with inputs and
outputs retained. Write $F=1$ for simultaneous equality of the two original and returned words, and $F=0$
otherwise. Choose a
small linear communication allowance $b_*$, at most $2^{-24}$
times the shorter length and, for the long quantum key, at most $2^{-24}\chi$. Choose $M$ dyadic and linear so that
$(2C_X+2C_U+10D)M<b_*/16$. Set $s=M/256$.
We take the fingerprint length $p$ dyadic and much smaller than
$s$, as specified below. In particular $4p\le M-3$.

The advice consists of the two $p$-bit prefixes and the two
polynomial evaluations of the full words at the sum of the
prefixes in the $p$-bit field. Use its
index $a$ from Theorem~\ref{thm:query}. Take $x$ to be the first $C_X M$
bits of $X$ and $t$ the next $DM$ bits of $Y$ after its first
$s$ bits. Let $u$ be the query obtained from $Y'$ in the same positions, so $U'=L_{a',u}x'$ with $x'$
taken from $X'$. Primes on all other fields likewise denote the same formulas on the returns. Compute
\begin{equation}\label{eq:q12}
 \begin{aligned}
 U&=L_{a,t}x, & Z&=\Ext_s(X,\pi_sY),\\
 T&=\Ext_{8s}(Y,Z)=(r_0,t_0),&
 V&=\pi_s\big(t_0 P_U(r_0)\big).
 \end{aligned}
\end{equation}
Here $r_0,t_0$ are $4s$-bit field elements, $P_U$ is the
coefficient polynomial of the fixed-length string, and $\pi$
takes a prefix. The extraction maps can use Lemma~\ref{lem:gridlinear} with
entropy requirement at most one third the respective raw length.
For the long quantum key include a final extractor on $X$ of output length $\ell$ and entropy requirement
$\ell+\fl{\chi/2}$. All independent errors are exponentially small for fixed positive length fractions.
Fix $p$ so small that these errors are at most $2^{-200p}$ and
$4096p\le s$. The maps at the end of the construction can be
truncated from fixed longer outputs. Thus their constants need
not depend on a later choice of a smaller final key.

\subsection{The ordering that protects the partner}\label{sec:keys}

The target is $V$ fresh against Bob including $V'$ on change.
We detail the order because supplying $U'$ after a transcript
test without accounting for selection could give a false estimate.

\paragraph{Specialization to an empty physical transcript.}
Apply Appendix~\ref{app:filter-order} with $b=0$. The only
instruments are the local columns with their failure rows. The
formulas in \eqref{eq:q12} agree with \eqref{eq:inner-key} and the
input lengths meet the same grid and advice requirements. The
record in \eqref{eq:F} now has $L_{\rm rec}=8p+4$ bits. It contains
both success flags even on a padded failure. In the completed
experiment equal advice on change has mass at most $2n2^{-p}$.
Records below the $2^{-32p}$ cutoff have mass at most $2^{4-24p}$.

On each remaining successful record, the two numerical indices
are fixed before consistency is imposed. On equality use a distinct
dummy index and discard its answer. Theorem~\ref{thm:query} first
bounds unconditional guessing by $2^{-M}$. The pulled-back effects
in Appendix~\ref{app:filter-order} allow the two filters to be
imposed with a single division by the record mass, giving
$2^{-M+32p}$. Zero-mass records require no conditional state.

The same retained copies put $V'$ at Bob before the transfer of
$T$ on change. After the two $Z$ strings the guessing bound is
$2^{-M+32p+2s}$. Thus the factor errors for $Z$ and $V$ are at
most $2^{-83p}$ and $2^{-79p}$, respectively, for large lengths.
The auxiliary cost through $T$ is at most
$8p+4+(2D+C_U)M+12s$. Even with $8s$ further short messages
it is below $b_*/2$ on every record. The entropy deficit through
this step is at most $32p+b_*$ before an idle transfer or long
report. Forgetting the auxiliary copies after dephasing recovers
the actual retained laboratory and its original success mass.

\subsection{A key for either quantum laboratory}\label{sec:qkey}
Take $|X|=|Y|=h$ and a key length $\ell\le s$. With \eqref{eq:q12} use
\begin{equation}\label{eq:qkey}
 (W_1,W_2)=\Ext_{\ell+s}(Y,V),\qquad
 K=W_1+\Ext_{\ell}(X,W_2),\qquad |W_1|=\ell .
\end{equation}

Truncate fixed longer outputs from Lemma~\ref{lem:gridlinear}. Let $B^+$ contain the receiving
laboratory's private work, its original and returned words, the equality flags, $J=K(X',Y')$ on change (a
constant on equality), and at most $\fl{h/4}$ idle qubits transferred from the other laboratory after
both operations. The two failure flags have already been counted in $L_{\rm rec}$.
\begin{lemma}[Two-sided key]\label{lem:twoarms}
For independent uniform $h$-bit words, arbitrary commuting
local suboperations and either recipient separately, the full
trace error on the successful substate, also on either subnormalized
equality branch, obeys
\begin{equation}\label{eq:qreport}
 \|\rho_{K B^+}-U_\ell\otimes \rho_{B^+}\|_1\le 2^{-p/3}
\end{equation}
eventually. Here $\rho_{B^+}$ is the actual marginal after forgetting
$K$, including the original mass. The deterministic protocol computing
the flags and revealing $J$ on change uses fewer than $b_*$ bits on
every input.
\end{lemma}
\begin{proof}
Choose $p$ small enough for all independent extraction bounds.
Equation~\eqref{eq:qkey} is exactly the short output \eqref{eq:K}
of Appendix~\ref{app:endings}. In the comparison for Alice, Bob
sends the primed pair on change and the idle wire before receiving
$V$. In the comparison for Bob, Alice sends $J$ on change and the
idle wire before receiving $W_2$, with a copy of $W_1$ already
retained at Bob. The worst entropy remaining in either use is at
least $h-2\fl{h/4}-b_*-32p-4s>h/3$. These are separate tests of
$B^+$. On equality omit the primed messages.

Apply \eqref{eq:averaged-header} with $b=0$. Its retained term pays
for the remaining transfers, marginal comparison and conversion
to full norm. Each discarded mass is charged twice. Restricting
to the joint success block and then either equality block contracts
the direct-sum norm and preserves the actual marginal on the right.
For both endings this gives
\begin{equation}\label{eq:isolated-header}
 e_H\le 2^{-70p}+2^{5-24p}+4n2^{-p}\le 2^{-p/3},
\end{equation}
where the final inequality holds for $p\ge16$ and $4\cl{\log n}\le p$. This proves \eqref{eq:qreport}. To
compute the changed key on any inputs, exchange the flags, the short primed fields in \eqref{eq:q12} in
evaluation order and the last pair, and send the answer. These fields and the final $O(s)$ bits fit
within $b_*$. This auxiliary communication defines a deterministic partition inside each fixed physical
transcript. It does not draw on the physical budget.
\end{proof}

\subsection{A long key with the changed key disclosed}\label{sec:longkey}
\begin{lemma}\label{lem:longkey}
Assume $\chi=\min(a_Y,a_X-2\ell)=\Omega(n)$ and $\ell=\Theta(n)$. Set
\[
 S=\Ext_s(Y,V),\qquad K=\Ext_\ell(X,S).
\]
Let $J$ be the returned key on change and a fixed star on equality. Bob's register $B$ may include his
original and returned words, his whole retained laboratory and commuting spectators. For arbitrary
commuting local suboperations,
\begin{equation}\label{eq:headerlong}
 \|\omega^{\rm ok}_{KFJB}-U_\ell\otimes\omega^{\rm ok}_{FJB}\|_1
 \le e_H\le 2^{-\gamma_H n}
\end{equation}
for some $\gamma_H>0$, with $e_H$ as in \eqref{eq:isolated-header}.
\end{lemma}
\begin{proof}
Apply the long output argument of Appendix~\ref{app:endings} to
the empty physical transcript of Section~\ref{sec:keys}. Bob sends
$S'$ before receiving $V$ on change. Alice sends the entire
$\ell$-bit $J$ before receiving $S$. The one classical disclosure
leaves $a_X-32p-b_*-\ell\ge\ell+\chi/2$ bits of entropy against
Bob. Omit both primed sends on equality. The final transfer
\eqref{eq:T5} and \eqref{eq:isolated-header} permit any sufficiently
small positive lower bound on $p/(3n)$ for $\gamma_H$.

In the many-share application group all data algebras with Bob for this comparison and postpone their
operations by commutation. Given $K$, append the prescribed encoded data and reference to each header
block. Apply the local data operations and decode using $K$ on equality and $J$ on change. These
controlled maps contract the full norm, uniformly in the joint input. Thus \eqref{eq:headerlong} costs
$e_H$ once for the complete accepted map. In the two-share application the data and headers enter the
same laboratory. There we use \eqref{eq:qreport} on operations with Bell halves inserted.
\end{proof}

\subsection{Purity tests on a single share}\label{sec:checks}
The distinction between testing harmful Paulis and testing every
nonidentity Pauli is the distinction between ordinary and strong
purity testing~\cite[Definition 3]{BCGST}, \cite[Definitions 3.1--3.2]{Port}.
We need the latter bound for each fixed Pauli in the independent experiment.

We use Hermitian tensor Paulis $i^{x\cdot z}X^x Z^z$ with the exponent
computed as an integer. They are orthonormal for normalized trace.
The following local test will be applied after the header comparison.
For binary $t\times l$ matrices $A,B$ and a $t\times t$ matrix $C$, use
\begin{equation}\label{eq:perm}
 (x,z,v)\longmapsto (x+B^{\mathsf T}v,\ z+Ax+Cv,\ v).
\end{equation}
Initialize the middle block with computational label $z$ and the last with Hadamard label $f$. On
computational output $(u,v,w)$ the inverse recovers $x=u+B^{\mathsf T}w$. The computational and Fourier
checks, the latter on $(p_0,e,g)$, are
\begin{equation}\label{eq:checks}
 v+Au+(AB^{\mathsf T}+C)w=z,\qquad
 g+Bp_0+C^{\mathsf T}e=f .
\end{equation}
The second formula uses the transpose of the forward circuit. The projectors commute by conjugation of
disjoint input checks. Each displayed basis provides a separate way to test one equation.

For a purity test take $t=m$, $l\le 2n$. Choose $A,B$ independently as $x\mapsto a'P_x(b')$ with
independent uniform $m$-bit field words per matrix. Let $C$ be an independent uniform binary $m\times m$
matrix. For any nonidentity Pauli its probability of zero syndrome is at most
\begin{equation}\label{eq:beta}
 \beta=(2n+1)2^{-m}.
\end{equation}
For a nonzero bit shift a nonzero last component gives a uniform syndrome by $C$. Otherwise the data
component uses the polynomial root bound, or a lone middle shift fails. For phase shifts the middle, data
and last components use $C^{\mathsf T},B$ and deterministic failure, respectively. Both $C$ and its
transpose send each fixed nonzero vector to a uniform vector.

\begin{lemma}[Purity in an independent experiment]\label{lem:purity}
For a fixed operation $V=\sum_P P\otimes V_P$ with rectangular laboratory coefficients in the Hermitian
Pauli basis, normalized partial trace gives $\sum_P V_P^*V_P\le\|V\|^2 I$. Remove its identity
coefficient. The mean squared accepted amplitude of the remainder is at most $\beta\|V\|^2$ in either of
these cases.
\begin{enumerate}
\item For every fixed choice of test matrices and labels, after averaging any other preparation coins the
reduced data--laboratory input is $I/2^l\otimes\tau$ with the \emph{same} laboratory marginal $\tau$
independent of the test randomness. The labels are independent uniform strings. An extension may record
the preparation.
\item The joint data and laboratory state is arbitrary and independent of the test and pad, the labels
zero, and an independent full Pauli pad is added after encoding and removed before testing. Orthogonal
conjugation characters kill distinct terms.
\end{enumerate}

The operation is fixed independently of the test randomness, including the pad when used. The full norm
change of the accepted output, with any extension, is at most $(2\sqrt\beta+\beta)\|V\|^2$ times the mass
for a substate.
\end{lemma}
\begin{proof}
Each Pauli passes or fails identically at fixed matrices. For passing Paulis the cross term is their
product evaluated before inverse decoding. In the first case averaging both labels makes the transmitted
block completely mixed in product with $\tau$. Distinct Paulis are orthogonal. In the second case the
independent pad supplies orthogonal conjugation characters. Apply \eqref{eq:beta} to the remaining
squares, using the same marginal across matrices. Cauchy--Schwarz on the amplitude columns with the
identity term gives the trace norm assertion. The independence hypothesis concerns the comparison
experiment where the lemma is used. No such hypothesis is imposed on a physical attack.
\end{proof}

\section{Long projections with a tracial conditioning algebra}\label{sec:linear}
\subsection{Conventions and conditional entropy}

Write $\pow{x}$ for rounding down to a power of two,
and $\fl{x},\cl{x}$ for ordinary integer rounding. The notation $\cut_j$
means a prefix of length $j$. Ties use the first index in the fixed
ordering. At infeasible lengths we use a zero-qubit message. The choices
are made by testing lengths and available work, without a security test.
For binary fields of dyadic degree start at $\F_2$ with $\theta=1$, adjoin $z$ with $z^2+z=\theta$ and
replace $\theta$ by $\theta z$. Its absolute trace stays one by relative trace, proving irreducibility at
each step. Use the tower basis and its trace dual, computed by elimination. For other fields of
polynomial order, trial division finds an irreducible polynomial. Write $P_x$ for the polynomial whose
coefficients are successive field words of $x$, constant coefficient first, padding the last with zeros.
All lengths in each use are fixed and binary addition is XOR.

For every degree $d$, including the small auxiliary fields of nondyadic degree,
$X+X^2+\cdots+X^{2^{d-1}}$ is a nonzero polynomial of degree below $2^d$ taking binary values. The
absolute trace is therefore nonzero. Multiplication by any nonzero element gives a balanced trace
functional. The tower arithmetic takes polynomial time in the degree by recursive quadratic
multiplication. Enumerating monic polynomials and testing factors takes polynomial time in the order for
the small fields.

For a classical register of $l$ bits the conditional entropies of two
normalized states at half trace distance $e$ satisfy
\begin{equation}\label{eq:cont}
 |\Delta H|\le el+(1+e)\Hb(e/(1+e))\le el+4\sqrt e .
\end{equation}
Here $\Hb$ is binary entropy. To obtain the first inequality add the negative
Jordan part of the difference to the first state and the positive part to
the second, and divide by $1+e$. These are the same mixture. Use the range
of conditional entropy and its binary mixing bound proved below, then
$\Hb(x)\le 2\sqrt x$ for $0\le x\le1/2$ (by differentiation).
The conditioning algebra may be diffuse. For bounded densities use $S(D)=-\tr D\log D$ relative to the
specified finite trace. For classical labels the chain rule, monotonicity under forgetting classical
conditioning and \eqref{eq:cont} with width the log alphabet size hold in this convention. Here are
details. For invertible positives $A_i,B_i$ and sums $A,B$ the isometry
\[
 X\longmapsto (XA^{-1/2}A_i^{1/2})_i
\]
compresses $\bigoplus_i L_{B_i}R_{A_i^{-1}}$ to $L_B R_{A^{-1}}$. Apply compression Jensen for $-\ln$
(integrate the resolvent inequality from the Schur complement) at $\sqrt A$. This gives joint
subadditivity of $\tr A(\log A-\log B)$ under summation of pairs. Scalar Jensen at the same vector gives
nonnegativity on states. Add $\epsilon I$ to each term in singular cases and pass to the limit by
continuity of $x\log x$, monotone convergence for the logarithms subtracted from a common upper bound,
and $\epsilon|\log\epsilon|\to0$ at finite trace. The negative sum of relative entropies of the word
blocks against their marginal is the conditional entropy. This proves concavity and the assertion on
coarsening. Log monotonicity and nonnegativity on normalized blocks give its range $[0,H(W)]$. The chain
rule follows by subtraction. A binary mixture gains between zero and its flag entropy, giving
\eqref{eq:cont}. Concavity also gives entropy increase under pinching.

\subsection{Information vectors and small spectra}
For an $l$-bit group $X$ let $D=\rho_{XB}$, $F=I_X\otimes\rho_B$, and use the commuting right $D$ and
left $F$ spectral measures on $v=\sqrt D$. Give spectral rectangles $(U,V)$ mass $\|\one_V(F)\sqrt
D\,\one_U(D)\|_2^2$, and call the two variables $p,f$. For $Z=\log(f/p)$,
\[
 \E Z=H(X|B),\qquad \E 2^Z\le 2^l,\qquad \E 2^{-Z}\le1 .
\]
Both variables are positive almost surely by $D\le F$. For the two bounds use $\tr(F\supp D)$ by
cancellation on increasing right cuts and $\lim_{\epsilon\downarrow0}\tr D(F+\epsilon I)^{-1}D\le\tr D$
by inverse order. Thus the vector $h(X|B)=(\log F-\log D)\sqrt D$ is well defined by truncation. A left
action $Y\sqrt D$ lifts isometrically to $(Y\otimes I)\sqrt{D'}$ on a finer classical ensemble by summing
its blocks. These lifts compose. On the full word the log differences telescope and bijective relabeling
given the conditioning labels preserves the vectors.
\begin{lemma}\label{lem:drop}
Adding classical conditioning $S$ gives, on the common lift,
\[
 \|h(X|B)-h(X|BS)\|_2^2\le C l[H(X|B)-H(X|BS)]+C2^{-l}
\]
for an absolute $C$.
\end{lemma}
\begin{proof}
Write $\Delta=L_F R_{D^{-1}}$ on the right support of $D$ and use primes for the finer ensemble. For the
lift $T$ the closed forms satisfy $q_{\Delta'}(Ty)\le q_\Delta(y)$. Indeed on $y=Y\sqrt D$ with bounded
$Y=Y\supp D$ the finer form is
$\|\sqrt{F'}(Y\otimes I)\supp D'\|_2^2\le\tr Y^*FY$.
These vectors form a core by cutting the right spectrum away from zero and using bounded arrays dense in
$L^2$ on that cut, where the form is bounded. Closedness gives the domain inclusion. Maximizing
$2\operatorname{Re}\ip vy-q_\Delta(y)-a\|y\|_2^2$ and testing the finer functional on the lifted
maximizer gives, with $w=(\Delta+a)^{-1}v$,
\begin{equation}\label{eq:res}
 a\|w'-Tw\|_2^2\le \ip{v'}{w'}-\ip vw .
\end{equation}
Indeed the loss from the finer maximum is the squared difference in form norm including the $a$ term.
Integrating the right side gives $\ln2$ times the entropy drop by the logarithm resolvent formula. On
$[2^{-4l},2^{4l}]$ apply Cauchy--Schwarz with weight $a$, costing $8l\ln2$ in square. At spectral value
$x$ the omitted tails are bounded together by
$\ln(1+2^{-4l}/x)+\ln(1+2^{-4l}x)+2\ln(1+2^{-4l})$.
Use $\ln^2(1+y)\le4y$ and the two exponential moments, then change bases.
\end{proof}

If $\Pr[Z<u]=v_*$, take $U_j=\one_{(2^{-j-1},2^{-j}]}(D)$,
$V_j=\one_{[2^{u-j-1},\infty)}(F)$ and $T_0=\sum_{j\in\mathbb Z} V_j\sqrt D\,U_j$. The right supports
give orthogonal convergence in $L^2$. Only pairs with $Z<u$ are removed. The square $T_0T_0^*$ differs
from $D$ by at most $2\sqrt{v_*}$ in full norm, and is dominated by $\sum_j2^{-j}V_j\le4\,2^{-u}F$ by
geometric summation. This smoothing preserves the classical blocks.

\section{A constant list of long linear projections}\label{sec:constant}
For the four-row test the number of chunks per row must stay bounded independently of the block length.
The following construction uses the information vectors of Section~\ref{sec:linear}. Increasing partial
matchings interleave the children while preserving the conditioning order within each child.

\begin{lemma}[Fixed output fraction]\label{lem:constant}
Fix dyadic $0<d_0,\gamma<1/4$. For any sufficiently small fixed ratio $m/R$ that is a power of two, there
are $0<\rho,c_0<1$ such that for every sufficiently large dyadic $R$ one can construct in uniform
polynomial time a constant-size list of binary linear maps from $R$ to $m$ bits. For positive blocks in a
normalized tracial algebra with
\[
 A_v\le2^{-d_0R}I,\qquad \sum_v A_v\le2I,\qquad
  2^{-\rho m}\le M_0=\sum_v\tau A_v\le1,
\]
some map has at least $c_0 M_0$ in the spectral parts at most
$2^{-m+\gamma m}$ of its bin sums. Each map may have a fixed translation.

\end{lemma}
\begin{proof}
Choose $\nu>0$ so small that the continuity bound \eqref{eq:cont} at half trace distance $5\sqrt\nu$ from
a uniform bit gives conditional entropy at least $1-\gamma/4$. Choose a dyadic branching number $B$ with
$4/B<\nu d_0^2/10^4$.

\paragraph{Discretizing monotone expansion.}
We use the construction preceding Theorem 1.2 of Bourgain and Yehudayoff~\cite{BY} and the theorem
itself. Their fixed family consists of rational increasing fractional linear maps on restricted
subintervals of $[0,1]$, two translations by $\pm1/K$ on their domains and the identity. For a measurable
set of measure at most $1/2$ the union of its images has measure at least $1+c$ times its measure, for a
constant $c>0$. The derivatives on the restricted domains are bounded above and bounded away from zero.

Partition the interval into $M$ equal cells in their natural order. For each map draw an edge whenever
the image of the part of a cell in its domain meets a target cell in positive length. All tests are
rational comparisons. The two derivative bounds give constant outdegree and indegree. Within one map
greedily color edges so no two of one color share a source or target. This uses a constant number of
colors. Distinct source cells cannot reverse target order, so each color is a strictly increasing partial
matching. The expansion applied to unions of cells gives at least $c|S|$ edges leaving each $S$ of size
at most $M/2$.

Include reversed edges. To see the energy bound, take the positive and negative parts $f$ about a median
of a scalar function. For each part,
\[
 c\sum_i f_i^2\le\int_0^\infty |\partial\{f^2>t\}|\,dt
 =\sum_{\{i,j\}}|f_i^2-f_j^2|
 \le\Big(\sum_{\{i,j\}}(f_i-f_j)^2\Big)^{1/2}
       \Big(2\Delta_0\sum_i f_i^2\Big)^{1/2}
\]
with $\Delta_0$ a degree bound in the undirected multigraph. Sum the two estimates and use that the mean
minimizes the squared deviations. Summing over coordinates gives a constant gap for Hilbert-valued
functions. Add layers of partial identities at deficient vertices to regularize the walk, then make it
half lazy. Its normalized operator is positive. A fixed power has norm at most $\epsilon$ off constants,
where $4\epsilon^2<\nu d_0^2/10^4$. Products of partial increasing matchings are partial increasing
matchings. The resulting list has length at most $l$ with exactly $d$ paths defined at each starting
point, counting multiplicities. These are constants independent of $M$.

For precision about uniformity, the generator needs only the discrete
walk. Fix bounds on the numerators and denominators of the rational
maps and interval endpoints, the family size and the degree that
include one expanding family as above. One may equivalently enumerate
such finite descriptions in a fixed order. For each $M$ keep the first
one whose discretization meets the degree bound and required contraction
after the fixed number of lazy steps. To test the latter for the
symmetric stochastic power $A$ with $J_M$ the uniform averaging matrix,
test $\epsilon^2 I-(A-J_M)^*(A-J_M)\ge0$ by rational elimination.
A positive diagonal pivot permits a Schur complement. A zero diagonal
requires the corresponding row and column to vanish. A negative
diagonal fails the test. The entries have polynomial bit length by
the minor formulas, and $\epsilon$ can be chosen dyadic.
The same bounds and power work at every size by the expansion
argument. This search uses neither the input word nor the conditioning
state.

\paragraph{Plans and segments.}
Choose dyadic $g$ sufficiently small after fixing these bounds,
$J=2/g$, $\eta=\rho=g^2$, and dyadic chunk length $t$ sufficiently
large after $g$. With $C\ge1$ the absolute constant from Lemma~\ref{lem:drop}, require
\[
 8g<\nu d_0^2/10^4,\qquad
 l^B(3C g+C2^{-t}/t^2)<\nu d_0^2/10^4,
 \qquad 2\cdot2^{-d_0Bt/4}<\sqrt\nu.
\]
At depth $j<J$ the node has $B$ children, each of $M=R/(B^{j+1}t)$
chunks. Each plan chooses one path map per child. On their common
domain in increasing order, group the $B$ corresponding chunks.
Include all common binary masks on $Bt$ bits, one bit per group.
Output consecutive complete segments of $m$ groups, discarding
each last incomplete segment. Choose $m\le R/(4l^B B^Jt)$.
There are boundedly many rows since even $R/m$ is constant.

For each node and each plan use every complete segment and every mask, extending each row by zero on the
other positions. The mask computes a binary inner product on each group in its segment. A fixed
translation only permutes bins.

\paragraph{Stopping and dispersion.}
Normalize at the root. At a visited node of depth $j$ put
$d_j=d_0+jg$. If some child of length $s_0$ has mass at least $\eta$
at spectrum $\le2^{-d_{j+1}s_0}$ in its marginal word blocks, keep that
part, normalize and descend. On a node of length $N$ the register
density is bounded by $2^\chi I$ and each word density by
$2^{\chi-d_jN}I$ where
\[
 \chi=1+\rho m+J\log(1/\eta)\le 2g^2m
\]
eventually. Each cut commutes with its own marginal. Multiplication
by the original mass and all retained fractions therefore gives a
suboperator of the corresponding original marginal, also after further
summation. The word bound precludes reaching depth $J$ since
$d_J>2$ and $N\ge tm$. Stop at an internal node.

Write $d_*=d_j$ at the stopping node. We have $d_*\le1+\chi/N\le2$.
The node entropy given the register is at least $d_*N-\chi$ by the
word cap and the upper bound zero for the entropy of the register.

\paragraph{Joint and conditional information.}
Let $W=C_1\cdots C_B$ be the stopped word, $E$ the side register and $s_c=N/B$. Since $j<J$, the length
bound $m\le R/(4l^BB^Jt)$ implies $m\le s_c$ and $\chi/s_c\le2g^2$. The joint surprisal
$Z_i=-\log\rho_{C_iE}$, sampled in its own density, has mean $S(C_iE)$. The normalized side trace permits
$S(E)<0$. In fact $-\chi\le S(E)\le0$ by the cap and scalar Jensen. Subadditivity conditional on $E$ gives
\begin{equation}\label{eq:children}
 \sum_i S(C_i E)\ge S(WE)+(B-1)S(E)\ge d_*N-B\chi .
\end{equation}
Thus for $D_i=Z_i-d_*s_c$, with $x_\pm=\max(\pm x,0)$,
\[
 B^{-1}\sum_i\E (D_i)_-\le B^{-1}\sum_i\E (D_i)_++\chi .
\]
Each child incurs the side entropy once. The failed cut gives $D_i\le g s_c$ outside mass $\eta$, and
$\Pr[Z_i>s_c+u]\le 2^{-u}$ for $u\ge0$ by the total trace $2^{s_c}$. Hence $\E(D_i)_+\le (g+\eta)s_c+2$.
The classical blocks of $\rho_{C_iE}$ sum to $\rho_E\le2^\chi I$,
so each satisfies the same cap. Thus $Z_i\ge-\chi$ and $D_i\ge-\chi-d_*s_c$.
On $[-\chi-d_*s_c,2s_c]$ we have $|D_i|\le4s_c$ since
$d_*\le2$ and $\chi/s_c\le2g^2$. Thus $D_i^2\le4s_c|D_i|$ there.
The upper tail beyond $2s_c$ is exponentially small in second moment
after division by $s_c^2$. This gives mean squared deviation $O(g)$ on that scale. The
extra $\chi/s_c=O(g^2)$ is absorbed uniformly over all stopping depths.

For explicit constants we use the relative spectral law of Section~\ref{sec:linear}, in which the side
log is included from the start.
For a whole child of length $s_0=s_c=N/B$, let $z_i$ be its log vector
given the register divided by $s_0$. On all but mass $\eta$ in its
relative spectral law,
$Z\le(d_*+g)s_0+\chi$, by the failed cut and register cap. On the
exception the positive squared part contributes at most
$2\eta s_0^2+10$ using $Z_+\le s_0+(Z-s_0)_+$, and the negative
squared part globally costs at most five. Thus
\begin{equation}\label{eq:c7}
 \|z_i\|_2^2\le d_*^2+6g,\quad
 H(\text{child}_i\mid\text{register})/s_0\le d_*+2g,\quad
 \mathrm{av}_i\|z_i-d_*\psi\|_2^2\le 8g .
\end{equation}
Here the variable $Z$ is the relative log ratio, distinct from the joint $Z_i$ above. The middle bound
uses the same tail with the first moment
(at most $\eta s_0+2$ on the exceptional positive part). For the last
one the mean entropy rate of the children is at least $d_*-\chi/N$
by subtracting $B S(E)$ in the first inequality of \eqref{eq:children} and using $S(E)\le0$. Here $\psi$
is the common unit
vector of the stopped ensemble.

Denote the normalized $t$-bit information vectors given each child's own prefix by $x_i(k)$, with squared
norm at most four by the exponential tails. Their child means are $z_i$ by telescoping. At a uniform
starting position choose the paths independently among those defined for each child. The conditional
variance of their mean is at most $4/B$. The constant part contributes at most $8g$ by \eqref{eq:c7}, and
the centered part at most $4\epsilon^2$ by contraction and convexity. All defined plan-position pairs are
weighted equally.

In a fixed plan insert missing chunks between successive groups in
their child orders, obtaining a total interleaving with the chosen
groups consecutive internally. The sum of entropy-rate drops over
all chunks is at most $3gBM$ by \eqref{eq:c7} and telescoping. Thus Lemma~\ref{lem:drop}
bounds the sum of squared changes to the fully conditioned vectors
by $BM(3Cg+C2^{-t}/t^2)$. Summing over plans and dividing by
$BMd^B$ costs at most the stated $l^B$ factor. At most $l^Bm$ groups are lost out of $Md^B$, a fraction
at most $1/4$. For the vectors conditioned on the whole interleaving, the mean in one group is the
group's information vector divided by $Bt$, by telescoping. The squared triangle inequality and the
spectral second-moment bound give mean probability of $Z<d_*Bt/2$ on retained groups at most
\[
 \frac{4}{d_0^2}\,\frac43\,2
 \left(\frac4B+8g+4\epsilon^2+l^B(3Cg+C2^{-t}/t^2)\right)<\nu .
\] The spectral truncation with $TT^*\le4\,2^{-d_*Bt/2}F$
of Section~\ref{sec:linear} and Lemma~\ref{lem:tracial-hash} for a uniform binary mask give average distance at most
$2\sqrt\nu+\sqrt{2}\,2^{-d_0Bt/4}$. The entropy conclusion follows
by the concave continuity bound. Earlier bits in a segment are
functions of earlier chunks for each fixed mask. Some segment
therefore has entropy at least $(1-\gamma/4)m$ given the register.

If its original light mass were below $\eta^{J+1} M_0$, descent
domination would put stopped mass at most $\eta$ outside the
original heavy projections. Their combined trace is at most
$2^{(1-\gamma)m}$. The stopped row entropy is then at most
$1+(1-\gamma)m+\eta m+\chi$ by pinching into the heavy projections and their complement, using the two
trace bounds and the register entropy lower bound $-\chi$. This is a contradiction
for small $g$. This proves the assertion with $c_0=\eta^{J+1}$.
No order is computed from a measured state.
\end{proof}

\section{Two quantum shares with exponentially small error}\label{sec:qq}
\begin{lemma}[Two separated quantum shares]\label{thm:qq}
For each fixed $0<\xi<1/2$ and all sufficiently large integers $n$
there is a uniform polynomial-time public code on two $n$-qubit shares
with exact recovery and
\[
 k/(2n)\ge 1/2-\xi,\qquad \epsilon\le 2^{-\Omega_\xi(n)}
\]
in \eqref{eq:security} against two commuting laboratories with no
communication. The encoder uses private coins and no shared secret.
\end{lemma}

Here and through Appendix~\ref{sec:qqend}, $n$ denotes the length
\emph{of each share}. In Section~\ref{sec:parallel} it is this length
which is denoted by $w$. Locally we reserve $w$ for the smaller data
width and $\zeta\in\{0,1\}$ for a switch in the encoder. The proof
starts with the exact circuit below. Appendix~\ref{sec:frame} controls
the data circuit on product tests, Appendix~\ref{app:four} analyzes
the four rows, and Appendices~\ref{sec:split}--\ref{sec:qqend}
combine the comparisons on the two branches.
We use the short two-sided key of Lemma~\ref{lem:twoarms}. Here both laboratories also hold data, so
testing acceptance can consume the secrecy allowance. Approximating all checks by a polynomial in the
number of failures can use too many Pauli directions when one needs exponential accuracy. We will keep
the decoder exact and upper bound its success by a family of necessary tests. Randomness used to select
these tests occurs only in the proof.

\subsection{Widths and the four rows}
The parameters in this part are new. Choose a dyadic
$0<\alpha_0<\min(\xi/4,1/100)$ and set
\begin{equation}\label{eq:qscale}
 u=\lfloor\alpha_0 n\rfloor,\quad
 h=\lfloor u/4096\rfloor,\quad R=\lfloor h/4096\rfloor,
 \quad r=\lfloor R/1000\rfloor .
\end{equation}
In this part $u$ is slack, $R$ is the environment cutoff, and
$d=2^w$ for a data width $w$ specified below. Let $e$ be the
public index length. Choose $e$ and the communication allowance
$b_*$ of Section~\ref{app:isolated} to be positive linear lengths, each at most
$2^{-16}R$, respecting the earlier upper bound on $b_*$. Fix
$s,p$ by Section~\ref{app:isolated}. Choose the index sampler of Section~\ref{sec:null} before
fixing tag lengths. For clarity, all small linear lengths below
can be rounded down to powers of two when field operations require
them. A notation $a\ll b$ below means the positive coefficient of
$n$ in $a$ can be chosen sufficiently small after fixing that of
$b$. No vanishing fraction is needed.

The two data registers each have $w$ qubits. Write $Z,X$ for the computational and Hadamard bases
respectively, with the left basis listed first. The source words $X,Y$ have length $h$ each. Their use
will be clear from the arguments of the key map \eqref{eq:qkey}.

Apply Lemma~\ref{lem:constant} to $y$ padded to $n_0$, the least dyadic length
at least $n$. Choose $d_0>0$ with $d_0n_0\le r-1$ and a dyadic
$\gamma>0$ with $8\gamma(n+n_0)\le r/8$. Use a common dyadic
projection length $m_0\le R/2^{16}$, list $h_i$ of bounded size
$D_0$, and constants $\rho,c_0>0$. Write $L=\lceil n/m_0\rceil$
and $\tau=\lfloor 8\gamma m_0\rfloor$. Let $L_*$ be a fixed
upper bound on $L$. The field $E_0$ has $m_0$ bits. For each
row choose an answer length $b$ dividing $m_0$, with subfield
$F_b$ of size $2^b$. Pad $x$ to $L$ chunks of $m_0$ bits and set
\begin{equation}\label{eq:bilin}
 f_{ij}(x,y)=\Tr_{E_0/F_b}
                \big(x_j h_i(y)\big),\qquad 0\le j<L .
\end{equation}
Here $h_i(y)$ is read in $E_0$. The two rows with right basis
$Z$ use $b_1$ bits per chunk and those with right basis $X$ use
$b_2$ bits, with $b_1\ll b_2\ll\min(\gamma m_0,\rho m_0)$.
The four bases, in decoder order, are $(Z,Z),(X,Z),(Z,X),(X,X)$.
Put $H_1=H_2=D_0 L b_1$, $H_3=H_4=D_0 L b_2$ and
$H_*=\sum_i H_i$. The four row lengths are even eventually.

Concatenate these outputs in list order, then chunk order, to form the row function $f$. The four
physical masks are substrings of $K=K(X,Y)$. The purity keys and the words for the index hash also come
from $K$. Independence of these fields is used only in the experiment with an independent uniform key at
a fixed index.

Each row adds $f$ in its indicated bases into its own computational tag initialized with a secret mask.
In a Fourier coordinate $c$ of that tag the data operation has phase $(-1)^{c\cdot f(x,y)}$, a Clifford
by binary bilinearity. At fixed $y$ it acts on the left by a Pauli. The full coherent controlled
operation need not be Clifford.

Encode in order $4,3,2,1$. Pair consecutive bits within each tag and apply
\[
 \ket{a,b}\longmapsto (\ket{0,b}+(-1)^a\ket{1,b+1})/\sqrt2 .
\]
Send the first qubit of each pair left and the second right. The two tag observables become the commuting
$XX$ and $ZZ$ parities. Apply one local purity encoding \eqref{eq:perm} of width $m$ to each side.
In \eqref{eq:perm} use the two polynomial-evaluation matrices and take $C$ to be multiplication by an
$m$-bit field element in binary coordinates. In the independent comparison this element and all four
evaluation words are independent uniform. Multiplication sends a fixed nonzero input to a uniform output.
For the transpose, any nonzero character of the output is a nonzero linear functional of the multiplier,
since multiplication by the character's nonzero vector is bijective. Thus the syndrome proof of
Lemma~\ref{lem:purity} applies without change. The two labels bring each local cost to $7m$ bits.
Including the two $m$-bit index hash words $r_0,t_0$ gives
\begin{equation}\label{eq:q14}
 \ell=H_*+16m,\quad
         w=n-h-H_*/2-2m-e-\zeta,\qquad k=w-u .
\end{equation}

Here $\zeta=0$ for ordinary computational source fields. We also give the alternative $\zeta=1$ using a
single outer Bell pair, at a cost of one position per share. The choice is fixed by the code. Choose
$\ell\le s$ as detailed below.
At original public index $I_0$ replace the right computational purity label $z$ by
\begin{equation}\label{eq:effective}
 z_{\rm eff}=z+t_0P_{I_0}(r_0).
\end{equation}
This permutes ideal uniform key fields at fixed index. Denote the isometry from the two data registers
through the four rows, Bell transform and purity layers by $S_K$, suppressing $I_0$. The physical blocks
have dimensions
\[
 D_A=D_B=2^{w+H_*/2+2m},\qquad
 \sigma_K=S_K S_K^*/d^2,\qquad \E_{K\ {\rm uniform}}\sigma_K=I/(D_A D_B).
\]
The last identity follows by averaging tag and purity labels at fixed matrices on tracial data. We use it
only after averaging.

\subsection{Preparation and inversion}
Sample independent uniform $X,Y,I_0$ with lengths $h,h,e$. Compute $K$ and adjust the label by
\eqref{eq:effective}. Tensor the $k$-qubit message with $w+u$ maximally mixed gauge qubits and apply the
unitary of Section~\ref{sec:frame} selected by $I_0$. Apply $S_K$. Call this channel to the physical
blocks $\mathcal C_K$. The whole gauge is mixed, hence $\mathcal C_K(I/2^k)=\sigma_K$ exactly.

For $\zeta=0$ send the two computational source words in their respective shares. Send the index on the
right and $e$ zero padding qubits on the left. The entire local header is available to the operation.
Measure the returned sources and index in the computational basis at decoding. The returned labels may
depend coherently on the whole local input before this measurement.

For $\zeta=1$ sample two more fair bits and prepare one Bell pair with these labels, using the displayed
Bell transform. Pair the $h$ local sources with the first $h$ local data positions in order. On each side
apply controlled NOT from each source to its data partner. Apply Hadamards to the sources if the first
Bell label bit is one, then controlled $Z$ across each local pair if the second is one. Both sides use
the same sampled labels. Include one Bell half per side, the computational index on the right and $e$
zero padding qubits on the left.

For this alternative read the joint Bell labels and returned index $I_1$, ignore padding, invert the
indicated local couplings and read $X',Y'$. In both cases discard the padding, derive $J=K(X',Y')$ and
adjust its label using $I_1$. Invert and check both local purity circuits, undo the tag Bell transform
and invert and check rows $1,2,3,4$. Undo the data circuit at $I_1$ and discard the gauge. Any failed
check gives the common failure flag. Honest recovery is exact for every coin string. The pass projectors
at fixed fields are conjugates of disjoint initial label tests. Earlier gates not using a given label
cancel in its conjugation. The gauge inverse does not enter any such test.

\paragraph{Classical choices and coherent controls.}
When $\zeta=1$ the sampled or measured outer Bell labels select the source Hadamards and phase gates by
classical feed-forward. The returned index likewise selects a classical gate list. The row additions and
the gauge-controlled Pauli act coherently. Implement a row by changing to the specified bases, evaluating
the binary function reversibly, XORing it into the tag, uncomputing workspace and undoing basis changes.
Compute the gauge mask reversibly, use controlled $X$ and $Z$ in a fixed order, then uncompute. This
fixes the Pauli phases consistently and gives the exact inverse. The Fourier-coordinate Clifford
expansions are for the analysis. They do not require a primitive coherently controlled Hadamard.

\paragraph{Accounting for the Bell coordinates.}
For $\zeta=0$ there is no outer pair or simulation cost. For $\zeta=1$, at fixed initial and final Bell
labels the initial state is extra shared entanglement. A projection on the specified final Bell vector is
realized in amplitude by an extra normalized shared Bell vector and a normalized local Bell bra per
party, with Pauli corrections. Contracting the two copied indices gives the desired bra divided by $2$
(three normalization factors instead of one). Thus the two local suboperations simulate this branch with
probability multiplier $1/4$. For each initial label, summing over final labels and restoring this
multiplier costs at most $16$ in error. Until then use intermediate coordinates with the original words
available as local controls. No branch is divided by its physical probability.

\subsection{Order of parameter choices}\label{sec:param}
Fix $u,h,R,r$, then $e,b_*$, then the key parameters. For the frame sampler choose a small fixed dyadic
$\lambda>0$, $t_f=\fl{\lambda n}$ and $J_f=4+\cl{\log(8/\lambda)}$ with $100J_f t_f\le u/2^{14}$. Write
$2^{-c_f n}$ for the rank failure bound per test in Section~\ref{sec:null}. It can be fixed uniformly
before the tag lengths since the input length to the seeded map is at most $4n$ and its seed and entropy
surplus have fixed positive linear lower bounds. Choose the list and $m_0,L_*$ independently of
$m,b_1,b_2$. With $D_0,L_*$ bounded choose $m,b_2$ sufficiently small, then $b_1$ sufficiently small, to
ensure
\[
 \begin{gathered}
 b_i\le\min(\gamma m_0,\rho m_0,r)/16,\qquad
 2D_0 L_* b_1\le b_2/(1000L_*),\\
 H_*+m\le\min\{c_f n/32,\ u/2^{16},\ r/(16(L_*+1)),\ p/2^{12}\}.
 \end{gathered}
\]
They remain positive linear lengths and give $\ell=H_*+16m\le s$.

All fractions can be rounded down dyadically, with room in the strict inequalities. For infeasible small
lengths use a zero-payload code. The security assertion concerns all sufficiently large lengths.
\section{A data circuit with a reference-sensitive bound}\label{sec:frame}
Fix an index and let $\mathcal T_K(X)=\sigma_K\tr X$. In this section write $F$ for a reference. For the
output $\Delta$ of $\mathcal C_K-\mathcal T_K$ on any pure message--reference state, we will prove at all
but a fraction $2^{-\Omega(t_f)}$ of indices, simultaneously for all keys,
\begin{equation}\label{eq:prod}
 |\text{product expectation on }\Delta|\le \epsilon=2^{-u/256}.
\end{equation}
Either physical block can be the first side $L$, with the reference attached to the other side $B$. Each
contraction may use a laboratory, including arbitrary input-independent prior correlations. A second
estimate will cover crossed factorizations.

\subsection{Frames and the controlled mask}
Put $D=2w$ within this section, so $d^2=2^D$. The full Pauli label space $\mathcal V$ has binary
dimension $2D$ with alternating form $[(x,z),(x',z')]=x\cdot z'+z\cdot x'$ summed across the blocks. Use
Hermitian representatives $i^{\sum_j x_j z_j}X(x)Z(z)$. They are orthonormal for normalized trace and
products add labels up to phase. By the alternating-form construction in Lemma~\ref{lem:parallel},
elimination splits any subspace into symplectic pairs and a radical. Completing the radical by solving
for dual partners in the perpendicular and synthesizing a Clifford carries a span of $v$ directions onto
at most $v$ qubits.

Let $\mathcal C$ denote the data Cliffords at fixed Fourier tag coordinates, including identity, at most
$2^{H_*+1}$ choices. For local label space $\mathcal V_L$ and ordered $C,C'\in\mathcal C$ put
\[
 A=C^{-1}\mathcal V_L,\qquad A'={C'}^{-1}\mathcal V_L,\qquad
 v=D-\dim(A\cap A').
\]
Here a Clifford also denotes its label action. The transport rank $v$ counts directions from $L$ to the
opposite output under $C {C'}^*$. It is symmetric between sides. Indeed apply this unitary to the
physical halves of two local normalized Bell pairs. Its reduced state on the $L$ pair is $d^{-2}$ times
the sum of surviving stabilizers indexed by input Paulis transported entirely into $L$, by the Bell
expansion in $P\otimes\overline P$. The $2^{D-v}$ survivors form a commuting group without negative
identity. Their average is a projection of rank $2^v$ by trace. The other reduction has the same nonzero
spectrum. Thus the largest operator Schmidt coefficient in normalized trace bases is $2^{-v/2}$.

For $v\le w$ the surviving subspace has codimension $v$ and radical dimension at most $v$, so contains
$w-v$ symplectic pairs. Match those pairs by possibly different local input and output Cliffords,
correcting signs. The transformed unitary commutes with the full algebra on $w-v$ qubits, hence by matrix
units is identity there tensored with a unitary on the rest. Expanding on the remaining $v$ left qubits
gives at most $4^v$ products of local contractions, since each right coefficient is a normalized partial
trace after a Pauli multiplication.

Let
\[
 b_g=\pow{u/4}>u/8,\qquad s_g=2b_g,\qquad
 m_T=2k+s_g,\qquad L_0=2k+2s_g+10J_f t_f.
\]
Use $s_g$ gauge qubits as control $a_g=(r,t)$ of two $b_g$-bit field words. Apply the logical Pauli labelled by
\begin{equation}\label{eq:gauge}
 H(a_g)=\cut_{2k}(tr,tr^2,\ldots,tr^{\cl{2k/b_g}}).
\end{equation}
Here $tr^i$ is the product of $t$ and $r^i$. Then apply a Clifford $U_0$ on $2w$ qubits selected below.
For $i=(x,l)$ of lengths $2k,s_g$ put
\[
 B_i=U_0(P_x\otimes Z_l\otimes I)U_0^*,\qquad
 c_i=\E_{a_g}(-1)^{[x,H(a_g)]+l\cdot a_g}.
\]
Identify $i$ with the physical label in a space $T$ of dimension $m_T$, with the $l$ directions radical.
Keep the displayed operator signs. We have $c_{0,l}=\one[l=0]$ and $|c_{x,l}|\le\cl{2k/b_g}2^{-b_g}$ for
$x\ne0$. Indeed averaging $t$ forces a polynomial in $r$ to vanish. Trace duality expresses the truncated
functional by field coefficients with a nonzero positive-degree coefficient. The $l$ term changes only
the constant and residual phase. Expanding the input in Paulis and its control-dependent signs in the
diagonal $Z$ basis gives the data output before the rows,
\begin{equation}\label{eq:data}
 d^{-2}\sum_i c_i\tr(P_x X) B_i .
\end{equation}
The term $i=0$ is the tracial replacement.

\subsection{Both nullspaces in the rank estimate}\label{sec:null}
We need the sampling estimate for both orders of every frame pair. In particular $T\cap A=0$ must hold
for each frame on either side. We also require the bound
\begin{equation}\label{eq:kernel}
\begin{aligned}
 \mathcal K&=\{(p',q')\in A\times A':p'+q'\in T,\ q'\perp T\},\\
 \dim\mathcal K&\le\max(D-v-L_0,0)+(L_0-m_T)+4J_f t_f.
\end{aligned}
\end{equation}

Generate $L_0$ labels. In each batch take $b$ equal to the ceiling of half the remaining count until at
most $t_f$ remain, then take the entire remainder. There are at most $J_f$ batches. Give each a disjoint
segment of $\fl{e/J_f}$ index bits and ignore spare bits. Use the $b$ rows of the map in
Lemma~\ref{lem:gridlinear} on $2D$ bits at entropy $b+t_f$, identifying linear functionals with vectors
by the symplectic form. A short final batch uses fewer graphs as in that lemma. The gap
$D-L_0=2u-2s_g-10J_f t_f$ exceeds $t_f$.
Conditionally on earlier batches the new labels have pairing rank at least $\min(b,z)-t_f$ on any fixed
argument space of dimension $z$, and full $b$ for $z\ge b+t_f$, except with probability at most $2^{-c_f
n}$ for a fixed $c_f>0$. Apply the rank conclusion of Lemma~\ref{lem:gridlinear} to the argument space,
enlarging it when necessary. If $E_j$ contains the first $j$ columns with span $T_j$, test on
$(A+T_j)^\perp$ of dimension at least $D-j\ge b+t_f$. This gives independence modulo $A+T_j$, hence
trivial intersections throughout. It also applies to $(A')^\perp$ by the opposite side.

At a batch boundary consider the square system of $2D+j$ equations and unknowns
\begin{equation}\label{eq:system}
 p'+q'+E_j z=0,\qquad E_j^\#q'=0,\qquad
 (p',q',z)\in A\times A'\times\F_2^j ,
\end{equation}
where $\#$ is the transpose for the pairing. Its kernel of dimension $d_j$ projects injectively onto $q'$
by $T_j\cap A=0$. The left nullspace consists of $(y,c)$ with $y\perp A,T_j$ and $y+E_j c\perp A'$. It
projects injectively onto $y$ by $T_j\cap(A')^\perp=0$. These two projected spaces have the same dimension.

Append the $b$ new columns $G$. With new coefficients zero the old kernel loses at least
$\min(b,d_j)-t_f$ dimensions by $G^\#q'=0$. For new coefficients $z_{\rm new}$ the old system must accept
right side $(Gz_{\rm new},0)$. Pairing with the old left nullspace requires $[y,Gz_{\rm new}]=0$ for
every such $y$. A second rank test bounds the image on these coefficients by $b-\min(b,d_j)+t_f$. Adding
kernel and image bounds yields
\[
 d_{j+b}\le|d_j-b|+2t_f,\qquad d_0^{\rm sys}=D-v .
\]
The initial nullity here is unrelated to the tree parameter $d_0$. The radical dimension of $T_j$ obeys
the same recurrence starting at zero. If the old radical pairs with new rows with rank $r$, both the old
part and the image on new coefficients lose $r$ dimensions by pairing with the other group. Starting at
$x_0$, after $i$ batches and $j$ rows the dimension is at most $\max(x_0,L_0)-j+(2t_f+1)i$ before the
last batch. Induct using $b\le L_0-j-b+1$ in the smaller branch of the absolute value. Taking the last
batch in full costs at most another $t_f$ in this bound. The final dimension is therefore at most
$\max(x_0-L_0,0)+4J_f t_f$. The union bound over stages, both sides and all ordered pairs costs at most a
constant times $J_f 2^{2H_*+2}2^{-c_f n}$, exponentially small by Section~\ref{sec:param}.
Select $k+s_g$ symplectic pairs in the sampled span. They fit since its radical is at most $4J_f t_f$ and
the slack is $10J_f t_f$. Use the first $k$ for logical Paulis and one phase direction of each remaining
pair for the controls, extending to define $U_0$. Solve linear systems for symplectic duals and clear
their mutual pairings. A Clifford implementing the basis is obtained as follows. Send the first member of
a pair to a single $Z$ by local basis changes, swaps and controlled NOTs. Its partner anticommutes there.
Use a phase gate if necessary to obtain $X$ there, convert the remaining nonidentity factors of the
partner to $X$ by local Cliffords, and clear them by controlled NOTs from that position. These gates fix
the first $Z$. All other pairs now act on the complement by commutation, so induction completes the
synthesis. A final Pauli corrects arbitrary signs by nondegeneracy of the form. Lemma~\ref{lem:parallel}
implements this same change of basis in parallel. On dependence or insufficient pairs take $U_0=I$, with
the same prescribed logical and gauge slots. The circuit never tests frame intersections. Restricting the
sampled span to $T$ preserves trivial intersections. In the final system retain the larger sum space
while relaxing just orthogonality to $T$, dropping at most $L_0-m_T$ equations. Further restricting the
sum to $T$ cannot increase dimension. This proves \eqref{eq:kernel}.

\subsection{The operator Gram calculation}\label{sec:gram}
Fix a good index and ordered frames. Write $z_i(a,b)$ for the normalized trace Pauli coefficients of
$Z_i=C B_i {C'}^*$. Form a matrix from the $a$ coordinate tensored with the logical space to the
corresponding $b$ space with blocks
\[
 N[b,a]=\sum_i c_i z_i(a,b)P_{x_i}.
\]
Let $N^\circ$ omit $i=0$. We claim
\begin{equation}\label{eq:gramnorm}
 \|N^\circ\|\le 2^{-u/150}.
\end{equation}
For identical frames each physical label projection is injective on $T$ by the trivial opposite
intersection. There is at most one nonzero block per row and column, of norm bounded by the nonconstant
coefficient estimate following \eqref{eq:gauge}. For $v\le u/64$ write $Z_i=(CB_iC^*)C{C'}^*$. Right
multiplication by a product of contractions acts by contractions on both normalized Hilbert--Schmidt
coordinate spaces, with a transpose on the input coordinate. The expansion of $C{C'}^*$ therefore gives
the sufficient bound $4^v\cl{2k/b_g}2^{-b_g}$.

For $v>u/64$ first keep $i=0$ and put $\mathcal G=N^*N$. On the $d^2$-dimensional $a$ coordinate space
take the entrywise conjugates of
$Q_{a_1,a_2}:Z\mapsto P_{a_1}ZP_{a_2}$
in the left Pauli basis. These $d^4$ unitaries are an orthonormal operator basis for normalized trace by
left and right multiplication on matrix units. Write
\[
 U_p=C^*(P_{a_1}\otimes I)C,\qquad U_q={C'}^*(P_{a_2}\otimes I)C'
\]
for the signed Paulis, with labels ranging bijectively over $A,A'$. Here $p,q$ are local label variables.
The logical coefficient of $\overline Q$ in $\mathcal G$ is
\begin{equation}\label{eq:gram}
 2^{-D}\sum_{i,j}c_i c_j\,\tau_{\rm phys}(B_i U_p B_j U_q)P_{x_i}P_{x_j},
 \qquad \tau_{\rm phys}=d^{-2}\tr .
\end{equation}
Indeed contracting $\sum_b\overline{z_i(a,b)}z_j(a',b)$ against the conjugate basis gives the normalized
inner product of $Z_i$ with $(P_{a_1}\otimes I)Z_j(P_{a_2}\otimes I)$. The extra $2^{-D}$ is the
normalized coordinate trace.

Only $\delta=p+q\in T$ contributes, with $j=i+\delta$. By cyclicity,
\[
 \tau_{\rm phys}(B_i U_p B_j U_q)=(-1)^{[q,i]}\tau_{\rm phys}(U_qU_p B_j B_i).
\]
The reversed physical product $B_jB_i$ has phase relative to $B_\delta$ conjugate to that of
$P_{x_i}P_{x_j}$ relative to $P_{x_\delta}$. The gauge factors commute and all $B_i$ use the same
Clifford. Thus the norm of \eqref{eq:gram} is
\[
 2^{-D}\left|\sum_i c_i c_{i+\delta}(-1)^{[q,i]}\right| .
\]
Write $[q,i]=[y,x_i]+t\cdot l_i$ on $T$. In the two coefficient averages the sum over $l_i$ forces the
second gauge argument to be $a_g+t$. The sum over $x_i$ forces $y=H(a_g)+H(a_g+t)$. The residual sign has
exponent $[x_\delta,H(a_g+t)]+l_\delta\cdot(a_g+t)$. The norm is therefore at most
\[
 2^{2k-D}\Pr_{a_g}[y=H(a_g)+H(a_g+t)] .
\]
For each $a_g$ exactly $2^{s_g}$ pairs $(y,t)$ meet this condition. On the space of pairs with $p+q\in T$
the linear map to $(y,t)$ has kernel $\mathcal K$ in \eqref{eq:kernel}, so every nonempty fiber has size
$2^{\dim\mathcal K}$. Summing the coefficient norms in the unitary basis gives
\[
 \|N\|^2\le 2^{-2u+s_g+\dim\mathcal K}
 \le 2^{-\min(v,2u-2s_g)+14J_f t_f} .
\]
The omitted block matrix by itself has norm $2^{-v/2}$ by the operator Schmidt calculation for $C{C'}^*$.
For $v>u/64$, the choice of $J_f t_f$ leaves an exponent strictly larger than $u/150$ after taking the
square root. Subtraction proves \eqref{eq:gramnorm}.

\subsection{Rectangular restrictions on the reference}\label{sec:rect}
Use the unnormalized channel matrix obtained by acting on the first half of the outer product of
$\sum_j\ket{j,j}$. Restrict the two copy legs of the matrix for $\mathcal C_K-\mathcal T_K$ to arbitrary
subspaces of ranks $s_1,s_2$ on the ket and bra, calling the result $Z$. For a physical $L$ matrix $A_0$
of ordinary Frobenius norm one we have
\begin{equation}\label{eq:rect}
 \|\Tr_L[(A_0\otimes I) Z]\|_{\rm F}
 \le d^{-1}2^{-u/150+H_*}\sqrt{\min(s_1,s_2)} .
\end{equation}
First take a data frame pair acting on \eqref{eq:data} without $i=0$. In the ordinary Frobenius basis
$P_a/\sqrt d$ contraction uses a unit coefficient vector $\alpha$ absorbing transposes. For the right
basis $P_b/\sqrt d$ the copy coefficient before restriction is $d^{-1}F_b^{\mathsf T}$ with
$F_b=\sum_a\alpha_a N^\circ[b,a]$. The scale follows from the two basis normalizations and $d^{-2}$ in
\eqref{eq:data}. For each unit logical $\psi$, testing $\alpha\otimes\psi$ gives
$\sum_b\|F_b\psi\|^2\le\|N^\circ\|^2$. The same bound for $F_b^*$ follows by reversing the ordered pair
and conjugating $\alpha$. Restricting $F_b^{\mathsf T}$ and counting either columns or rows gives the
smaller rank. This is why the operator norm had to keep the logical input free.

Expand both arms of $S_K$ in tag Fourier coordinates. Each pair adds a Bell-transformed tag matrix unit
and local pure purity labels, with combined Frobenius norm one. In the matrix grouping the $L$ operator
indices against the remaining indices, tensoring multiplies the norm by at most that Frobenius norm.
Local purity unitaries preserve it. The two uniform lists of amplitudes have joint absolute sum at most
$2^{H_*}$. This proves \eqref{eq:rect} on the physical registers.

A scalar matrix of norm $\lambda$ contracted against inner products of two Hilbert space vector lists
costs at most $\lambda$ times their Euclidean list norms, by tensoring with identity. Apply this to the
matrix just grouped, whose norm is bounded by \eqref{eq:rect}. Schmidt decompose the message and
reference and group the probabilities into $(2^{-j-1},2^{-j}]$ for $0\le j<8n$. The omitted vector has
norm at most $\sqrt{2^k2^{-8n}}$. For each band pair use the conjugate message subspaces on the copy. The
diagonal amplitude weights cost at most $2/\sqrt{s_1s_2}$. With contractions $A$ on $L$ and $B_0$ on
$B,F$, each including its laboratory, the tested coefficients have form
\[
 \langle\phi,A_{i',i}(B_0)_{j'f',jf}\psi\rangle .
\]
The laboratory vectors may be distinct unit-ball vectors. Place one factor on each vector. The squared
list norms are bounded by $D_L$ and $D_B\min(s_1,s_2)$ by summing squared columns or rows of
contractions. Commutativity including adjoints allows the shorter reference band to be counted as input.
Pad rectangular laboratory wires by zeros as needed. Thus a pair costs at most
\[
 \frac{\sqrt{D_LD_B}}{d}\,2^{-u/150+H_*}
 \frac{2\min(s_1,s_2)}{\sqrt{s_1s_2}} .
\]
Since both dimensions are $d\,2^{H_*/2+2m}$ and $H_*+m\le u/2^{16}$, summing $O(n^2)$ pairs and paying
the omitted vector error on the two original channels proves \eqref{eq:prod}. Factoring the difference of
vector squares justifies that tail cost. In particular the full reference can accompany one local
marginal by testing identity on the other.

\subsection{Opposite factorizations}\label{sec:crossed}
Call a local amplitude factored if a contraction $\overline W$ on its laboratory first prepares a return
and memory, then $U$ acts on the memory and physical input to give the discarded environment. Bound each
such $U$ and each ordinary local amplitude by $L'\ge1$. For two product amplitudes, one on each arm and
each factored on at least one side, any joint contraction $H$ on returns and reference has pairing on
$\Delta$ bounded by
\begin{equation}\label{eq:cross}
 \epsilon(L')^4 .
\end{equation}
If the factored side agrees, prepare its two $\overline W$ outputs in separate lab vectors, placing the
prepared return with the opposite side. The factors are $U_{\rm bra}^*U_{\rm ket}$ and $H$ sandwiched
between the opposite ordinary operations. Use the two-vector version of \eqref{eq:prod} with the
reference on the latter side. Only finite wires were reindexed.

Otherwise take the ket ordinary on $L$ and factored on $B$, with the opposite choice on the bra. Let
$f_i$ be the vector after the $L$ ordinary map on input $i$ and the $B$ preparation on the ket. It
carries both returns, $L$ environment and $B$ memory. Let $g_{j'}$ be the corresponding bra vector after
the $B$ ordinary map on $j'$ and the $L$ preparation. Each column map has norm at most $L'$. For
reference indices $a,a'$ the coefficient is
\[
 \left\langle
 \big[(H^*\otimes I)(U_B^*g_{j'}\otimes\ket{a'})\big]_{j,a},
 \big[U_L^* f_i\big]_{i'}
 \right\rangle .
\]
Indeed start from the pairing of $U_L[i']g_{j'}$ with $H U_B[j]f_i$ at the indicated reference indices.
Move $U_L[i']^*$ through $H$ and $U_B[j]$, then take the adjoint of $H U_B[j]$ on the other vector. Only
cross-lab commutation and scalar wire operations enter. The common indices are both memories, returns and
laboratory space. Adjoint the whole test and exchange sides if needed so $a'$ lies in the shorter band.
Summing on $i$ and on $(j',a')$ gives squared list bounds $D_L(L')^4$ and $D_B\min(s_1,s_2)(L')^4$
respectively. Apply \eqref{eq:rect} with the same band weights. The tail costs at most $(L')^4$ times the
two trace errors. This proves \eqref{eq:cross} without a Schmidt representation of the laboratory.

\section{Four tests on prior correlations}\label{app:four}
For ordinary local composition write $M(W)$ for the unnormalized partial trace of $WW^*$ over the
returned finite wires. In the tracial array picture a right operation $W$ acts by left multiplication, a
left operation $A$ by right multiplication with symbol $\widehat A$, so $\Phi$ becomes $W\Phi\widehat A$.
The left input effect has symbol $\widehat A\widehat A^*$ and its output square $\widehat A^*\widehat A$.
We use bounded arrays. Only state amplitudes have the $L^2$ normalization of Section~\ref{sec:calc}.

\subsection{One common evaluation per row}
After inverse decoding of the local checks, the exact group
equalities in a row imply all the equalities obtained by summing
its chunks with weights $1,z,\ldots,z^{L-1}$, for any $z\in F_b$.
In particular for every $i$ the required answer is
\begin{equation}\label{eq:q15}
 \Tr_{E_0/F_b}\big(X_z h_i(y)\big),
       \qquad X_z=\sum_{j=0}^{L-1} z^j x_j .
\end{equation}
There is one \emph{common} $z$ for all $i$ of a row. Use independent
uniform choices for the four rows. This is a projection of honest
equalities for an upper bound on acceptance, with no changed
evaluation point. An estimate of independence from another
polynomial value would be false here and is not used.

Let $\widetilde\Pi$ be the product of the four transported
projectors for \eqref{eq:q15} and the two local purity pass projectors.
These commute because before the inverse checks each condition
is on its own initial label register, with its fixed returned
key and index. In particular
\begin{equation}\label{eq:q18}
 0\le\Pi\le\widetilde\Pi\le I
\end{equation}
for the actual pass projector $\Pi$, for every choice of the
four auxiliary points. No extra classical seed is stored.

\subsection{Ordered moments for heavy evaluation bins}
Use $\tr_{\rm amb}$ for the ambient trace of Section~\ref{sec:calc}. First fix a band with $\|\Phi\|_2=1$
and equal support traces $q_0>0$ on the two sides, with operator norm squared at most $2/q_0$. The
equality of support traces follows from polar decomposition. For the left word $x$ and any additional
measured label $t$ of at most $H_*$ bits, let $L_{x,t}$ be the effect symbol compressed to the original
left support. Before forming any direct sum we require, on this \emph{single} support,
\begin{equation}\label{eq:commonsupport}
 L_{x,t}\ge0,\qquad \sum_t L_{x,t}\le2^{-r}I\quad\text{for each }x,
 \qquad \sum_{x,t}L_{x,t}\le I .
\end{equation}
The last inequality follows from the contraction of the original instrument, since compression to the
common support preserves the order bound. Write $Q_t=2^{|t|}$ and $A_x=\bigoplus_t L_{x,t}$. On one
support let $\tau_0=\tr_{\rm amb}/q_0$. On the tag sum let $\tau_\oplus(\bigoplus_t
B_t)=\sum_t\tau_0(B_t)$. Thus
\[
 \tau_\oplus I=Q_t,\quad
 0\le A_x\le 2^{-r}I,\quad \sum_x A_x\le I,\quad
 \sum_x\tau_\oplus A_x\le1.
\]
For $w_0\in E_0$ let
\[
 D_{z,w_0}=\one_{(2^{-\tau}/Q_t,\infty)}
                   \left(\sum_{x:X_z=w_0}A_x\right),
 \qquad B_x=\mathbb E_z D_{z,X_z}.
\]
For fixed $z$, $\sum_{w_0}D_{z,w_0}\le 2^\tau Q_t I$ by
spectral domination. Put $a=\sum_x\tau_\oplus(A_x B_x)$.
Then
\begin{equation}\label{eq:q16}
 a^L\le \binom{L}{2}2^{-b}
           +\left(2^{-r}Q_t(2^\tau Q_t)^L\right)^{1/2}.
\end{equation}
Indeed scalar Jensen on the spectral laws of $B_x$ tested by
$A_x$, padded at zero, gives $a^L\le\sum_x\tau_\oplus
(A_x B_x^L)$. Repeated seed tuples cost at most their probability
since every ordered word contracts. For distinct $z_1,\ldots,z_L$
put $W_x=D_{z_1,X_{z_1}}\cdots D_{z_L,X_{z_L}}$.
Cauchy--Schwarz bounds the absolute sum over $x$ by
$(2^{-r}\sum_x\tau_\oplus W_x^*W_x)^{1/2}$.
The tuple of values determines $x$ by the Vandermonde determinant,
including padding. Enlarge the sum of the positive squares to
all tuples of values. Summing from the middle outward uses
$\sum D_{z,w_0}^2\le2^\tau Q_t I$ at every step. This proves
\eqref{eq:q16}. The individual words have never been interpreted as
probabilities.

Choose $(L_*+1)H_*\le r/8$. Since $L\tau\le r/8$, the second
term in \eqref{eq:q16} is at most $2^{-3r/8}$. The mass $a$ is exponentially
small, as $L$ is bounded and $b$ is linear. This is the point at
which a growing number of chunks would lose the desired exponent.

\subsection{The tracial one-row test}

For right effects $Y_y\le2^{-r}I$ with $\sum_y Y_y\le I$, put $C_y=q_0\Phi^*Y_y\Phi$ on the \emph{single}
left support. Since $\|\Phi\|^2\le 2/q_0$,
\[
 C_y\le 2^{1-r}I,\qquad \sum_y C_y\le 2I,\qquad
 \sum_y\tau_0(C_y)\le\tr_{\rm amb}(\Phi^*\Phi)=1 .
\]
This mass bound precedes repetition over tags. For $\widehat C_y=\bigoplus_t C_y$ the joint weights satisfy
\[
 \tr_{\rm amb}(L_{x,t}\Phi^*Y_y\Phi)=\tau_0(L_{x,t}C_y),\qquad
 \sum_t\tau_0(L_{x,t}C_y)=\tau_\oplus(A_x\widehat C_y).
\]
In particular $\tau_\oplus(\widehat C_y)=Q_t\tau_0(C_y)$. Consider the event that \eqref{eq:q15} equals
prescribed functions of $y,t,z$ for all $i$.

Split the amplitudes $\sqrt{A_x}$ on the left by $D_{z,X_z}$
and its complement. The first piece costs at most $2a$ in
average squared norm after the right effects, by their total cap.
For the second piece the new blocks at each $X_z=w_0$ are at
most $2^{-\tau}I/Q_t$, by compression of the bin sum. Their
total trace is at most one. This is a $\tau$-bit entropy witness
for $X_z$ including $t$.

Apply the list of Lemma~\ref{lem:constant} to the $C_y$ with trace $\tau_0$. At each step remove
the light projections on amplitudes and continue on complements.
In at most $\lceil m_0/c_0\rceil$ removals the tail has mass
at most $2^{-\rho m_0}$. On a piece removed at $i$ call the
blocks $C'_y$. Their bins at $h_i(y)$ are bounded by
$2^{-m_0+\gamma m_0}I$ and $\sum_y C'_y\le2I$.
Explicitly start with $S_y=\sqrt{C_y}$. For a chosen map $h_i$ write $P_{h_i(y)}$ for the light spectral
projection of the current bin sum. Remove the amplitude $P_{h_i(y)}S_y$ and continue with
$(I-P_{h_i(y)})S_y$. The individual caps persist by compression. Summation within each bin gives a
smaller positive operator since the projection commutes with that bin sum. Each continuation retains at
most $1-c_0$ of the current mass. The triangle inequality is applied to the arrays $\sqrt{L_{x,t}}S_y$
restricted to the tested event, with trace $\tau_0$ summed over the labels and with the left light cut
inserted between the factors when it is in force. There is no assumption that the pieces are disjoint
measurement histories.

For independent uniform $v\in E_0$ the map
$w_0\mapsto\Tr_{E_0/F_b}(v w_0)$ has exact
collision probability $2^{-b}$ on distinct arguments. This
uses nondegeneracy of the relative trace even when the extension
degree is even. At seed $v$ measure the sub-POVM with effects
$2^{m_0-\gamma m_0} C'_y$ in its bin and repeat on the
$t$ blocks. Rescale by $2^{\gamma m_0}$. This restores the
joint weights. The uniform baseline is bounded using the actual
total right effect, so the squared test on this piece costs at most
\begin{equation}\label{eq:q17}
 2^{1-b}+2^{\gamma m_0}\sqrt{2^{b-\tau}} .
\end{equation}
For the tail one must also control the sum of the low left
blocks. For each $z$ it is at most $I$. Indeed after summing first
in a bin the deleted projection commutes with the bin sum, so
compression only decreases that sum. The trace bound on the
tail therefore applies, with the direct sum over $t$ if needed.
More explicitly, \eqref{eq:commonsupport} holds on the common support, and the same holds after the bin
compressions on
each $t$. Thus there is no $Q_t$ loss in the tail.

The triangle inequality on the direct sum of tested amplitudes,
including the uniform $z$ coordinate, now gives exponentially
small success. For instance, for $b\le\min(\gamma m_0,\rho
m_0,r)/16$ we may use $2^{-b/(4L_*)}$ eventually on a band.
The cut was necessary only for the evaluation values on the
left. We did not assume that a random projected value of a
low-entropy word is uniform.

In symbols, for arbitrary prescribed targets $a_i$ the normalized-band bound is
\begin{equation}\label{eq:onerow}
 \Pr_{z,x,y,t}\big[\Tr_{E_0/F_b}(X_z h_i(y))=a_i(y,t,z)\text{ for all }i\big]
 \le 2^{-b/(4L_*)}.
\end{equation}

\subsection{Returning from a normalized band}
Return to the ambient trace $\tr=\tr_{\rm amb}$. For a general $\Phi$ cut on the right by the spectral
bands $(2^{-j-1},2^{-j}]$ of $\Phi^*\Phi$, $j\in\mathbb Z$. Write $\Phi_j$ for the arrays of squared
masses $a_j$ and support traces $q_j\le2^{j+1}a_j$. Each nonzero $\Phi_j/\sqrt{a_j}$ satisfies the
normalized hypothesis. For contractions $U,V$ and $i<j$,
\[
 |\tr(\Phi_i^*U\Phi_j V)|\le q_i2^{-(i+j)/2}\le2a_i2^{-(j-i)/2}
\]
by the $L^1$ bound on $\Phi_i$ and operator norms on the rest. Tests on $O(n)$ returned qubits expand
into $2^{O(n)}$ products of contractions by matrix units, also after local pullback. Thus gaps above $Cn$
for sufficiently large constant $C$ contribute $2^{-\Omega(n)}$ in all. Shorter gaps cost at most
$(2Cn+1)$ times the diagonal sum by Cauchy--Schwarz on the tested vectors. Take finite sums first and
pass by $L^2$ convergence. This gives an exponentially small bound from \eqref{eq:onerow} and also
permits band reductions for the whole four-row test. Keep the initial contractions and test fixed in such
a reduction. Each diagonal estimate may depend on its band.

\subsection{Moving the split tags}
\begin{lemma}[Four rows with split tags]\label{lem:fourrows}
Suppose contractions $W_A,W_B$ return the two data blocks and their split tag halves, with
$M(W_A),M(W_B)\le d\,2^{-R/2}I$.
For every fixed mask string the mean probability of passing all four projected rows at independent
uniform points is at most $2^{-\Omega_\xi(n)}$.
\end{lemma}
\begin{proof}
Reduce to a normalized band and restrict both inputs to the band supports of trace $q$, which only
decreases $M$. Apply $W_B$ first and reindex its tag halves as column indices beside the left input. The
new array $\Psi$ has rows the right data and environment. Its column support has trace at most
$q2^{H_*/2}$, and so does the support of $\Psi\Psi^*$ by polar decomposition. Its right environment
density satisfies
\[
 \Tr_{\rm right\ data}\Psi\Psi^*\le (2/q) M(W_B)
\]
by tracing the relocated wires and using $\Phi\Phi^*\le 2I/q$. Let $P_B$ project onto $\Psi\Psi^*\ge
2^{-R/12}/q$. Dropping $(I-P_B)\Psi$ costs squared norm at most $2^{H_*/2-R/12}$. Use $P_B\Psi$ as a new
prior array and $P_B$ as a right contraction on a copy of its row space with the same output wiring. It
reproduces the retained amplitude by idempotence. Its $M$ is at most $2^{1+R/12}M(W_B)$ by $P_B\le
q2^{R/12}\Psi\Psi^*$. On the left apply $W_A$ with identity on the relocated halves, then invert the Bell
transform. Its $M$ is at most $2^{H_*/2}M(W_A)$. This refactors the tested vector without a basis of a
diffuse support.

All tags are now on the left and $M\le d\,2^{-R/3}I$ on both sides. Reduce anew to normalized bands,
restricting both inputs to the respective supports of trace $q$. We continue to call the contractions
$W_A,W_B$.

\paragraph{Two rows sharing a right basis.}
Suppose each right outcome $y$ in that basis has effect at most $2^{-r}I$ and $M(W_A)\le d\,2^{-4r}I$.
Consider either rows $1,2$ or rows $3,4$. In the left computational basis let $A_x$ denote a whole row
retaining all tags. Split each input by the projection $P_x$ of $A_x^*A_x$ above $2^{-r}$. Both resulting
arrays are contractions and $\sum_xP_x\le2^r I$. The low part is small by \eqref{eq:onerow} on the first
row. On the high part the Fourier amplitude at fixed tag coordinate $t$ is
\[
 d^{-1/2}\sum_x(-1)^{p\cdot x} A_{x,t}P_x v .
\]
The horizontal matrix of $A_{x,t}P_x$ has squared norm at most $\|M(W_A)\|$. The stacked inputs cost
$2^r$ in square. Summing over the $2^{H_*}$ tag coordinates gives effect at most
$2^{-3r+H_*}I\le2^{-r}I$. Ignore the first mask test but undo its unitary. In its tag Fourier coordinate
this only shifts the left Fourier word by a function of $y$ and the tag coordinate. Linearity in
\eqref{eq:bilin} moves the shift into $a_i(y,t,z)$. This necessary effect is diagonal in those labels, so
\eqref{eq:onerow} for the second row and addition of amplitudes give at most $2^{-b/(8L_*)}$ in squared
norm eventually, also with inactive tags. The splits do not depend on the fresh evaluation points.

\paragraph{Changing the right basis.}
Set $r_B=\fl{R/40}$. Split $W_B$ on its computational rows $B_y$ at threshold $2^{-r_B}$ with high
projections $Q_y$. The low part uses rows $1,2$ by the preceding observation. For the high part drop both
first tests and undo the first two unitaries. Resolve their tag registers in Fourier bases, leaving the
corresponding output kets in place. There are $2^{H_1+H_2}$ terms. For each pair of fixed coordinates the
bras on the left are contractions and the data action is controlled by $y$, applying a unitary $D_y$ on
the left alone.

In the restricted right input corner $\sum_y Q_y\le2^{r_B}I$, so their direct-sum support trace is at
most $q2^{r_B}$. Let $A$ be the left map after those two Fourier bras. Write $G_y=Q_y\sqrt{B_y^*B_y}$ and
$B_yQ_y=V_yG_y$ by polar decomposition. Form
\[
 \Psi_y=G_y\Phi\,\widehat{D_y A},\qquad
 B_{\rm new}((v_y)_y)=\sum_y\ket y V_yv_y .
\]
The array of block rows $\Psi_y$ and this right map reproduce the high term coherently. The array has
squared norm at most one since $\sum_y G_y^2\le I$. Also
\[
 \sum_y V_yV_y^*\le2^{r_B}\sum_y B_yB_y^*=2^{r_B}M(W_B)
\]
by $G_y^2\ge2^{-r_B}Q_y$. The new map is contractive and its Fourier row effects are bounded by
$2^{r_B-R/3}I$ by the horizontal matrix estimate divided by $d$. Tracing out the left returns in the
column density of $\Psi$ gives at most $(2/q)M(W_A)$. Indeed $D_y$ acts on traced wires,
$\Phi^*(\sum_yG_y^2)\Phi\le2I/q$, and projection onto fixed bras only decreases the partial trace.

The support trace of $\Psi^*\Psi$ is at most $q2^{r_B}$ by the row support bound. Project it by $P_A$ at
values at least $2^{-3r_B}/q$. Dropping $\Psi(I-P_A)$ costs squared norm at most $2^{-2r_B}$. Use $\Psi
P_A$ as prior array and $P_A$ as the right multiplication symbol of a left contraction from a copy of its
column space. The latter has
\[
 M(A_{\rm new})\le q\,2^{3r_B}(2/q)M(W_A)\le d\,2^{-4r}I .
\]

Apply the two-row argument to rows $3,4$. Another band decomposition, if needed, only restricts the new
input supports and preserves contraction and outcome caps. The normalized one-row estimate is
$2^{-b/(4L_*)}$ in square. Short band gaps cost a polynomial, and the long-gap tail can be cut to
$2^{-2n}$. Adding the two tested norms thus leaves the stated squared bound $2^{-b/(8L_*)}$ for either
pair. Each of the $2^{H_1+H_2}$ terms has tested norm at most a polynomial times $2^{-b_2/(16L_*)}$ plus
an exponentially small truncation error. The inequality $H_1+H_2\le b_2/(1000L_*)$ absorbs this sum even
after squaring, and $b_2\le r/16$ absorbs the cut errors. Include the low part and undo both band
reductions. The index $y$ was never dephased in the high term. All reallocations precede the choice of
the last two evaluation points.
\end{proof}
\section{Splitting the physical instruments}\label{sec:split}
Fix a good $I_0$ and arbitrary local suboperations, allowing any dependence on the public index. The
operations are fixed independently of the message. When $\zeta=1$ also fix the initial and final outer
Bell labels, using the scaled suboperations of Section~\ref{sec:qq}. The original words may serve as
local controls. Write $F=1$ if and only if $X'=X$ and $Y'=Y$, regardless of $I_1$. At each original local
source value let $V$ be the local Stinespring contraction from laboratory and physical block $I$ to
return $O$ and environment. The returned label ($X'$ or $(Y',I_1)$) is a single coordinate in the
environment. No copy is read until after the split. Both physical dimensions on this side are $D_{\rm
loc}$. Feed half a normalized Bell vector on $I$ into $V$, keeping the copy $I^*$ in the environment,
giving a contraction $W$ on the lab alone. Unfolding treats $I^*$ as input and multiplies by
$\sqrt{D_{\rm loc}}$.

Let $P_0$ project onto $M(W)>D_{\rm loc}2^{-R}$. This cut may mix labels. Set $W_h=P_0W$, $W_l=(I-P_0)W$
and unfold to $V_h,V_l$. Then
\begin{equation}\label{eq:low}
 M(W_l)\le D_{\rm loc}2^{-R}I,\qquad
 V_h\ \text{is factored with }\|U\|\le2^{R/2},\qquad
 \|V_l\|\le1+2^{R/2}.
\end{equation}
Indeed take $\overline W=W_h$ into a copy of the whole environment including $I^*$ and $U$ the unfolding
of $P_0$ from the copy. Idempotence yields the factorization. In local multiplication order $UU^*=D_{\rm
loc}\Tr_{I^*}P_0$. Moreover $D_{\rm loc}\Tr_{I^*}M(W)$ sums $D_{\rm loc}$ diagonal blocks of $VV^*$,
hence is at most $D_{\rm loc}I$. Use $P_0\le2^R M(W)/D_{\rm loc}$ and subtraction. Reading a label on the
high part restricts the output of $U$. On the low part it compresses the environment bound. Both parts
use the same final measurement, so at each label their sum is the original amplitude. With Bell
insertions the low maps are themselves valid subinstruments for \eqref{eq:qreport}.

\subsection{The two low parts on tracial inputs}\label{sec:lowmixed}
On $F=0$ use independent tracial physical inputs and $W_l$ on both sides. At fixed source words the mean
probability of passing $\widetilde\Pi$ is at most $2^{-\Omega_\xi(n)}$. Indeed fix a transcript computing
equality flags and $J$ as in Section~\ref{sec:qkey} and reporting $I_1$. Its length is at most $b_*+e$.
Each fixed transcript selects a rectangle in the returned labels since every next bit is a local function
given preceding bits. Restrict the two low maps to this rectangle. Undo and check both local purity
circuits at $J,I_1$. Each resulting contraction $B$ still has $M(B)\le D_{\rm loc}2^{-R}I$ since a
coisometry on returns only decreases the environment sum.

Drop the spectrum of $G=B^*B$ below $2^{-R/8}$ at amplitude cost at most $2^{-R/16}$. On the retained
part write $B=(BG^{-1/2})\sqrt G$. The first factor has $M$ at most $2^{R/8}D_{\rm loc}2^{-R}I\le
d\,2^{-R/2}I$. Apply Lemma~\ref{lem:fourrows} on the prior vector after the two square roots, scaling by
its squared norm. These squared norms sum to at most one over transcripts since the input effects are
dominated by those of disjoint joint label rectangles. Only the exponentially small discarded costs need
be summed over up to $2^{b_*+e}$ transcripts without weights. This is absorbed by $R/16$ since $b_*,e\le
2^{-16}R$.

\section{From tracial inputs to arbitrary messages}\label{sec:real}
Let $J_c$ denote the effective returned check fields, computed from $J,I_1$ by \eqref{eq:effective},
excluding the index and the two hash words after adjustment. Their length is at most $\ell$. Write
$\Pi_{J_c}$ for the physical pass projector.
\subsection{Two expansion costs}

For fixed points, masks and local purity fields, the Fourier
expansion of the equalities in one projected row has coefficient
absolute sum one. A character of all its outputs has bilinear
phase
\[
 (-1)^{\Tr_{E_0/\mathbb F_2}
         (X_z \sum_i \lambda_i h_i(y))},\qquad \lambda_i\in F_b.
\]
Thus its data Pauli expansion is on at most $m_0$ directions per
side. This follows by expanding the function on the two linear
images in characters. The tag character is a Pauli. To conjugate
by any earlier rows, resolve their tags in Fourier coordinates.
An earlier row has its own tag on which the later test acts as
identity. Orthogonality therefore forces the same Fourier coordinate
on both arms of that conjugation. The selected data unitary is
Clifford, even for the unprojected rows. Hence the transported data
directions occupy
at most $2m_0$ left directions per row before charging tags.
Conjugate also by the tag Bell transform and local purity
circuits. A tag projector or matrix supported on tag and purity
wires adds at most twice their bit count in Pauli directions,
and all those original directions can be included together.
The product for the four rows and local checks is therefore a
sum of contractions with
\begin{equation}\label{eq:q19}
 \text{absolute coefficient sum}\le 2^{32(H_*+m)+10},
 \qquad \text{left directions per term}\le 8m_0+16(H_*+m).
\end{equation}
For example resolving both conjugating arms separately at every
row costs at most $2^{8H_*}$, and one can include the entire
tag and purity label spaces before the common final Clifford.
The count does not charge an expansion into individual data
Paulis. The number of characters is irrelevant because their
coefficients are normalized.

A linear span of $j$ Pauli directions can be moved onto at most
$j$ qubits by a local Clifford, by separating symplectic pairs
and the radical. This gives a test with at most the indicated
number of transferred left return qubits. Alternatively expanding
on these qubits costs at most $4^j$ in absolute coefficients of
products of local contractions, since each right coefficient is
a normalized partial trace after a Pauli multiplication. This is
the second expansion. It will be charged against $R$, whereas
the first expansion's coefficients are charged against $p$.
This distinction allows $m_0$ to exceed the key error exponent.

\subsection{The input copy and its control qubit}
The functional of input $\sigma$ on unfolded matrices is obtained on $W_l\otimes W_l$ by inserting $D_A
D_B\sigma^{\mathsf T}$ on the two retained Bell copies. This follows on matrix units with transpose in
the insertion basis. For $\sigma_K$, expand both tag arms of $S_K$. Each term consists of a product of
two data frames with one adjointed, local tag matrix units and rank-one local purity label projectors,
conjugated by local purity circuits and transposed. The Bell transform of a tag unit uses at most
$2^{2H_*}$ local matrix units with coefficients of modulus at most one, and $D_A D_B/d^2=2^{H_*+4m}$. The
pair of Fourier arms costs at most $2^{H_*}$. Thus the total absolute coefficient sum is at most
$2^{8(H_*+m)+4}$.

For a data Clifford of transport rank $v\le16R$, the local input and output basis changes of
Section~\ref{sec:frame} leave at most $v$ active left data qubits. The changes may differ. On Alice's
retained copy \emph{after} the environment cut put
\[
 T=\frac{\ket0\otimes U+\ket1\otimes V}{\sqrt2},\qquad
 \tr(V^*R_*U\rho)
 =2\tr\!\left[(\ket1\bra0\otimes R_*)T\rho T^*\right].
\]
Here $U,V$ are the two changes, $\rho$ the post-cut state and $R_*$ the contraction on the active
coordinates and Bob's wires with identity implicit on inactive Alice wires. Alice transfers the active
coordinates and this one control qubit once. Bob tests the off-diagonal block by trace-norm duality. The
factor two charges the matrix element, and only transferred wires count toward leakage. The tag and
purity factors add $O(H_*+m)$ qubits.

For $v>16R$, in ordinary Frobenius coordinates the norm after grouping the two sides of a single such
input term divided by $D_A D_B$ is at most $2^{-v/2}/\sqrt{D_A D_B}$. This follows from the operator
Schmidt computation since tensoring with local contractions cannot increase the normalized coefficient
and local unitaries preserve it. The two list norms in Section~\ref{sec:rect} cost at most $\sqrt{D_A}$
and $\sqrt{D_B}$ without a reference. Thus each complex term individually has product-test bound
$2^{-v/2}$, including the laboratories.

\subsection{Comparison on the projected tests}
Let $A(H)$ denote the expectation of tests $H_{J_c}$ on the changed-source branch of $V_l\otimes V_l$
with input $\sigma_K$, averaged over the actual words and summing the actual return labels. Let $B(H)$
denote the same quantity with independent tracial physical inputs. For the necessary test include the
average over the four independent evaluation points in both functionals. We claim
\begin{equation}\label{eq:q20}
 |A(\widetilde\Pi)-B(\widetilde\Pi)|
                               \le 2^{-\Omega_\xi(n)}.
\end{equation}
For each small-$v$ term fix guesses of $K,J_c$ and a term from \eqref{eq:q19} before choosing the local
transfers. With the two Bell-inserted low contractions send to Bob the indicated input-copy and return
qubits. They are disjoint and, including the control and a success bit for completion of a suboperation,
use at most $16R+8m_0+32(H_*+m)+8<h/4$ qubits. All guess-dependent preparations are local. Bob retains
his success flag and $I_1$. On change his comparison register in \eqref{eq:qreport} contains $J$, so he
can check the guess of $J_c$ by \eqref{eq:effective}. In particular $I_1$ is never guessed. Test both
guesses and the indicated contraction. Replacing $K$ by an independent uniform key costs at most a
constant times $2^{-p/3}$ per term, also for complex tests. Summing over the guesses and coefficients
costs at most
\[
 2^{2\ell+40(H_*+m)+20-p/3}.
\]
Each comparison represents a functional on the same unprocessed outputs of the two low contractions.
Local changes leave all label and success probabilities unchanged. Thus summing the independent-key sides
averages only the input key and retains the actual returned check fields.

For $v>16R$ use the second expansion in \eqref{eq:q19}. The absolute coefficient sum for this step pays
$4^j$ for $j\le8m_0+16(H_*+m)$ active directions in addition to the first expansion. Each product test
has the $2^{-v/2}$ bound just proved. In the unfolded
maps charge $(1+2^{R/2})^4$ for the norms. At fixed original words
the rectangle count is at most $2^{b_*+e}$. The total, on both
inputs, is bounded by
\[
 2^{b_*+e+16m_0+80(H_*+m)+24}
                   (1+2^{R/2})^4 2^{-8R}.
\]
This proves \eqref{eq:q20} by Section~\ref{sec:param}. Indeed $2\ell+40(H_*+m)\le72(H_*+m)\le72p/4096$
and $b_*+e+16m_0+80(H_*+m)+2R<3R$. Finally
for the real message in place of $\sigma_K$, the same rectangle
and product expansion now costs at most that prefactor with
$2^{-8R}$ replaced by $\epsilon$. The product estimate of
\eqref{eq:prod} applies to any message marginal. By \eqref{eq:q18} and
Section~\ref{sec:lowmixed}, the squared accepted norm of the two low parts on
the real input is exponentially small. There is no approximation
error multiplied by an unfolded norm, and no conditioning on a
successful decoded branch.

In particular the projected estimate bounds the full accepted vector on a purification by positivity,
without any factor depending on the size of the reference.
\section{One simulator for both quantum branches}\label{sec:qqend}
\subsection{Changed source words}
On $F=0$ expand the product by \eqref{eq:low}. Delete the low--low amplitude by Section~\ref{sec:real}.
The full accepted vector has norm at most one, so factoring the difference of squares costs
$2^{-\Omega_\xi(n)}$ in full norm. This holds on a purification, with coins and outcomes in orthogonal
summands. In each of the nine pairings of the three remaining terms each arm has a factored side. At
fixed source and return labels pull a decoded joint contraction back through the accepting decoder and
use \eqref{eq:cross} with $L'=1+2^{R/2}$. Final label projections on environments can be included in the
last maps. Summing even over all $2^{2h+e}$ returns costs at most
\[
 9\,2^{2h+e}(1+2^{R/2})^4\epsilon=2^{-\Omega(n)}
\]
since $2h+2R+e+O(1)<u/512$ eventually. The comparison replaces the input by $\sigma_K$, which equals
$\mathcal C_K(I/2^k)$ exactly. Restore the deleted term on this input. For the subnormalized accepted
changed-source map $\mathcal B_0$ we obtain
\[
 \|\mathcal B_0-\mathcal B_0\circ\Dep\|_\diamond\le2^{-\Omega_\xi(n)} .
\]
Here $\Dep$ replaces the logical message by normalized identity. There was no restriction on the message eigenvalues.

\subsection{Unchanged source words}
On $F=1$ but $I_1\ne I_0$, drop Alice's operation, the source restrictions and all tests except index
change and Bob's purity test in bounding the accepted square. This positive upper bound uses only the
fixed index, $Y,K$, Bob's operation and his reduced input. By \eqref{eq:prod} replacing the input by
$\sigma_K$ costs at most $\epsilon$. Now use \eqref{eq:qreport} for identity word operations to replace
$K$ by an independent uniform key at cost $2^{-p/3}$. It applies to the resulting scalar probability
function of $Y,K$ even though these fields are used for both preparation and testing.

Reparametrize by $z_{\rm eff}$ in \eqref{eq:effective}. Holding it and the fields other than $z,r_0,t_0$
fixed makes the sent state and operation independent of the still uniform $r_0,t_0$. For any particular
altered $I_1$ the required label is
\[
 z_{\rm eff}+t_0(P_{I_1}(r_0)+P_{I_0}(r_0)).
\]
The polynomial difference is nonzero of degree at most $n$. By the root bound and uniform multiplier
every value has probability at most $(n+1)2^{-m}$. The test projectors at different labels are orthogonal
by transport of computational projectors through the same unitary. Sum the averaged tests against the
actual masses of returned indices, giving this same bound altogether, without a factor $2^e$.

On $F=1,I_1=I_0$ expand the branches returning the original labels in Paulis and retain their identity
coefficients on the laboratories. Remove nonidentity terms first on the left with full right amplitude,
then on the right with the left identity coefficient. For each squared error drop the opposite
contraction and test and the inner tests. The nonidentity sum has norm at most two. Replacing by
$\sigma_K$ and then independent uniform $K$ costs at most $4\epsilon+4\,2^{-p/3}$ by the two one-sided
estimates. At fixed purity matrices and labels, averaging the four row masks gives mixed data and tag
halves, since $\sigma_K$ starts from tracial data. In this independent experiment the lab marginal is the
same for all these choices, and the effective labels are independent uniform. Lemma~\ref{lem:purity} thus
gives squared error at most $(2n+1)2^{-m}$ in addition to those costs. Add norms and factor squares to
restore the joint trace comparison. The retained operations act only on the laboratory, giving exact
recovery with a nonnegative input-independent weight.

\subsection{Normalization and resources}
\begin{proof}[Conclusion of the proof of Lemma~\ref{thm:qq}]
At a good index, before any restoration of outer Bell coordinates, the total accepted error is at most a
constant times
\[
 2^{-\Omega_\xi(n)}+9\,2^{2h+e}(1+2^{R/2})^4\epsilon
 +\sqrt{(2n+1)2^{-m}+4\epsilon+4\,2^{-p/3}} .
\]
The unchanged comparisons sum to a nonnegative multiple of identity. On change take the actual accepted
changed map on the normalized identity, times trace. At a bad original index take the zero comparison, at
cost at most its mass. Average the positive coefficients at their original weights. For $\zeta=1$ also
restore the outer Bell branches at total cost factor at most $16$. This proves \eqref{eq:accepted} for
contractions, including branches of arbitrarily small probability. Proposition~\ref{prop:tracial} with
success flags and the compactness observation after Lemma~\ref{lem:lift} give the same bound at fixed
wire sizes in the original model.

\paragraph{Exponential margin.}
For a quantitative bound reduce $c_f$ if necessary before the tag choices so the bad-index fraction is at
most $2^{-c_f n/2}$ eventually, by the union bound in Section~\ref{sec:null}. Set
\begin{equation}\label{eq:lambda}
 \Lambda_n=\min\{\fl{c_f n},R,p,m,\fl{b_1/L_*}\}.
\end{equation}
There is $a_\xi>0$ with $\Lambda_n\ge a_\xi n$ eventually. Here are deliberately relaxed exponents for
the preceding estimates. The norm bounds for the first pair of rows and for the second pair after
resolving earlier tags have exponents at least $b_1/(24L_*)$ and $(1/30-1/1000)b_2/L_*$. Indeed the
two-row squared estimate gives $b_i/(16L_*)$ in norm before resolving the tags, and $H_1+H_2\le
b_2/(1000L_*)$. The two spectral cuts cost norms at most $2^{-r_B}$ and $2^{H_*/4-R/24}$. Discarding
small effects over the rectangles costs at most $2^{1+b_*+e-R/16}$. The band losses are polynomial with
exponential tails whose exponents can be made arbitrarily large by increasing the gap cutoff. Each of
these exponents before polynomial losses is at least $\Lambda_n/64$ eventually, so the independent-input
norm is at most $2^{-\Lambda_n/128}$.

The two squared-test comparisons of Section~\ref{sec:real} cost at most $2^{-p/4}+2^{-5R}$ and
$2^{-u/512}$ eventually. Taking square roots, including the nine pairings, the purity errors, the bad
indices and either fixed choice of $\zeta$, gives the conservative bound
\begin{equation}\label{eq:qqdelta}
 \delta\le 2^{-\Lambda_n/4096}.
\end{equation}
Apply Lemma~\ref{lem:lift} at $b=0$ for Lemma~\ref{thm:qq}. For total length $N=2n$ or $2n+1$ even
$b\le(a_\xi/2^{16})N$ leaves error $2^{-\Omega_\xi(N)}$. The odd position is fixed padding, absorbed in
local workspace on input and discarded on return.

Each wire before odd padding has length $w+H_*/2+2m+h+e+\zeta=n$. By \eqref{eq:q14},
\[
 \frac{k}{N}=\frac12-\frac{u+h+H_*/2+2m+e+\zeta+(N-2n)/2}{N}\ge\frac12-\xi
\]
eventually by $\alpha_0<\xi/4$ and Section~\ref{sec:param}. For fixed slack the tree has constant depth,
the monotone matchings use rational comparisons and the grids have deterministic enumeration. Linear
algebra, field arithmetic and reversible circuits all have polynomial cost. The decoder regenerates the
gate list at the returned index including fallback and inverts it exactly. No spectral cut, auxiliary
evaluation test or simultaneous rank check is performed by the algorithms.
\end{proof}
\paragraph{A check by completion.}
For the computational source fields ($\zeta=0$) one may also reset a locally failed operation to an
independent normalized identity on its whole share. Measuring its source and index leaves its physical
block tracial and independent of the other share. Conditional on the returned labels, inverting the
selected local purity circuit preserves that identity. The two $m$-bit tests then pass with probability
$2^{-2m}$. Branches with at least one reset have total pre-reset mass at most one, so their additional
accepted diamond norm is at most $2^{-2m}$. For a completely positive map this norm is the maximum
success probability, by dilation. The direct proof of \eqref{eq:qqdelta} does not require this completion.

\section*{Scope of the finite checks}
\phantomsection\addcontentsline{toc}{section}{Scope of the finite checks}
The accompanying program checks exponent arithmetic and selected finite instances
of the constructions. The packet tests include all fixed-point-free partial injections
on four vertices under the symmetric group, two shears over the four-element field,
a small CSS check matrix, a centered hash matrix and color identities over the
sixteen-element field. They also cover the one-qubit example in
Section~\ref{sec:stop}, the swap sign, polynomial divisions, traffic and rank
inequalities.

Further tests enumerate small causal diagrams, lattice placements, alternating
forms, list comparisons and conflict graphs. They check the signed Fourier
coefficients of a short pad distribution, a rational instance of the operator
comparison, Pauli syndromes, the Bell statistic, the strict one-qubit
Clifford gap in Section~\ref{sec:covariance}, cut multiplicities, small
copied-slot laws, tower fibers and parameter margins. The program reads
the active source, checks the order of the results, references and
citations, and compares selected local formulas with exact arithmetic.

The scattered-group checks enumerate failure patterns for truncated
interpolation, ordered edge lists, conditional affine placements and
seed filters. They also test field shifts, limited independence,
Bell contractions, all four adaptive read sites, tag syndromes,
each of the 64 corrected matrices in a two-site example, their
four record averages and the restriction of a twirled column.
The isometry checks cover polynomial layouts, successive dephasing,
terminal catalogues selected by the returned key, recovery on matrix units,
the failure flag with an entangled reference, signed deletion, Bell tests, exact projection
distances, graph counting, field products, paired actions, tag and
Pauli averages, parameter inequalities and endpoint reachability.
Separate checks compare both blocks of a failure example with a
reference and the signed truncation with its absolute-weight bound.
Source digests cover the normalized active text from the preamble
through the bibliography. They detect changes to the text and do
not establish the truth of an equation. The program reports the
total only after completing the ordered list of checks.

The finite examples do not certify general operator inequalities, diamond norms,
asymptotic error exponents or circuit depth. In particular, the reversible walk
example does not establish an infinite expander family, and the tower arithmetic
does not prove the genus formula. The proof of \eqref{eq:H} is analytic.
The two-share argument is proved in Appendices~\ref{app:keys}--\ref{sec:qqend}.
The monotone expansion theorem~\cite{BY}, the circuit mixing bound~\cite{BHH}
and the tower genus bound~\cite{GS} are published mathematical inputs.
References to unrefereed work give context and attribution. All
estimates adapted from that work are proved in this paper.
The computational statements assume the decisional indistinguishability
specified in Section~\ref{sec:generator}.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\paragraph{Licenses.}
The manuscript and its source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The verification program is licensed under MIT.

\begingroup
\small
\phantomsection
\endgroup
\end{document}